\documentclass[11pt,oneside,openany,letterpaper]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\pdftrailerid{}
\input{glyphtounicode}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{3.5em}}
\makeatother
\usepackage{microtype,booktabs,graphicx,xcolor,geometry,fancyhdr,enumitem}
\usepackage{titlesec,caption,needspace}
\usepackage[unicode,pdfencoding=auto,hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{152E43}
\definecolor{sea}{HTML}{00645F}
\definecolor{brick}{HTML}{913D22}
\definecolor{slate}{HTML}{425B6D}
\definecolor{ruleblue}{HTML}{9FB5BE}
\hypersetup{pdftitle={Deciding isotopy of surfaces and surface links in three-space and the three-sphere},
  pdfsubject={Boundary extension, relative Heegaard splittings and marked group diagrams},
  colorlinks=true,linkcolor=sea,citecolor=brick,urlcolor=sea,linktoc=all,
  bookmarksopen=true,bookmarksopenlevel=0}
\setlist{itemsep=.26em,topsep=.36em,parsep=0pt,leftmargin=1.9em}
\setlist[itemize]{label={\color{sea}\textbullet}}

\titleformat{\chapter}[display]
  {\normalfont\raggedright\bfseries\color{ink}}
  {\color{sea}\sffamily\small CHAPTER\enspace\thechapter}{6pt}
  {\fontsize{23}{26}\selectfont}
  [\vspace{4pt}{\color{ruleblue}\titlerule}]
\titleformat{name=\chapter,numberless}[display]
  {\normalfont\raggedright\bfseries\color{ink}}
  {}{0pt}{\fontsize{23}{26}\selectfont}
  [\vspace{4pt}{\color{ruleblue}\titlerule}]
\titlespacing*{\chapter}{0pt}{-18pt}{18pt}
\titleformat{\section}{\large\bfseries\raggedright\color{ink}}
  {\textcolor{sea}{\sffamily\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .55ex minus .2ex}{.95ex}
\titleformat{\subsection}{\normalsize\bfseries\raggedright\color{sea}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{2ex plus .5ex}{.7ex}

\renewcommand{\sectionmark}[1]{\markright{\thesection}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleblue}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{sea}\thepage}%
  \renewcommand{\headrulewidth}{0pt}}
\newcommand{\statementtext}[2]{#2}
\newcommand{\assertion}[1]{\par\Needspace{3\baselineskip}\addvspace{.76\baselineskip}\noindent\phantomsection
  {\bfseries\color{ink}\let\sref\statementtext #1}\enspace\ignorespaces}
\newcommand{\topic}[1]{\par\Needspace{3\baselineskip}\addvspace{.57\baselineskip}\noindent
  {\bfseries\color{sea}#1}\enspace\ignorespaces}
\newcommand{\pf}{\par\addvspace{.42\baselineskip}\noindent\textit{Proof.}\enspace\ignorespaces}
\newcommand{\qend}{\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak
  \hfill{\color{sea}\ensuremath{\square}}\par\addvspace{.42\baselineskip}}
\newcommand{\sref}[2]{\hyperref[#1]{#2}}

\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Conf}{{\mdseries\scshape Configuration}}

\newcommand{\F}{\mathbb F}

\newcommand{\Out}{\operatorname{Out}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\hit}[2]{\hyperref[#1]{#2}}
\newenvironment{procedure}[1]{\par\addvspace{.68\baselineskip}\begingroup
  \small\sffamily\raggedright\setlength{\parindent}{0pt}
  {\color{ruleblue}\hrule}\vspace{5pt}{\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}}
  {\par\vspace{5pt}{\color{ruleblue}\hrule}\endgroup\par\addvspace{.7\baselineskip}}
\newcommand{\step}[2]{\hangindent=\dimexpr#1em+1em\relax\hangafter=1\hspace*{#1em}#2\par}

\let\finish\qend
\let\claim\assertion
\newcommand{\fig}[3]{\begin{figure}[htbp]
 \centering\includegraphics[width=#2\linewidth]{figures/link-#1.pdf}
 \caption{#3}\label{fig:link-#1}
 \end{figure}}
\newcommand{\result}[2]{\par\Needspace{4\baselineskip}\addvspace{.8\baselineskip}
 \noindent\phantomsection\label{result:#1}{\bfseries\color{ink}Theorem #1\enspace
 \textnormal{\color{sea}\sffamily\bfseries #2}}\par\nobreak\smallskip\noindent}
\newcommand{\introtitle}[1]{\section*{#1}}
\begin{document}
\let\originalsection\section
\renewcommand{\section}{\par\Needspace{5\baselineskip}\originalsection}
\thispagestyle{plain}
\pdfbookmark[0]{Title and abstract}{title}
\begingroup
\parindent=0pt
{\sffamily\small\bfseries\color{sea}GEOMETRIC TOPOLOGY\hfill RESEARCH PREPRINT\par}
\vspace{6pt}{\color{ruleblue}\hrule}\vspace{20pt}
{\fontsize{25}{29}\selectfont\bfseries\color{ink}\raggedright
Deciding isotopy of surfaces and\\
surface links in three-space and\\
the three-sphere\par}
\vspace{15pt}
{\sffamily\small\bfseries\color{sea}ABSTRACT\par}\nobreak\smallskip
\endgroup
\noindent
We propose a uniform algorithm to decide whether two compact connected
tame surfaces in $\mathbb R^3$ or $S^3$, given by finite PL models, are
ambient isotopic. The surfaces may have arbitrary genus and any number
of boundary circles. We also treat ordinary isotopy and prescribed
endpoint maps. The closed case in three-space addresses Problem 3.32 of the Kirby list \emph{K3}.

The main difficulty is to choose a single surface map that extends over
the cut manifold. We reduce the simultaneous extension equations to
integer conditions, surface maps of lower complexity and a relative
Heegaard splitting problem. The central argument constructs finite
lists of splittings with a procedure to recognize the class of a given
splitting. It treats ordered splittings and a marked one-sided version.

We extend the algorithm to finite disjoint unions, allowing arbitrary
linking, nesting and mixtures of free and prescribed maps. We give
independent algorithms for prescribed maps and for six types of free
component, including tori. For torus gluings along a forest we compute
the entire set of boundary matrices. Finally we extend the fundamental
tree of Bellettini, Paolini and Wang to include surfaces with boundary.
The completeness proof for the resulting marked group diagram is
independent of splitting recognition.

\par\medskip
{\noindent\small\color{slate}\textsc{MSC 2020}\enspace 57K35, 57K30, 57K10
\hfill\textit{Keywords}\enspace Isotopy, boundary maps, Heegaard splittings\par}
\medskip{\color{ruleblue}\hrule}
\par\bigskip
\phantomsection\label{introduction}
\addcontentsline{toc}{chapter}{Introduction}
\markboth{Introduction}{}
{\noindent\Large\bfseries\color{ink}Introduction\par}\nobreak\medskip
\noindent
Cut the three-sphere along a closed connected surface and compare the
two resulting manifolds with those obtained from a second surface.
Suppose we can match the pieces in pairs. Can we choose the matches to
agree on their common boundary? This is the obstruction singled out by
Lackenby in \cite[Problem 3.32]{K3}. A piece may admit infinitely many
boundary actions. Checking the restrictions of one pair of matches can
miss a solution, while trying pairs in succession need never certify
failure.

We address this issue by keeping the maps on the common surface
as variables until their restrictions on both sides have been
imposed. The same point of view works when the surface has a
boundary and the two local sides belong to a single region.

\vfill
\noindent{\small\sffamily\color{slate}%
\sref{result:A}{A\enspace Connected surfaces}\hfill
\sref{result:B}{B\enspace Prescribed maps}\hfill
\sref{result:C}{C\enspace Finite choices}\par}
\smallskip
\noindent{\small\sffamily\color{slate}%
\sref{result:D}{D\enspace Simultaneous isotopy}\hfill
\sref{result:E}{E\enspace Marked group diagrams}\hfill
\sref{proofroute}{Guide to the proof}\par}
\clearpage
\introtitle{What the algorithm decides}
An input surface is a subcomplex of a finite triangulated oriented
three-sphere. For three-space we also mark a point of the complement,
representing infinity. We use the term \emph{tame} for an embedding
carried to a polyhedral one by an ambient homeomorphism. The finite
model is supplied, including the marking of the surface up to isotopy
when required. We make no algorithmic assertion about converting
arbitrary topological presentations to finite models.

There are two independent choices. In the \emph{image} problem we
may choose the final correspondence of points. For embeddings
$e_0,e_1$ of the same source we can instead require the correspondence
$e_1e_0^{-1}$, given by a PL map on subdivisions. An \emph{ambient}
isotopy moves the entire space starting at the identity. An
\emph{ordinary} isotopy is a continuous path of embeddings, with no
local flatness assumption on intermediate images. We impose all
correspondences at the endpoint only. In particular, the boundary
circles can move during the isotopy.

\result{A}{Connected surfaces}
For compact connected tame surfaces with these data, there is a
uniform decision procedure for both endpoint problems and both
notions of isotopy in $\mathbb R^3$ and $S^3$. The surface can be
closed or have nonempty boundary, including the nonorientable case
with boundary. There is no genus bound in the input convention.
For each endpoint problem the two notions of isotopy give the same
answer.

This is \sref{st:17.1}{Theorem~17.1}. In genus zero the closed
problem uses Schoenflies. In genus one the meridian of a solid torus
relates it to marked knot exteriors and classical recognition
\cite{Hak,Hem,Mat}. Baroni treats genus two in the sphere, including
the oriented comparison \cite[Theorem 4.1 and Remark 4.2]{Bar}.
The argument here uses his results on boundary actions. It does not
need a knot isotopy decision as an oracle. The equivalence of endpoint
questions uses Craggs's small ambient isotopies \cite{Cra,CraI} and
Bing's approximation theorems \cite{Bing,BingC}. It asserts nothing
about extending a particular path through wild embeddings.

For a \emph{surface link} take a finite disjoint union of such
surfaces, disjoint also at their boundaries. We allow any specified
finite list of component bijections, for instance those respecting
labels. In each bijection a component may have a prescribed endpoint
map or be left free. Every intermediate embedding is an embedding of
the whole union. This simultaneous requirement already matters for
two thin annuli whose cores form a Hopf link. Each annulus can look
exactly like its counterpart in a split pair.

\result{B}{Prescribed maps on a link}
If every component map is given, realizability is decidable without
a splitting calculation. From a finite list of candidate maps the
procedure returns precisely those that occur.

See \sref{st:18.1}{Theorem~18.1}. The point is that the complementary
regions may be reducible and that disjoint boundary components of one
region impose conditions on the \emph{same} homeomorphism.

\result{C}{Finite choices and torus equations}
Suppose every free component is a sphere, torus, disk, annulus,
M\"obius band or pair of pants. Prescribed components are unrestricted.
For each matching of components and sides the algorithm computes the
finite set of tuples of isotopy classes on the entire cut boundary
that can occur. In particular it decides simultaneous isotopy.

For the separate gluing problem of \sref{sc:19.6}{\S19.6}, take
oriented irreducible pieces with nonempty torus boundary, each
individually embeddable in $S^3$. Pair boundary components along a
forest and prescribe the maps on unpaired components. For a fixed
matching respecting this decomposition, the tuples of compatible
boundary matrices form an effectively computable finite union of
translates of integer lattices. Here the set can be infinite.

These statements are \sref{st:19.1}{Theorem~19.1} and
\sref{st:19.6}{Theorem~19.6}. They use different properties of tori.
In the sphere a torus considered alone has two homology kernels
forming a basis up to signs. In a forest of abstract gluings,
propagation from the ends of paths replaces that basis argument.
Neither procedure invokes the relative splitting assertion.

\result{D}{Simultaneous isotopy in arbitrary genus}
With no restriction on the types of the free components, simultaneous
isotopy is decidable in either ambient space, for ordinary and ambient
isotopy. On a positive input one can recover an orientation-preserving
PL homeomorphism realizing the requested endpoint.

The reduction in \sref{st:20.1}{Theorem~20.1} and the algorithm in
\sref{st:20.2}{Theorem~20.2} distinguish two issues. One can place
all the boundary conditions simultaneously in the sphere without
using splitting recognition. Solving the resulting equations in
general uses the intermediate configuration calculation in the proof
of Theorem~A. Applying the connected decision separately to the
components would lose the linking information. In \sref{sc:20.2}{\S20.2}
even the three pairwise answers miss a nontrivial word in a free group.

\result{E}{A marked group diagram}
There is a computable complete invariant with one fundamental group
for each complementary region, peripheral homomorphisms from the
cut boundary, and the incidence and marking data of
\sref{sc:21.2}{\S\S21.2}--\sref{sc:21.3}{21.3}. Completeness means equivalence of the two existence questions. We need not realize each given regional group isomorphism. The isomorphism rules allow the same choices of assignments and prescribed maps as
in Theorem~D. Isomorphism is decidable under the promise that the
inputs are realizable.

For a closed union this recovers the fundamental tree of Bellettini,
Paolini and Wang \cite{BPW1,BPW}, with the corresponding conventions
on the exterior and on labels. A bordered component contributes the
group of its closed double and the action of its sheet involution.
Even a disk, whose double has trivial fundamental group, retains an
incidence. Completeness (\sref{st:21.1}{Theorem~21.1}) uses no
splitting recognition. The decision in \sref{st:21.8}{Corollary~21.8}
uses a geometric decision after recovering realizations. We do not
decide which abstract diagrams arise from embeddings.

\introtitle{From a motion to equations on the cut}
Consider a fixed matching of sides of closed connected surfaces.
Choose reference matches, with boundary classes $p,q$ from the
source surface to the target. Let $G_A,G_B$ be the respective
restriction images of the target pieces in the mapping class group
of the target surface. The problem becomes
\[
             G_Ap\cap G_Bq\ne\varnothing
       \quad\Longleftrightarrow\quad
             pq^{-1}\in G_A G_B .
\]
Here $G_A G_B$ is a set of products, one factor from each group. The order matters. In the standard genus-one
splitting the two pieces preserve different primitive slopes. The
matrix example in \sref{sc:0.3}{\S0.3} shows why searching the
subgroup generated by their actions would give the wrong test.
In $S^3$ we can try both matchings of sides. In $\mathbb R^3$ we
have to match the sides containing the marked points. Moving one
point inside the matched open region then suffices.

With boundary there is a single cut piece for a connected surface.
Transporting a local orientation labels the two approaches to an
interior point. At a boundary circle, or \emph{rim}, the approaches
join. If $\rho,\rho'$ are the projections of the cut boundaries to
the two surfaces, a proposed homeomorphism $f$ has a forced
orientation-preserving lift $L(f)$ with
\[
                        \rho' L(f)=f\rho .
\]
A seam is the circle where the two approaches join. To impose the
lift we remove a narrow strip from each rim and use the horizontal
boundary of an interval bundle over the remaining surface. The
bundle can be twisted. On the intervening annuli the map is fixed
by the rim data. Twists of the base can remain in the trimmed
surface, but an extra free twist at a seam would change the
extension problem. The framed annuli in \sref{sc:0.7}{\S0.7}
illustrate the error.

For a union, cut along every surface at once. The closed components
form the edges of a tree of complementary regions. Each bordered
component contributes its double at one vertex. Mark the vertex at
infinity in three-space. For any fixed assignment, let $E_v$ mean
extension across region $v$, and let $x$ list the free maps.
The order of quantifiers is
\[
                \exists x\quad \bigwedge_v E_v(x).
\]
We can separate reducing spheres inside the regions while retaining
all boundary restrictions. Each cut creates one more piece with
old boundary. There are $n+c$ old boundary components for $n>0$
surfaces of which $c$ are closed, and $c+1$ initial regions.
Consequently at most $n-1$ cuts occur. Reassembly relative to those
old boundaries and realization of all bundles in the cut spheres
are the steps that let the same equations handle linked surfaces.

\introtitle{How the algorithm disposes of infinite choices}
Chapters~\sref{ch:1}{1} and \sref{ch:2}{2} isolate the calculation.
When the maps are fixed except on disjoint annuli, the remaining
unknowns are integers. Extendible powers form the empty set or a
coset of a computable lattice. If two twists are paired, the same
integer occurs at both places. Solving separately for each boundary
component would discard that equality.

A free map on a more complicated surface is kept as a surface map.
A forced curve system allows us to cut the surface and record the
remaining twist powers. Product regions can identify unknowns, and a
closed chain of such identifications calls for a separate argument.
When both ends of a product compress, take their maximal relative
compression bodies. Joining them across the product gives an ordered
Heegaard splitting. A compressible horizontal boundary of a twisted
bundle gives the one-sided analogue. We must compute which boundary
actions survive when a homeomorphism has to preserve this splitting.

Here is where the main proof is concentrated. For the irreducible
regions specified in \sref{relative}{the relative splitting assertion}
we fix the whole boundary, bound the Euler genus and ask for a
finite list of classes under homeomorphisms, with a procedure to
locate each given splitting in the list. The ordinary sides are
ordered. In the one-sided case we retain an orientation of the
determinant line of first homology of the capped surface. These
regional equivalences are used to solve a global isotopy problem.

The starting points are thin position \cite{ST} and amalgamation
\cite{Sch,Lac}. For methods using auxiliary arcs and paths of
surfaces, see Bachman \cite{Bac} and Johnson \cite{Joh}. Here a
comparison has to preserve boundary values and, in the one-sided
case, the covering symmetry and the homological marking.

A list meeting every class would leave open whether two entries
represent the same class. Our procedure describes a splitting by
systems of levels and lowers those systems by elementary changes.
The finite comparison graphs serve two purposes. Every edge must
preserve the actual output, and all ways of reading a presentation
must reach a single graph component. The latter requirement includes
presentations introduced solely to implement a local comparison.
Together with connectivity of presentations this gives recognition
by \sref{st:0.10}{Lemma~0.10}.

There are two inductions to keep apart. For the boundary equations
we decrease a multiset of complexities of free surfaces, grouping a
product substitution with the compressions it enables. For splitting
recognition the principal parameter is the weight of an enclosing
manifold cut into geometric blocks. At a hyperbolic block some
operations instead shorten the list of sutures at fixed weight.
The incompressible case of the boundary equations is available
\emph{before} the splitting calculation and is used inside it.
This order is essential to avoid calling the original decision
problem on itself.

\introtitle{What the algebra records}
For a region $v$ let $G_v$ be its fundamental group. Each incident
cut boundary component $D$ gives a homomorphism
$k_D:\pi_1D\to G_v$ up to conjugation. Send the oriented class of $D$
to $H_2(G_v;\mathbb Z)$ by the classifying map followed by $k_D$,
and denote its image by $z_D$. A sphere contributes zero. Consider
\[
      \mathcal R_v=\ker\!\left(
        \mathbb Z^{\{D\text{ at }v\}}\longrightarrow H_2(G_v;\mathbb Z),
        \quad (a_D)_D\longmapsto\sum_D a_D z_D\right).
\]
Two boundary components belong to the same irreducible factor
precisely when their coordinates agree on every vector of
$\mathcal R_v$. Each factor contributes a relation from its relative
fundamental class. Asphericity in the nonspherical cases and
retractions onto the free factors show that these are all the
relations. This is \sref{st:21.3}{Proposition~21.3}.

For example, take thin annuli around a Hopf link, add a separate
unknotted annulus and put a disk in another ball. In this order the
four arrows have class images $z,-z,0,0$, where $z$ generates the
second homology of the region group $\mathbb Z^2*\mathbb Z$. Thus
$\mathcal R_v$ consists of $(a,a,b,c)$. The last two arrows are
distinguished even though both class images vanish. Factoring out
the normal closure of the other boundary images then recovers the
group belonging to any one block. The point of retaining a common
regional group is that the boundary partition can be read from it.

This characterization is used in the completeness proof. We do
not need an algorithm for computing second homology from an arbitrary
finite presentation. With the realization promise we can instead
search for marked geometric models, where reducing spheres give the
partition directly.

\clearpage
\introtitle{Reading the proof}\phantomsection\label{proofroute}
Chapter~\sref{ch:0}{0} develops the cut model, examples and
connected invariants. The procedures \texttt{MatchSurfaces} and
\texttt{CompareLinks} can be read first in
\sref{sc:17.1}{\S17.1} and \sref{sc:20.12}{\S20.12}.
The following routes give the main steps behind those calls.

\begin{itemize}
\item \textbf{Boundary actions.} After Chapters~1--2,
\sref{ch:3}{Chapters 3}--\sref{ch:5}{5} develop the moves,
the data at disks and the passage from relative recognition to
actions on a variable boundary. \sref{ch:6}{Chapters 6}
and \sref{ch:7}{7} construct the ambient induction and specify
which comparisons may be delegated to smaller regions.
\item \textbf{Recognition.}
\sref{ch:8}{Chapters 8}--\sref{ch:12}{12} treat the hyperbolic
case. Piece counts leave a possible unbounded collar near a torus. We must compare different openings of that collar.
\sref{ch:13}{Chapters 13}--\sref{ch:16}{16} use annular tests in
the remaining cases. Here winding can grow while the number of
strands stays bounded. The two recognition proofs end at
\sref{st:12.2}{Proposition~12.2} and
\sref{st:16.2}{Proposition~16.2}. The inductions are assembled in
\sref{sc:17.4}{\S17.4}.
\item \textbf{Links and direct algorithms.}
\sref{ch:18}{Chapter~18} treats the common cut and fixed maps.
\sref{ch:19}{Chapter~19} uses the two slopes and then solves the
forest equations. \sref{ch:20}{Chapter~20} proves the general
reduction and decision, including additional cases where a
prescribed end of a product forces the other end.
\item \textbf{Classification.}
\sref{ch:21}{Chapter~21} realizes commuting outer actions by lifts.
Relations among the images of oriented boundary classes in second
group homology recover the irreducible factors of each region.
Quotients recover the individual group maps. Realizing each whole
boundary map and reassembling the factors proves completeness.
\end{itemize}

\medskip
\noindent{\small\renewcommand{\arraystretch}{1.26}%
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Conclusion} & \textbf{Proof} & \textbf{Splitting recognition}\\
\midrule
\sref{result:A}{A}\quad Connected images & \sref{sc:17.4}{\S17.4} & In general\\
\sref{result:B}{B}\quad Prescribed maps & \sref{sc:18.8}{\S18.8} & No\\
\sref{result:C}{C}\quad Finite choices and forests & \sref{sc:19.5}{\S19.5}, \sref{sc:19.11}{\S19.11} & No\\
\sref{result:D}{D}\quad Simultaneous reduction & \sref{sc:20.8}{\S20.8} & No\\
\sref{result:D}{D}\quad Simultaneous decision & \sref{sc:20.12}{\S20.12} & In general\\
\sref{result:E}{E}\quad Completeness & \sref{sc:21.8}{\S21.8} & No\\
\sref{result:E}{E}\quad Diagram decision & \sref{sc:21.10}{\S21.10} & As for the geometric test\\
\bottomrule
\end{tabular*}\par}
\medskip
These are theoretical algorithms. In particular, a positive search
for a PL witness is used only with a proof of existence or in a
dovetailed search with guaranteed coverage. We give no practical
time bound.

\par\medskip
\noindent{\small\textit{Preparation of the manuscript.}
OpenAI Codex was used extensively to develop the arguments, write
the text and check the manuscript. The proofs are presented for
independent mathematical review.\par}

\begingroup
\setcounter{tocdepth}{1}
\clearpage\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\endgroup
\chapter*{Notation and terminology}
\addcontentsline{toc}{chapter}{Notation and terminology}
\markboth{Notation and terminology}{}
\newcommand{\entry}[3]{\par\addvspace{.65\baselineskip}\noindent
  \textbf{\color{ink}#1}\quad
  \sref{sc:#2}{\small\S\,#2}\enspace #3\par}
\noindent The same letter can have a different local meaning in the two graph constructions. Section references here lead to definitions or to the first part of the relevant calculation.

\section*{Surfaces and boundary maps}
\entry{$S=\partial A=-\partial B$}{0.1}{The separating surface with the orientation induced by one closed side. For three-space infinity is in the interior of $B$. An ordered comparison matches $A$ to $A$.}
\entry{$G_A,G_B$}{0.3}{Images of the two groups of orientation-preserving self-homeomorphisms in the mapping class group of $S$. The order of factors in $G_A G_B$ matters.}
\entry{$M_S,\Sigma(S),\rho_S,L(f)$}{0.4}{Cut the sphere along $S$ to get $M_S$. Its boundary $\Sigma(S)$ projects to $S$ by $\rho_S$. The map $L(f)$ transports local orientations by $f$, with a single value at each seam.}
\entry{$P,E_R,Q_C$}{0.5}{The trimmed cut manifold, the interval bundle over the trimmed surface and the annulus about the seam over a boundary circle $C$.}
\entry{$D(S),k_a,\Gamma_F$}{0.6}{The diagram with intersection form for a closed surface, or the marked inclusion and its allowed changes of marking for nonempty boundary.}
\entry{Rim, rel boundary}{1.1}{A rim is a boundary circle of a surface. A map rel boundary fixes the boundary pointwise, or has the given boundary values in a comparison. An isotopy rel boundary keeps those values throughout.}
\entry{Top, bottom, front}{1.2}{A compression body runs from its negative boundary, the bottom, to its positive boundary, the top. Vertical annuli join their rims. Compressing from a boundary region produces a new boundary on the inside, called the front.}
\entry{Free and rigid regions}{2.1}{A free region has a surface map still to be determined. The interval bundle adjoining it constrains that map. A rigid region has a prescribed map. Powers on annuli are recorded separately.}
\entry{Suture}{2.1}{A vertical annulus of a splitting region, with a specified middle circle for the rim of the splitting. The other parts of the boundary are called horizontal.}
\entry{$\Delta(F)$ and $\widehat F$}{4.3}{Cap the rims of $F$ by disks to get $\widehat F$. The line $\Delta(F)$ is the alternating determinant of its real homology. A marking chooses one of the two rays.}

\clearpage
\section*{Splittings and the two graph constructions}
\entry{Chamber, thick, thin}{3.2}{A system cuts the region on thin levels. Each chamber has a splitting surface, called its thick level or its top. The lower and upper bodies give the signs used for disks.}
\entry{Paired and fixed}{3.2}{In the double cover of a one-sided splitting, the involution $j$ reverses the order. A fixed level is invariant as a set and projects to a one-sided surface. The involution has no fixed points. A paired level has a distinct reflected mate.}
\entry{$a_{\rm am}$ and $a_*$}{3.3}{The Euler genus after amalgamation and the target Euler genus. Euler genus means twice the orientable genus, or the number of crosscaps. The output is stabilized to the target after the auxiliary arcs are forgotten.}
\entry{Switch and reduction}{3.4}{A switch interchanges an ascent and a descent at disjoint disks on opposite sides. Reductions include erasures and certain cancellations as well. The decreasing measure is a multiset of thick-level complexities $\lambda(H)$, counted upstairs in the reflected case.}
\entry{$X,F,C,T$}{6.2}{The ambient manifold for a relative calculation, its prescribed cuts, the region to be split and a distinguished boundary torus of $X$ when present. The ambient weight is computed before cutting on $F$.}
\entry{Reading and jump}{7.1}{A reading assigns the value of a lower system or a marked representative. A jump is the increment for passing from the negative to the positive side in a disk comparison. Its value at a weak pair must be the reading of the reduction there.}
\entry{$K,G_0,w,W$}{8.5}{In the hyperbolic construction $K$ consists of auxiliary strands. $G_0$ is the kernel of the homomorphism to $\operatorname{Out}(\pi_1 V)$ for the root block $V$. In \sref{sc:11.1}{\S\,11.1}, $w$ counts crossings of levels with $K$ and $W$ bounds the explicit part of the list.}
\entry{$G(v),L(v),d,w$}{15.2}{In the annular construction $G(v)$ consists of disks supported off the trace at a position $v$. The graph $L(v)$ also uses disks for steps across the annulus. The order first uses width $d$, then absolute winding $w$.}
\entry{Term and tuple}{16.1}{A supported term records an actual top and a graph on it that specifies where to test for disks. A tuple combines the marks of all chambers of one system.}

\setcounter{chapter}{-1}
\chapter{Connected surfaces and their cuts}\label{ch:0}

Can one embedded surface be moved onto another? One can move the whole ambient space, or one can ask only for a continuous family of embeddings of the surface. In either formulation, there is a second choice. For images we can choose which points correspond at the end. For parametrized embeddings the correspondence is part of the question.

Here is the common constraint. Cut the ambient space open along the surface. Over an interior point there are two local sides, even when one can walk from one to the other without crossing the surface. A map of the surface determines what must happen on \emph{both} sides. Does the resulting boundary map extend across the cut manifold? When the point correspondence is free, we have to decide whether \emph{some} surface map passes this test. Trying maps one at a time gives no stopping rule for a negative answer.

A torus and an annulus illustrate two different difficulties. For a torus we may find a match on each complementary piece and still have to reconcile their boundary maps. For an annulus there is only one complementary piece. Even an unknotted solid torus can contain annuli with different numbers of full twists. The boundary of the solid torus alone forgets this distinction. We will keep track of the two faces of the cut and the circles where they meet.

\section{Statement, input and scope}\label{sc:0.1}

Let $X$ be oriented $\mathbb R^3$ or oriented $S^3$. Write $F$ for a compact connected surface and $S$ for its image. We give $F$ no orientation marking. We allow any number $b$ of boundary circles. For $b=0$ write $F_g$ for the closed orientable surface of genus $g$, including the sphere.

\assertion{Connected case of Theorem A.} Given finite piecewise linear presentations of two tame embeddings in $X$, there is a uniform decision procedure for ambient isotopy and for ordinary isotopy, both for images and for parametrized embeddings. It applies to closed surfaces and to surfaces with nonempty boundary, orientable or nonorientable in the latter case. There is no fixed bound on genus or on $b$.

\noindent The four geometric inputs below each admit both isotopy questions. The same extension conditions apply whether the surface map is prescribed or has to be found.

\par\addvspace{.45\baselineskip}\noindent{\small\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.14}%
\begin{tabular}{@{}p{.215\linewidth}@{\hspace{.02\linewidth}}p{.105\linewidth}@{\hspace{.02\linewidth}}p{.64\linewidth}@{}}\toprule
\textbf{\color{ink}Surface} & \textbf{\color{ink}Space} & \textbf{\color{ink}Extension required after cutting} \\[2pt]
\midrule
Closed & $S^3$ & \raggedright On both pieces, trying both matchings of pieces. \tabularnewline[3pt]
Closed & $\mathbb R^3$ & \raggedright On both pieces, matching the pieces at infinity. \tabularnewline[3pt]
$\partial S\ne\varnothing$ & $S^3$ & \raggedright On the one piece, using the joined local sides. \tabularnewline[3pt]
$\partial S\ne\varnothing$ & $\mathbb R^3$ & \raggedright The same one-piece test. The point at infinity can move within the connected complement. \tabularnewline[2pt]
\bottomrule\end{tabular}\par}\addvspace{.6\baselineskip}

The boundary of the surface is allowed to move throughout. In the image problem even the matching between its components is free. In the parametrized problem the pointwise correspondence is imposed at the \emph{end}, including on the boundary. We make no assertion here about isotopy relative to a fixed link throughout the motion.

The closed three-space case is a proposed solution for connected surfaces to the question recorded by Lackenby in~\cite[Problem 3.32]{K3}. That question concerns closed surfaces. The main new claim used in the general image problem is the relative splitting assertion in \sref{sc:0.8}{\S{}0.8}. The reductions to the extension problem, the criteria for prescribed maps and the completeness statements about invariants can be read independently of that assertion. \sref{ch:17}{Chapter~17} gives the order of the calls.

\topic{Finite models.} A presentation consists of an oriented triangulated three-sphere and a surface subcomplex. In three-space mark a point off the surface, say the barycenter of a complementary tetrahedron. This point represents infinity. Starting with rational triangles in a box, use an arrangement of rational planes containing their faces and cutting out their edges, subdivide compatibly, and cone the boundary of the box to an exterior vertex. For parametrized inputs give the two piecewise linear (PL) maps from the same triangulated source, with subdivisions. Equivalently give the identification of the images. The ambient orientations fix the identifications with the standard spaces up to the isotopies of \sref{st:0.1}{Lemma~0.1}.

Tameness means that an ambient homeomorphism carries the image to a polyhedron. If it reverses ambient orientation, compose with a reflection and take the reflected model. We assume a finite model is supplied. In particular we do not extract one from an approximation oracle for a topological embedding. For a parametrization it suffices to retain a PL representative of the induced marking up to surface isotopy, as shown below.

The numbers $b$ and $\chi(S)$ and the orientability of $S$ are computable from the triangulation. Count components of the boundary graph, take the alternating simplex count and propagate orientations across edges. By the classification of compact surfaces~\cite[Theorem 6.1]{GX}, these data determine the type. One can also find a PL identification with a fixed model of the same type by subdivision search as in \sref{sc:0.9}{\S{}0.9}. The first test rejects unequal types. In particular a surface with boundary never has to be compared to a closed one.

\topic{Components of the cut.} We always cut in the compactified sphere. With $\mathbb F_2$ coefficients, Alexander duality~\cite[Corollary 3.45]{AT} gives
\[
 \widetilde H_0(S^3\setminus S;\mathbb F_2)\cong H^2(S;\mathbb F_2).
\]
For a closed surface this group has dimension one. The two component closures $A,B$ are PL manifolds with common boundary $S$. Indeed a PL surface is locally flat at its interior points by cutting the link sphere along the polygonal link circle, which gives two disks by surface classification. The pair of incident components is locally constant, allowing an exchange of local sides. Both components meet the surface in their closures, so each point has one side in each component. Thus $S$ is orientable. Orient it as $\partial A$ with outward normal first, so $S=-\partial B$ as well. In three-space put infinity in $\operatorname{int} B$.

For $b>0$ the group vanishes, so the open complement is connected. In a transverse disk at a boundary circle the surface ends in a radius. The two sides communicate around the tip of this slit. A path in the interior of the surface may itself exchange the two sides if the surface is nonorientable. In \sref{sc:0.4}{\S{}0.4} we construct the one compact cut manifold in this case.

Each closed side, and likewise the cut piece for $b>0$, is irreducible. A PL sphere in its interior is a sphere disjoint from $S$ in the ambient sphere. Of the two balls it bounds, the one away from the connected $S$ lies in the same open component as the sphere. We use the PL Schoenflies theorem~\cite{Alex},~\cite[\S{}3.2]{FMQR}. See also~\cite[Theorem 1.1]{Hat} for the smooth version.

\section{Ordinary and ambient isotopy}\label{sc:0.2}

For embeddings $e_i:F\to X$ an \emph{ordinary isotopy} is a continuous map $e:F\times[0,1]\to X$ with the given ends and each $e_t$ an embedding. An \emph{ambient isotopy} is a family of homeomorphisms $H_t$ of $X$ starting at the identity, with jointly continuous evaluation and inverse evaluation. The parametrized endpoint condition is $H_1e_0=e_1$. For images it is $H_1(S_0)=S_1$. Ordinary isotopy of images means that some parametrizations satisfy the ordinary condition. No smoothness or uniform local flatness of a path of embeddings is assumed.

\assertion{\sref{st:0.1}{Lemma~0.1} (the ambient endpoint).\label{st:0.1}} In $S^3$ an ambient match is equivalent to an orientation-preserving homeomorphism carrying one surface to the other. In $\mathbb R^3$ require such a sphere homeomorphism to carry the complementary component containing the source point at infinity to the one containing the target point at infinity. For $b>0$ this last requirement is automatic. A prescribed surface map must be the restriction of the homeomorphism.

\pf An ambient motion preserves orientation. Its final homeomorphism in three-space is proper and extends to the compactification fixing infinity. Conversely, given the component condition, move the image of the marked point to the required point along a path in the target open component. Use successive homeomorphisms supported inside a chain of coordinate balls. This leaves the entire surface fixed, rims included.

Every orientation-preserving homeomorphism of $S^3$ is isotopic to the identity. In the PL category first make it the identity on a small closed ball by the Disc Theorem~\cite[Theorem 3.34]{RS}, in the form~\cite[Theorem 3.1]{FMQR} for parametrized balls. Use the Alexander trick~\cite[Proposition 3.22(i)]{RS} on the other ball. In the topological category first isotope the map to a PL homeomorphism by~\cite[Theorem 2(2)]{Ham}, applied to the transported PL structure. If both endpoints fix a specified point, identify $S^3$ with the unit quaternions and the point with $1$. Replacing a path $h_t$ by $x\mapsto h_t(1)^{-1}h_t(x)$ fixes the point throughout and changes neither endpoint. Restrict to its complement.\qend

\assertion{\sref{st:0.2}{Lemma~0.2} (ordinary isotopy).\label{st:0.2}} For the tame endpoints in \sref{sc:0.1}{\S{}0.1}, ordinary and ambient isotopy have the same endpoint pairs, for images and for parametrized embeddings. This remains true when wild intermediate embeddings are allowed.

\pf Evaluation gives one implication. For the other, a compact triangulated surface, with or without boundary, is a finite polyhedron without local cut points. Disk and half-disk neighborhoods remain connected after removal of the central point. The ambient three-manifold has no boundary. Thus Craggs's small ambient isotopy theorem applies to the \emph{whole} source, including its boundary circles. For PL endpoints the conclusion is also the direct statement of~\cite[Theorem 2]{CraA}.

Here is the argument for tame endpoints. For every embedding $u$ there is a uniform neighborhood $U_u$ in which any two embeddings with tame image are carried one to the other, as maps, by an ambient isotopy starting at the identity. The center $u$ can be wild. We use the explicit form~\cite[Theorem 1.1(a)]{CraI}. See also~\cite[Theorem 8.2]{Cra}. By Bing's approximation theorem~\cite[Theorems 7 and 8]{Bing},~\cite[Theorem 5]{BingC}, embeddings with tame image are dense. The finite two-complex version applies even when the boundary circles lie in the interior of the ambient manifold. See~\cite[Theorems 4.9 and 4.10 and \S{}4.5]{Par} for the surface case.

By compactness of $F$ the given path is continuous in the uniform topology. Subdivide its parameter interval so that each subinterval maps into some $U_u$. At a shared endpoint choose a tame approximation in the intersection of the two neighborhoods. Keep the original two endpoints. Consecutive chosen embeddings now admit ambient isotopies. Concatenate them, at each join composing the next motion with the homeomorphism already reached. This carries the initial embedding to the final embedding. The image statement follows by choosing parametrizations.\qend

The construction may replace the given path. It does not extend every intermediate embedding by the same ambient motion. The argument would fail for a circle alone, which has local cut points.

\topic{Passage to PL maps.} By \sref{st:0.1}{Lemma~0.1} we can first take the images to be PL. By~\cite[Appendix, Theorem A4]{Eps} a surface marking is isotopic to a PL marking, also for surfaces with boundary. Apply the theorem after choosing one PL identification of source and target. Changing a marking by such an isotopy gives an ordinary path with constant image, so \sref{st:0.2}{Lemma~0.2} applies. Between PL parametrized endpoints Craggs gives a PL ambient match~\cite[Theorem 2]{CraA}. In the image problem start with a PL parametrization, follow the motion and then adjust the last parametrization in its image. For a three-space match one can work in the sphere at this step. In the closed case the orientation induced by the bounded component determines its local side, so an orientation-preserving match with this same surface map still matches the components at infinity. For $b>0$ there is only one component. Then move the marked point by PL maps in its component. Thus PL tests suffice for the topological questions.

We will also use a collar adjustment. If a boundary homeomorphism extends and is then changed by isotopy on the whole boundary, its new representative extends. Compose in a target collar with the isotopy of the identity given by the new maps times the inverse old map. Run that isotopy fully at the boundary and taper its time to zero on the inside. For a PL isotopy choose the time as a PL function of collar height. Collars exist by~\cite[Corollary 2.26]{RS}.

\section{Closed surfaces and a common map}\label{sc:0.3}

Suppose first that $S$ is closed. Let $M_S=A\sqcup B$ denote the manifold obtained by cutting, and let $\rho_S:\partial M_S\to S$ project its two boundary copies to the surface. A map $f:S_1\to S_2$ has a unique lift $L(f)$ on the two copies preserving the induced boundary orientations. The two copies of any point correspond to the two local orientations there. One transports a local orientation by $f$ and takes the copy so labeled. This determines which components must correspond for a prescribed $f$.

For an image comparison choose a matching of sides and name it $A_1\mapsto A_2$, $B_1\mapsto B_2$. For the three-space problem this is fixed. For the three-sphere problem make two runs, retaining a success in either run. In the second run reverse the names on the second input and recompute the surface orientation. Throughout, a map of three-manifolds must preserve orientation.

Write $\operatorname{Mod}(S)$ for orientation-preserving surface homeomorphisms modulo isotopy. Let $G_A,G_B\le\operatorname{Mod}(S_2)$ be the images of restriction from self-homeomorphisms of $A_2,B_2$. Changing the convention on both domain and range from the boundary orientation of $B$ to that of $A$ has no effect on whether the map preserves orientation. In a calculation with twists the same change reverses the sign assigned to a positive twist.

\assertion{\sref{st:0.3}{Proposition~0.3} (the matching criterion).\label{st:0.3}} Suppose we have found maps of the individual sides. Let $p,q:S_1\to S_2$ be the boundary classes of one map on each side, respectively. The selected matching occurs if and only if
\begin{equation}
  G_A p\cap G_B q\ne\varnothing
  \quad\Longleftrightarrow\quad p q^{-1}\in G_A G_B . \tag{0.1}\label{eq:0.1}
\end{equation}
Here products mean composition, with the rightmost factor acting first. If either side has no map, the chosen matching fails.

\pf All boundary classes from the first comparison are $G_Ap$, since one can compose with the inverse of the reference map on that side. The same holds for the other comparison. A pair of maps in the same boundary class can be made to agree on the nose by a collar adjustment. They then glue, and \sref{st:0.1}{Lemma~0.1} applies. Conversely the restrictions of an ambient match give the same map. Finally $up=vq$ implies $pq^{-1}=u^{-1}v$. From $pq^{-1}=st$ with $s\in G_A$ and $t\in G_B$ take $u=s^{-1}$ and $v=t$.\qend

There is no group closure in $G_AG_B$. For instance, take the standard genus-one splitting of $S^3$ and use the two meridians as a basis of the torus. The two groups in $\mathrm{SL}(2,\mathbb Z)$ consist of the upper and lower triangular matrices respectively. Their product has lower right entry $1$ or $-1$. In the other order one obtains, for example,
\[
  \begin{pmatrix}1&0\\1&1\end{pmatrix}
  \begin{pmatrix}1&1\\0&1\end{pmatrix}
  =\begin{pmatrix}1&1\\1&2\end{pmatrix}.
\]
Replacing the product by the subgroup generated by its factors can change an answer.

\assertion{\sref{st:0.4}{Corollary~0.4} (specified identification).\label{st:0.4}} For two maps $e_i:F_g\to X$ with a prescribed parametrization, use $f=e_2 e_1^{-1}$ on the two images. In each allowed matching check the orientation of $f$ for the induced orientations. If it is correct, test whether that prescribed map extends over each of the two sides, by \sref{st:1.1}{Lemma~1.1} with no annuli. Accept exactly if both tests succeed in one matching.

\pf A solution has the specified restriction, up to a collar adjustment. Conversely realized restrictions glue as in \sref{st:0.3}{Proposition~0.3}. The correction at infinity, when needed, is disjoint from the image. \sref{st:0.2}{Lemma~0.2} gives the ordinary version.\qend

This decision procedure for parametrized embeddings does not use any splitting calculation. In particular, allowing a different parametrization of the source at the end is a substantive change of problem.

\section{Cutting along a surface with boundary}\label{sc:0.4}

Suppose now that $b>0$. There is still a natural lift $L(f)$ of a surface map. To describe its domain we first make a construction on the abstract surface. Let $\widetilde S$ denote its orientation double cover, with deck transformation $\tau$. A point upstairs specifies a local orientation downstairs. At a boundary point use the orientation of the interior of a half-disk chart, compatible under restriction. Give the cover its tautological orientation. Form the closed surface
\[
 \Sigma(S)=\widetilde S\,/\,(z\sim\tau z\text{ for }z\in\partial\widetilde S).
\]
The two boundary lifts of each circle are identified point by point over that circle. We call their common image a \emph{seam}. The gluing reverses the induced circle orientations, so $\Sigma(S)$ is oriented. Write $\rho_S:\Sigma(S)\to S$ for the projection. There are two points over each interior point and one over each boundary point.

If $S$ is orientable, two oppositely oriented copies of $S$ meet at the seams. If $S$ is nonorientable, the surface before the gluing is connected. In either case $\Sigma(S)$ is connected, and
\[
 \chi(\Sigma(S))=2\chi(S),\qquad g(\Sigma(S))=1-\chi(S).
\]
The same definition with empty seam set in the closed case gives the two components of $\partial M_S$ in \sref{sc:0.3}{\S{}0.3}.

\assertion{\sref{st:0.5}{Lemma~0.5} (the cut manifold).\label{st:0.5}} For a PL $S\subset S^3$ with $b>0$ one can construct a compact connected oriented PL three-manifold $M_S$ with $\partial M_S=\Sigma(S)$ and a quotient map $q_S:M_S\to S^3$. It is a homeomorphism of the interior onto $S^3\setminus S$ and restricts to $\rho_S$ over $S$. To restore the sphere identify just the pairs of boundary points over the same interior point of $S$.

\pf Take separate copies of the tetrahedra of a compatible triangulation. Make all face identifications except those across triangles in $S$, imposing only the lower-dimensional identifications forced by these gluings. Subdivide the resulting face complex as needed. Away from $S$ this gives the old manifold. At an interior vertex of $S$ the link sphere is cut along a simple polygonal circle, giving the two disk links for the two preimages. At a boundary vertex the link sphere is cut along a simple polygonal arc, giving one disk. Indeed the link complement of the arc is connected by duality. Cutting replaces the arc by two copies joined at the endpoints. It duplicates each edge and each interior vertex of the arc. The result has one boundary circle and Euler characteristic $2-1=1$, hence is a disk. These link checks apply at arbitrary points by subdivision. In particular the end of the slit produces an ordinary boundary point of $M_S$.

Give the interior the ambient orientation. At each interior point of $S$ label the two preimages by pushing their induced boundary orientations down to the surface. The two labels are opposite and are transported by the local charts. At a rim, a transverse disk cut along a radius shows that these two faces join at their endpoints. This is exactly $\Sigma(S)$ with its stated orientation. The tetrahedron maps give $q_S$ and show that the indicated quotient restores $S^3$. Connectivity and irreducibility follow as in \sref{sc:0.1}{\S{}0.1}.\qend

For a homeomorphism $f:S_1\to S_2$ define
\begin{equation}
 L(f)[x,o]=[f(x),f_*o],\qquad
 \rho_{S_2} L(f)= f\,\rho_{S_1}.
 \tag{0.2}\label{eq:0.2}
\end{equation}
Here $o$ is a local orientation and the brackets indicate the seam identification. Both choices of $o$ give the same value on a rim. This is the unique orientation-preserving lift. Indeed on the open faces the orientation specifies the sheet and continuity determines the values on the seams. The lift commutes with composition. An isotopy of $f$ lifts to an isotopy of $L(f)$, by lifting on the orientation covers and passing to the quotients. In local oriented disks or half disks the sign of a homeomorphism is locally constant during the isotopy. These constructions are PL on PL data.

\assertion{\sref{st:0.6}{Proposition~0.6} (one extension).\label{st:0.6}} With nonempty surface boundary, a given $f:S_1\to S_2$ is the restriction of an orientation-preserving sphere homeomorphism if and only if $L(f)$ extends over $M_{S_1}\to M_{S_2}$. The answer is unchanged in three-space. In particular the prescribed-map problem needs just a single boundary extension test.

\pf Write $M_i=M_{S_i}$ and $\rho_i=\rho_{S_i}$. A match induces a homeomorphism of the interiors of $M_1$ and $M_2$ through their identifications with the open complements. At an interior point of the surface it takes each local side to a local side, inducing exactly the map in \sref{eq:0.2}{(0.2)} by the boundary orientations. This extends the complement map continuously there by the two half-ball charts. At a rim there is just one point over the image point. Any limit in the compact cut manifold must project to that image, so the extension is continuous there too. Apply the same argument to the inverse.

Conversely an extension of $L(f)$ preserves the fibers of the quotient in the sense that it bijects each fiber onto its corresponding fiber. It descends, as does its inverse, to a homeomorphism carrying $S_1$ to $S_2$ by $f$. An extension is orientation preserving since it preserves the induced boundary orientation. The descended map therefore preserves orientation on the open complement. If we only realize the class of $L(f)$ on the whole boundary, use the collar adjustment of \sref{sc:0.2}{\S{}0.2} \emph{before} descending. No seam has to be preserved at intermediate times of this adjustment. \sref{st:0.1}{Lemma~0.1} deals with infinity, and \sref{st:0.2}{Lemma~0.2} deals with ordinary isotopy.

For the algorithm compute the lift simplicially on subdivisions. Use \sref{st:1.1}{Lemma~1.1} with no variable annuli, since the entire boundary map is specified. The hypotheses hold by \sref{st:0.5}{Lemma~0.5} and irreducibility. For a disk the boundary of the cut is a sphere and the cut manifold is a ball. Indeed an interior parallel sphere bounds a ball on the side away from the boundary by irreducibility. Restore its collar and extend the sphere map by coning.\qend

\section{The interval bundle and the seams}\label{sc:0.5}

It remains to allow $f$ to vary. This requires two checks. The two faces must be coupled by a bundle actually embedded in the sphere, a hypothesis used in \sref{ch:2}{Chapter~2}. Also the map between their rims must encode exactly the lift in \sref{eq:0.2}{(0.2)}. An arbitrary twist inserted at a seam would change the test.

\topic{The configuration.} Choose disjoint PL collars $C\times[0,2]$ of the boundary circles $C$ in $S$, with inward parameter $u$ and $u=0$ at $C$. Write $R$ for the surface left after deleting $u<1$. Over the original collar the cut boundary has coordinates $(x,s)\in C\times[-2,2]$, with $u=|s|$. Orient each $C$ for coordinates only. The sheet with $s>0$ is the one whose local orientation of $S$ induces this direction on $C$ by outward normal first. The other sheet has $s<0$. Thus the part over $R$ is its orientation cover, and the intervening annuli are $Q_C=C\times[-1,1]$.

Take an inward collar $\Sigma(S)\times[0,1]$ in $M_S$, with height $t=0$ at the boundary. Use a longer collar initially so that trimming this one gives a copy $P$ of $M_S$ by a linear change of height near the boundary. The copy of $\Sigma(S)$ at $t=1$ is $\partial P$. Identify $P$ with its embedded image under $q_S$. The image of the collar over $R$ is the embedded bundle
\[
 E_R=(\widetilde R\times[0,1])\,/\,
             ((z,0)\sim(\tau z,0)).
\]
In a disk chart two half intervals join to one interval. Changing the local orientation interchanges its ends. Thus $E_R$ is a product for orientable $R$ and the orientable twisted interval bundle otherwise. It meets $P$ precisely in its horizontal boundary $\widetilde R$ at $t=1$. The two ends of a product now lie on the \emph{same} piece. In the twisted case there is a single horizontal surface. The construction works with arbitrarily small collars, in particular away from the marked point.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/seam.pdf}
  \caption{A section transverse to one rim. On the left the two bottom segments at $t=0$ are to be identified by $s\mapsto-s$. On the right they form the slit radius in the restored sphere. The interval bundle begins at $u=1$. Its vertical side and the annulus $Q_C$ at $t=1$ bound the unused part of the collar over this rim.}\label{fig:seam}
\end{figure}

In detail, the remaining part of the collar over $Q_C$ has cross section
\[
 ([-1,1]\times[0,1])\,/\,((s,0)\sim(-s,0)).
\]
This is a disk. Split the rectangle at $s=0$. The two halves glue along a single boundary arc of each, consisting of the edge $s=0$ followed by the half of $t=0$ in that rectangle. Its boundary consists of the top interval and the two outer edges joined at the fold. Thus the unused region is a solid torus, one for each rim. There is no request in \sref{sc:2.1}{\S{}2.1} to match an arbitrary filling of this torus. We will recover the ambient map by the exact quotient of \sref{st:0.6}{Proposition~0.6}. In particular we have not assumed that an arbitrary equivalence of surfaces preserves any chosen bundle coordinates.

\topic{Circle data.} Try all bijections of rims and both directions on each matched pair. For a choice fix one PL circle identification $r_C:C\to C'$ of the chosen degree $\epsilon_C=\pm1$ in the chosen coordinates. On $Q_C$ prescribe the map
\begin{equation}
       (x,s)\longmapsto (r_C(x),\epsilon_C s).
       \tag{0.3}\label{eq:0.3}
\end{equation}
The sign is forced. Transporting a local orientation transports its induced boundary direction. On $\widetilde R$ take the orientation-preserving lift of \emph{one} unknown map $g:R_1\to R_2$ with the indicated rim values at $u=1$. In the product case try both global end matchings, requiring the lift to induce the chosen one. In the twisted case use the lift rule, with no determinant sign prescribed. Demand agreement with \sref{eq:0.3}{(0.3)} on the rims. This prevents independent choices of the signs of the two sheets. The annular powers in \sref{eq:0.3}{(0.3)} relative to these references are fixed to zero. All relative mapping classes of $g$ with those rim values are still allowed, including twists in its own rim collars.

\topic{Feasibility on the base.} One can decide the rim data on the abstract surface before testing any extension in space. For orientable surfaces, measure directions using boundary orientations from a choice of orientation on each base. Either all are preserved or all are reversed, as required by the chosen end matching. Both global signs are possible, by reflection of a symmetric surface model. On either type of surface any permutation is possible. Cap the rims and interchange two cap disks in a disk neighborhood of the pair and a joining arc missing the others.

On a nonorientable surface one can also reverse just one rim. In the capped surface join its disk to an orientation-reversing simple loop by an arc missing the other disks. A neighborhood of their union is a M\"obius band. Take the selected disk to be a small symmetric rectangle centered on the core, by a change of coordinates using the Disc Theorem~\cite[Theorem 3.34]{RS}. In coordinates
$(x,y)\sim(x+1,-y)$ on $\mathbb R\times[-1,1]$ use
\[
                  [x,y]\longmapsto[x+a(y),y],
\]
where $a$ is even, PL, one near the rectangle and zero near the outer boundary. This is a homeomorphism with inverse given by $-a$. It reflects the small rectangle and fixes the outside. Removing the disks gives the claimed change. Thus all independent directions are possible on a nonorientable base. Finally any discrepancy of circle maps of the same degree can be removed in rim collars. These are tests on the base alone. The extension over $P$ remains to be tested.

\assertion{\sref{st:0.7}{Proposition~0.7} (exactness of the configuration).\label{st:0.7}} The free image problem with $b>0$ is equivalent to solvability of one of these finitely many configurations of \sref{sc:2.1}{\S{}2.1}. The construction is effective for both types of bundle.

\pf Suppose first that an ambient match induces $f$. Select its rim permutation and directions. Change $f$ by isotopy to have the values $r_C$ on its rims. In fact two circle maps of the same degree are isotopic by interpolation of lifts to the real line. Extend the correcting circle isotopies into disjoint target collars by tapering their time. For PL circle data take a PL correction on the collar. In lifted coordinates take a common subdivision for the two increasing endpoint maps. Divide each resulting rectangle of the strip by a diagonal and interpolate affinely on triangles, periodically under unit translation. Each level is increasing, since on each triangle the horizontal slope is positive. Throughout this change $L(f)$ stays in its class on the whole boundary, so extendibility is preserved.

For $0\le d\le1$ let $j_{i,d}:S_i\to R_{i,d}$ push each collar $[0,2]$ linearly onto $[d,2]$ and be the identity elsewhere. Here $R_{i,d}$ is obtained by deleting $u<d$. On $R_{1,d}$ use $j_{2,d} f j_{1,d}^{-1}$ and on each strip $0\le u\le d$ use $(x,u)\mapsto(r_C(x),u)$. The formulas agree at $d$ and give an isotopy starting at $f$. Continuity at $d=0$ follows from the agreement on the old rim and the uniform convergence of the rescalings to the identity on their domains. At $d=1$ the first formula gives the required $g$. The lift of the second formula is exactly \sref{eq:0.3}{(0.3)}. The lift extends over $P$ after identifying $P$ with $M_S$ by the collar. We can take $f$ PL initially. The final map is PL, so if a PL witness is needed after the isotopy, descend the corrected extension and apply the PL endpoint conclusion of \sref{sc:0.2}{\S{}0.2} to this final parametrized match, then cut it open. All of the original twisting of $f$ near its boundary can remain in $g$.

Conversely take a solution. On $R_1$ use its base map $g$ and adjoin the strips by $(x,u)\mapsto(r_C(x),u)$. This defines $f$ on the whole surface. If the solution specified only relative classes on the horizontal parts, use the actual lifts of this representative. The relative isotopies fix the rims and glue to the prescribed annular maps, giving the same class on the whole cut boundary. The assembled map there is $L(f)$. Transfer the extension from $P$ to $M_S$, correct its restriction by a collar and apply \sref{st:0.6}{Proposition~0.6}. There is no further choice of slope or framing.

All collars can be found by PL search using~\cite[Corollary 2.26]{RS} and \sref{sc:0.9}{\S{}0.9}. The cover is obtained by propagating both orientation choices on the triangulated faces. The cuts, lifts, circle maps and bundle identifications therefore use finite data. There are at most $2^b b!$ rim assignments before trying the end matchings. Incompatible assignments give no solutions. In each trial the horizontal regions and intervening annuli and the actual embedded $E_R$ meet exactly the requirements of \sref{sc:2.1}{\S{}2.1}.\qend

\topic{Small cases.} A disk uses the ball test of \sref{st:0.6}{Proposition~0.6}. An annulus gives two horizontal annuli. Their twists must come from the same base map. A M\"obius band gives one horizontal annulus with its rims exchanged by the deck transformation, joined by just one $Q_C$. After a reference is fixed there is no relative twist freedom on the horizontal annulus. The difference commutes with the deck transformation, which inverts a twist, and the relative twist group is infinite cyclic. These are the elementary rules of \sref{sc:2.2}{\S{}2.2}. A concrete test of the zero power in \sref{eq:0.3}{(0.3)} appears in \sref{sc:0.7}{\S{}0.7}.

\section{Group invariants of the cut}\label{sc:0.6}

\topic{Closed surfaces.} For a closed surface with ordered sides let $D(S)$ be the diagram
\begin{equation}
  \pi_1(A)\ \xleftarrow{\ i_A\ }\ \pi_1(S)\
            \xrightarrow{\ i_B\ }\ \pi_1(B),
  \qquad \omega_S:H_1(S;\mathbb Z)^2\longrightarrow\mathbb Z . \tag{0.4}\label{eq:0.4}
\end{equation}
The homomorphisms come from inclusion. The form $\omega_S$ is algebraic intersection with the orientation of $\partial A$ on the abelianization of the middle group. Choose a base point on $S$ and paths to base points in the sides. Changing these choices conjugates homomorphisms and leaves the following equivalence relation unchanged.

An isomorphism has one middle isomorphism $\phi$ and two side isomorphisms $\alpha,\beta$ satisfying
\begin{equation}
 \alpha i_{A_1}\sim i_{A_2}\phi,\qquad
 \beta i_{B_1}\sim i_{B_2}\phi,\qquad
 \phi_{\mathrm{ab}}^*\omega_{S_2}=\omega_{S_1}. \tag{0.5}\label{eq:0.5}
\end{equation}
Here each $\sim$ allows one conjugation in the corresponding target group, the same conjugation on every generator of that square. Neither arrow is required to be injective. A meridian that bounds a disk in one side gives a typical kernel element. In the unbased sphere allow the further change
\[
 (A,B,i_A,i_B,\omega_S)\longmapsto(B,A,i_B,i_A,-\omega_S).
\]
The minus sign is forced by the outward-normal convention. It does not permit an orientation reversal of the ambient three-sphere.

\assertion{\sref{st:0.8}{Theorem~0.8} (Bellettini, Paolini and Wang).\label{st:0.8}} For connected closed surfaces with ordered sides, isomorphism of \sref{eq:0.4}{(0.4)} is equivalent to ambient isotopy respecting the chosen sides. In the unbased sphere take the two conventions above. For positive genus the middle isomorphism of a given algebraic match can be realized up to inner automorphism.

The classification by this diagram is due to Bellettini, Paolini and Wang~\cite{BPW1}. In their more general fundamental tree~\cite[Theorem 1.1, Corollary 1.4 and \S{}5, Case 1]{BPW}, a connected surface contributes a single edge with its middle vertex. Here is the connected argument, to identify precisely the role of the boundary data.

\pf An oriented match gives the three isomorphisms by functoriality. Conversely the common genus follows from twice the genus being the rank of the middle abelianization. For genus zero the balls on either side of a sphere give the result, with no marking detected by $\pi_1$. For a torus the unimodular matrix of $\phi$ is realized by its linear map $f$, with determinant $+1$ by the form condition. For genus at least two the Dehn-Nielsen-Baer theorem~\cite[Theorem 8.1]{FM} gives a homeomorphism $f$ inducing $\phi$ up to conjugacy, unique up to isotopy. The form condition selects the orientation-preserving choice. Take a PL representative.

For either side $M\to M'$ the corresponding square supplies a group isomorphism whose composite with boundary inclusion agrees with the map induced by $f$ followed by inclusion, after a change of connecting path. These compact orientable irreducible manifolds with nonempty boundary are aspherical. Indeed the sphere theorem~\cite[Theorem 3.8]{Hat} gives $\pi_2=0$. The simply connected universal cover has vanishing $H_2$ by Hurewicz and vanishing $H_3$ since it is noncompact or has boundary. Higher homology vanishes by dimension, so it is contractible by Hurewicz and Whitehead~\cite[Theorems 4.32 and 4.5]{AT}. Thus a map realizing the group isomorphism exists, is a homotopy equivalence, and restricts on the boundary to a map homotopic to $f$. This is the mapping property of a $K(\pi,1)$~\cite[Proposition 1B.9]{AT}. Use the homotopy extension property~\cite[Proposition 0.16]{AT} to make the restriction equal to $f$. Push the remaining image into the interior off a boundary collar, using the product map on a thinner collar. More explicitly, insert a source collar and map it by $f$ times the identity onto the target collar, mapping the old source into the trimmed target by collar shrinking. Relative PL approximation gives a proper PL map with that restriction.

If the target is sufficiently large, Waldhausen's relative homeomorphism theorem in the form~\cite[Lemma 3]{Ham} replaces this map by a PL homeomorphism rel boundary. By~\cite[Proposition 7.3]{FMQR} the only other case to consider is a handlebody. Here the closed two-sided incompressible surface supplied in the sufficiently large case can be used in Hamilton's formulation, by the loop theorem~\cite[Corollary 3.3]{Hat}. For a handlebody take disjoint meridians in the target cutting it into a ball. The inverse boundary images are nullhomotopic in the source by the isomorphism and the square. By Dehn's lemma~\cite[Corollary 3.2]{Hat} they bound disks there, which can be made disjoint by innermost-circle surgery. Cutting gives connected sphere boundary by the same surface surgery as in the target. Each cut component has boundary and is irreducible, so the result is a single ball. Extend the disk maps and then the map on the ball, choosing the same disk map on both copies of each cut. This produces the required extension. The two extensions agree on $S_1$ and glue.\qend

Thus the possible common middle classes in \sref{eq:0.5}{(0.5)} are precisely the elements of the intersection in \sref{eq:0.1}{(0.1)} when the genus is positive. The geometric algorithm seeks such a class by controlling boundary restrictions. It need not solve isomorphism of arbitrary finitely presented groups.

\topic{Surfaces with boundary.} There is a related description with one inclusion. It is important to specify the allowed changes of marking on its domain. In particular there is no appeal to a nondegenerate intersection form on $H_1(S)$ for a surface with boundary.

Fix once and for all a triangulated model $F$ for each surface type with $b>0$. With $\Sigma(F)$ as in \sref{sc:0.4}{\S{}0.4}, put
\[
 \Pi_F=\pi_1\Sigma(F),\qquad
 \Gamma_F=\{[L(h)_*]\mid h:F\longrightarrow F\text{ a homeomorphism}\}
               \ \le\operatorname{Out}(\Pi_F).
\]
Here square brackets mean outer class. We allow all induced rim permutations. This group is intrinsic to $F$. In \sref{st:21.2}{Theorem~21.2} we identify it algebraically by the intersection form and the sheet exchange. For an identification $a:F\to S$, the inclusion $\iota_S:\Sigma(S)\to M_S$ gives the marked homomorphism
\[
       k_a=(\iota_S L(a))_*:\Pi_F\longrightarrow G_S=\pi_1(M_S).
\]
Keep the type of $F$. Compare two such homomorphisms by the rule
\begin{equation}
     \alpha k_{a_1}\sim k_{a_2}\gamma,\qquad
     \alpha:G_{S_1}\xrightarrow{\ \cong\ }G_{S_2},\quad
     [\gamma]\in\Gamma_F.
     \tag{0.6}\label{eq:0.6}
\end{equation}
As above, $\sim$ allows a single conjugation for the entire homomorphism. Thus the condition is independent of the lift of the outer class to an automorphism. Replacing either marking precomposes its arrow by an allowed automorphism. For parametrized embeddings take the supplied markings and require $[\gamma]=1$.

\assertion{\sref{st:0.9}{Corollary~0.9} (the marked inclusion).\label{st:0.9}} For connected surfaces with nonempty boundary, equality of type and \sref{eq:0.6}{(0.6)} characterize the respective image and parametrized equivalences in both ambient spaces.

\pf A match with surface map $f$ gives the square with $h=a_2^{-1}fa_1$ by cutting. Conversely realize the chosen $[\gamma]$ by $h$ in the definition of $\Gamma_F$, taking $h=1$ for fixed parametrizations. Use $f=a_2 h a_1^{-1}$. Condition \sref{eq:0.6}{(0.6)} gives precisely the fundamental group square for the boundary map $L(f)$ of the cut manifolds. It preserves orientation by construction. Use PL representatives up to isotopy. For positive genus of $\Sigma(F)$ apply the single-manifold argument in the proof of \sref{st:0.8}{Theorem~0.8}. Each cut manifold is compact, connected, orientable and irreducible with its entire boundary marked. That argument used only these properties and the square, so it realizes the required boundary class. If $\Sigma(F)$ is a sphere then $F$ is a disk and coning suffices. Apply \sref{st:0.6}{Proposition~0.6}, adjusting the boundary representative if necessary.\qend

This last criterion is a consequence of the cut construction and the relative extension argument. We use the theorem of Bellettini, Paolini and Wang for the closed diagram only. In \sref{eq:0.6}{(0.6)} allowing an arbitrary automorphism of the group of the closed surface $\Sigma(F)$ would discard the condition that the two local sides come from the same map of $F$.

\section{Computation and examples}\label{sc:0.7}

\topic{Computing the diagrams.} In the closed case cut the triangulation open along $S$. Choose maximal trees in the one-skeleta of the surface and sides. Use oriented edges outside the tree as generators and boundaries of triangles as relators, collapsing the tree edges in the attaching words. Higher simplices add no relations to $\pi_1$. Express a based generator of the surface as an edge loop using the tree paths and read its image in each side by the same prescription. This gives all three finite presentations and the two homomorphisms. See~\cite[\S{}1.2, Proposition 1.26]{AT} for the cellular presentation.

One can obtain the form by integral row and column operations and simplicial cup product~\cite[\S{}3.2]{AT}. Namely, choose a basis of $H_1(S)$ and dual integral cocycles on a common ordered triangulation. If $u,v$ are such cocycles, sum $u([a,b])v([b,c])$ over ordered triangles $[a,b,c]$, weighted by their signs in the fundamental cycle. This is the matrix of the cup form on the dual group. Equivalently to preserving homological intersection, require that the dual of the proposed map preserve this cup form in the opposite direction. For a homological intersection matrix with the convention $a_i\cdot b_i=1$ in a symplectic basis, the matrix is the negative inverse of the dual cup matrix. This last formula follows in a symplectic basis, where both matrices are the same standard skew matrix, and hence in every dual pair of bases.

For a surface with boundary, form $\Sigma(F)$ from the fixed triangulation of its type and identify it with $\partial M_S$ by the lift of the chosen marking. Compute $k_a$ by the same edge and tree procedure. The input format here consists of the type, a finite presentation of $G_S$, and the images of the fixed generators of $\Pi_F$ in this presentation. We keep $\Pi_F$ in its standard presentation.

\topic{What completeness gives algorithmically.} Dovetail all finite words describing three maps, inverse maps and conjugators for \sref{eq:0.5}{(0.5)}. For every required word equality in a presented group enumerate expressions for the difference as a finite product of conjugates of relators and inverse relators in the free group. Check all defining relations, both compositions on generators, both squares and the integral form. This is a positive semidecision procedure. An isomorphism has a finite certificate of this kind. A timeout has no negative meaning.

For closed images the geometric decision problem and isomorphism of the realized diagrams reduce to one another, with the corresponding convention on sides. In the converse direction suppose finite presentations, arrows and a form are given with the promise that they represent such a diagram. Enumerate finite subdivisions of the standard triangulated sphere and connected closed embedded surface subcomplexes with a distinguished complementary component. Form their diagrams and run all isomorphism searches in parallel against the given diagram. A PL presentation occurs up to common subdivision, so some search succeeds. Do this for both inputs and apply any geometric decision procedure to the two recovered models. \sref{st:0.8}{Theorem~0.8} makes the answer independent of the chosen realizations. This argument asserts nothing about recognizing the promise. It also explains why a geometric proof of termination supplies a decision result for the algebraic invariant.

For \sref{eq:0.6}{(0.6)} enumerate PL self-homeomorphisms of the fixed $F$ by subdivision, computing their lifts and induced automorphisms up to inner automorphism. By surface triangulation and isotopy this covers $\Gamma_F$. For marked inputs use only the identity. In parallel try group isomorphisms on the target groups with inverses, checking the square as above. Thus no membership test for an independently given element of $\operatorname{Out}(\Pi_F)$ is needed. Under the realization promise enumerate surface subcomplexes of the required type \emph{with} PL markings from $F$ and dovetail these certificate searches. For a marked input the marking is essential even when two enumerated images coincide. After recovering the models compare them by the appropriate geometric test. This uses \sref{st:0.9}{Corollary~0.9}. Neither realization search decides whether arbitrary proposed data are realizable.

\topic{The first three closed genera.} An embedded sphere gives two balls. For a torus, the loop theorem supplies a compression disk since $\pi_1(S^3)=1$~\cite[Corollary 3.3]{Hat}. Compression gives a sphere. On the compressed side the torus collar with the 2-handle attached is a solid torus minus a ball. By irreducibility the spherical frontier caps in that side, so at least one side is a solid torus. Recognize solid tori by~\cite[Theorem 1.3(4)]{Bar}. If both sides are solid tori, their meridians have algebraic intersection of absolute value one by the homology of $S^3$. Choose their signs to give an oriented basis. The basis match carries each meridian to a meridian and extends over the two solid tori, including for the reversed choice of labeling.

If there is just one solid torus, record which side it occupies in the ordered problem. The complementary manifold with the meridional slope marked is the exterior of its core knot. A match preserving this slope extends across the solid torus by cutting along a disk. Conversely a match of solid tori preserves meridians. The resulting unoriented-knot test is the classical application of Haken, Hemion and Matveev~\cite{Hak},~\cite{Hem},~\cite[Theorem 6.1.6]{Mat}. It can alternatively be run using the marked-boundary argument of \sref{sc:1.1}{\S{}1.1}. A knot orientation is immaterial here, but the ambient orientation remains fixed. In genus two use~\cite[Theorem 4.1 and Remark 4.2]{Bar}, taking the boundary orientation of $A$ for the ordered version.

\topic{Two diagrams in genus one.} Take the standard splitting and choose the oriented basis $a,b$ of the middle group $\mathbb Z^2$ given by the meridians of $A,B$ with $a\cdot b=1$. Choose the generators of the two side groups by the images of the other meridians. In these bases we have
\[
 \mathbb Z\ \xleftarrow{\ (x,y)\mapsto y\ }\ \mathbb Z^2\
 \xrightarrow{\ (x,y)\mapsto x\ }\ \mathbb Z,\qquad
 [\omega_S]=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
An ordered automorphism of this diagram preserves both coordinate kernels. The only such middle matrices preserving the form are $I$ and $-I$. Thus the two infinite triangular groups of \sref{sc:0.3}{\S{}0.3} have just two common elements. If the ends are exchanged, exchanging the two basis vectors is allowed because the target form has also changed sign.

To see the effect of the ambient space, put a trefoil in $S^3$ and use the boundary of a small tube as the surface. Take the $(2,3)$ curve on a standard splitting torus and remove an open tube about the curve. The two solid tori with a shallow groove removed are again solid tori. Their intersection is the annulus left on the splitting torus. Its core winds twice around one solid torus and three times around the other. Van Kampen's theorem~\cite[Theorem 1.20]{AT} therefore gives the exterior group
\[
          \langle u,v\mid u^2=v^3\rangle .
\]
It surjects onto the permutation group on three letters by sending $u$ to a transposition and $v$ to a three-cycle. The other side of the tube boundary has infinite cyclic group. Delete a point on one side or on the other and identify the punctured spheres with oriented three-space. The original surface in $S^3$ is the same in both constructions. In $\mathbb R^3$, moving infinity from one side to the other changes even the isomorphism type at the first vertex of the ordered diagram. Both vertex groups have infinite cyclic abelianization, so that simpler test would miss the difference.

\topic{Markings.} Return to the standard torus. Precompose its parametrization by a single Dehn twist about the meridian of $A$. The image has not moved. The meridian of $B$ is sent to a slope meeting the original meridian of $B$ once, so this new parametrization cannot be reached by an ambient isotopy preserving the sides. In the unbased sphere that particular twist cannot interchange the meridians either.

\topic{Annuli and the seam condition.} Fix a standard unknotted solid torus $V=S^1\times D^2$ with zero longitude $\lambda$ and meridian $\mu$. Let $A_n$ consist of short diameters about the core, rotating through $n$ full turns in this framing. In coordinates it is the image of
\[
      (\theta,v)\longmapsto (e^{i\theta},v e^{in\theta}),\qquad
           -\tfrac12\le v\le\tfrac12.
\]
Use the compatible smooth and PL models of \sref{sc:0.9}{\S{}0.9}, or draw the full turns in a polygonal band. Orient their two boundary circles in the same core direction. Reversing the common generator reverses both orientations, so their linking number is an invariant even for unparametrized annuli. Push one boundary curve to the core inside its half band, disjoint from the other. The latter has slope $\lambda+n\mu$ on a parallel torus, so the linking number is $n$ with the positive meridian convention. Thus $A_1$ and $A_{-1}$ differ in both ambient spaces.

Here is what an extra annular power would do. Use the rotating coordinates of the band. In each meridional disk cutting along the short segment gives an annulus, with inner circle the two sides of the segment joined at their ends. Taking the product around the core identifies this part of the cut with a torus collar. On the inner torus use $\ell$ along a seam and $m$ around the slit. Transported to $\partial V$ these are $\lambda+n\mu$ and $\mu$, respectively. The outside solid torus therefore kills precisely the subgroup generated by $\ell-nm$.

There is a direct check using the lift. Use the same meridional disk orientation in all rotating frames. A map of the bands takes a seam to a seam, so its lift sends $\ell$ to $\pm\ell$. A representative of $m$ goes out along a transverse segment in one sheet and returns along the same segment in the other. After applying the lift its longitudinal displacement is still zero, since the projected paths cancel. Orientation of the torus and invertibility therefore give the \emph{same} sign on $m$ and $\ell$. The kernel slopes can match only for equal $n$.

Now take $n=1$ and $n=-1$. The reference identification by band coordinates identifies $\ell,m$ in the two inputs. If an independent twist about a seam were allowed, we could follow that identification by the square of a twist with $m\mapsto m+\ell$. It would send
\[
       \ell-m\ \longmapsto\ \ell-(m+2\ell)=-(\ell+m),
\]
so the modified torus map would extend over the cut solid torus. This would give a false positive. The product rule on the faces together with \sref{eq:0.3}{(0.3)} excludes exactly this extra freedom.

\topic{A triangulated one-sided example.} Let $a_i$ run round a four-cycle and $b_j$ round an eight-cycle, with indices modulo four and eight respectively. Their join is a PL three-sphere. Indeed the eight-cycle subdivides a four-cycle, and the join of two four-cycles is the boundary of the four-dimensional cross-polytope. Take the sixteen triangles
\[
           a_j a_{j+1} b_j,\qquad
           a_{j+1} b_j b_{j+1}\qquad (0\le j<8).
\]
The link in this surface of $b_j$ is the path $b_{j-1},a_j,a_{j+1},b_{j+1}$. The link of $a_i$ is the cycle obtained by joining $a_{i-1}$ to $a_{i+1}$ through $b_{i-1},b_i$ and back through $b_{i+4},b_{i+3}$. Thus the boundary is the single eight-cycle. There are twelve vertices, twenty-eight edges and sixteen faces. The surface is connected with Euler characteristic zero and one rim, hence is a M\"obius band.

To see the reversal, follow the two halves of the band on either side of its oriented core. Along $a_i a_{i+1}$ the incident triangles have third vertices $b_i,b_{i+4}$. The connecting triangles continue each index by one, so the two transverse directions in the band trade places after one circuit. This reverses the surface orientation and therefore exchanges the local sides in the oriented three-sphere. Cutting the sphere gives one piece with a torus boundary. Cutting this torus at its single seam gives one annulus, the orientation cover of the band. In the preceding annulus example the cut boundary was also a torus, but cutting it at the two seams gave two annuli. This is why the algorithm keeps the projection as well as the cut manifold.

\section{How to read the algorithm}\label{sc:0.8}

For a closed input, put a copy of $S\times[0,1]$ between the two sides. The common map in \sref{eq:0.1}{(0.1)} is a single base map seen at the two ends. For an input with boundary start instead with the piece $P$ and the bundle $E_R$ in \sref{sc:0.5}{\S{}0.5}. Both constructions give one surface variable with constraints on its lifts. These are already instances of the same problem. When pieces are cut apart there may be several variables. Some maps are prescribed, others differ by integral twists, and some are still unrestricted on smaller surfaces. \sref{ch:2}{Chapter~2} specifies the equations and the order in which to eliminate these last variables.

If a free surface compresses at both ends, take maximal compression bodies at those ends. Joining them through the product produces a region with an ordered Heegaard splitting. One also meets a twisted interval bundle with a single horizontal surface. A compression body on that surface gives a splitting with a one-sided central surface. The calculation in \sref{ch:5}{Chapter~5} reduces the required actions on the remaining boundary to the following assertion.

\assertion{Relative splitting assertion.\label{relative}} Let $C$ be a compact connected oriented irreducible three-manifold embedded in $S^3$, with nonempty boundary divided into incompressible horizontal surfaces and intervening vertical annuli. Use the disk and sphere conventions of \sref{ch:6}{Chapter~6}. Fix a bound on Euler genus. There is a finite algorithm to list, without repetition, the ordered ordinary and determinant-marked one-sided splitting classes under orientation-preserving homeomorphisms fixed on the entire boundary. The algorithm locates a given splitting in the resulting list.

Each central surface is connected and has one boundary circle at the prescribed middle circle of each vertical annulus. Ordinary means that it has a compression body on each side with a specified order. In the one-sided case it has a twisted interval neighborhood and the complement of that neighborhood is a compression body. A determinant marking is an orientation of the determinant line of real first homology after capping the boundary circles. \sref{ch:4}{Chapter~4} gives the transport rule. Here one compares splittings up to homeomorphism of a region. Even though the final question is isotopy in the ambient sphere, replacing these regional comparisons by an isotopy requirement would change the problem.

\topic{The reason for two finite graphs.} The same splitting has many decompositions into simpler levels. A move can lower a decomposition without changing the final splitting. Even a finite list meeting every class leaves a difficulty. A search for a map between two entries in that list need never finish if they represent different classes. To recover a decision we have to impose enough finite relations to identify every repetition.

Here is the principle behind both constructions. It is useful for checking the logic of the longer arguments. Fix the ambient data, target type, genus and markings, including the permitted group of maps. A \emph{presentation} is an auxiliary description of an actual output splitting. Write $o(U)$ for its true class. A reading of $U$ ends at a vertex $x$ of a finite graph. Each vertex has its own actual output $o(x)$. The true classes are used in the proof only.

\assertion{\sref{st:0.10}{Lemma~0.10} (finite comparison).\label{st:0.10}} Suppose the following hold.

\begin{enumerate}
  \item Every output has a presentation. Every presentation has a reading that can be found by search.
  \item Every edge preserves the output. A reading $U\leadsto x$ satisfies $o(U)=o(x)$.
  \item All readings of a presentation end in the same component. Any two presentations of the same output class are connected by a finite sequence of elementary changes, inverse changes and transports. Each step preserves the component.
  \item For each vertex $x$ some presentation of its output reads into the component of $x$.
\end{enumerate}

Then graph components and true classes are in bijection. Given a presentation, reading it identifies its class.

\pf Send a component to the output of any vertex in it, using 2. Conversely take any presentation of a class and read it, using 1 and 3. Going from a class to a component and back gives the class by 2. Going the other way gives the component by 4.\qend

In particular, coverage of the true outputs does not alone prove that two vertices with the same output have been connected. The fourth condition matters for auxiliary vertices introduced to keep the list computable. \sref{ch:12}{Chapters 12} and \sref{ch:16}{16} give the two comparisons, according to the type of a distinguished piece of the torus decomposition. The descending induction that proves uniqueness ranges over infinitely many presentations. The program only builds a finite graph.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/route.pdf}
  \caption{Order of reduction. Both lower branches use the induction in \sref{ch:6}{Chapters 6} and \sref{ch:7}{7}. \sref{ch:17}{Chapter~17} gives the order of the calls, including the independent use of \sref{ch:2}{Chapter~2} on incompressible data.}\label{fig:route}
\end{figure}

\topic{An example of a reduction.} Consider a single ordinary splitting. Draw it as the high level of a handle description, with the handles from the first side below it and those from the second side above it. Suppose two compressing disks on opposite sides have disjoint boundaries. We can work with handles dual to these disks next to the high level. Interchange their heights. Locally a surface of genus $h$ can then be replaced by two high levels of genus $h-1$ with a low level of genus $h-2$ between them. These numbers apply when the surfaces are closed and the two compressions together leave a connected surface. Putting the handles back in their original order recovers genus
\[
            (h-1)+(h-1)-(h-2)=h.
\]
There is no need to recognize the original splitting to perform the interchange. This is the prototype of the reductions in \sref{ch:3}{Chapter~3}. The high levels are called thick and the separating low levels thin. We keep a multiset of complexities of the thick levels. A reduction decreases it, even in this example where the sum of the thick genera can increase.

Now give the original level a second pair of disks. If all the operations are independent, doing both in either order leads to the same lower description. When they interfere, one needs a comparison. The aim of the local arguments is quite specific. Assuming the lower descriptions already have unambiguous values, we must force agreement for two first moves out of the same description. Outside the part where they interfere, a third independent reduction would settle the question by two comparisons lower down. This accounts for the special role of systems in which every other part admits no simplification. The incompressibility results of \sref{ch:4}{Chapter~4} and the lists of \sref{ch:6}{Chapter~6} can then be used on the intervening thin levels. We also need comparisons in a double cover when a level is one-sided. In that case an operation and its reflection must fit together.

\topic{Where induction enters.} The calculation on a single remaining thick level asks which compressions are available in a small part of the manifold. Cut that part out and compress a sheet from its two sides as far as possible. Between the resulting surfaces the sheet itself specifies a splitting. To compare two such configurations one has to do a relative splitting calculation again. Genus alone would give no evident induction. Instead, for the original relative problem we attach drilled complements once, keeping the old region marked. This gives a manifold with torus boundary to which we apply the Jaco-Shalen-Johannson decomposition. The block at a chosen torus determines cuts into smaller ambient manifolds. The number and types of blocks give a decreasing weight (\sref{sc:6.2}{\S{}6.2}). \sref{ch:7}{Chapter~7} carries out the sheet comparison in these smaller manifolds. Repeating the drilling before each such call would lose the decrease.

\topic{What can still be unbounded?} Even with a bound on the topology of the levels, their intersections with the chosen cuts need not have an evident bound. The two constructions treat different ways in which intersection data can grow.

\begin{itemize}
  \item At a hyperbolic block we use a decomposition into cells and keep track of arcs in the region. After the bounded part of a normal trace has been removed, many parallel layers can remain around the distinguished end. We analyze the order of these layers and where they can be opened. A shortening can record the required output by operations at the boundary and a calculation with fewer sutures, that is, fewer prescribed vertical annuli. One has to compare the different choices of opening. Otherwise the large configurations might impose new identifications on the bounded ones.
  \item In the Seifert case a test annulus cuts a block over an arc in its base. Even two disjoint arcs running from one end of the annulus to the other can wind together arbitrarily many times. Discarding this integer would change slopes on the cut pieces. At large winding a move across a disk can reduce the number of passages across a core circle. There is also a two-strand case in which winding itself enters the decrease. The comparisons must be consistent when the disk or the test annulus is changed. The simpler ambient manifolds at the bottom of the induction have analogous tests.
\end{itemize}

Thus in neither construction do we enumerate all possible intermediates between two splittings. We build a finite set of relations, each justified on actual splittings, and prove that the omitted comparisons follow from those relations. The distinction is useful in reading the searches of \sref{sc:12.4}{\S{}\S{}12.4} and \sref{sc:16.5}{16.5}. To insert a relation we can follow a prescribed first move and search for \emph{one} continuation to a listed representative. To justify the decision we must show that \emph{every} allowable continuation gives the same component.

The \sref{proofroute}{guide in the introduction} describes both branches.
For the order of calls and the termination argument see \sref{sc:17.3}{\S\S17.3}--\sref{sc:17.4}{17.4}.

\section{Effectivity conventions}\label{sc:0.9}

All comparisons use finite triangulations, finite labels and representatives of all gluing maps. The input is promised to have the indicated topology. We use compatible smooth structures on compact PL manifolds in dimensions at most three~\cite[Theorems 3.4(2) and 3.5(2)]{FNOP}. To round finitely many disjoint proper surfaces first cut along them, use product collars at their copies, and smooth the pieces with matching boundary data. The relative isotopy conventions for the resulting motions are explained in \sref{sc:3.5}{\S{}3.5}. We count twists in integers, solving linear equations and congruences by integral diagonal reduction. A congruence can use an extra unknown for the multiple of its modulus. To intersect cosets equate their two generator expressions and project the solution lattice. We do not assume an oracle for determining whether an enumerated search will ever return an answer.

We will also use finite additive generating sets, called Hilbert bases when chosen minimal, for the nonnegative integral solutions of homogeneous integral equations. To find one, intersect the real cone with the hyperplane where the sum of coordinates is one. Unless the cone is zero this is a bounded rational polytope. Enumerate its vertices by linear algebra and triangulate it, for instance by successively coning a face from its barycenter. Clear denominators on the rays of each simplex to obtain integral vectors $v_i$. Every integral point of the resulting cone is the sum of nonnegative integral multiples of the $v_i$ and an integral point of the bounded set $\{\sum_i t_i v_i:0\le t_i<1\}$. Subtract integer parts of the coefficients to see this. Enumerate the bounded sets and take the union with the rays, removing zero and redundant generators by the sum of the coordinates. Inhomogeneous equations can be treated by an extra homogenizing coordinate which is required to be one at the end.

We use the normal form theorem for graphs of groups and the associated action on a tree~\cite[Chapter I, \S{}\S{}4--5]{Tree}. In particular, after gluing along connected surfaces whose two inclusions induce injections, all vertex and edge groups inject. A nontrivial element of a group acting on a tree which fixes two vertices fixes the path between them. We use the same statement for a subgroup, by applying it to each of its elements. Boundary surfaces with more than one component give one edge per component, with paths to base points chosen along a maximal tree.

A positive PL search can enumerate subdivisions, simplicial maps, traces of elementary isotopies, finite disk systems and finite sequences of the indicated moves~\cite[\S{}1.3]{Bar}. Here is a precise way to treat realization of the subdivisions. At a fixed combinatorial size specify the simplex carrying each new vertex and use barycentric coordinates for that vertex. Containment, intersection in a prescribed face and covering an old simplex are first-order conditions over the ordered real field. For example, covering says that every nonnegative barycentric tuple of sum one represents a point of at least one of finitely many specified new simplices, again using barycentric coordinates. Include the face identifications on both sides. Disjointness, distinguished subcomplexes and affine agreement on common faces have analogous tests. Quantifier elimination~\cite[Theorems 2.77 and 14.16]{BPR} decides these finite conditions, and a nonempty realization over real algebraic data has real algebraic witnesses, obtainable by enumeration. Alternatively many of the searches can use combinatorial subdivisions alone. This argument avoids a rational realizability assumption for a system of exact incidences.

For a PL ambient isotopy one can use a subdivision of the time cylinder and a level-preserving simplicial homeomorphism with the required ends. Its inverse also preserves the time coordinate. Smooth local models below are used to specify elementary moves, with regular collars at the unchanged boundary. A search uses their PL versions on small balls and products, retaining the specified order and any disjointness of compact sets. The local description of each singular change specifies the two adjacent regular positions. The program need not sample a given path of smooth functions.

Finally write $b$ for the number of boundary circles, called rims, and $a$ for Euler genus, twice the genus for an orientable surface and the number of crosscaps otherwise. For a connected surface $\chi=2-a-b$. On an orientable thick level $H$ the usual complexity below is $2g(H)+b(H)+k(H)$, with $k$ counting auxiliary crossings when present. In the one-sided calculation count in the double cover. Compare finite multisets at the largest entry where multiplicities differ, with smaller multiplicity smaller. Replacing one entry by any finite collection of strictly smaller nonnegative entries decreases this order. The ordinal sum of the corresponding powers of $\omega$ in decreasing order proves well-foundedness.

\chapter{Boundary extensions}\label{ch:1}

To see why annuli occur in an algorithm with arbitrary genus, first fix a boundary map everywhere except near a finite family of disjoint circles. There might be infinitely many possible completions. The first result below gives their exact integer parameters. The rest of the chapter finds the larger surface regions on which one must still allow arbitrary mapping classes.

Boundary maps in this chapter are taken up to isotopy. On a surface with prescribed boundary values the isotopies fix those values. On a closed surface cut along annuli we specify explicitly when the cut circles can rotate. Positive twists on the boundary of an oriented three-manifold use its boundary orientation. A comparison across a gluing that reverses orientation reverses the signs of the twist coordinates.

The following tools will be used with triangulated orientable manifolds. Disk and sphere detection, the decomposition into prime factors, product recognition, and normal surface constructions are understood in their effective versions. Some specific sources are~\cite[Theorems 1.2--1.4 and \S{}2]{Bar} and~\cite[\S{}\S{}6--7]{FMQR}. We give details of the boundary data in order to specify the versions of recognition needed.

\section{Rigid maps and disjoint annuli}\label{sc:1.1}

\assertion{\sref{st:1.1}{Lemma~1.1}.\label{st:1.1}} Let $M,M'$ be compact connected oriented irreducible three-manifolds with nonempty boundary, initially without sphere boundary. Given an orientation-compatible boundary identification $p$ and disjoint annuli with cores $c_1,\ldots,c_l$ on the target boundary, the set
\[
\{n\in\mathbb Z^l\mid T^n p\text{ extends over }M\to M'\},
\qquad T^n=\prod_i T_{c_i}^{n_i},
\]
is effectively empty or a computable coset of a lattice. Prescriptions on all boundary components are simultaneous. When $l=0$ this decides extension of a given boundary map.

\pf For the test with no annuli, put a rigid marked triangulation on the entire target boundary and pull it back. More generally assume for a moment that all cores are essential and none of the corresponding circles on either side bounds a disk in the manifold. Triangulate the complement of the interiors of the annuli, including all its boundary circles, by an honest simplicial triangulation. Use its whole graph. Attach sufficiently many short pendant edges in one incident triangle at each vertex to distinguish all the original vertices by valence, with distinct choices across components. Use a subdivision with an interior vertex of valence at least three in each component before adding pendants.

Every homeomorphism preserving this pattern fixes the original vertices and the original edges setwise. In a comparison between two boundaries apply this to the composition with the inverse prescribed map. The cyclic order at an interior vertex forces the required orientation. A boundary isotopy can straighten the homeomorphism on every original edge and then on the triangles. To justify the straightening, the interior vertices have at least three incident triangulation edges. An order-reversing map of their link circles cannot fix three directions. Once the edges have been straightened, the cyclic orders determine the incident sides and the triangular faces. Disregard the short pendant edges during straightening, since the graph is only used to find a boundary class. Use the Alexander trick on each triangle. The remaining ambiguity is an integral twist on each of the annuli~\cite[Proposition 2.4]{FM}. Conversely one can realize the twists while keeping the pattern.

In the terminology of~\cite[Definitions 6.4 and 6.8]{FMQR}, a graph with no isolated points is a pattern. A disk is clean if it misses the pattern. It is reducing if its boundary fails to bound a clean disk in the boundary of the manifold. The Haken-Matveev pattern recognition theorem applies. Indeed a properly embedded disk missing the pattern has boundary either in a slit triangle, which is an open disk, or in an open annulus. Inessential circles in these regions bound disks missing the pattern, and essential annulus cores cannot bound by hypothesis. The pattern is nonempty and the irreducible manifold is sufficiently large or a positive-genus handlebody. See~\cite[Definitions 6.4, 6.8 and 7.2, Proposition 7.3 and Theorem 7.4]{FMQR} and~\cite[Theorem 6.1.6]{Mat}. Thus this decides existence, in particular when all of the boundary is marked.

For arbitrary input discard inessential curves and combine parallel curves for the extension test, pulling the resulting conditions back by the integer summation map. For each remaining target curve test disk-bounding in the target, and test its preimage under $p$ in the source. Indeed every candidate $T^n p$ has the same effect on the isotopy classes of those very curves. This can use the word problem and Dehn's lemma, or the specified-map test just proved applied to one power of a single twist, by~\cite[Theorem 1]{Mc}. A mismatch gives the empty set. Matched disk twists can be set to zero by disk twists in the target. These coordinates will be free when we restore the original variables. Include their annuli in the rigid marked surface. Apply the preceding existence test. Upon success find one vector $n_0$ by enumeration using the specified-map test.

For precision, if $u$ extends $T^n p$ and $v$ extends $T^m p$, then $uv^{-1}$ extends $T^{n-m}$. Conversely compose $v$ with the extension of any such difference. The difference set is the lattice of extending twists for the identity on $\partial M'$ in the coordinates with inessential and repeated classes suppressed. Test the following vectors and take the integer span of the successes,
\[
 e_i,\qquad e_i-e_j\quad(i<j).
\]
To prove sufficiency apply McCullough's theorem to the nonzero support of an extending product. Each curve in that support either bounds a disk or cobounds an incompressible annulus with another curve of the support. In the first case a disk twist realizes $e_i$. In the second an annulus twist realizes $e_i-e_j$ up to overall sign. This uses the induced orientations also for two different boundary components. Subtract an integral multiple canceling the coefficient at $i$. The second coefficient already belonged to the support, so this subtraction creates no new index. The support decreases strictly, proving the assertion by induction. The answer is $n_0$ plus this lattice. The test for a successful difference of two nondisk curves also allows a positive search for a realizing annulus. All pullbacks, intersections, projections and additional affine integer equations or congruences on the answers can be handled by Smith normal form.\qend

\topic{Remark on patterns.} Suppose a compact subsurface and the complementary annuli are to be preserved literally. A representative of a tested boundary class on the \emph{whole} boundary can always be prescribed literally by a collar isotopy. Thus in testing extension of a product of supported annulus maps it is legitimate to combine parallel powers. In comparing the restrictions with other pieces one must still keep the individual exponents. This is the reason for pulling back the lattice.

Boundary spheres can be capped for a boundary action problem. Their specified parametrizations are recovered by moving balls and using collars. For a reducible submanifold of the sphere use the irreducible summands with their labels. No nonseparating sphere occurs. Prime decomposition and its relative uniqueness~\cite[Theorem 1.5 and its proof]{Hat} give a finite set of matchings of the nontrivial factors with their exterior boundary components. Conversely realizations on the matched capped factors can be summed in an arbitrary prescribed order, since the summing balls can be moved. Sphere boundary components can be restored in the required positions after the sum. For the full proof with all old boundary maps retained see \sref{st:18.5}{Theorem~18.5}. This argument applies to \textbf{boundary actions}. A splitting carried by the manifold requires the additional checks of \sref{ch:5}{Chapter~5}.

\section{Relative compression}\label{sc:1.2}

For a connected orientable surface $R$ on the boundary of a three-manifold, a compression disk has boundary an interior circle of $R$ not bounding a disk in $R$. This includes circles parallel in $R$ to a rim. A relative compression body with top $R$ is obtained from products on a possibly disconnected surface $L$ by attaching three-dimensional 1-handles in the interior of the upper ends, with a connected final upper surface. A handlebody is allowed when $L$ is empty. One can also start with extra balls, absorbing those joined by a single handle during simplification. The vertical sides are the products on the rims. Call the components of $L$ the bottoms or the fronts, according to the use. For now allow disks and cap sphere redundancies.

\assertion{\sref{st:1.2}{Lemma~1.2}.\label{st:1.2}} In an irreducible $M$ a finite family of disjoint boundary regions $R_i$ has simultaneous maximal relative compression bodies $V_i$ with these tops. Use disjoint collars also at their rims. They are unique up to isotopy rel the given top data and can be constructed algorithmically. The fronts in the remaining regions are incompressible there. A prescribed map of the top and vertical sides between two such bodies determines at most one mapping class on the fronts rel the rims, apart from the sphere convention. Existence of such a body map, and the induced classes on success, are computable.

\pf We recall the construction, related to the characteristic compression body construction in~\cite[\S{}\S{}3.1--3.2, especially Propositions 3.2.1 and 3.2.3]{CM}. Start with collars, add neighborhoods of compression disks and absorb the balls beyond spherical front components. Compress on the exposed side until no further essential disk remains. At any step a new curve can be moved off the scars of earlier compressions and lifted back to the top. Its essentiality follows by cutting the top again. Retain parallel disks when the vertical boundary requires them. In particular a rim compressible in $M$ can first be separated on the front by a parallel compression curve, leaving a disk at that rim. If the top was a disk its collar suffices. A sphere obtained by capping the rest of a planar region contributes a ball with one product column to each remaining disk. A ball beyond a sphere in the interior cannot contain a part still attached to the original boundary. A whole handlebody obtained by absorption has no other exterior boundary left over.

Compression at one connected surface splits it into two smaller surfaces or lowers its genus, except for the just described capping conventions. Boundary-parallel compression curves each remove a rim from the component on which further compression is possible. Hence the construction terminates. The disjoint disk systems for distinct regions can be chosen simultaneously by removing intersection circles. A frontier after maximal compression injects on the remaining side by the loop theorem~\cite[Corollary 3.3]{Hat}, and on the body side by construction. For algorithmic purposes one can test for a disk on a specified surface of a boundary by putting the full pattern of a triangulation on the rest, including the rims, so that a clean reducing disk must have its boundary essential in the indicated surface. When the rest is empty use the ordinary boundary test. Use the disk algorithm of~\cite[Theorem 7.9]{FMQR}, after the elementary sphere cases. Cutting an irreducible manifold along this collection of disks leaves irreducible regions.

For uniqueness take a second system. Its disks may be taken off the first fronts, using an innermost intersection and incompressibility on both sides of a front, the body side being a bottom. The disk isotopies can be made rel their rim curves by irreducibility. After shrinking neighborhoods the second set of disks lies in the first compression bodies. To see why no essentially smaller body can also be maximal, use the following elementary fact. In a compression body a complete compression of the top leaves bottom products and balls. One verification is to put a cutting disk off an original system of co-cores by outermost surgery of that system, keeping it complete. Insert the two surgery disks and remove the old one, which now cuts off a ball with the two new scars. After complete cutting a further disjoint disk in a ball or a bottom product is boundary parallel at the cut top. Thus cutting the body at any top disks gives compression bodies, and a final one with no top compression is a product or a ball after redundant joins are removed. Applying this to the second complete compression inside the first leaves just collars and absorbed balls. Disk and ball pieces next to a rim are read with their specified vertical collars. The inclusions of the second bodies in the first differ by sliding fronts through the remaining products and resizing balls. Extend those slides over slightly larger collars. The top and the old vertical boundary stay fixed and the operations for distinct tops take place in disjoint neighborhoods. This proves the relative uniqueness and the simultaneous assertion.

For the boundary statement consider the difference of two body maps, fixed on top and vertical boundary. The fundamental group of the top surjects onto that of the body, by the dual description using 2-handles and fillings. The group of each bottom injects. Thus on a bottom with rims the difference fixes the homotopy classes of based loops and of arcs between boundary points, using vertical paths and paths in the top to close the arcs. The surface arc criterion gives the identity rel rims. Indeed take disjoint arcs cutting the bottom to disks. Homotopic simple arcs with endpoints fixed are isotopic rel endpoints~\cite[Theorem 3.1]{Eps}. They can be straightened successively, since cutting along an already straightened arc keeps the groupoid of the cut surface injective in the uncut surface for paths with fixed endpoints in a cut component. This follows by undoing the cut with a 1-handle. The Alexander trick finishes on the disks. For instance the arc between two rim circles detects an annular twist. A closed positive-genus bottom gives a nontrivial free factor of the body group. The action on the group based on the top is trivial, so distinct such factors cannot be interchanged and the action on each is inner, by the normalizer property of a free factor. This gives the identity mapping class there as well. Disks and spheres use their elementary isotopy theorems.

To decide existence put the rigid graph of \sref{sc:1.1}{\S{}1.1} on the top together with the vertical annuli. Every further complementary surface is a bottom, which is incompressible in the body. The same clean-disk test works, and in a ball use direct boundary matching. A successful realization can be found by search. This computes the induced map. One can also test the images of a complete cutting system and match the resulting products and balls. A power parallel to a top rim transmits to the corresponding bottom rim through a product near that rim, or is absorbed by a disk. This proves the claim.\qend

\section{The action on incompressible boundary regions}\label{sc:1.3}

We need a more specific conclusion than finite generation of the image of the boundary restriction map. We detail how to obtain it from the JSJ calculation for manifolds with boundary pattern.

Suppose that disjoint annuli $Q$ divide the boundary of an irreducible $M\subset S^3$ into incompressible regions $R$. Use all remaining boundary components as regions too. Assume for now that no region is a sphere or a disk, allowing annuli. Take prescribed finite matches of the components, sides and directions at each seam. We want all boundary maps of oriented homeomorphisms of such pairs. We compare actual restrictions modulo isotopy of the pattern, putting back any specified rim positions at the end.

\assertion{\sref{st:1.3}{Lemma~1.3}.\label{st:1.3}} There is an algorithm giving finitely many reference maps, and over each reference the following remaining freedoms on the target boundary.

\begin{enumerate}
  \item On two horizontal regions of a product over an orientable surface, use the same arbitrary base map in the two identifications. On the horizontal region of a twisted interval bundle use the lift of an arbitrary boundary-fixed base map on a nonorientable surface. After trimming rim collars all these bundles are disjoint submanifolds of $M$. The base maps can be taken to fix the boundary pointwise. In the twisted case one can separate the finite determinant choices as in \sref{sc:1.4}{\S{}1.4}.
  \item There are integer powers on a system of disjoint annuli. Their restrictions are computable affine integer equations, allowing auxiliary integer variables.
  \item On a closed torus that is not horizontally paired by a product, there is only finite freedom or a shear preserving one slope, already covered by the second rule. The exceptional product of closed tori can use the full product rule.
\end{enumerate}

All maps represented in this description are realizable. Finite choices from different parts of the target may have to be taken in combination.

\pf We give the construction so that the use of~\cite[\S{}\S{}2.1--2.7]{Bar} is precise. We use the canonical annulus and torus decomposition of Jaco and Shalen~\cite{JSh} and Johannson~\cite{Jhn} (JSJ). We take the version for a pair in~\cite[Theorem 2.6]{Bar} and use the individual piece calculations in the proof of~\cite[Theorem 2.23]{Bar}. In particular no commutativity assumption about the generators in the statement of that theorem is needed.

\topic{Preparing the pair.} When $Q$ is empty the boundary is incompressible, so the hypothesis of sufficient largeness holds by taking a parallel copy of a boundary component. When necessary drill a pushed-in parallel copy of the core of each annulus of $Q$, using a product collar. On the new tori mark the annuli of the meridians and remove their interiors from the regions. Use the original regions as well. This operation allows the sufficiently large hypothesis even for a handlebody. Indeed the new manifold is obtained by attaching copies of $T^2\times I$ along longitudinal annuli on one of their ends. In a section across a core one adds a collar with a hole. The cores have infinite order on the original side by injection of the adjacent regions. Incompressible gluing gives irreducibility. Normal form gives injection for the other torus ends of the products, hence sufficient largeness. The original regions still inject and the remaining annuli on the new tori inject as well. The manifold is still embedded in the sphere. A map preserving the old pattern can be made product in the collar and so extends to the drilled match, including the meridian conditions. A match preserving these data fills back. Thus projection to the old exterior after filling gives exactly the required set of boundary maps.

When $Q$ is nonempty, prescribe the correspondences of the new tori along with those of the original annuli. This is a finite requirement. It excludes exchanges between a drilled end and an original torus even if they happen to look alike.

If there are no labels to distinguish a particular annulus, branch on the finite set of compatible labels. With at least one seam one can also test a directed matching of seam circles by the patterned algorithm. Put three fans of short pendant edges of different valences on the same chosen side of each circle in the prescribed cyclic order. Use distinct marks for different circles. This enforces their order, directions and sides. The complement near each such fan is a boundary slit and the clean-disk test follows from the injection of each complementary surface. Do not place a freestanding mark inside a surface, since a clean circle around such a mark could bound a disk containing the mark. The piece computation below also tests complete prescribed matches, including the permutations of any closed boundary components.

\topic{Reference choices.} Use the JSJ system for the resulting pair from~\cite[Theorems 2.6 and 2.22]{Bar}. Its hypotheses hold since there are no disk regions and the remaining boundary consists of annuli. Denote its cutting surfaces by $J$. The cut pieces are Seifert pieces, interval bundles or strongly simple pieces in the sense of~\cite[\S{}2.7]{Bar}. In the Seifert test retain the annuli of the old boundary pattern not covered by the cut regions and the copies of $J$ as a fourth, labeled part. In particular, with the cut triple denoted by $(N,R',J')$ the Seifert test is on $(N,R',J',\partial N\setminus\operatorname{int}(R'\cup J'))$. The distinction is relevant when a product torus has an annular pattern on one of its ends. The pieces are reasonable in the sense of~\cite[Definition 2.15 and proof of Theorem 2.23]{Bar}, so the strongly simple piece algorithm applies. The system is canonical up to isotopy of the pair. The following are the finite comparisons of the JSJ graphs. They apply to maps between two different pairs as well as to self-maps.

\begin{itemize}
  \item Choose a graph isomorphism, the directions and sides on all gluing annuli and the matches of the marked exterior regions. On strongly simple pieces decide whether a map of triples exists, then compose one such map with the finite list of self-maps up to isotopy~\cite[Proposition 2.18]{Bar}. Include the component choices at every boundary of a piece.
  \item On each shared torus keep the induced matrix. The choices are finite. A simple side gives a finite list. Two Seifert sides prescribe two distinct fiber slopes by minimality of $J$. There are only finitely many identifications of two different ordered unoriented slopes with the target ones. The exceptional Seifert cases in~\cite[Proposition 2.8 and \S{}2.7]{Bar} cause no infinite list here. A twisted bundle over a closed nonorientable surface contains a closed one-sided surface, impossible in the sphere. A product with two torus walls would be a redundant product or participate in a closed torus bundle, excluded here. An entire torus product with no cutting wall has its separate product rule. Where an annular pattern singles out a fiber direction in a product or solid torus keep that direction.
  \item Test realizability piece by piece with these prescriptions. For the Seifert and interval-bundle cases use the descriptions in~\cite[\S{}\S{}2.3--2.4]{Bar} with the following explicit choices at rims. At annuli only their classes with free rim rotations are prescribed at this stage. Finite boundary and direction data enter the surface and fiber matches in these algorithms. In a product over the torus the matrices on the two ends must coincide in product coordinates. In a solid torus the meridian has to be preserved. For the drilled tori retain their specified meridian slope along with the annulus pattern. If a fiber-preserving matrix on a torus is needed, it is determined up to powers of the shear along the fiber after finite signs are chosen. The simultaneous restrictions on such powers are the boundary equations on the Seifert piece. One can also use \sref{st:1.1}{Lemma~1.1} on that piece after choosing a realizable reference with the correct finite signs and circle data. At a boundary torus divided into fiber annuli there is only the total such power for the underlying torus map.
  \item Maps that agree in class at a common annulus or torus can be adjusted by collars to coincide. Glue and fill. Keep one actual map for each success. In particular use combinations of choices over all the pieces and all the orientations. A nonempty set has effective witnesses by positive search.
\end{itemize}

The use of the piece algorithms can be phrased by retaining in the graph test all the exterior annuli as additional incidences at which the matching is prescribed. For an interval bundle the vertical annulus correspondence comes from a base surface map with specified local directions. The oriented total space determines the lift after specifying the side matches.

Here is the direction check for an interval bundle. One needs the prescribed permutation of the vertical annuli and, on each, the prescribed correspondence of its two rims. For an orientable base, fixing the correspondence of the two connected horizontal copies determines all the rim exchanges simultaneously. It also determines whether the base map must preserve orientation or reverse it. A map of the appropriate sign with any allowed permutation of base circles exists by the classification of surfaces. For a nonorientable base the horizontal surface is its orientation cover. After matching the base circles, either local sign at each circle can be chosen independently. Cap that one circle temporarily, move the disk once around a one-sided loop missing the other disks, and identify it at the end with its initial image as a set. This reverses its local orientation. Removing the disk gives the required change. The lift acting on local orientations exchanges the two corresponding rims and fixes the remaining rim correspondences. Do this before requiring pointwise boundary agreement. The direction around each individual circle upstairs is then checked using the required orientation of the horizontal map. All these operations are finite and can be made with polygonal arcs. Once a reference is chosen, differences preserve each ordered pair of rims, and we can straighten the vertical annuli up to free rim rotation. This is the fixed-vertical-boundary case used below.

A Seifert piece with distinguished fibration uses a base map matching its cone data and labeled boundary intervals, followed by the integer fiber rotations of its boundary sections. One sees the latter by choosing a section after deleting the exceptional-fiber disks. Here the orientable base is planar since a vertical nonseparating torus cannot embed nonseparatingly in a sphere submanifold, and a reversing base loop would give a Klein bottle. The degrees of a change of section on the oriented boundary circles sum to zero. Conversely all such degrees are realized by maps of the base to the circle. The exceptional meridian slopes prescribe the degrees on the removed cone disks. This gives the same integer test with any specified boundary incidences. If an annulus has been subdivided further, its finite order and sign data must agree, and individual rotations are left to the seam calculation.

\topic{Remaining freedom.} Consider two realizations with the same reference choices, and take their quotient as a self-map of the target. First compare the actions on the boundary regions cut at the frontier curves, with each rim collapsed to a marked puncture. The simple-piece actions are trivial in this projection. The Seifert regions supply only annuli and tori and leave the indicated shear freedom on whole tori. Every remaining nontrivial punctured action is on the horizontal parts of an interval bundle. It is the simultaneous base action or its orientation-cover lift, by the interval-bundle description in~\cite[proof of Proposition 2.14]{Bar}. A choice of boundary rotations on the base can be changed to fixing the rims pointwise. Negative Euler characteristic horizontal regions cannot have another horizontal copy in the annular regions of a drilled torus. Trim the bases close to their rims so all relevant horizontal actions are supported in the original regions. A base map fixed there extends on its interval bundle and by the identity elsewhere. This gives independent realizations of all the stated actions. For torus horizontal ends use the same assertion on a whole product.

Subtract these realized maps. The difference is now trivial on the components cut open and punctured at their rims, apart from the specified torus shears. By the exact sequence for cutting a surface it is supported on disjoint annular collars, including the original seams, together with annular neighborhoods of the designated slopes on whole tori. For the cutting and capping kernels compare~\cite[Propositions 3.19 and 3.20]{FM}. To include repeated or inessential cuts without an independence assumption, isotope on the punctured pieces to the identity, retaining small disks about the punctures. On restoring the rims the lifts of this isotopy differ by turns on the rims. A whole annulus has just one relative twist. On gluing, the two rim twists contribute to the total power in the intervening collar. With permutations and orientations fixed, the remaining twists commute and are central with respect to maps fixed at the rims.

Compute \textbf{all} extending powers by \sref{st:1.1}{Lemma~1.1} on the original target. Pull back along the integer map adding exponents on parallel annuli. This step also retains twists about a frontier shared by two simple pieces. Such a twist may disappear from both maps when their rims are allowed to rotate separately. Requiring the original whole-boundary extension test accounts for it. Conversely every selected twist product is realizable, with the prescribed boundary representative, by \sref{st:1.1}{Lemma~1.1} and a collar adjustment. This proves coverage and sufficiency of the descriptions.\qend

When there are disk regions after simultaneous compression, a disk cannot be adjacent across an annulus to an incompressible nondisk. The rim would be nullhomotopic there. Thus the component is formed by two disks and an annulus, or is already a sphere. Use its cap and restore the disk labels and rim maps in collars. There is no restriction on a shear as a map of the capped sphere. This is done separately from any matching constraints imposed on its two disks by other pieces.

\section{The possible sign on a nonorientable base}\label{sc:1.4}

Let $\widehat N$ be obtained by capping the boundary of a compact connected nonorientable surface $N$ with disks. For a homeomorphism fixing its boundary put
\[
D(h)=\det\left(h_*\mid H_1(\widehat N;\mathbb R)\right)\in\{1,-1\}.
\]
The determinant on $H_1(N;\mathbb R)$ is the same. Indeed the kernel of capping has basis the rim classes, since $H_2(\widehat N;\mathbb R)=0$. A prescribed permutation or reversal of rims contributes the determinant of its signed permutation. Thus either form of the sign can be used for a map between specified surfaces with bases.

\assertion{\sref{st:1.4}{Lemma~1.4}.\label{st:1.4}} The subgroup of the boundary-fixed mapping class group generated by twists about two-sided circles is $\ker D$. In genus one the determinant of every boundary-fixed map is positive. In genus at least two a representative of negative determinant can be constructed in the interior.

\pf Use~\cite[Corollary 6.3]{Stu} for nonorientable genus at least three. A transposition of two crosscaps in a punctured Klein bottle gives the negative representative, since it interchanges two generators of capped homology before the sum relation. For genus one the capped homology is zero.

Here are details for the two small genera. For the closed projective plane the mapping class group is trivial~\cite[Theorem 5.5]{Eps}. For the closed Klein bottle use
\[
\pi_1=\langle a,b\mid aba^{-1}=b^{-1}\rangle .
\]
The subgroup generated by $b$ is characteristic as the preimage of torsion in the abelianization. Up to inner automorphism the possibilities are $a\mapsto b^j a^{\pm1},\ b\mapsto b$ with $j$ taken modulo two. The exponent sign on $a$ gives $D$. The positive part is realized by the identity and a twist along the two-sided fiber $b$. The classification of surface homeomorphisms up to isotopy~\cite[Theorem 6.4(a)]{Eps} gives the stated kernel.

Cap one rim at a time. Twists on the capped surface can be represented off the new disk. A map in the kernel of forgetting the disk comes from rotating this disk or pushing it along an orientation-preserving based loop, by following the disk during an isotopy on the capped surface. Equivalently evaluate the isotopy on a center and a small tangent frame, shrinking the disk first. The rotation gives the rim twist. A push about a two-sided simple loop is a product of the two twists at its annular sides with opposite powers. It suffices to realize a generating set for the orientation subgroup by such loops, with the marked point on them.

Use a disk picture with one or two crosscaps and holes, with generators $x_i$ going once through a band and $y_j$ around the holes. The orientation character sends the $x_i$ to one and the $y_j$ to zero modulo two. With coset representatives $1,x_1$ the subgroup is generated by
\[
 y_j,\ x_1y_jx_1^{-1},\ x_1^2,
 \quad\text{and in genus two also}\quad x_1x_2,\ x_2x_1^{-1}.
\]
The closed surface relation, if present, only gives a quotient of this generating set. Replace $x_2x_1^{-1}$ by $x_2^2$ using $x_2x_1^{-1}=x_2^2(x_1x_2)^{-1}$. Each square runs round a band neighborhood. Choose the directions through the bands so the two-band path $x_1x_2$ smooths at its intermediate visit to the basepoint with no crossing. For a conjugate of a hole loop one can first push the single marked \textbf{point} around the first band by a surface isotopy, before using a disk at it. This returns the point, and the action on based loops is conjugation by the track or its inverse, so choose the direction giving the desired conjugation. The image of the original simple based loop is still simple and two-sided. This use of a point motion only constructs a curve. It does not require pushing a framed disk around a reversing loop with the frame returning. Now use the two-sided loop for the disk push. This gives the indicated based loops one at a time. The evaluation argument uses only paths of disk embeddings and extension of isotopies on a disk. One may take the disk small in a smooth structure and use its center and oriented frame locally. Over an orientation-preserving loop the possible returned frames differ by an integer number of turns, just the previously allowed rim twist. This proves the kernel assertion by induction on the rims.\qend

A twist on a base surface lifts to an annulus twist in its orientable interval bundle. For a nonorientable base use a two-sided circle, so its inverse image is again an annulus. In the ordinary product use generation of the boundary-fixed orientable mapping class group by twists~\cite[Theorems 4.9 and 4.11 and Proposition 3.19]{FM}, including the boundary-parallel twists. In particular on a closed torus use the usual two generators of $\mathrm{SL}(2,\mathbb Z)$ realized by twists. Consequently the variable base actions of \sref{st:1.3}{Lemma~1.3}, after separating the sign in a twisted case, have realizations by products of twists on properly embedded annuli. They need not all be disjoint. When the annulus extends a rim power from \sref{st:1.1}{Lemma~1.1}, its two boundary circles are in the indicated collars or parallel to them. In the nondisk case its core is essential in the manifold.

The last observation will matter for a manifold marked by a splitting. A twist acting trivially on the unmarked boundary pieces need not have been shown to preserve that splitting. \sref{ch:5}{Chapter~5} supplies a separate geometric test for this use.

\chapter{Solving equations for surface maps}\label{ch:2}

In \sref{sc:0.3}{\S{}0.3} the same surface map is tested on two pieces. In \sref{sc:0.5}{\S{}0.5} its lift is tested on one piece, with a prescribed map across each seam. Here we generalize both situations just enough that a cut can change the number of variables without changing the kind of problem. A variable is most easily pictured on an actual strip of three-space, a product of a surface and an interval. Its two copies on the ends have to be restrictions of the same map of the base. We also allow the twisted form of this strip and use the boundary lemmas of \sref{ch:1}{Chapter~1}. An interval bundle will always be an actual submanifold in the ambient configuration. This matters when the equations close up in a cycle.

\section{Configurations and the required subroutine}\label{sc:2.1}

Work with two finite configurations, each in a finite disjoint union of oriented three-spheres. The initial connected-surface call uses one sphere on each side. The capped configurations of \sref{sc:20.11}{\S20.11} can use several. Each has disjoint connected compact oriented three-manifolds, called pieces. Fix a proposed matching of them. The boundaries have a decomposition as follows.

\begin{itemize}
  \item On the rigid regions the map is prescribed. On disjoint intervening annuli it is prescribed up to powers of a twist. Keep one integer per annulus with any imposed affine integer equations and congruences. The prescribed value on a rim is an actual circle identification. These values can be arranged independently after the finite choices of directions.
  \item Each remaining region, called a free region, is a horizontal end of a product over an orientable surface or the entire horizontal boundary of an orientable twisted interval bundle over a nonorientable surface. A region may be closed. The bundles have disjoint interiors from each other and the pieces. Their horizontal ends are distinct even if two lie on the same piece. Prescribe the matches of the bundles, the ends and the rim circles, with orientations and corresponding directions.
  \item At a product the two maps are to be the same base map via the two product identifications. At a twisted bundle the map is the lift of a base map to its orientation cover, using the lift respecting the required orientations of the three-manifolds. An additional prescription of the determinant sign of \sref{sc:1.4}{\S{}1.4} is allowed. Any finite system of signs can first be branched into individual choices.
\end{itemize}

On each piece require that the assembled boundary map extend over the piece. Surface classes with rims are taken rel the specified rim maps. The test on the whole boundary of an undecorated piece is allowed to use isotopy on that whole boundary. If it succeeds the exact assembled representative is realized in a collar. The two configurations need not exhaust their spheres. If one piece is split and capped on interior spheres, cut the whole ambient space on exactly those spheres and cap on both sides. By Schoenflies the ambient components are again spheres. Other connected pieces and bundles miss the cuts and are retained intact. A later connected chain of bundles still lies in one ambient sphere. This convention is needed, for example, when an entire capped summand is a product and has no spare room for a summing ball. When prescribed exterior maps are involved, each configuration may already be in the same underlying submanifold with matches only rel exterior.

Before using relative compression on any \textbf{undecorated} piece, split and cap its reducible summands and try the finite matchings of the summands as in \sref{sc:1.1}{\S{}1.1}. In particular, if a marked exterior sphere is separated by a parallel interior sphere, retain the ball with the marked sphere as boundary, with every free region and collar still attached to that sphere. Any required orientation-compatible map on that sphere extends over this ball. The decomposition is used only for the extension condition on the original piece. Conversely one can restore all summing balls in its interior, away from the exterior, using the transitivity on placements of finitely many disjoint balls in each connected summand. The summing tree contributes no condition on the boundary restrictions. Perform the ambient cuts and cappings at the same time as just described. This normalization does not change the collection of free surfaces or their weights. In particular there is no appeal to relative compression uniqueness in a reducible piece.

For a closed surface use the two complementary manifolds with the intervening $S\times I$ as the only product. In three-space match the components at infinity. With surface boundary use the one piece $P$ and the actual bundle $E_R$ of \sref{st:0.7}{Proposition~0.7}. Fix the intervening annuli to \sref{eq:0.3}{(0.3)}. Their powers relative to this choice start at zero and must still satisfy the original constraint after any redistribution among collars. The region beyond each such annulus is not part of the configuration. Other comparisons use this formalism for parts of the configuration, and need no conclusion about extending across the unused portions of the spheres.

When annular powers are left over next to a free region leave a narrow separate collar in which to put them. For example an extra twist prescribed at just one end of a product is put outside the trimmed product at that end. With rim values fixed, powers parallel to rims commute with the variable maps, with transported indices and signs. A row of annular maps has one total power between its final ends, obtained by adding the powers in consistent coordinates. An isotopy realizing this fact can rotate the intervening circles.

\topic{The splitting subroutine used here.} An ordered ordinary splitting of a region $Y$ is a connected two-sided surface $H$ and an ordering of the two complementary compression bodies. Their tops are the copies of $H$. Each rim of $H$ lies in the middle of a vertical annulus of $\partial Y$. These annuli, one for each rim, will be called sutures. The remainder of $\partial Y$ consists of horizontal negative surfaces. Either negative surface may have several components or be empty. For a one-sided splitting replace the two bodies by a neighborhood of a connected nonorientable surface $N$ and a compression body whose top is its horizontal orientation cover. The negative surfaces and sutures have the analogous meaning, with one rim of $N$ in each suture. One can require a sign for the induced map on real homology after capping the rims of $N$.

We require a procedure comparing two such splittings by orientation-preserving maps carrying the ordered or one-sided surface, returning the following description of the possible \textbf{boundary actions}.

\begin{enumerate}
  \item Extract relative compression bodies on the horizontal negative surfaces by maximal compression in $Y$, using capped summands and the sphere conventions of \sref{ch:5}{Chapter~5}. At each nontrivial compression body allow exactly the maps of its top extending with the indicated maps on the bottoms. This is an undecorated piece of a new configuration.
  \item On the compressed surfaces return a finite union of descriptions by the three rules above. The products and twisted bundles in the descriptions must be realizable on their inner sides, using the preceding simultaneous capping convention. A trivial compression body transmits the description directly. Include all necessary finite summand and determinant conditions.
  \item Respect the suture maps, with the middle rim marked. One may use isotopies preserving the marked pattern, allowing rotations on its circles. A total twist through a suture can be moved into an adjacent rim collar. Two distributions of the same total twist differ by moving the middle circle through a whole number of turns. A marked isotopy extends in a product collar of the pair.
\end{enumerate}

\sref{st:5.1}{Proposition~5.1} reduces this calculation to the relative splitting assertion of \sref{sc:0.8}{\S{}0.8}. In the present chapter it is an explicit hypothesis.

\assertion{\sref{st:2.1}{Proposition~2.1}.\label{st:2.1}} Given this subroutine, solvability of the configuration is decidable. If all free regions are incompressible in their incident pieces, the subroutine is unnecessary. The latter assertion also holds when rigid regions need compression, with the prescribed rim powers.

We prove the proposition in \sref{sc:2.2}{\S{}\S{}2.2}--\sref{sc:2.6}{2.6}. The proof of the closed-chain step below uses a mapping torus and keeps track of all prescribed rim positions. This gives an alternative to using a conjugacy and centralizer algorithm for surface mapping class groups.

\section{Elementary regions and comparing markings}\label{sc:2.2}

Handle disks and spheres by their elementary mapping class groups. A product with annular base gives a single integer variable in the two coordinates, with the signs coming from the identifications. The horizontal annulus over a Möbius band gives no variable relative twist. Indeed a boundary-fixed lifted class commutes with the deck involution, which conjugates a twist on the annulus to its inverse. The relative annulus group is infinite cyclic~\cite[Proposition 2.4]{FM}. In this argument take a reference matching first. It is the difference of two matches that fixes both rims and commutes with the deck involution. A determinant condition on a Möbius band is fixed by the rim data. A pair of pants has only peripheral powers after the finite choices. A closed nonorientable zero section cannot occur in $S^3$. Keep closed orientable tori as possible product bases. Their full group in oriented coordinates is $\mathrm{SL}(2,\mathbb Z)$. In particular the calculation will not impose an artificial finite list of torus actions on a piece being compared on its own.

For surfaces of negative Euler characteristic collapse every rim to a marked puncture. On an orientable horizontal surface the kernel from boundary-fixed classes to the pure punctured group is free abelian with one generator per rim~\cite[Proposition 3.19 applied successively]{FM}. One sees this by following an isotopy on the capped surface fixing the cap centers, shrinking the cap disks and recording rotations of their boundaries. Independence follows by testing spanning arcs to the rims, or by the usual cutting exact sequence. Use the same construction at internal curves. Equality of surface classes and of curve and proper arc classes, straightening disjoint collections, and recovery of the turn exponents are effective surface operations~\cite[Theorem 1.2]{Bar},~\cite[Theorems 2.1 and 3.1]{Eps}. For example one can cut to a disk by a system of arcs with endpoints marked on the rims and use the bigon criterion. In a kernel known to be generated by powers of twists, enumeration with the equality test also recovers an exponent vector.

Here are two applications on an incompressible region calculation of \sref{st:1.3}{Lemma~1.3}.

\begin{itemize}
  \item An already prescribed region might now be cut by the canonical annuli. First check the images of their curves under the prescribed map, including their order at parallel copies. Match representatives by isotopy. On each punctured piece read off the required map. A prescription at one end of a product prescribes the other, and two prescriptions must agree under the two product identifications. When a cut lies in a parallel collar distribute all corresponding seam powers by the integer addition rule. Any two choices of straightening the cutting curves differ, in the cut description, by rim rotations and these powers after the finite component and direction choices.
  \item On a twisted bundle with prescribed punctured horizontal class, check conjugacy of the free orientation-cover involutions by that class and the required matches of the rim pairs. This is sufficient. Take a triangulation by ideal arcs on the quotient with its rims punctured, and lift it. Such triangulations can be obtained by cutting into ideal polygons and drawing diagonals. Give both punctured covers invariant complete finite-area hyperbolic metrics by lifting quotient metrics. Straighten the images of the arcs. The conjugacy condition permutes the geodesic representatives in the indicated pairs. Use directed edges and remember the corners of each lifted triangle. Work with proper arcs modulo isotopy into the indicated cusps~\cite[\S{}1.2]{FM}. Geodesic straightening gives the same edge in each orbit whichever lift is used first, by uniqueness for a prescribed ordered pair of ideal endpoints in the universal cover. Each edge and triangle in the original ideal triangulation lifts in a pair. Thus one defines an equivariant map on the edges and extends over the complementary triangles in pairs. The lifted map realizes the prescribed class since the two maps agree, after isotopy, on all the directed arcs and then on the complementary disks by the Alexander trick. This avoids trying to infer a marking from an action on unoriented arc classes alone. This is also an existence test for a positive search for a PL realization. The orientation on each lifted rim fixes the required local direction downstairs. The determinant on the base is determined on real homology by the invariant subspace upstairs, using transfer. Different relative lifts with this punctured action differ by rim twists. The allowed differences at the cover rims are pairs of opposite powers on the exchanged rims, by commuting with the orientation-reversing involution. All such differences come from base rim twists.
\end{itemize}

After these checks keep the integer equations for all lifts and all collars, including those in a prescribed region. They are linear. For example an action on an uncut prescribed region after subtracting a reference and the required interior lifts is now a product of twists on one multicurve. Its prescribed value supplies equations on the total powers at each isotopy class. If an entire prescribed torus occurs, compare its matrices. A shear about a fixed primitive class is integral linear in its power. A prescribed matrix on one end of a whole torus product fixes the other by the product rule.

A relative compression at a rigid region uses exactly the constant map and its rim powers. First put all designated variable annuli outside the rigid region. Use \sref{st:1.2}{Lemma~1.2} for the constant map and transmit any rim powers to the corresponding front rims. There is no new free choice caused by such a compression.

\section{Refining an unknown map}\label{sc:2.3}

Suppose a free end $R$ has an essential nonperipheral simple circle $c$ with a known finite list of possible images on its matched end. On a closed torus use any primitive essential circle with this property. Try the list and both circle directions. For a product carry the circles to the other end by its identifications. Cut the product over the circles, retaining one collar with an integer twist at each cut, matched at both ends by the product rule. A surface map carrying the specified classes can be isotoped to this position. The other end may be compressible and the corresponding cut circle may bound a disk there. No finiteness assertion on its orbit in that other end is needed.

For the twisted case write $\tau$ for the covering involution. Use the union of $c$ and $\tau c$ in simultaneous minimum position. One may choose geodesic representatives in an invariant hyperbolic metric with geodesic boundary on the orientation cover. Distinguish three cases.

\begin{enumerate}
  \item With coinciding geodesics the involution acts freely on the circle. A collar descends to a Möbius band.
  \item With disjoint different curves the two collars are exchanged.
  \item With crossing curves take the embedded graph, both curve labels, cyclic orders and involution.
\end{enumerate}

The list of graph matches, including matches of their complementary regions, is finite. It suffices to try these matches and then the free maps of the complementary surfaces with their prescribed rim data. For coverage, a given base map carries the first geodesic picture to the geodesic picture for the transported metric. Join that quotient metric to the chosen target metric by a path of hyperbolic metrics with geodesic boundary, up to isotopy of the markings. This uses only path connectedness of the Teichmüller space of the quotient. For instance cut along disjoint one-sided cores of its crosscaps and use pants coordinates on the remaining orientable surface. Vary the positive lengths and real twists continuously, regluing the single boundary circle of each one-sided cut by its half-translation. The geodesics of the specified classes vary continuously in the lifted metrics. Distinct intersecting classes meet transversely at their minimal number of crossings throughout. A triple point cannot occur since there are just two simple geodesics upstairs. The crossings remain in one order, giving an equivariant isotopy of the embedded graph. Descend this isotopy and use isotopy extension on the quotient. Rims can be left fixed in this adjustment, since the geodesic graph stays in the interior. The coordinates just used are also given by the generalized Fenchel-Nielsen theorem~\cite[Theorem 2.2 and \S{}3]{PP}. This proves the straightening assertion even when the projected curve has self-intersections.

A graph neighborhood with the graph matched has only finitely many actions modulo its rim twists. Here is an effective way to get the particular geodesic picture, avoiding a choice between different minimum diagrams. Give the quotient a hyperbolic structure by gluing pants with zero twists and chosen boundary lengths having algebraic exponentials. Use half-length identifications at the one-sided cuts. The right-angled hexagon formulas~\cite[Proposition 10.4 and its proof]{FM} give algebraic matrices in the hyperboloid model, since the necessary hyperbolic sines, cosines and their positive square roots are algebraic. Mark the resulting finite polygon system by the chosen topological cut system. Lift it to the orientable cover. A word representing the class determines a translation matrix with algebraic axis, computable from its two ideal fixed points. Follow one translation interval on this axis through the lifted polygons. Only finitely many are encountered, by local finiteness on a compact interval. This can be done by successively intersecting the segment with geodesic sides, continuing through the finitely many incident polygons at a vertex or along a common side. All incidences and their orders can be tested by real algebraic arithmetic. Project the segment, and its image under the deck map, to the chosen polygons. The finite subdivisions at their crossings with sides and each other give an equivariant drawing with the required labels. Use a small subdivision also to implement this incidence picture by PL edges. Coinciding curves are detected by their classes. This computation only uses an arbitrary fixed marked hyperbolic metric chosen at the start. Cut away these neighborhoods and keep matched maps on the rigid parts. In the complement two exchanged components give a product and a connected invariant component gives a twisted interval bundle. Include the collar twists of the \emph{quotient} description and their lifted powers. A prescribed determinant is imposed by multiplying the sign of one reference by the variable signs on the nonorientable components. Indeed Mayer--Vietoris on the base gives the determinant on the whole surface from the determinant on its components, since boundary-fixed maps act trivially on the overlap and relation terms. Orientation-preserving changes on the orientable parts have determinant one. This proves both the necessity and the sufficiency of the refinement. All new free ends are realized by trimming the original bundles.

\section{Periods along paths in a torus-boundary piece}\label{sc:2.4}

Here we prove an auxiliary effective fact for the case of a closed chain of products. Take an oriented compact connected irreducible $W\subset S^3$ with nonempty incompressible torus boundary. Fix a class $\phi\in H^1(W;\mathbb Z)$. Index the boundary tori by $i=0,\ldots,s-1$ and choose a path $\gamma_i$ from a given point of torus 0 to a point of torus $i$. For a homeomorphism $g$ fixed on $\partial W$ define
\[
 b_i(g)=\langle\phi,g\gamma_i-\gamma_i\rangle\qquad (1\le i<s).
\]

\assertion{\sref{st:2.2}{Lemma~2.2}.\label{st:2.2}} The image of $b$ is a computable integer lattice. A finite list of realizing maps generating the lattice can be obtained.

\pf Mayer--Vietoris in the sphere gives a surjection $H_1(\partial W)\to H_1(W)$, so $g$ acts trivially on $H_1(W)$. Changing a path with its endpoints fixed adds a cycle and subtracts the image of the same cycle, which has no effect in homology. One may also move either endpoint along its torus, since the added segment is fixed. Finally
\[
  [(gh)\gamma_i-\gamma_i]=g_*[h\gamma_i-\gamma_i]+[g\gamma_i-\gamma_i],
\]
so $b$ is a homomorphism. More generally a period from torus $i$ to torus $j$ is $b_j-b_i$, taking $b_0=0$. We detail the computation since an unmarked boundary action alone does not compute these numbers.

Apply the ordinary torus JSJ decomposition. The walls separate and the pieces also embed in the sphere. With nonempty incompressible torus boundary the pieces are hyperbolic or Seifert fibered by geometrization~\cite[Theorem 1.7.6]{AFW}. Here are details of effectiveness that we will also use in \sref{ch:6}{Chapters 6} and \sref{ch:8}{8}.

\topic{Torus decomposition convention.} Use~\cite[Theorem 2.22]{Bar} on $(W,\partial W)$. The boundary is nonempty and incompressible, hence a parallel torus gives sufficient largeness. To identify the output, the ordinary minimal geometric torus system satisfies the pair definition~\cite[Definition 2.5]{Bar}. Its Seifert pieces have boundary made of whole tori. A hyperbolic piece is simple for the induced triple. Indeed an incompressible annulus with both boundaries on exterior tori conjugates nonidentity cusp elements. These parabolic elements determine a common lifted cusp, since each has just one fixed point at infinity. Consequently the ends are on the same torus, and the spanning path belongs, after closing on that torus, to its peripheral subgroup. One can homotope the path into the torus rel endpoints. Cut the annulus at that path. Its boundary loop now contracts on the torus by injectivity, and the two fillings are homotopic rel boundary by asphericity. Thus the annulus is homotopic into that torus and is parallel by~\cite[Lemma 5.3]{Wal}. Atoroidality handles the tori.

Conversely, a proper subcollection of this torus system satisfying the pair conditions would leave only Seifert or atoroidal pieces. An interval-bundle piece with whole torus boundaries and no vertical annular frontier is itself Seifert. A simple piece has no nonperipheral incompressible torus, hence it is hyperbolic or Seifert by geometrization. Such a subcollection would contradict ordinary minimality. Pair uniqueness~\cite[Theorem 2.6]{Bar} therefore identifies the two systems. Recognize the Seifert pieces by~\cite[Proposition 2.19]{Bar} and construct their fibrations by search. This argument does not ask for an effective flow proof of geometrization.

\topic{Computing periods.} A torus product as the whole manifold can be handled directly. In that case the difference along the single path is represented by a loop on one end, and both generator translations in a torus collar are available. By a collar translation we mean a map on $T^2\times I$ translating the torus through an integral period as one crosses the interval, fixed at both ends.

For the other cases isotope a map to respect the walls. Use finitely many choices of graph map, torus matrices, and unmarked classes of maps on the hyperbolic pieces. One can compute these finite choices exactly as in \sref{sc:1.3}{\S{}1.3}. Use~\cite[Proposition 2.18]{Bar} for the finite list of unmarked classes of a hyperbolic piece. Take the triple with all boundary tori as regions and empty additional pattern. It is reasonable and strongly simple by the preceding paragraph. Any boundary permutation requirements are then checked on the returned list. Inner walls between Seifert pieces have the two distinct fiber slopes. Require the identity on the exterior, and check compatibility and realizability at every vertex, including the Seifert degree equations. Take one actual realization for each success. The images of these maps are included in the generating list.

After subtracting a reference, the map respects every wall and piece with identity torus matrices and trivial unmarked hyperbolic action. Isotope it rel exterior to be the identity on all walls. It now splits into boundary-fixed maps of individual pieces. The contribution from a piece $V$ to $b$ can be computed with $\phi|_V$ and the collection of path segments there. Use the same independence of path choices for $V$, since it too embeds in the sphere. In particular we need only generate the periods on arcs from boundary to boundary in $V$, with one value per ordered pair of boundary components. This is weaker than finding a presentation for the whole relative mapping class group.

For a hyperbolic piece the remaining map is homotopic to the identity, by asphericity and trivial outer action. At a point on a boundary torus the trace of this homotopy is a loop centralizing the peripheral group. It lies in that group by peripheral malnormality~\cite[Theorem 2.5.8(1)]{AFW}. Indeed a commuting isometry preserves the common fixed point of the cusp group and in the discrete torsion-free finite-volume group its stabilizer is the cusp subgroup. The homotopy square on a path shows that the effect is the difference of the two endpoint periods. They can all be generated by independent collar translations on the boundary tori of $V$. These maps extend by the identity in $W$.

For a Seifert piece use an oriented planar base with a finite number of cone points, as in \sref{sc:1.3}{\S{}1.3}. One can first replace the map by a fiber-preserving one, up to adding collar translations. Here is a justification. The original map is the identity on each boundary torus. Apply~\cite[Lemma VI.19]{Jac} at one boundary fiber. The resulting boundary maps are fiber preserving with identity matrices. They can be changed to the identity through fiber-preserving maps, by first straightening the base circle map and then the circle maps along the fibers, which have zero total shear. Extend the change over collars. In this isotopy with boundary free the trace at a boundary point is a loop on its torus. Again the endpoint differences are generated by the collar translations.

Delete small cone disks and fix a section on the regular planar base. Choose the meridian coordinates on the removed tori consistently, by normalizing their second coefficients modulo their multiplicities and adjusting the section on an outer boundary. Oriented base maps fixing the exterior boundary and preserving the cone types have lifts acting as the identity in the fiber coordinate off these disks, for representatives standard at the disks. They extend over the fibered solid tori, since the normalized meridians match. Use a finite generating set of the mapping class group of this planar surface with labeled cone disks and exterior boundary fixed, allowing the finite permutations that preserve the types. Such a set is effective, for example by using pure braid generators and rim twists and adding representatives for the finite allowed permutations~\cite[Theorem 4.9 and Proposition 3.19]{FM}. Deleting disks in place of marked points only adds the corresponding collar twists. Compute the contributions of their lifted maps.

For completeness, the listed generators account for the remaining periods. The fiber direction of a boundary-fixed map is preserved, hence so is the orientation on the base. Near a cone, the peripheral meridian forces the same type at its image. Subtract the appropriate lifted base action. On the base, any projected path between actual boundary points away from the cone points is now homotopic to the original projection rel ends in the regular base. Use paths with endpoints at the specified points and interiors avoiding the exceptional fibers. By the section, the difference between the new and the old path in the total space is then a power of the regular fiber, for the purpose of evaluating $\phi$. Choose paths from one base torus to each other boundary torus. The fiber powers on this set of paths are generated by the independent fiber translations at their final ends. This proves the assertion about the periods without any additional claim of relative isotopy at the singular fibers. Conversely all the proposed generators are actual maps fixed on the relevant boundaries. Concretely, subdivide each $\gamma_i$ at the walls. For a map supported on $V$, add the values on the resulting oriented segments in $V$, using zero for a segment with both endpoints on the same torus. The other segments contribute zero. List the resulting vectors for the maps on all pieces and for all reference maps. Taking their integer span gives exactly the image, since the sum rule follows from the composition formula for $b$.\qend

\section{A closed chain of products}\label{sc:2.5}

Suppose product relations run through a cyclic sequence of surfaces with no remaining exterior face carrying an unknown map. Each relation uses the actual product identifications in the source and the target, with an additional specified power at each rim, possibly a linear expression in the twist variables. Geometrically, concatenate the trimmed bundles. Use the prescribed matching at every horizontal end. This produces two embedded manifolds $W,W'$ fibered over a circle, with fibers $R,R'$ of the same negative Euler characteristic. If the fiber were closed, the total space would be a closed submanifold of the sphere and hence the sphere, impossible by its map onto the fundamental group of the circle. This also excludes a closed torus fiber. Choose directions of traversal compatible with the proposed matching, so both projections $p,p'$ use the same oriented parameter circle. The orientations of the three-manifolds determine the corresponding orientations of the fibers. Check the given end labels for consistency with these choices.

Here is the surface equation in each successive segment, in the two trivializations of that segment. The unknown maps at the two horizontal ends, with the end identifications made, must agree up to the \textbf{specified rim powers}. This has the following equivalent interpretation. On each vertical annulus use a prescribed map preserving height, with the given maps on its two end circles and the indicated integral rotation along the interval. The two horizontal maps must be joined by an isotopy inducing the prescribed paths on the rim circles. To see the equivalence, extend the rim paths in the surface collars, starting with the first map. The endpoint changes by precisely the corresponding rim twists. The residual condition is isotopy rel rims to the second map. Fix the signs by this convention. Thus a solution is precisely a height-preserving bundle homeomorphism with the specified boundary prescription $P$ assembled from these annuli, over the identity on the parameter circle. The order on the products specifies every intermediate cross section. All the choices of rim paths between fixed endpoints with a given rotation are homotopic rel their ends. For an algorithm choose affine rotations in circle coordinates after interpolating the prescribed endpoint maps.

\assertion{\sref{st:2.3}{Lemma~2.3}.\label{st:2.3}} This condition gives effectively either failure or a system of affine integer conditions on the specified powers.

\pf First use \sref{st:1.1}{Lemma~1.1} for the prescribed torus maps, with the variable powers collected on each boundary torus. The manifolds are irreducible with incompressible boundary. For example the infinite cyclic cover is $R\times\mathbb R$, and cutting at a fiber gives the incompressible gluing of a product. On a boundary torus the fiber circle injects and a transverse circuit has nonzero image under $p_*$. In this use the lattice of \emph{total} extending powers on the distinct tori is zero. No fiber circle can bound a disk. An annulus between fiber circles of different boundary tori would lift to the infinite cyclic cover, since its core has degree zero under the projection. Projection to $R$ would give a free homotopy between two different boundary components of $R$. Indeed the two circles belong to different orbits of the monodromy. Such a homotopy is impossible for a surface of negative Euler characteristic. Now use McCullough's theorem as in \sref{st:1.1}{Lemma~1.1}. We therefore have uniquely determined totals, giving linear conditions on all individual powers.

Take one extension $h$ of a successful boundary prescription. The equality
\[
 h^*[p']=[p]
\]
holds because it holds on the boundary and restriction to the boundary is injective in first cohomology by the sphere embedding. Regard $S^1$ as $\mathbb R/\mathbb Z$. The difference $p'h-p$ has a real lift $v$ constant with integral value $v_i$ on each boundary torus. These constants are defined up to a common integer. The differences $v_i-v_0$ can be computed along the paths of \sref{st:2.2}{Lemma~2.2}, by lifting the circle coordinate. For example, for a path $\gamma_i$ as above use the integer
\[
 d_i(h)=\Delta(p'h\gamma_i)-\Delta(p\gamma_i),
\]
where $\Delta$ means terminal minus initial real coordinate on any continuous lift. For a subdivision into arcs contained in circular charts, add these displacements along the arcs. The result is $v_i-v_0$ with the torus labels transported by $h$. Thus no choice of a global branch for an argument function is needed. An extension preserving height must have all these differences zero. For a boundary-fixed homeomorphism $g$ of $W'$ one has
\[
 d_i(gh)-d_i(h)=\langle [p'],g h\gamma_i-h\gamma_i\rangle=b_i(g),
\]
where we choose the reference torus in $W'$ to be the image of torus zero. The last equality uses path independence. Thus the possible changes are exactly the lattice in \sref{st:2.2}{Lemma~2.2} for $[p']$. Every other extension is so obtained. Test whether the differences can be made zero. Reallocating powers on a given torus with sum fixed has no effect on this test. The two boundary maps differ by a height-preserving isotopy on that torus, since the total rotation of their difference is zero. Extend it over a collar. Indeed the difference has maps of circles on the successive heights, agreeing at the joints. Lift their angular coordinates starting at a joint with zero chosen displacement. A complete circuit through the annuli of the torus returns the same lift precisely when the sum of extra turns is zero. Interpolation between this family of increasing lifts and the identity gives the isotopy, using a section to trivialize the circle family along the circuit. The interpolation can rotate the intermediate circles before returning them. The boundary traces in this extension have no height displacement.

Suppose then that $v$ can be chosen zero on the whole boundary after the correction. Use a suspension flow $\Phi'$ on the target mapping torus, advancing height at speed one. The map
\[
 x\longmapsto \Phi'_{-v(x)}(h(x))
\]
is a continuous map over the identity of the circle, homotopic to $h$ rel boundary. We do not assert that this formula is a homeomorphism. Its restriction to each fiber induces an isomorphism on fundamental groups, by identifying these groups with the kernels of the projections to $\mathbb Z$. Its boundary values on that fiber are precisely the specified rim maps.

Here is the relative surface argument we need. Let a map of these fibers induce an isomorphism of fundamental groups and a homeomorphism of their boundaries. Make it a product on a small boundary collar and take the rest of the interior into the interior. Choose a disjoint system of proper arcs cutting the target into one disk, with all endpoints distinct. Make the map transverse to the arcs, keeping its boundary restriction. Each arc has exactly one arc in its preimage, since precisely two boundary points map to its endpoints. There can also be circles. Each such circle is nullhomotopic in the source by injectivity, and bounds a disk. Take an innermost one. Just outside its disk the image is in one side of a thin rectangular neighborhood of the target arc. Replace the map on the slightly enlarged disk by a filling on this side. This is a homotopy rel the new disk boundary by asphericity of the target. Repeat until just the arcs remain.

Every component obtained by cutting the source at these arcs maps to the cut target disk. Its group injects into the uncut source, by reattaching the bands. Thus its group is trivial by injectivity of the original map. All the components are disks. There is exactly one, since the original surfaces have equal Euler characteristic and we made equally many cuts. Straighten the restrictions on the preimage arcs to interval homeomorphisms rel ends. This can be done on collars by interpolating the interval coordinate while preserving the sides. The cut boundary now maps homeomorphically to the cut boundary. The two copies of an arc correspond to opposite sides by transversality and they have identical parametrizations under the gluing. Replace the map of disks by a homeomorphism with this boundary map, by a homotopy rel boundary. Gluing gives the desired homeomorphism on the fiber, homotopic to its original map rel all actual rims.

At the finitely many chosen horizontal sections select such representatives. On each intervening interval the continuous family gives a homotopy between the chosen end maps with the prescribed rim motion. Extend the rim motion first by collars. The two resulting homeomorphisms are then homotopic rel boundary and therefore isotopic rel boundary. For a direct proof straighten their images of a cutting arc system, successively, by~\cite[Theorem 3.1]{Eps} and use the Alexander trick as in \sref{st:1.2}{Lemma~1.2}. Compose this latter isotopy with the collar motion at the same parameter value. This gives the exact prescribed track on the rims. This constructs the required isotopy of homeomorphisms on the entire interval. Do it for every interval, using the same maps on shared sections. They glue to the required height-preserving match. The necessity of all tests follows by applying them to such a match.\qend

The path-period test is useful even with the equality of absolute first cohomology classes. A boundary torus can meet a fiber in several rims. Moving once around the torus transversely can then change a lift of the height by more than one. Equality on closed curves alone would omit the relative condition at different boundary components.

\section{The recursion and its decrease}\label{sc:2.6}

We finish the proof of \sref{st:2.1}{Proposition~2.1}. Throughout the recursion each cut or absorption changes the matching problem by a finite disjunction. We require that every solution induce a solution in at least one of the new problems and that every solution there glue back. A finite list of possible images used to choose a cut can contain superfluous entries. The test in the cut problem must still enforce all the original equations on reassembly. Make finite matches of all orders, component types, signs, references and orientations as required. Keep source and target identifications separate. For a remaining free horizontal surface use the weight
\[
 w(R)=(-\chi(R),\,3g(R)-3+b(R))
\]
in lexicographic order, using the orientation cover in the twisted case. A torus has weight $(0,0)$. A product counts once, with its common weight. Use the multiset of these weights, omitting all regions already reduced to elementary or integer data.

\topic{First step.} When both ends of a product compress in their pieces, or the one horizontal end of a twisted bundle compresses, extract the corresponding relative compression bodies by \sref{st:1.2}{Lemma~1.2}. The ends might be on the same piece. Branch on the necessary disk and component matches. A match must carry a compressible end to a compressible end, and carries these bodies up to relative isotopy. Join the bodies with the intervening bundle. In the product case the middle surface gives an ordered ordinary splitting. In the twisted case the zero section gives a one-sided splitting. Denote the union by $Y$ and take the annuli over the rims as sutures. If it is closed it is the sphere, and the ordinary splitting is standard for its genus by Waldhausen's theorem~\cite[Satz 3.1]{WS}. Its two sides can be interchanged by an oriented map of the standard model, so the ordering can also be accommodated. No closed one-sided case occurs.

A map respecting this splitting gives precisely the needed match across the extracted bodies and original bundle. In one direction glue. In the other straighten a regular neighborhood of the indicated top, then restrict to the complementary bodies. The isotopies at a middle circle and the freedom to move peripheral powers into adjacent collars are exactly those of \sref{sc:2.1}{\S{}2.1}. For instance in the product case the middle map can have the specified values on its rims, by extending a rim adjustment in surface collars and passing its integral turns to the neighboring annuli. In the twisted case use the corresponding base adjustment and its lifted pair of rim turns. Keep the base determinant requirement.

Here is an explicit rule for splicing the powers. Insert zero-power collars if necessary. At each lifted rim $i$ of a product or twisted end split the adjacent old collar, of power $n_i$, into a part on the vertical side of the extracted body, of power $t_i$, and the remaining part, of power $n_i-t_i$. Here the two parts are measured in the same boundary chart. If one old collar has two extracted ends, subtract both contributions, with the corresponding signs, to obtain the remainder. The new front rim at the splitting of a collar has a chosen circle map, and we retain its individual relative class on the front. At each new suture of $Y$ impose the equation that the returned total on this suture is the sum of its two $t_i$ in \textbf{one} oriented annular chart across it, with a constant term for the reference paths. Determine the signs by transporting the two oriented charts, reversing a parameter when the annulus is traversed backwards. The intervening original bundle uses a constant map in the interval coordinate, so contributes only the chosen reference discrepancy. Apply the same rule at the two lifted rims of one base rim in a twisted bundle.

In one direction restrict a map of the original configuration, straightened on the bodies, to obtain these variables. In the other direction realize the returned boundary map of $Y$, including its middle circle, and straighten the normal bundle of its splitting surface. Prescribe the actual map on the middle circle by isotopy there. Turning this circle once in a collar isotopy of the marked pair changes the two adjacent side powers by $+1,-1$ in the common chart. Extend the rotation over a collar in the splitting surface and take its normal extension. This gives every distribution with the imposed total and preserves the product description on the smaller normal bundle. In the twisted case it turns the two lifted circles together with the orientations from the base chart and does not change the determinant. The parts on the remainder of the original piece now glue at the chosen front maps. If only the total of an old collar matters, a final boundary isotopy allocates it as originally prescribed, leaving the maps at its two outer ends unchanged. This checks the use of an actual common map, including when rim parametrizations are imposed elsewhere.

Use the splitting subroutine on $Y$. Join each new horizontal surface at the old remainder to its copy in the result of that subroutine by a short product. Keep the nontrivial compression bodies in the answer as new undecorated pieces. Across a trivial body transmit the returned constraints directly, using their indicated subdivisions on the corresponding remaining surfaces. All new bundles can be placed in the vacated regions and the short collars after simultaneous capping. In particular they are still embedded in the ambient spheres.

Every resulting free surface has smaller weight than the consumed one. For a nonseparating compression the Euler characteristic increases by two. For a separating compression the increase is split between the two pieces. If a disk is split off, the remaining part still gains one in Euler characteristic. A sphere side would require a redundant disk. An annulus giving two disks has already been dealt with, and compressing a torus leaves just a sphere. Removing essential collars or taking smaller regions in the incompressible boundary calculation cannot undo the decrease. This proves strict decrease in the first step.

\topic{Second step.} Suppose the first step does not apply. For each piece do the auxiliary calculation of \sref{ch:1}{Chapter~1} on all the boundary regions simultaneously. Compress in their separate interiors. Retain the compression bodies temporarily and use the boundary calculation on the remaining incompressible surfaces. Impose the prescribed regions by \sref{sc:2.2}{\S{}2.2}. When positive-genus boundary components are in different prime factors use the boundary-action convention following \sref{st:1.1}{Lemma~1.1}. The calculation so far concerns each individual piece. In particular the possible images of a curve it gives at an incompressible end form a necessary list for a simultaneous match, without having to realize every such image in a simultaneous solution.

At an incompressible end, any essential nonperipheral frontier class in that surface has its possible images in the finite frontier list. If the whole punctured end is prescribed, or in a simple part, it has just finitely many possible maps once the finite choices are fixed. A nonperipheral curve on it again has a finite image list. On a whole torus the nonproduct case is finite or preserves a specified primitive slope up to the finite choices, by \sref{st:1.3}{Lemma~1.3}. Use such a curve there as well. An end at which a product mate is prescribed has the same finite punctured-map property. Whenever one such test applies, use \sref{sc:2.3}{\S{}2.3} and restart. Preserve any finite reference constraints that were already imposed, or use the finite \textbf{union} of the necessary lists and recompute the piece calculations in the refined configuration.

A cut at an essential nonperipheral circle gives strictly smaller weights. For a nonseparating cut with unchanged Euler characteristic the second entry drops by one. For a separating cut into negative Euler characteristic parts the first entry decreases. A torus cut gives an annulus. For the graph version in \sref{sc:2.3}{\S{}2.3}, the retained complementary components in the orientation cover are subsurfaces of the components after the first cut. Ignore disk and peripheral collars by filling disk holes on the graph side and extending to any isotopic rims. More precisely take the regular neighborhood of the graph with all its complementary disks attached, and take peripheral annular components separately. It has incompressible essential frontier away from the rims. Within the cut at the first curve the retained components therefore cannot increase either complexity beyond that of their containing component. A connected retained double cover is measured upstairs just as before. This gives the same strict decrease.

\topic{Third step.} All remaining old incompressible ends can now be taken to be entire horizontal regions of bundles in the auxiliary calculation, up to annular collars. Extract the nontrivial compression bodies at the compressible ends as actual new pieces. Their bottom maps must have the constraints from the auxiliary calculation on the remaining regions. On these bottoms keep any subdivisions it specifies.

At each old incompressible end there are now two equations for the map of the \emph{whole} surface, from the old bundle and from the new calculation. Follow the product identifications through such intermediate ends. In the two actual configurations a product identification at a free end is the identification by following the intervals, in its own source or target. Finite references preserving a product can be taken in product form on the punctured horizontal maps. This is why their discrepancy from these identifications requires at most rim powers. Any change of parametrization on an intermediate surface simply conjugates the two adjacent identifications. Along a path one transports the required rim powers by the known permutations and orientation signs. This is addition of integer expressions. A path between two still free faces gives one product relation. A path to a twisted bundle gives a single twisted relation, transporting the sign by the known base identifications. Put any remaining powers into the annular collars of the free ends. The products are actual concatenations in the ambient spaces, after trimming the horizontal regions to match. A cycle with no free end is handled by \sref{sc:2.5}{\S{}2.5}. In graph terms, put a vertex at each whole intermediate horizontal face. An old identification uses one incident place, a new one the other. An unpaired end of a product path is either an actual face still requiring a map or the end of a twisted bundle. Hence there is no choice of route even if a path returns to a previous three-dimensional piece on a different face. The equations along such a path are substitutions. In charts in which a step sends one end map $h$ to $b h a^{-1}$, a preceding peripheral twist is carried by $b$ to a twist about the image circle with the transported sign. Local constants and these signed permutations give the affine formula for composition.

There is no path joining two twisted ends. To see this, its trimmed union would be a compact three-dimensional submanifold $D$ of $S^3$ consisting of two twisted bundles with the product portions between them. The mod-two class dual to the union of the two zero sections is nonzero on an orientation-reversing loop of one base, by the normal line there. It is zero on $\partial D$. Indeed in the boundary tori the vertical annuli of a twisted bundle join two different lifted rims. In a circuit transverse to the rims one turns back at each such annulus, with the turns alternating between the two ends of the path. Thus the number of crossings of the sections is even. The rim direction itself has zero intersection as well. This contradicts the injection
\[
 H^1(D;\mathbb F_2)\longrightarrow H^1(\partial D;\mathbb F_2)
\]
from Mayer--Vietoris. This proof includes the case of just one common horizontal surface between the two twisted bundles.

For the termination check use the largest weight present before the third step. No bottom from a nontrivial compression of any free end can have that weight. A rigid region contributes no free bottom. Thus every remaining free face of that weight is the whole top of a nontrivial extracted compression body. Each new relation of that weight can immediately be consumed by the first step. There are at most as many such relations as before since their paths are disjoint and each uses an old relation. After these consumptions no relation of the old maximum weight remains. This proves strict decrease for the grouped operation. A branch with no free region uses just \sref{st:1.1}{Lemma~1.1} on each piece and a finite system of integer equations.

All steps have finite branching. The choice of a closed path, subdivision or family of signs has been included only when compatible with the surfaces and the specified matches. Sufficiency follows by recovering the maps on successive products and pieces and making representatives equal in collars. Conversely the relative uniqueness in \sref{st:1.2}{Lemma~1.2}, the full boundary action in \sref{st:1.3}{Lemma~1.3} and the covering assertions of the three steps carry a solution to some branch. This proves \sref{st:2.1}{Proposition~2.1}.

In the independent case with only incompressible free regions the first step never arises. Cutting preserves injection and the third step has no free compression-body top or bottom to keep. All paths close or are excluded. In particular this special computation will be available for comparing marked arrangements of incompressible surfaces later, before the relative splitting claim is proved.

\chapter{Systems of splittings}\label{ch:3}

We now develop the comparison used by the splitting subroutine of \sref{sc:2.1}{\S{}2.1}. A splitting can be described by a sequence of simpler splittings separated by surfaces called thin levels. There are two operations to keep apart. \emph{Amalgamation} takes a sequence back to a single splitting. \emph{Reduction} simplifies the sequence while preserving the splitting, up to the stabilizations specified below. \sref{st:3.2}{Proposition~3.2} goes the other way. It connects descriptions of an isotopic splitting by a chain in which reductions are allowed in both directions. The chain need not stay inside the finite lists constructed later.

We follow the thin position method of Scharlemann and Thompson~\cite{ST}, the amalgamation construction of Schultens~\cite{Sch} and its choice argument in~\cite[\S{}3, Proposition 3.1]{Lac}. For the role of strands and orderings compare Bachman~\cite{Bac} and Johnson~\cite[\S{}\S{}3--18]{Joh}. We give the details for the version used here, especially at the vertical boundary and under reflection. The arcs control the positions of the levels and are forgotten at the output. No recognition algorithm for Heegaard splittings is assumed.

\section{Bodies with marked arcs}\label{sc:3.1}

Let $M\subset S^3$ be connected with nonempty boundary. Its boundary has horizontal surfaces and vertical annuli, the sutures of \sref{sc:2.1}{\S{}2.1}. Use a finite disjoint family $K$ of properly embedded arcs with their endpoints in the interiors of the horizontal surfaces, possibly the empty family. We regard the endpoints as distinct. If $K$ is nonempty we will work in an irreducible $M$. The only use of reducible $M$ will be with $K$ empty. Spherical exterior boundaries without sutures are capped first, recording their sides, as explained in \sref{ch:5}{Chapter~5}.

In a relative compression body of \sref{sc:1.2}{\S{}1.2} the auxiliary arcs in the body are required to be of the following kinds, simultaneously.

\begin{itemize}
  \item A vertical arc goes from bottom to top over a point of a product, away from the attaching disks of the handles.
  \item A bridge has both ends on the top and lies in a small collar of a top arc. All these top arcs are disjoint and avoid the vertical endpoints.
\end{itemize}

Call this pair a \textbf{body}. At a crossing a top disk of the surface is transverse to the strand. Going from the bottoms to the top will be called ascending in a body, even if the heights in the ambient manifold later run the other way. Equivalently, starting from its bottoms, the elementary stages are products, ordinary 0-handles and 1-handles, and births of pairs of intersections with the marked arcs. To see the equivalence, the cap of a birth can be moved past a subsequent ordinary 1-handle by isotoping its projected arc on the intermediate surface off the two attaching disks, missing vertical points. Move the attaching centers away from the disjoint projected arcs and shrink the disks. This change is made in the regular level between the events and fixes the marked points. The 0-handles introduce separate balls. Conversely the given product and bridge presentation gives such stages by putting the births last. It follows that bodies concatenate along an entire top matched with a bottom component, retaining the vertical collars.

Write $H^\circ$ for a surface with small open disks at its intersections with $K$ removed. An ordinary disk for the top means a compression disk off $K$ with boundary essential in $H^\circ$, where essential here means not bounding a disk. A bridge disk has boundary a simple top arc and a segment of $K$ between successive crossings, its interior disjoint from $H$ and $K$. These will be called top disks. A top disk specifies a last ascending event, either a 1-handle or a birth. The reverse cut compresses the top or pushes a return of the strand through it. At a bridge the little neighborhood on the strand side can be used to make a surrounding compression. Its boundary encloses the two endpoints and the top arc. It is essential except on a sphere with exactly two crossings.

\assertion{\sref{st:3.1}{Lemma~3.1}.\label{st:3.1}} With unpunctured sphere bottoms absent, each top disk can be used as the first cut from that top in a presentation of the body. The same holds for a finite disjoint collection with distinct disjoint bridge intervals, permitting redundant cuts in the presentation. Existence of a body structure for a given pair with its top and bottom data is decidable.

\pf Drill the marked arcs. Complete the punctured top by the annuli on the tubes of the bridges. The tubes of the vertical strands give new vertical annuli. This is an ordinary relative compression body with the punctured bottom as bottom. Drilling one trivial bridge adds a 1-handle. The core of each of the added top annuli has a dual disk meeting it once, and one can take these disks mutually disjoint missing every other core. Thus the drilled body is irreducible, and its bottom incompressible. In the use here any punctured spherical bottom has at least two punctures. Indeed a sphere downstairs bounds a ball in the ambient manifold in the case with strands, and the endpoints of the strands are on the exterior.

An ordinary top disk gives a disk missing the cores, and a bridge disk gives a disk meeting the designated core once. Arrange duals to the unused cores disjoint from the specified disks as follows. Remove intersection circles. An outermost arc on a specified disk cuts off a subdisk avoiding its possible one core crossing. Surger the intersecting dual and keep the part meeting its own core. Here take an outermost arc of intersection with the union of the duals. If there are intersections there are at least two outermost subdisks, so at most one of them is excluded by the core point. The interior of the chosen subdisk misses every dual. A parallel push leaves a disjoint dual system with fewer intersections. Continue until the specified disk system and the remaining duals are disjoint. This works for the whole specified collection since the other specified disks were disjoint.

Ordinary cutting at disks on the completed top gives ordinary compression bodies, by the disk-system argument of \sref{st:1.2}{Lemma~1.2}. Cutting a dual opens the corresponding annulus into a strip with the two indicated scars. The other cores still have a disjoint system of duals, hence are jointly nonseparating on the completed tops containing them. Cutting those duals too and restoring the tubes in the collar shows the product and bridge description of the remaining parts. In detail the vertical tubes fill to vertical strands, an opened annulus restores a strip of the new top at a deleted bridge, and closing an unused dual restores one boundary-parallel strand in its own collar. If a disk has become inessential it cuts off a ball, giving an extra minimum followed by a joining handle. These observations give the required presentation.

For recognition, check the endpoint types and the boundary incidences. Test irreducibility of the drilled manifold. Use the clean-disk test on the punctured top, with the rest rigidly marked, to find an ordinary compression or certify that none exists. Cut along any success and repeat, keeping the marked strands. This process terminates by compression of punctured surfaces. By the preceding argument any choices work on a genuine body. Without such a disk, a body is a product with vertical strands or an empty ball or a ball with one trivial bridge. Indeed a bridge gives a surrounding disk except on the two-point sphere. On that sphere the possibilities from the handle and endpoint count are a vertical product or the one-bridge ball. With no bridges the duals to the ordinary 1-handles supply disks unless they are redundant ball joins. A ball without handles is allowed. Check products by the ordinary relative product test in the drilled manifold, with the two ends and the vertical annuli distinguished and the puncture labels retained. Test incompressibility of both punctured ends. Compare with the model product by the incompressible boundary calculation of \sref{sc:1.3}{\S{}1.3}, retaining exactly the indicated annuli, including their incident ends. The two end parametrizations are allowed to vary. A map of drilled products with this data extends on each vertical tube. Indeed the map of the lateral annulus extends to the two end disks by coning, and the resulting map of the sphere extends across the cylinder preserving its core by coning from its midpoint. A disk product is a ball with its prescribed disk ends. For the one-bridge ball the drilled object is a solid torus and the meridional circle about the drilled strand must be longitudinal there. This is also sufficient by filling the standard marked solid torus. Reversing successful cuts constructs a presentation.\qend

A bridge or ordinary disk at a \emph{bottom} of an arbitrary region will mean the corresponding disk with its boundary on that bottom, with the interval of a bridge lying along a single component of $K$. No such disk exists on the bottom side inside a body. For an ordinary disk use bottom incompressibility in the drilled body. A bridge would require a segment of a strand joining two bottom points without going up to the top.

\section{Systems and covers}\label{sc:3.2}

For the ordinary case use an ordered splitting with the prescribed lower and upper exterior surfaces. A system has disjoint cooriented connected \textbf{thin} surfaces cutting the manifold into chambers. Each chamber has one connected \textbf{thick} top separating two bodies with the chamber's horizontal boundaries as their bottoms. Directions agree through the thin surfaces, so each thin has an incoming chamber and an outgoing one. Exterior vertical annuli continue through the bodies. On any one of them the successive crossings form a list alternating thick and thin beginning and ending with a thick. Require the directed graph of chambers and thin surfaces to be acyclic. Its underlying unoriented graph may have cycles. Take compatible heights. Each suture goes monotonically from its lower to its upper end, so a particular connected level occurs there at most once. Components of all levels are transverse to $K$ and disjoint from each other. On a suture all their positions can be standardized in the required order by collar adjustments. A product on any unchanged component of a regular surface can be left implicit.

For the one-sided case let $u\in H^1(M;\mathbb F_2)$ be dual to the splitting surface $N$. It is determined by the prescribed rims, since restriction to the boundary is injective by Mayer--Vietoris and its restriction there is dual to those rims. It is nonzero for a nonorientable surface by following a normal-reversing loop. Compute it by cohomology, rejecting impossible boundary classes. The double cover $\widetilde M$ with this character has a free deck involution $j$. The preimage of $N$ is its orientation cover. It separates the two copies of the exterior compression body, because $u$ vanishes on that exterior. It is a Heegaard surface with the two sides exchanged. Conversely an invariant connected splitting top with the two sides exchanged gives this model. The involution on that surface reverses its orientation since the ambient involution preserves orientation and reverses its normal.

Use the ordinary systems in $\widetilde M$ preserved by $j$ with the directions reversed. Use the lifted $K$. Assign heights equivariantly, with the two heights on paired chambers negatives of each other. Antisymmetrize any compatible assignment, retaining all strict inequalities. A component invariant as a set is at height zero. It is one-sided in the quotient, and a pair of components exchanged by $j$ projects to an ordinary component. At a fixed thick there is just one exterior body downstairs. A thin preserved as a set can also be described by putting a little product neighborhood around it with that section as an artificial fixed thick. This gives in the quotient its normal interval bundle with the horizontal double as boundary. The extra product is omitted in counting moves.

In this notation use \emph{paired} for a chamber in a two-element orbit and \emph{fixed} for one preserved as a set. All the exterior horizontal surfaces and sutures lift in pairs, since loops in either can be moved in the boundary off the rims. A choice of one lifted end over each lower horizontal region determines the increasing directions there. For a prescribed one-sided splitting one obtains the signs by choosing one of the two lifts of the complementary body. Choose signs on their lifted occurrences consistently with the increasing sutures and with reflection. Keep these choices and all incidences. A homeomorphism in a comparison can use either lift when permissible. It is not sufficient to allow unrelated exchanges at arbitrary boundary components. With an actual system the choices can be checked by cutting at the levels, making two copies of a paired chamber, and matching the orientation cover at a fixed component. Alternatively build the covers and compare the finitely many assignments in them. For $u=0$ one can regard an ordinary ordered problem as one chosen component of the trivial cover, with the other component a reflected copy. The ordinary order must still be respected.

A given connected component on a \textbf{lifted} suture occurs at most once. A paired level can occur twice in the list downstairs, with other levels between the occurrences. It is important to use the actual list. A fixed level occurs at most once on each suture downstairs.

\topic{Example.} Start with the orientable interval bundle over a Möbius band, a solid torus. Use the vertical boundary as the suture and a collar of the horizontal annulus as the exterior body. The zero section of the bundle is the one-sided splitting. Its core represents the generator of the solid torus group, and the boundary of the section goes twice around this generator. The mod-two class $u$ is nonzero on the generator and vanishes on the boundary of the section. Upstairs the bundle is a product on the annulus. The middle annulus is invariant and the involution interchanges its two sides, as well as the two preimages of the suture. Thus a single rim downstairs has two different lifted occurrences. In this example the capped section is a projective plane. Its real first homology vanishes, so an automorphism of the section cannot exchange the two determinant markings.

\section{Amalgamation and its genus}\label{sc:3.3}

Ignore the marked arcs temporarily. Present the two bodies of each thick as ascending and descending sequences of ordinary handles. An ascent has index zero or one, a descent two or three. Include product continuations of the inactive components. Reading through the chambers in compatible order gives a word of these elementary events. Conversely such a word gives a system. Take thick levels at changes from ascent to descent and thin levels at changes from descent to ascent, with products at missing end blocks. Each chamber has connected thick surface since each half is a disjoint union of bodies with connected tops. Subdivision of a monotone block at a regular level merely inserts a product on one side of the new thick. Read components separately, omitting unchanged products.

To amalgamate, put the ascents before the descents. At a descent followed by an ascent the scars of the descent and the attaching disks of the ascent can always be separated on the intermediate surface. Shrink and move the finitely many spots first. Interchange the events by their disjoint supports. Independent balls that start or end by an index zero or three event can be put first or last as appropriate. Make the interchanges with their reflected partners in the symmetric case. For a central interchange choose the attaching spots disjoint also from their translates. There is no fixed point of $j$. This gives one connected top since the underlying manifold is connected and both halves are unions of bodies with a single top on each component.

\topic{Choice of the amalgamation.} We recall the choice argument, since a uniqueness result in the cover alone would lose information about the quotient. With the elementary presentations fixed, lift each ascending attachment back across the preceding descending stages, keeping its spots off the scars. For each passage the choices are connected up to isotopy of the result. In fact a path between choices of spots on the common surface can be chosen missing the prescribed noncoincidences of their centers. A coincidence of a pair of centers in a surface has codimension two. Shrink the spot radii uniformly along the resulting path, then restore them at the ends. The same argument excludes coincidences after projection through a free double cover. Each spot remains in its designated component. There is a distinction here between choosing the final spots and choosing the paths used to place them. On the regular surface two such motions from the given spots are automatically homotopic with the initial positions fixed and the final positions free, by running each motion back to its start. During this homotopy we require avoidance of the opposing scars at the \emph{final} positions. Perturb the final path of centers rel its two prescribed ends off the codimension-two coincidences, and extend the perturbation over a collar of that path through the space of distinct centers of the moving family. Thus even an initial motion which winds round a handle gives no new component of choices. Movements need avoid the other spots in their own family at all times. This is already so in the contraction just used. One may keep the actual product identification and vary just the flow in a short interval to implement any of these motions. A choice of rotations of individual parameter disks contributes only changes within disk charts to the carried surfaces. The reflected comparison uses the same perturbation with the additional translated coincidence conditions. A change of a product parametrization fixed at one end induces an isotopically trivial change at the other by the surface homotopy criterion, rel the given side collars. Thus the elementary placements transport by paths. One can arrange a simultaneous choice by successively pulling back the attaching spots. At each step a compact parameter interval of previous choices permits the same perturbation. Inversions of a word of the two event types always use a descent before an ascent. Two choices of an \emph{adjacent} inversion at any stage use disjoint event pairs. They commute, with the spots chosen in the preceding prescription. This proves independence by induction on the number of inversions. Under reflection choose either a central inversion or a reflected pair. Distinct choices again use disjoint events. Changing the initial order of incomparable chambers amounts to interchanging disjoint blocks with their product continuations. They give the same final placements.

For changes inside an ordinary body with no spherical bottoms use complete disk systems cutting to products and balls. Two are related by additions and deletions of disjoint disks through complete systems. Remove circles of intersection, use an outermost arc on a target disk to surger a current one, insert the two slightly displaced surgery disks and delete the old disk. Completeness for the addition follows by cutting in the products and balls. For deletion the old disk has become boundary parallel using the new scars. The number of intersections with the target drops. Once the systems are disjoint pass through their union. Adding the redundant disk in a complete system means putting in a ball and one joining handle before the remaining attachments. In amalgamation these cancel on the retained surface. They can be done away from the spots lifted across the body, or one can put the later attachments above the disk containing their projected spots. A small ball and joining handle under that disk make the same ordinary cancellation. In the symmetric case choose the presentation in one of the exchanged bodies and make the change in the other by reflection. Invariant levels always have their two sides exchanged. This proves the required independence up to isotopy in the quotient. When there are unpunctured sphere bottoms, cut at the corresponding thin spheres and first cap. The precise choice assertion in this case, proved in \sref{sc:4.1}{\S{}\S{}4.1} and \sref{sc:5.2}{5.2}, is up to homeomorphism fixing the original boundary. For inessential spheres the balls can also be put in place by isotopy. We discuss orientation of the determinant line separately in \sref{ch:4}{Chapter~4}.

Let $\Gamma$ have one vertex for each thick and an edge for each thin. For a connected ordinary system the genus is
\[
 G=\sum_v g(H_v)-\sum_e g(S_e)+\beta_1(\Gamma).
\]
One proof is by the handle count. Over a connected chamber the number of ascending 1-handles minus the number of 0-handles equals the genus increase from all the lower components plus the number of lower components minus one. This follows by Euler characteristic of surfaces since the total number of rims is unchanged. Sum over the chambers and compare with the same formula for the single amalgamation. For example, if two distinct chambers are joined along two connected thins of genera $p,q$, the amalgamated genus is $g(H_1)+g(H_2)-p-q+1$. After the first join the second join adds a cycle. In general the extra term is $|E|-|V|+1$. In particular the sum of the genera in any regular front is at most $G$. Amalgamate first in the connected regions above and below that front. Each such genus bounds the sum of the incident front genera on its side, by the body formula. Final amalgamation subtracts the sum only once and adds a nonnegative cycle rank. This applies to a front through any chosen thick time as well, using the corresponding regular level.

For any connected level $L$ set $a(L)=2-\chi(\widehat L)$, with $\widehat L$ obtained by capping all its rims. This is its Euler genus. Upstairs in the connected double cover $G=a-1$ where $a$ is the nonorientable genus of the amalgamated top downstairs, by doubling the Euler characteristic of the capped surface. In the quotient insert the artificial product chambers at invariant thins just for the count. Thus every edge is paired. Using the quotient graph one obtains
\[
 a_{\rm am}=\sum_v a(H_v)-\sum_e 2g(S_e)+2\beta_1(\Gamma).
\]
Indeed, if $z$ vertices are fixed, upstairs there are $2|V|-z$ vertices and $2|E|$ edges. The fixed vertices contribute $a(H_v)-1$ upstairs and paired ones contribute $2g(H_v)$. This gives the formula and the orientable version follows directly in the trivial cover.

For a fixed target Euler genus $a_*$ allow all systems of the specified type with $a_{\rm am}\le a_*$ of the same parity. The \textbf{output} is the ordinary amalgamation, one-sided in the nontrivial cover case, stabilized in balls up to $a_*$. Stabilization means summing at a disk of the surface with the standard genus-one splitting of the sphere. Its place on the connected surface can be moved by isotopy.

\section{Reductions}\label{sc:3.4}

The following are the genuine reductions. An actual placement of the disks supplies the change. All supports are off the sutures except for a product collar. Ordinary transverse equivalence of systems uses isotopies preserving $K$ as a set, rel exterior after choosing rim positions. Equivalently move surfaces transversely to the strands, with their punctures sliding in order. The equivalence uses isotopy extension in a thin tube of each strand and in the complementary regions. When a larger group is used for a particular calculation it will be stated separately.

\begin{enumerate}
  \item \topic{Sphere deletion.} If a thin sphere disjoint from $K$ bounds a ball in $M$, drop the entire branch inside that ball and use the ball to fill the corresponding spherical bottom of the outside body. The ball is disjoint from $K$ since the arcs reach the exterior. In the reflected case a thin sphere cannot be invariant, since a projective plane would embed downstairs. Use the two copies of the same ball. In a reducible base keep essential sphere cuts for the argument of \sref{ch:5}{Chapter~5}.
  \item \topic{Product contraction.} If one body is a product to an interior thin surface with vertical strands, drop that thick and thin and concatenate the remaining bodies. Make paired contractions symmetrically. Two exchanged product chambers facing a fixed thin can be replaced by a single fixed thick at the section, adjoining their opposite bodies. When a fixed thick is parallel on both sides to the neighboring thins, replace the two products by a fixed thin. A product to an exterior surface alone is not erased.
  \item \topic{Switch.} At an ordinary thick take opposite top disks with disjoint supports including their intervals. Use their elementary stages as the last ascent and first descent at this peak. Interchange them. The two thick collections at this part are given by cutting the old top on just one side at a time, and the intermediate thin collection by both cuts. Read components separately, with products on unchanged components. This is called a weak reduction. At an exchanged pair of chambers make the reflected change as well.
  \item \topic{Bridge cancellation.} Two opposite bridge disks meeting just at a common endpoint give consecutive opposite returns on the same strand. Remove this minimum and maximum. The local model is obtained by moving the strand up to the two surface arcs along the two disks. In a disk neighborhood of their chain the strand has three successive crossings, which can be replaced by one. The two short caps removed were trivial bridges on their respective sides by \sref{st:3.1}{Lemma~3.1}. The two bodies left are bodies. Use this operation at ordinary chambers with the reflected operation when necessary.
  \item \topic{Fixed switch.} At a fixed thick $H$ switch an actual disk with its disjoint translate of opposite sign. Equivalently use one \textbf{geometric disk} at the quotient top $N$. For an ordinary disk the projected boundary must be an embedded essential circle on $N^\circ$ with the disk on a consistent local side. For a bridge use an embedded projected arc and the indicated strand interval. The disk is taken in the exterior body of $N$. Its lift on one side has interior disjoint from the other body, and simple projection gives disjointness of the two lifted boundaries. An embedded loop with this side choice is two-sided, and its lift is essential precisely when the projected loop is. A fixed switch therefore gives a paired change with a new central thin section equal to the result of the surgery downstairs. In the bridge case this specifies the two new peak levels too. Merely pushing a one-sided top over the arc need not produce a new one-sided splitting.
\end{enumerate}

In an ordinary chamber we include both disjoint opposite pairs and the one-endpoint bridge pairs in the term \emph{weak pair}. No boundary-interval moves have yet been added. There will be extra comparisons at empty annular sectors in \sref{ch:10}{Chapter~10}.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/switch.pdf}
  \caption{Read upward. The two events have disjoint supports. Heavy strokes are thick levels and the lighter stroke is the new thin level. Each cut denotes the whole resulting collection. Unchanged product components may be omitted.}\label{fig:switch}
\end{figure}

For sphere deletion one can amalgamate first on either side of the sphere. The last amalgamation across it joins the capped tops by one neck through the sphere. This follows also by keeping the summing ball as a spot when the attaching disks are projected. The ball part, after filling, gives a splitting of the sphere and therefore just a stabilization by Waldhausen's theorem~\cite[Satz 3.1]{WS}. The order on that standard summand can be interchanged by an oriented map, for example by summing the side interchanges of standard genus-one splittings. All placements of the balls here are equivalent in a given connected complementary region. Work rel the given ball boundary by isotoping its map there and using the ball isotopy theorem. In the symmetric case this calculation is the same sum in a ball downstairs, with two exchanged lifts. The determinant convention when a positive genus is lost is in \sref{sc:4.3}{\S{}4.3}. Product contractions preserve the output by concatenation. A switch preserves it by reversing the single interchange in the amalgamation. A bridge cancellation is an ordinary isotopy. These arguments use actual embedded supports. In particular the genus calculation for a switch uses the cycle term in \sref{sc:3.3}{\S{}3.3} when the union of compression curves separates even though its individual curves do not.

Measure a system by the finite multiset of
\[
  \lambda(H)=2g(H)+b(H)+|H\cap K|
\]
over its thick components. In a one-sided problem measure upstairs. Each reduction decreases this multiset. An essential separating cut splits the entry into two positive parts. A zero part would have come from an unpunctured disk side of the curve. A nonseparating cut, a return cut or a bridge cancellation lowers it by two. A product contraction deletes an entry, with the central two-to-one case replacing two equal entries by one. A sphere deletion drops the entries of its ball branch. Artificial copies used to describe an unaffected component in a switch of one peak are not retained elsewhere in the system. All the thick components created at that peak have smaller entry. This is strict even when several smaller components or copies must be retained.

An essential sphere in the reducible case is treated by stopping at its branch before applying any disk calculation requiring irreducible bodies there. For comparisons with inessential spheres present, one can keep the ball branches when displaying a word of events and erase them in reading the states. If a disk elsewhere uses a body with a sphere bottom which is about to be filled, the elementary support is still present on filling. A disk boundary that becomes redundant is treated by the ball rule in \sref{ch:4}{Chapter~4}. Several disjoint inessential spheres have nested or disjoint balls, since the ambient manifold has exterior boundary. Thus the erasure has a single result.

\section{Connectivity after forgetting the strands}\label{sc:3.5}

Here is the converse needed in the irreducible relative calculation. We also use the version without strands in a possibly reducible base when comparing to a single amalgamation. Only the inessential sphere branches are discarded.

\assertion{\sref{st:3.2}{Proposition~3.2}.\label{st:3.2}} In the irreducible case systems with isotopic outputs, with ordered sides and transported markings, can be joined by transverse isotopies, reductions and inverse reductions within the bound $a_{\rm am}\le a_*$. For an ordinary isotopy the arcs need play no role in the hypothesized identification of the outputs. The same assertion holds using the symmetric moves for a one-sided output. The convention on comparing determinant choices along these moves is specified in \sref{ch:4}{Chapter~4}. In the reducible case one can pass from a specified system to any of its specified single-peak amalgamations, and between isotopic single peaks, by these moves with the extra allowance of an independent interchange at a redundant disk with spherical bottoms retained, as in \sref{sc:4.1}{\S{}4.1}. This last allowance is for connectivity. It need not decrease the multiset.

\pf Choose the word description of \sref{sc:3.3}{\S{}3.3}, now including edge minima as ascents and edge maxima as descents. One can realize it by a height function in product collars and ordinary handle charts with the indicated marked arcs. Conversely choose a smooth function on the manifold with the assigned lower and upper exterior positions and vertical product boundary. Take it Morse in the interior and on $K$, with ordinary critical points off $K$ and distinct critical values of both kinds. Use the ascending and descending blocks as in \sref{sc:3.3}{\S{}3.3}. The elementary stages give the bodies of \sref{sc:3.1}{\S{}3.1}. Throughout use arbitrary subdivisions of regular product levels, which amount to product insertions. In a general directed acyclic diagram assign each chamber its own little interval in a compatible order and extend the products along the other components at each stage. This realizes a given system up to these insertions.

An interchange of independent events of one type does not change a system up to the product convention. An independent ascent followed by a descent can be interchanged by a switch if both events are essential. If an ordinary event is redundant it is a ball and joining handle, possibly with spherical bottoms in that ball, as in \sref{sc:4.1}{\S{}4.1}. In the latter case retain the sphere cuts in the comparison. An isolated minimum introducing a new sphere component cannot be involved in an independent event on that component at the same value. Use disjoint components with products. The corresponding assertion holds at a maximum. This realizes the reverse interchange too. In particular a descent followed by an ascent can always be interchanged after choosing disjoint little footprints on the intermediate level. Ordinary scars and attaching disks can be separated as in \sref{sc:3.3}{\S{}3.3}. The tip of a marked cap gives a little disk footprint disjoint from the intermediate marked points, just as for an ordinary handle. Keep these points fixed during the placement. For the arcs the two little caps use disjoint disks with the remaining marked strands going vertically past them. This interchange does not reconnect strands. For an ordinary spot the placement can equivalently be made by changing a product identification in the intervening collar by an isotopy off its marked points. In this description the inverse is a genuine switch at the resulting peak, or the redundant-ball case.

We can therefore pass to a single bridge splitting with its ordinary handles ordered. The genus during the passage is bounded by the genus of the original amalgamation. To check this before sphere removal use the word with the ball branches retained. Ordinary genus is invariant under these interchanges, and removal can only lower it. One can increase to $a_*$ by puncturing a body in a ball away from the graph and inserting a standard genus-one splitting in the ball across its new thin sphere. This is inverse sphere deletion. Reorder to a single peak again. The same construction with reflected balls gives the prescribed stabilization downstairs.

It remains to compare two height functions whose middle surfaces are isotopic after forgetting $K$. We give the height argument to control the maximum ordinary genus. Transport the first function by the isotopy to have the second middle surface. Use middle collars in which both functions are product functions. On the two halves change the handle presentations keeping the regular middle level. We need only a path using 0- and 1-handles on a lower body, and its reverse for an upper body. Here the original exterior bodies have no sphere bottoms.

For the smooth version of these arguments one can use the consequences of the Smale conjecture in~\cite[pp. 604--605, (1) and (3)]{Sm}, including the TOP version there. In particular the relative mapping classes of a compact three-manifold agree in these categories. Use collar charts throughout. To replace an ambient isotopy between two marked middle surfaces, smooth its end map first on the surface~\cite[Theorem B]{Kir}, then on its normal bundle and finally on the pieces cut open along that bundle, with the resulting smooth boundary data. The last operation uses relative smoothing, or equivalently the relative mapping class comparison after choosing a smooth identification with those boundary data by uniqueness of three-dimensional smoothing~\cite[Theorem 3.5(2) and its proof]{FNOP}. In this use one prescribes a smoothing on a boundary collar. The obstruction argument there is relative as well. The fiber is 6-connected, and even the parameter cylinder on a three-manifold has dimension only four. This gives a smoothing in the original ambient isotopy class. The same relative comparison now gives a smooth path from the identity to that end map. No part of this argument requires smoothing a path \emph{through} a specified sequence of tangencies to the strands. They are allowed to move off the middle surfaces here. For a fixed surface make the normal-bundle choices downstairs and lift them.

\begin{itemize}
  \item With a chosen complete co-core system take the 0-handles first and order the 1-handles arbitrarily. This can be done by a gradient with disjoint co-cores pulled up to the top and no trajectories between saddles of the same index, rearranging the ordinary critical heights. In the downward direction these are cuts on disjoint disks in the top.
  \item Use the complete-system changes of \sref{sc:3.3}{\S{}3.3}. Each disjoint addition to a complete system splits a ball or cuts off a new ball from a product. It is realized by a canceling 0- and 1-handle birth. In a ball split the minimum into two joined by a handle. In a product start a ball just under a boundary disk and join it to the old top. To locate the disk as prescribed one may first make the boundary-parallel cut very close to the upper face of that stage. Before the remaining handles are attached take the new disk to the desired disk on that face. More explicitly put the new cancelling pair below all old saddle values. In a ball replace the minimum by the two-minimum local birth model, also below those values. On a regular section above the new saddle and below the old ones the new co-core has a disk side. An isotopy of this section, rel its actual rims, can send the disk to any prescribed internal disk. Realize that isotopy by the flow chosen through a short regular product interval. The prescribed boundary misses the later feet but may enclose any of them. The projecting flow can thus give the desired co-core while retaining the old co-cores above. No path of flows with the same separatrices is required. One chooses the flow after making the birth and can choose it again for the next presentation. In the cut ball or product, disk uniqueness identifies this with the proposed disjoint addition. Reverse this construction for a removal.
  \item Fixed ordered co-cores up to isotopy give the same handle model up to isotopy and changes of regular parametrizations. Match small saddle neighborhoods in the usual handle charts, taking the match isotopically trivial on their upper attaching strips after the co-core circles have been identified. Extend through regular levels by product flows and across balls by the minimum charts. A self-map of an ordinary compression body inducing a trivial class on the top and prescribed product collars is isotopic to the identity allowing the bottoms to move. First straighten the top, then a complete disk system by disk uniqueness, then cut to balls and products. For products use~\cite[Lemma 3.5]{Wal} and contract the level-preserving motion from the fixed end. One can keep the vertical product collars in this argument. The bottom functions are constant there on each horizontal end, so adjustments of bottom parametrization can be extended in short collars.
\end{itemize}

This gives a path of ordinary height functions with a regular middle level, allowing the described births and deaths separately below and above it. It requires no ordinary birth of indices one and two. Approximate generically including the restrictions to the marked arcs. Use ordinary one-parameter Morse transversality~\cite[\S{}2, through Definition 2.3]{GK}, keeping the end functions, boundary products and the strict height separation of ordinary ascending and descending events. This separation persists under a small perturbation. The only ambient degeneracies present before perturbation are isolated transverse births or deaths of the indicated indices. Isolate them in their own charts first. A critical point of the ambient function misses $K$ throughout a generic path, since vanishing of the ambient differential has codimension three and the arc with its path parameter has dimension two. A birth or death of consecutive extrema on a marked arc is exactly bridge perturbation or cancellation after the two events are isolated. Birth and death of an ordinary 0- and 1-pair or its reverse occurs away from $K$ and leaves the ascending or descending body unchanged. For completeness, in a chart meeting a strand one may vary the restriction to the strand by adding a bump function of the strand coordinate and time, multiplied by a bump equal to one in the two normal coordinates near the strand. Jets at a finite list of distinct space points can therefore be varied independently. At a nondegenerate critical point its value is a local coordinate on the data of functions, by adding a constant near that point. Two equalities of independent critical values, or a coincidence with a birth value, impose at least two conditions. A single equality is transverse along a generic path. The local fold and birth forms preclude accumulation at a degenerate point. Compactness gives only finitely many changes. Thus the other exceptional times are crossings of two critical values at distinct points. Disjoint Morse charts give the independent interchanges already described. At regular parameters the chosen surfaces move by transverse isotopy. If a bridge or ordinary event must be isolated by inserting a subdivision, that subdivision contributes zero to ordinary genus. At every regular time the underlying ordinary handles give the original ordered genus, before the possible erasure of ball branches.

In the one-sided case use $f(jx)=-f(x)$ and antisymmetrize heights. For a single top choose one body presentation and reflect it. Keep the regular collar at zero during the change. Lift the given isotopy of the quotient top and work with the corresponding exterior assignments. The action is free, so use a perturbation supported in a chart and its negative translate in the disjoint mate. Values at representatives of distinct orbits are independent as before. Equality of a value with its own reflected value imposes the one condition that it be zero. Equality with a second orbit at zero or a birth at zero imposes two conditions. A critical value crossing zero interchanges an event with its mirror. Their neighborhoods are disjoint. When this is at an invariant peak the ordinary disk or return that is switched has simple projection because the two neighborhoods on the intermediate surface are disjoint. It is precisely the fixed switch or its inverse. At distinct components one reorders the events on disjoint components, using product levels at the intervening zero cut. A prescribed independent pair of spots at such a cut can be chosen off one another and all their translates by the spot argument above. Off-center births occur in reflected pairs. The same genus bound follows upstairs. This proves connectivity.\qend

\chapter{Disks and boundary tests}\label{ch:4}

This chapter gives the local comparison argument used at several places in the algorithm. A \textbf{value} can be a component of a finite graph. At a given system assume that each immediate reduction has a value, obtained at the smaller system, and that further reductions and transverse transports there preserve the value. We will use this assumption in inductions in which the systems considered are actual embedded systems, whether or not they occur on any of the finite lists. All comparisons respect the indicated orientation, order and cover data.

The main use of the chapter is a test for where two different values could arise. If changes in two distinct chambers are available one can usually make both. At one peak a triangle of disjoint disks gives the same comparison. When these elementary comparisons do not suffice, a test disk or sphere gives a two-parameter family of comparisons. It follows that the thins near a possible disagreement are incompressible. This conclusion lets us use a smaller problem in a complementary region.

\section{Erasures, redundant interchanges and spheres}\label{sc:4.1}

Products can be retained during a comparison. A product side gives no top disk. A contraction away from a switching peak leaves its disk neighborhoods in the concatenated bodies. Thus the switch before or after contraction gives the same result with the remaining products contracted. Two contractions are independent except if they use the same thick or thin surface. In either case slide across the product between the two retained copies. In the reflected case do this on the whole string of consecutive copies. At the center its section is a fixed thick if the exchanged thicknesses contract onto a fixed thin, and a fixed thin if a fixed thick loses both its incident products. If products continue there, keep contracting. This comparison can equally be made with all the product copies still present.

The directed order is preserved in a product contraction. On the product side the chamber has just that one bottom, so no alternative directed path between the contracted ends is possible. For a chamber paired with a different chamber by reflection, an edge leading directly to its mate would be invariant or have a different reflected edge leading the same way. The second possibility precludes a sole bottom there. The first is the central case.

A deletion of a ball branch erases any moves inside it. An exterior move still uses its disk neighborhoods after filling the corresponding spherical bottom. The balls are disjoint or nested. In particular two new ball branches created by switches at different levels can be removed after both switches, even if one removal would have eliminated the other switch. If the product being contracted is on an unpunctured sphere, all the other bottoms at its thick sphere are unpunctured spheres, by the genus and rim count and the vertical-strand condition. Its chamber is a punctured ball. On the ball side of a deletion the whole branch goes, and on the other side the contraction merely concatenates bodies with the corresponding sphere capped. It follows that erasures give the same value as any other immediate move, whenever both values are read by the stated smaller-system rule. Two changes in different chamber orbits likewise give the same value. One uses their disjoint supports before making the erasures.

\topic{Redundant interchanges.} It is useful in comparing two switches to put additional disjoint events into the word. A later ordinary cutting disk can have boundary bounding an unpunctured disk $P$ of the current top. First suppose there are no sphere bottoms. The two disks bound a ball on the side of the cut, by irreducibility of the drilled body. The formal event is just a joining handle from that ball. If the opposite disk is essential or is a bridge, it lies off $P$. Switching gives the old retained top with $P$ pushed through the ball and an extra sphere. The same holds on the level cut by the opposite disk. There is now a thin sphere with its ball branch and, on the retained part, a product at the extra thick copy. Deleting and contracting gives the unswitched system. If both disks are redundant, disjoint or nested caps give the same check. In a nested pair first treat the entire branch on the outside disk. At an unpunctured sphere the whole comparison takes place with sphere products and balls. One can keep the formal switch in a connectivity argument, since it is obtained by inverse erasures followed by erasures. In a comparison below a larger system we use it only when all the displayed intervening peaks at the change have smaller complexity than the original peak, or make the comparison after erasure.

Here and in the sequel a displayed formal cut that becomes redundant after deleting a ball is interpreted on the capped body. If the entire chamber has been deleted there is no change to check. A boundary circle bounding $P$ in a body with spherical bottoms can cut off a \textbf{punctured} ball. Cap the spherical bottoms first and apply the preceding argument. The punctures put back in that ball are exactly entire spherical bottoms. This proves the following convention for a reducible base with $K$ empty.

\begin{itemize}
  \item If a visible thin sphere is essential, keep it, cut on it downstairs, and compare on the two capped sides. The two spheres in a nontrivial cover need not separate individually. Cap all the lifted cuts, choosing the caps as balls on the appropriate sides. The sphere cuts can be kept throughout an independent interchange in a chamber, even at a redundant event. The calculation after capping is either a genuine move or the ball calculation just made. Extra sphere products and joins in the punctured ball only subdivide the tree of sphere sums. An essential sphere created by the first of several switches is kept in exactly the same way for the subsequent switches.
  \item In amalgamating one can first amalgamate on the capped sides. For a direct check, keep the capping balls as initial balls at the indicated bottoms in presentations of the adjacent bodies. In projecting the ascending spots through the descending handles, choose the order first within the two sides. Leave little disks on the two final tops for the last joining neck. An incident puncture in a product collar can be brought to that disk by following an arc in the indicated half of the chamber, avoiding the other spots. In a ball the choice is the same disk choice on its developed top. Equivalently, do the projections with the spherical ends retained as the regular summing spheres. Project their finitely many incident spots away from one selected small disk on each sphere. The complement of that disk is itself a disk. Everything on that complement projects through the neck as a single packet of attachments on a disk of the other developed top. This is the ordinary connected sum at the two disks. The identification of the two punctured developed tops is obtained by matching the two hemispheres of the summing sphere. The spot and reordering argument of \sref{sc:3.3}{\S{}3.3} works with each chosen presentation, including punctured bodies. If several spheres occur, use this argument successively. Nontrivial choices remaining for the homeomorphism problem are precisely the locations and local side choices of the summing disks, treated in \sref{sc:5.2}{\S{}5.2}. We do not require that an isotopy of punctured bodies realize every slide of a summing sphere.
  \item For an inessential sphere only a splitting of a ball is contributed. The connected sum has an ordinary stabilization in that ball for each unit of its genus, by the sphere splitting theorem~\cite[Satz 3.1]{WS}. These stabilizations can be moved along the connected amalgamated top. In particular preliminary choices in this case do not affect the isotopy class of the stabilized output.
\end{itemize}

All uses of an essential sphere reading in the following triangle argument are conditional on the smaller \textbf{summand} readings. There is no call at the same reducible manifold. Their agreement at two different sphere cuts and at product contractions on spheres is included in \sref{sc:5.3}{\S{}5.3}.

\section{Agreement at disjoint disks}\label{sc:4.2}

\assertion{\sref{st:4.1}{Lemma~4.1}.\label{st:4.1}} At an ordinary thick surface let $D$ have one sign, $E,E'$ the other. Suppose the three disks are disjoint, permitting shared endpoints of bridge intervals and, for like signs, a common bridge interval with disjoint open surface arcs. The two weak pairs $(D,E),(D,E')$ have equal value. At a fixed thick two disjoint geometric disks in the quotient have equal value, with the same bridge conventions.

\pf At an ordinary peak write $D,E,E'$ in increasing order, $D$ an ascent. \sref{st:3.1}{Lemma~3.1} gives this presentation, initially for disjoint intervals. Reverse the two descents for the second calculation. Switch $D$ past $E$ and then past $E'$, or first past $E'$ and then past $E$. The two lists now have a descending block $E,E'$ and then $D$. Their systems agree with products on the unchanged components collapsed. Equivalently the new thick surfaces come from $H/D$ and $H/(E,E')$ and the new thins from $H/(D,E,E')$. Between the first switch and the end every intermediate peak in this portion is obtained by at least one of the original essential operations. Thus each is strictly smaller than $H$, even if a subsequent cut is redundant or a product needs to be retained. This comparison uses the original uncut top only for choosing the three events. The other direction of the calculation is obtained by reversing heights.

If $D,E$ share a bridge endpoint and $E'$ misses them, cancel $D,E$ or first pass $D$ through $E'$ and then cancel. The cancellation has support in the chain of two arcs and yields the same remaining event $E'$. If $E'$ shares the other endpoint of $D$, the three arcs form a chain on four consecutive crossings of a strand. Its neighborhood on the surface is a disk. Bring the three short strand portions close to the chain using the three bridge disks. Canceling at either choice leaves the same return up to transverse isotopy. In coordinates along the chain the two residual graphs have two simple zeros and the same signs at the ends. Align their zeros in order, then interpolate keeping the signs in the complementary intervals. This is an isotopy of the strand relative to the local surface picture, which gives the same transverse equivalence by moving the surface instead.

For disjoint geometric disks at a fixed top use the lifted ascents $A,B$ and their opposite images $a,b$. Starting with $A,B,b,a$ use the orders
\[
 A,b,B,a,\qquad b,A,a,B,\qquad b,a,A,B.
\]
The middle change is two reflected interchanges. Starting with $B,A,a,b$ gives the same result with the orders inside the two final blocks exchanged. Again each intermediate peak after the first switch is strictly lower, and independent components can be read separately. Use \sref{sc:4.1}{\S{}4.1} for redundancies. If two geometric bridges meet at one endpoint their intervals downstairs are consecutive. On one lift of the chain the two events are $A,b$ and on the other they are $a,B$, since the incident local sides at the common endpoint are opposite. After switching $A,a$ the remaining pair $B,a$ at one peak and its image $b,A$ at the other can be canceled. What is left is product toward the new zero cut. Contract to the fixed top. In the other order the remaining crossing in the disk of the chain is at the other end. The same graph isotopy, now with one simple zero in the quotient, identifies the answers.

Finally, bridges on the same interval give a disk on joining them along the interval. Take its boundary along the two open surface arcs, pushed off the two endpoints and off both arcs on one side of the resulting loop. This loop has a consistent local side also in a one-sided top, since the lifts of both arcs on the interval side use the same two lifts of the endpoints. If the arcs cobound an unpunctured bigon, the bridges have the same class. A third opposite arc incident at one end stays outside the open bigon, since its far endpoint is different. Otherwise the two push-offs are essential on the punctured surface. Choose the push-off away from a possible incident third arc. The joined disk displaced to that push-off gives a compression disjoint from the two original disks and the third. Apply the preceding calculation twice. At a fixed top use just the two disjointness comparisons with this compression. These arguments use uniqueness for a disk with prescribed boundary and sign in the drilled body by irreducibility. For a bridge, first carry an isotopy of its surface arc to the punctured surface and tube, turning the endpoint germs as necessary. Once the surface arcs are literally aligned, any remaining difference on the drilled tube is a multiple of its core in first homology. That core has infinite order in the drilled body, since its algebraic intersection with a dual disk is one by \sref{sc:3.1}{\S{}3.1}. Both boundary classes bound disks, so the remaining difference is zero. The tube arcs can now be matched rel ends. This proves disk uniqueness also when the initial surface arc was given only up to isotopy with free tangent directions at its punctures.

For two bridges of the same interval with surface arcs disjoint off their feet, choose the end germs disjoint and compare the lifted arcs on the drilled tube. The two closed disk boundaries have algebraic intersection zero on the boundary of the drilled body, since they bound there. The only intersections left are in the tube, where spanning arcs with fixed distinct endpoints can be made straight in the annular cover and have all crossings of the same sign. Hence they can be made disjoint. Remove interior circles between the disks and fill the tube with radial strips back to their common interval. These arguments concern the same interval in a single body, including the exterior body of a fixed peak. For consecutive intervals on opposite sides only their common tangent data at one endpoint need to be separated. The two germs can move together, compensating turns at their distinct free ends. This proves the lemma.\qend

In particular if two immediate values differ, with no special sphere or exterior reading pending, there is no erasure and all possible changes occur at one orbit of thick surfaces. Every other ordinary peak has \textbf{no} weak pair. Every other fixed peak has no geometric disk. This follows by comparing each value with a change at the other peak. The assertions here concern ordinary top and strand disks only. There will be additional comparisons involving sutures.

\section{Transport of the determinant}\label{sc:4.3}

The marking of a connected one-sided splitting must also make sense before amalgamation, when the section at height zero may be disconnected and partly orientable. We use the determinant of homology. For a vector space $V$, $\det V$ means its top exterior power, with $\det 0=\mathbb R$. An orientation means one of the two rays of a real line, also when the line is canonically trivial. Thus a zero-dimensional first homology has a distinguished positive ray. No isomorphism of the zero vector space exchanges the rays. Use orientations of real lines, ignoring positive scales. Cap every actual rim formally by a disk, and set
\[
 \Delta(F)=\bigotimes_{i=0}^{2}
       \left(\det H_i(\widehat F;\mathbb R)\right)^{(-1)^i}.
\]
A negative exponent means the dual line. A component has degree its capped Euler characteristic modulo two. For example, interchanging two copies of the capped section in the example of \sref{sc:3.2}{\S{}3.2} is an odd interchange. Even though neither copy has real first homology, the interchange of their degree-zero homology generators has negative determinant. Use graded tensor products, so interchanging two factors of odd degree has sign $-1$. On a connected nonorientable surface the orientation choice is just that of its capped first homology. On an orientable component of genus $g$ a reversal acts by $(-1)^{g+1}$, using the symplectic form on first homology and the sign on second homology. A change between the convention on capped and uncapped first homology of a nonorientable surface uses the determinant of the signed permutation of its rims, as in \sref{sc:1.4}{\S{}1.4}.

\topic{Cutting a marked surface into pieces.} Here is the sign calculation used when a later list records maps on subsurfaces. Round corners and cut along disjoint circles, keeping both incidences of every seam. Treat the formal disks at actual exterior rims as additional pieces of the capped surface. For a piece $R$ use $\Delta_0(R)$ for the same homology determinant \textbf{before} capping. Choose orientations on the individual circles for the calculation. The cellular exact sequence for attaching all the cap disks gives
\[
 \Delta_0(R)\otimes\bigotimes_{\partial R}\Delta_0(D^2)
 \simeq \Delta(R)\otimes\bigotimes_{\partial R}\Delta_0(S^1).
\]
On a disk the determinant is the line of $H_0$ of degree one. On a circle the degree is zero and the sign is its direction sign. Thus at a map of a single piece the uncapped action is the capped action times the sign of the rim permutation and the product of the rim direction signs, using corresponding orders and bases. For example this gives sign $+1$ on a disk even if its rim is reversed.

For the whole assembled capped surface $H$ use the analogous sequence
\[
 \bigotimes_{\text{pieces }R}\Delta_0(R)
 \simeq \Delta_0(H)\otimes\bigotimes_{\text{seams }e}\Delta_0(S^1_e).
\]
Indeed the kernel of the sum of the cellular quotient maps is generated by the differences of the chains of each seam in its two copies. Interchanging the two occurrences adds a minus to this difference in every dimension, with total determinant sign $+1$ since the Euler characteristic of the circle is zero. This includes a seam joining a piece to itself. Permute the piece factors with degrees $\chi(R)\ \mathrm{mod}\ 2$. These formulas can equally be used with a reference match and the quotient self-map. In particular two matches with the same piece signs, permutations and rim directions cannot differ on the global sign by an unrecorded turn at a seam. The formulas work on surfaces with a marked graph by first taking a ribbon neighborhood, together with the rim collars, and using its interior frontier circles. Maps on the marked pieces have their actual signs computed by their finite representatives. This is the sign rule used in \sref{st:16.1}{Lemma~16.1}.

For a system take the regular zero cut in the quotient, allowing a union of orientable and nonorientable components. Use a height assignment with no paired chamber at zero. Keep the fixed components there, using the section of their product collars. There is a cross section in any intervening directed edge spanning zero, including the product continuations out to the prescribed exterior levels. We describe the identifications of the two choices of orientation as we change this description or use a move.

\topic{Local rule.} For an isotopy use the induced identification. A strand change alone is an isotopy of the surface with its punctures filled. For a tube addition the changing subcomplex consists first of two disks and afterwards of an annulus. Its outside boundary is the same on both sides. Orient the annulus by the normal pointing toward the core of the three-dimensional handle, using the ambient orientation. Orient the two disks so the induced orientations at their outside rims agree with those of the annulus. With either order of the feet, identify the determinant of their two relative disk classes with the tensor of the annulus fundamental class and the dual of a relative spanning arc from the first rim to the second. The annulus has just one real relative class in each of dimensions one and two. Exchanging the order reverses both prescribed generators of the lines being compared. Thus the resulting identification is independent of the names. Use the inverse for removal, the side of the disk specifying the inside of the tube.

Extend this rule by the exact sequences with the same outside surface. To specify the signs more explicitly, the determinant of a short exact sequence $0\to U\to V\to W\to0$ uses the ordered basis of $U$ followed by lifts of the basis of $W$. For a chain complex $C$ with boundaries $B_i$ and homology $H_i$ use this rule in the order $B_i,H_i,B_{i-1}$ for $C_i$. Form the alternating tensor in increasing degree, dualizing odd terms in reverse tensor order. Commute the factors by the graded rule and cancel each boundary determinant against its dual by evaluation. With this convention one can compare a surface and a surgered surface using their common outside chains first and the two displayed relative complexes last. A basis change at $B_i$ and the same change at its lifts cancel. Refining cells in the unchanged surface therefore has the same effect on both identifications. Equivalently compute the maps from the exact sequences in homology of the two pairs, which are natural under subdivision. This also proves commutation on disjoint patches. The two sides of each patch replacement have even degree, so exchanging the order gives the same comparison even when the surgeries join or split components. The rule is natural under every oriented chart map preserving the surgery. For birth of a sphere use the choice on its line that makes a birth followed by a joining handle on a disk the usual identity after cancellation. This specifies the sign uniquely. Indeed, relative to the unchanged rim the final disk has one generator, and the composite may be adjusted by precisely the sphere sign. All such models are related by oriented chart maps with the ball side specified. Reversal of the chosen direction of the initial disk changes both the initial and final disk generators, leaving this prescription unchanged. Death uses the inverse.

\topic{Choice check.} Passing the zero cut through a paired block uses just one block downstairs. The other lift gives the same change on the same quotient patches. A disjoint refinement in the complete disk system of a body inserts a birth and a join. These can be considered first, keeping the later handles away until their turn, even if some of their spots fall on the first disk. The preceding cancellation rule and commutation show that refinement does not change the identification. The complete-system argument of \sref{sc:3.3}{\S{}3.3} proves independence of the ordinary presentation. For a body with spherical bottoms cap the bottoms by initial births. Every presentation induces such a presentation on the capped body. Cancel the same initial sphere identifications from both comparisons. This proves the assertion also in this case, with the spherical labels retained. A choice of the parametrization of a product inducing the identity at one end changes the other end by a homotopically trivial map, rel its prescribed sides. It does not affect this sign.

Compatible antisymmetric assignments of heights with strict order on incidences form a convex set. When moving between them one can avoid simultaneous zero crossings, except in the comparison of two paths. Two independent equations for crossing zero can meet there only for blocks incomparable with one another and each other's mates. Their replacements on the quotient front are disjoint. A generic straight-line homotopy between paths, perturbed at multiple crossings, therefore uses just cancellation of a crossing with its reverse and the above commuting rule. This proves consistency on height choices. We use a regular section at any fixed component throughout. If such a component is a thin with a product about it, both descriptions give the same section.

A switch off the center can be made at nonzero heights with no change at zero. A fixed switch is just the single surgery downstairs. The two central surgeries in the four-event comparison of \sref{st:4.1}{Lemma~4.1} commute, and the intermediate off-center change does not affect the line. The bridge comparisons use disk isotopies after filling. Products away from zero may be contracted with both copies on the same side of zero. To check this, contract the corresponding edge of the order first, using its sole-bottom property, and separate the heights a little afterwards. For products forced to cross zero use their actual invariant section as above. For an inessential sphere deletion put the entire ball branch on one side of zero with its mirror on the other. The branch has just one attachment and no exterior constraint. It is possible to do this by placing it beyond the adjacent chamber in the required direction. Consequently no change at zero is needed for the deletion. A positive genus lost in a ball will use the stabilization convention below.

The line transported by reversing the interchanges of an amalgamation is thus the line on the one-sided top. More explicitly, the disjoint spot paths, independent adjacent inversions, and refinements of \sref{sc:3.3}{\S{}3.3} have respectively natural, commuting and canceling comparisons on these lines. At an invariant regular level the inverse central changes have their indicated core sides. In a movie between isotopic marked single peaks without a genus change one may first carry the top by the given isotopy and change the two ordinary presentations keeping the regular middle collar. The marked-strand events in a generic approximation of this path only change the unpunctured cut by isotopy. The above comparisons give exactly the specified identification on the two tops. For connected sums an identification between \emph{different summing choices} also uses the sign calculation of \sref{sc:5.2}{\S{}5.2}.

\topic{Stabilization.} A stabilized connected one-sided top admits both determinant signs by oriented maps rel the exterior. Move the stabilization spot around a normal-reversing loop on the old top, off the other marks. Choose an isotopy of the old surface carrying a parametrized small disk once along the loop and ending on the same disk with its orientation reversed. One obtains it by following coordinate disks along the loop and then applying isotopy extension. Extend in the normal interval bundle and cut the motion off before the horizontal frontier of the bundle. For example lift it to the orientation cover starting at the identity and use the lifted isotopy at a time depending only on the absolute fiber coordinate. With time equal to the actual time near the zero section this carries a small round ball along with the disk. It is the identity near the ambient boundary. The ball returns with its local sides exchanged. The genus-one model in the ball admits an oriented interchange of its two halves, reversing the punctured torus. For example swap the two complex coordinates of the standard three-sphere, preserving the Clifford torus and a small ball centered on a fixed point of that torus. Use the complementary punctured model. The induced map of the sphere of the ball and the one just constructed are oriented and exchange the two disk faces. Their quotient preserves each disk and the seam circle with orientation. Isotope it to the identity first on that circle and then on the two disks rel the circle by the Alexander trick. This gives the required collar correction, keeping the punctured model fixed away from the collar. The old capped surface has been changed by a map isotopic to the identity, and the added two-dimensional homology summand has determinant $-1$. This is supported in the interior of the three-manifold. In particular a calculation using a positive number of final stabilizations can allow both signs. At a sphere deletion losing genus the same statement applies to the stabilized output. Even if the original presentation is later seen to have a destabilization, a comparison at an initially unstabilized target can retain the two actual markings until such an identification is proved.

One precise convention when assigning values by induction is to give both markings of any system below the target genus the \textbf{same} value. Its output, including at least one final stabilization, has both signs. At a decrease that loses genus allow both markings of the smaller system. In an induction proving this convention, descents that preserve the genus use the line comparisons, and links to the output with stabilizations use the actual ball interchange above. All the witness automorphisms for this convention are isotopic to the identity in the underlying manifold rel exterior. The point motion is by isotopy and the remaining ball map, fixed up on the sphere, is isotopic rel that sphere to the identity. Thus the convention is also valid when using only the restricted group of \sref{ch:8}{Chapter~8}.

\section{A testing disk or sphere}\label{sc:4.4}

We give a two-parameter argument when every position has a disk visible in a single testing surface. Compare the use of critical surfaces and families of positions in~\cite[\S{}5, proof of Theorem 5.1]{Cri}. The version proved here uses assignments to weak pairs, including the one-endpoint convention. A longer version with positions lacking such a witness will be needed in \sref{ch:9}{Chapter~9}. Here no cleaning of those positions is required.

In an ordinary chamber, assign values to all weak pairs with the triangle property of \sref{st:4.1}{Lemma~4.1}, invariant under transverse transport. At a fixed chamber use the geometric disks with the disjointness property. For this test use a body on each side with no unpunctured sphere bottoms, and work in the quotient at a fixed chamber. The possible test surfaces $B$ are

\begin{itemize}
  \item an ordinary compression disk for a horizontal bottom in the chamber, disjoint from $K$,
  \item a bridge disk at that bottom,
  \item an essential sphere in the chamber, used with $K$ empty.
\end{itemize}

At a test for a boundary of a chamber the interior of the disk is in the chamber, and the segment on a strand in the bridge case has no other chamber boundary on it. All isotopies of the thick surface are transverse to the strands. An essential sphere here means one not bounding a ball in the chamber.

\assertion{\sref{st:4.2}{Lemma~4.2}.\label{st:4.2}} No such $B$ exists if an ordinary top has disks of both signs but no weak pair, or has two weak pairs of different values. Exclude the unpunctured and two-point sphere top in this assertion. The same conclusion holds at a fixed top if it has no geometric disk or has two geometric disks of different values. An ordinary chamber product on both sides also has no such $B$.

\pf In every regular position of the thick surface relative to $B$ there is a disk visible in $B$. An innermost intersection loop essential on the punctured top bounds a witness on the disk, or on one of the two disk sides in the sphere. Choose its patch with no other essential loop. If the testing disk uses a strand, intersection arcs have both endpoints on the strand interval. An outermost cap there gives a bridge, taking an innermost essential loop instead if necessary. The cap of a bridge can be chosen to contain no other arcs. The loops left in a witness patch are trivial on the punctured top. Clear them by disk surgery using innermost disks on that top, keeping the essential boundary or bridge arc. No essential boundary and no arc reaching a puncture can lie in a disk used for this surgery. For a disjoint collection of patches make the replacements on their union. If necessary push the new caps slightly off the top on the incident side, using separate parallel copies. This produces actual top disks. Given the boundary trace and the side, the choice of clearing has no effect on the class so obtained. Use disk uniqueness in the drilled body, including the tube-arc argument at the end of \sref{st:4.1}{Lemma~4.1}. For the no-pair argument only the sign matters. In the one-sided case the local side along an intersection circle is supplied by the witness patch, so the circle is two-sided and the disk is geometric.

If there were no witness, surger the testing disk at trivial circles, retaining its original boundary. This would give a bottom disk in a body, impossible by \sref{sc:3.1}{\S{}3.1}. For a testing sphere retain an essential sphere at each surgery. If both resulting spheres bounded balls, rejoining them would again give a sphere bounding a ball. For disjoint balls use their union with a joining tube. For nested balls use the sphere theorem of Schoenflies inside a slightly enlarged outer ball. A final essential sphere disjoint from the top contradicts irreducibility of the body. This argument takes place downstairs, where every sphere separates. The two-product case follows directly from the body description.

For a comparison work on the original abstract punctured top by pulling back the disk data along the given transverse ambient isotopies. Give each position one visible witness. On a generic interval of such positions with at most one tangency to $B$, at a center or a saddle, the witnesses at the regular ends admit disjoint representatives off their strand intervals. Indeed hold the surface fixed and move the test instead. Near the event use the two nearby levels on the two sides of the tangency. On the rest of the test extend by very close parallel copies, tapering to a strand interval and separating their angular germs there. Over a regular subinterval intersection curves and caps merely correspond by transverse isotopy. The two chosen patches on these levels are disjoint and the disk surgeries can be made together. Equally one may use three levels through two changes in disjoint supports, provided the pushes are in a common normal direction on $B$. With the test held in a collar, order the copies in this direction at both patches. Each level then gives the position with the desired zero, one or two changes. This produces a triangle as in \sref{st:4.1}{Lemma~4.1}. The claim is about the transported disk classes, so a sufficiently small offset at a regular end makes no difference.

A chosen top disk can be made disjoint from the test, apart from possible strand data, by shrinking it with the top. An ordinary disk can shrink into a small ball off the test in its regular neighborhood. A bridge can be shrunk toward its strand interval in an angular sector missing the test. For the latter assertion choose the strip along the interval with its end germs in the desired sector. In flat coordinates at the punctures lift the angle of the strip on the interval to a real function. A rotation by a variable angle supported in the small tube, tapered to zero radially, straightens the strip. At the ends this just turns inside the flat puncture disks. There is no prescribed tangent of a surface arc at such a puncture. If two consecutive bridge intervals share a point, choose the two germs on its surface disk in disjoint small sectors, missing the one possible germ of the test. Accommodate turns at the two distinct far ends. The two shrinkings then have disjoint moving supports, keeping sufficiently short shared-end germs fixed. Disjoint disks use disjoint shrinking neighborhoods. At the final position a chosen shrunk disk is disjoint off the intervals from the visible witness and can be retained in clearing trivial circles of that witness.

For the no-pair case take a disk of each sign, shrink one, return and shrink the other. Generic perturbations within the supports give finitely many regular steps of the indicated type. The sign of a visible witness is constant at each step since opposite signs would give a weak pair. It must equal the chosen sign at each end, a contradiction. At a fixed peak use the same path between two differently valued geometric disks. Successive witnesses and the end disks have equal values by disjointness. With no disks the initial visibility is itself impossible.

For ordinary weak pairs of different values replace the values by integers distinguishing those two, for example by taking the indicator of one of the values. Give a directed edge of disjoint disks increment the integer on its pair from negative to positive, its negative in reverse, and zero on equal signs. Here and below include the interval conventions of \sref{st:4.1}{Lemma~4.1}. The sum on a triangle is zero by that lemma. Join the two negative endpoints by a same-sign disjointness path and likewise the positive endpoints. Such paths exist. First replace any bridge by its disjoint surrounding compression, essential by the exception concerning spheres. For ordinary disks remove circles and use an outermost arc of a target disk to surger the other. At least one surgery boundary is essential, since the original boundary is a product of the two new loops up to choices of paths. Push the surgery disks off the predecessor and continue with fewer intersections. This gives an actual cycle of disks with disjoint consecutive representatives and nonzero integral. A repeated vertex may have different occurrences. The only consecutive bridges needed are the original pairs, so choose the germs for these before the single-sign paths.

Choose a shrinking for each occurrence, with consecutive supports disjoint as above. These are choices on a polygon, with no demand for disjointness at nonadjacent vertices. In forming each same-sign path take the slight pushes literally on the current top. At the last step with zero intersections the last disk can be taken disjoint from the specified target itself. Thus the two representatives at an edge are disjoint simultaneously with the choices at their other incident edges. If along a path a disk is repeated, use separate parallel copies or suppress an immediate repetition. For every consecutive pair take the square of the two independent shrinkings. Glue their common axes, at the initial position, to form a disk of squares. On each outer side a prescribed disk stays shrunk off $B$, and at the common outer corner the two consecutive disks are both present. Arrange the one-parameter shrinkings generically for $B$. In each square the tangency parameters are vertical and horizontal lines in separate supports. Take a rectangular grid of regular positions with one change per step at most, agreeing on the glued axes. Direct each elementary change so as to push the test in a chosen normal direction. In a rectangle join the corner before both pushes to the corner after both. Each triangle now admits the three parallel levels just described. The sum of the increments between its visible witnesses is zero. Adjoin the shrunk disk on each outer side, using the same disk all along that side. It gives triangles of zero sum with the adjacent visible witnesses, as do the two shrunk disks with the witness at a corner. Write $w(P,Q)$ for the increment on an oriented edge of the disk cycle. For a side of the outer polygon with fixed shrunk disk $P$ and witnesses $W_0,\ldots,W_s$, the sum of the witness increments telescopes to $w(P,W_s)-w(P,W_0)$. At a corner shared with the next shrunk disk $Q$ the end witness $W_s$ contributes $w(P,W_s)+w(W_s,Q)=w(P,Q)$. On the other hand, summation over the triangles cancels all interior edges. The resulting zero integral on the original cycle is the desired contradiction.\qend

The proof works unchanged for a finite disjoint collection of orientable testing surfaces with visible disk patches at every position, when the patches can be used on the parallel levels as above. Direct the pushes on each test separately. On an annular test with boundaries away from the top, an intersection circle trivial on the annulus bounds a unique patch. This use of the argument will occur in \sref{sc:5.4}{\S{}5.4}.

\section{Consequence for the thin surfaces}\label{sc:4.5}

Here is the consequence used in the induction.

\assertion{\sref{st:4.3}{Corollary~4.3} (incompressible thin levels).\label{st:4.3}} Assume that the sphere and interior product erasures have been performed, that there is no essential thin sphere, and that no ordinary chamber has an exterior product on one side and a nonproduct on the other. Suppose the system is terminal for \sref{ch:3}{Chapter~3} or has two distinct immediate values in the sense above. Then the horizontal faces of the chambers, punctured at the strands, are incompressible after drilling. There are no bottom bridges. The assertions persist after gluing. Without strands the chambers are also irreducible. For the last conclusion and incompressibility of inner thins without strands the exclusion concerning exterior products can be omitted.

\pf Use the exterior sphere conventions of \sref{ch:3}{Chapter~3}. Begin with the exclusion concerning exterior products in force. By \sref{sc:4.2}{\S{}4.2} the hypotheses of \sref{st:4.2}{Lemma~4.2} apply at each fixed peak. In an ordinary chamber each nonproduct side has a disk, except for a ball without strands with sphere top. This follows from the co-cores or a bridge. A top that is a disk with no punctures has only disk products after sphere branches have gone. At an unpunctured thick sphere only sphere products or balls are possible and two balls would give a closed component. At a sphere with two punctures the options are a product to a two-point sphere or a ball with one trivial bridge. Indeed the spherical bottoms have at least two crossings each, and every bottom crossing continues to the top. Again two balls are impossible. These checks leave just the two-product case or the ordinary peaks of \sref{st:4.2}{Lemma~4.2}.

It follows that each horizontal chamber boundary is incompressible after puncturing and drilling, with no bottom bridge inside. With no strands each chamber is irreducible as well. At an invariant thin insert its normal interval bundle, using as two-sided boundary the horizontal double. The same conclusion concerns this double in the adjacent region. The bundle itself is a product in the cover and has incompressible horizontal boundary and no bottom return downstairs. For the latter statement its vertical strands run between the two sheets, while any returning bridge disk would lift with its boundary arc on a single sheet. If testing in a lifted chamber, a bottom compression is impossible by injection of the drilled bottom group downstairs and passage to the cover. A bridge there would project to a nullhomotopic simple curve in the drilled boundary, consisting of the bottom arc and one longitudinal arc of the tube. Each labeled bottom of a fixed chamber lifts in two copies, so the projected bottom arc is embedded. Dehn's lemma downstairs and restoring the strand give a forbidden bridge.

Incompressibility of the cutting faces and of the exterior horizontal components now holds throughout the glued manifold. For an ordinary disk use an innermost circle after removing intersections trivial on the cutting surfaces, or apply the normal form theorem for gluing along injective subgroups. For a strand disk remove circles and use an outermost arc cutting off a subinterval of the strand. A global disk would therefore give a chamber disk. For irreducibility without strands the analogous innermost-circle argument glues irreducible manifolds across the incompressible faces. For the conclusion about irreducibility and \textbf{inner} thins alone when $K$ is empty one may allow a chamber with a product to one exterior bottom and a nontrivial body on the other side. Such a chamber is itself a compression body with an added collar. Its inner boundaries are all bottom surfaces of that body and inject, and it is irreducible with the unpunctured sphere bottoms set aside. It admits no weak pair. Thus it causes no obstruction to the gluing proof for these conclusions. For the full statement with these chambers excluded, the arguments also apply to the original exterior horizontal components. In particular, if the exterior is already incompressible with no bottom bridge globally, a product to it on one side and a disk on the other side is impossible. Continue that disk through the product to see this. This proves the assertions.\qend

\chapter{Splittings with variable boundary}\label{ch:5}

\assertion{\sref{st:5.1}{Proposition~5.1}.\label{st:5.1}} Assume the relative splitting claim of \sref{ch:0}{Chapter~0}. Then one can perform the calculation of \sref{sc:2.1}{\S{}2.1} for an ordered or determinant-marked one-sided splitting with prescribed Euler genus. On an irreducible manifold with incompressible horizontal regions the boundary-action part of the calculation needs the relative splitting claim only on that very manifold.

Here the comparison is by homeomorphism with specified exterior data. A claim of isotopy inside an arbitrary summand would be stronger. We use the calculus of \sref{ch:3}{Chapters 3} and \sref{ch:4}{4} with $K$ empty.

There are two separate issues. First remove the ambiguity introduced by summing spheres and by the compression bodies of the exterior. For each input this gives a finite collection of records with the original exterior held fixed. Then ask how an arbitrary exterior map changes these records. The second step uses the fact that a twist on an incompressible annulus can be made to preserve a given splitting. Consequently the infinite families of boundary maps of \sref{sc:1.3}{\S{}1.3} can be handled by testing finitely many images of the splitting.

\section{How to build the models}\label{sc:5.1}

Fill unsutured boundary spheres by balls, remembering for an ordinary splitting the prescribed side of each ball. The balls are just punctures in the indicated bodies. After a match move them to the desired positions using the Disc Theorem~\cite[Theorem 3.1]{FMQR} and correct their coordinates by collars. For several labeled balls shrink all of them first, move their centers successively by paths in the complement of the remaining balls and then use the parametrized version of the theorem in the selected neighborhoods. For a one-sided splitting there is one exterior body downstairs. This treatment preserves every sign on the surface. A manifold left closed is the three-sphere. Use the sphere splitting theorem there. Keep all spheres \textbf{with} sutures as actual boundaries.

Every interior sphere separates. It is essential precisely when both sides contain original boundary components. Indeed each side in the ambient sphere is a ball by Schoenflies. With no original boundary in it the ball lies in the manifold. Split into summands by essential spheres and cap the summing spheres. Equivalently use ordinary prime decomposition after allowing one ball factor for each spherical boundary with its pattern. There are no closed nontrivial factors. Prime uniqueness~\cite[Theorem 1.5]{Hat}, with the original boundary labels retained, gives the same list of oriented capped factors up to homeomorphism relative to those boundaries. To see the marking assertion, the usual moves of a summing ball along an interior arc and changes of an interior sphere system are off the exterior. One may also compare two decompositions by surgery on intersecting splitting spheres. An innermost disk gives two spheres at a sphere being changed. Keep the other disjoint spheres. Adding the two new spheres beside the old one inserts a punctured three-sphere between adjacent cuts, then dropping the old one reattaches a ball at one capped end of the new cuts. Discard cuts empty of boundary on one side. Repeating reduces intersections with the other family. Disjoint complete systems give the common refinement with only sphere factors extra. All capped identifications obtained this way preserve the labeled exterior. For an effective choice first apply the irreducibility test~\cite[Theorem 1.3(1)]{Bar}. In the reducible case enumerate embedded PL spheres until a cut has an original boundary component on each side. The criterion above guarantees success. Cap the cut on each side and repeat. Each capped piece embeds in its own copy of the sphere, by using the whole opposite ball of the cutting sphere as its cap. A component with a spherical boundary and at least one other boundary component is split first by a parallel sphere. Thus each retained essential cut partitions a finite set of boundary labels into two nonempty parts. In particular one need not fix a summing sphere under every automorphism.

On an irreducible summand take the simultaneous maximal relative compression bodies $V_i$ of its horizontal exterior surfaces $L_i$, by \sref{st:1.2}{Lemma~1.2}. Write $U_{ij}$ for their remaining fronts. The exterior annuli between the $L_i$ continue between the corresponding rims of the $U_{ij}$. The remaining manifolds $C$ are irreducible with incompressible horizontal surfaces. Keep short products wherever fronts coincide. An identity body at an uncompressed $L_i$ can be suppressed. A disk front forces the component to be a ball with two disks and the annulus between them. The next horizontal surface at its rim must be a disk by injection, and the sphere so made is a boundary component of an irreducible manifold. Its ordered splitting is the disk product with possible stabilization. For a proof cap the one rim with an equatorial disk in an attached ball, apply the sphere splitting theorem and move the disk spot on the standard top. Restore the ball coordinates by the disk and hemisphere isotopy theorems. There is no one-sided splitting of the ball. If the entire summand has become a handlebody with one closed top $L_i$ and no fronts, use the exterior-parallel splitting with possible stabilization. Coverage of this last rule is part of \sref{sc:5.3}{\S{}5.3}.

Use these finite model data, called records.

\begin{enumerate}
  \item On each remaining $C$ take a splitting entry of the relative claim, including its exterior order if ordinary. Use the elementary cases just given. For a product region retain the entry for the product splitting, even when there are also other entries. For a normal bundle of a one-sided level this includes its actual section as a possible splitting.
  \item Adjoin every nontrivial $V_i$ as a chamber with a product from $L_i$ to its parallel thick top and with $V_i$ on the other side. We call such a chamber an exterior prefix. With $L_i$ negative take this chamber first, presenting the $U_{ij}$ as negative horizontal surfaces of the rest. With $L_i$ positive use the reverse order. Identity products can also be kept as exterior chambers for this description. An ordinary diagram must have the required order. In a one-sided problem take a copy of every prefix at the negative end and its mate at the positive end. For each ordinary core take its two copies with opposite orders, and for each one-sided core its actual double cover. Join to negative occurrences at one end and positive at the other. Keep all the incidences, the labels on the rims, and the literal through orders of the sutures. The prefixes can be placed before or after all the inner chambers as appropriate, so they give no directed cycle. Check by gluing that this gives the desired cover and order. One may compute the cover afresh and use the boundary determination of \sref{sc:3.2}{\S{}3.2}. An interchange of the two lifts at one place need not be available independently at a different place.
  \item Amalgamate. By \sref{sc:3.3}{\S{}3.3} the resulting Euler genus is the sum of the entries of the $C$, the contributions
\[
  2g(L_i)-\sum_j 2g(U_{ij})
\]
of the exterior chambers, and twice the cycle rank of the assembled graph. Here the graph has an edge for each attachment. The contributions are nonnegative. A handlebody taken as the whole piece has its indicated parallel genus. In a symmetric calculation use one orientation of the determinant line at the zero cut for the \textbf{whole} assembly, transported to the amalgamation by \sref{sc:4.3}{\S{}4.3}. A choice of the zero cut can be made away from all exterior prefixes. Its components lie in the cores with their product continuations. This convention works also when there are only ordinary cores but the glued double cover is connected.
  \item Join the summands along a tree by small balls centered at disks of the developed tops, matching hemispheres. This means remove the balls and glue their spheres so the surface disks make the connected sum. The Euler genera add. The type is ordinary when all are ordinary and one-sided if any summand is one-sided. Include the choices for local normals and determinant specified in \sref{sc:5.2}{\S{}5.2}. Allow a final stabilization count making up the target genus, adding two to Euler genus each time.
\end{enumerate}

Thus all required core Euler genera are at most the target. The relative claim gives the stabilization relation too. Construct the stabilization of an entry and recognize it on the higher list. Record identities are generated by the following comparisons, with no increase beyond the target.

\begin{itemize}
  \item Match the summands and the compressed pieces with their labeled exterior data. Compare entries on the $C$ using the relative claim after any one map with the specified boundary action. Use a consistent lift at every incident lower or upper component. In case of permitted order reversal use the oppositely ordered entry in the comparison. For one-sided cores try both determinant actions. On the whole symmetric zero cut take the product of the resulting signs and the permutation signs of \sref{sc:4.3}{\S{}4.3}. In particular it is the action on the \textbf{whole} line that must be correct. On an orientable component it is determined by the orientation action and the genus. The actual maps on the pieces give these data. Conversely maps of the entries respecting the indicated boundary identifications glue to maps of the records by naturality of amalgamation.
  \item The map of an exterior compression body is required only to extend over that body with the given top, bottom and side maps. Any such map works since it carries its product thick surface to its counterpart. For fixed top and sides the bottom classes are determined by \sref{st:1.2}{Lemma~1.2}, relative to their rims. This accounts also for a change of presentation of the maximal bodies. In particular there is no additional action of an arbitrary change of disk system on the inner surface classes.
  \item Use the summing identifications of \sref{sc:5.2}{\S{}5.2}. Permit a stabilization of any core or summand to be transferred to the final count or back. The stabilizing ball can be placed disjointly from all the other spots. It persists through the projections of the attaching disks, and its place on the final connected top can be moved by isotopy. If any such stabilization is present on a one-sided output both global signs are possible. Allow chains of the comparisons, always at the specified total genus including the final count.
\end{itemize}

With the original exterior fixed these rules give a finite graph on the records. All possible prescribed maps used on inner boundaries in this graph are determined by finite matches and the fixed exterior by \sref{st:1.2}{Lemma~1.2}. For variable exterior we describe the full calculation in \sref{sc:5.4}{\S{}5.4}. We first justify the summing and the assertion that no other identifications are needed.

\section{Sums, local sides and the sign at a sphere}\label{sc:5.2}

For ordinary ordered tops match the indicated hemispheres. Each connected top admits motion of finitely many labeled spots to new positions by isotopy. On a one-sided top a spot with one designated side is a point of its connected orientation cover, with the little disk in a chart. It can be moved to either lift of any specified disk, independently of the other spots, by a path missing them. In particular one may reverse both the local normal and the local orientation of this disk by pushing it around a normal-reversing loop. The map of the old capped surface is isotopic to the identity. Once local sides agree, maps of the oriented summing spheres with their equators and hemispheres matched have just one isotopy class, by the circle and disk isotopy theorems. These facts give independence of the sites of a sum and associativity of disk connected sums of pairs. For the local changes we may use the identity outside a neighborhood of the moving spots, the adjacent sphere and the joining tube. For instance two successive joins can move their two attaching disks into one disk of the intermediate top, in which the joining tubes give the usual three-punctured sphere. Reassociation only changes the subdivision of this patch. One may use the opposite order on an ordinary summand in a one-sided sum by changing its local matching to the one-sided part. On a subtree consisting of ordinary summands use compatible orders, which propagate from the first summing site. Try all compatible orders and all finite assignments of factors.

To display a sum as a directed system in the ordinary case, order the summands, puncture the upper body at the lower peak and the lower body at the higher peak, and put the thin summing sphere between them. Use any tree of these joins. The punctures are spherical bottoms in the incident bodies. In a symmetric system two fixed peaks could not be connected directly in this way because both are forced to zero. One general construction is first to put the developed one-sided tops in as fixed \textbf{thins}, with a product toward each from a peak just below and a peak just above. At an ordinary summand use one of its copies as the lower copy. Put all the selected lower peaks below zero in a strict order and the reflected ones above, using product continuations to the exterior. Puncture and connect the lower peaks along a tree as in the ordinary construction, and do the same by reflection. The originally product sides can also be punctured. Choose the copy at an ordinary summand and the spots on lifts of one-sided tops according to the required hemispherical matches. The tree permits these choices by propagation along its edges. Erasing the products after cutting and capping recovers the original summands. Reversing the procedure by amalgamation gives the required connected sum, by \sref{sc:4.1}{\S{}4.1}.

Here are the sign rules on the actual sum, capping all original rims. In the case of a single one-sided summand the first real homology of the connected sum identifies with the sum of the first homologies of the capped summands. In each join to an orientable surface the seam dies on the punctured orientable side, by the oriented fundamental class. Mayer--Vietoris then gives this assertion. The ordinary summands have even first Betti numbers. Reversing the order at a genus-$g$ ordinary summand reverses its orientation and has determinant $(-1)^g$ on this contribution. It is important to distinguish this from the exponent $g+1$ on the graded determinant of a separate orientable cut.

For two one-sided summands the first homology surjects onto the two capped first homologies, with a one-dimensional kernel generated by the oriented seam. Each punctured one-sided component gains one class at its open disk, and the gluing identifies these two up to sign. Move both spots around normal-reversing loops and match the returning maps in a collar of the summing sphere. Their actions after separate capping are isotopic to the identities and the seam reverses. Thus both signs are available rel the exterior when there are at least two one-sided summands. This can be done off the remaining summing disks. We retain the two sign labels with an edge between them in this case.

\subsection*{Checking the sign in a system cut at an essential thin sphere}

We give the details for a single one-sided part. When there are two or more, either sign already works for the marked comparison, and an all-ordinary sum uses just the order. A sign at a sphere cut must be independent of how heights were chosen for the intervening products. Merely identifying the real homology of the final connected sum does not by itself check this.

First choose reference orientations $\theta$ of the graded lines for \textbf{ordered orientable} surfaces with their actual rims capped. Use the sphere birth of \sref{sc:4.3}{\S{}4.3} with increasing normal outward. Obtain the higher genera successively by ascending tubes on one connected component, always taking the increasing normal. This is well defined on every oriented surface, since all oriented models of the two spots and a joining tube of this kind are identified by oriented charts and surface maps. All orientation-preserving maps preserve the resulting orientation of the line. Use products of these choices on disconnected orientable surfaces. Then

\begin{itemize}
  \item every ascending ordinary event carries $\theta$ to $\theta$,
  \item every descending ordinary event carries $\theta$ to $-\theta$.
\end{itemize}

For the first assertion a merge of two spheres is the cancellation with a birth. For other merges make all the self-tubes producing the indicated genera off the two joining disks and commute them past the join. This also proves the rule in the presence of formal caps. For the second assertion use the inverse comparison with the normals reversed on the levels. Reversal multiplies the reference by $(-1)^{\sum(g_i+1)}$. The exponent changes parity at \textbf{each} ordinary elementary event, whether a birth, death, merge, split or genus change, giving the claimed minus.

In a capped ordinary part of a symmetric system select a lift, hence an order, of that part. At its zero cut $F$ use the orientation
\[
  \Theta=(-1)^{d}\theta(F),
  \qquad
  d=\#\{\text{ordinary descending events below zero in this lift}\}.
\]
Use the empty tensor product when appropriate. This is the orientation transported from $\theta$ of its single amalgamated top. Indeed move all the ascents before and all the descents after zero. Interchanges confined to one half preserve the count. Across zero exactly the descents contribute a minus by the local rule. A redundant pair of descending events contributes two. Equivalently one can follow the specified presentation during this reordering. The choices of \sref{sc:4.3}{\S{}4.3} make the result independent of refinement. Changing the selected lift changes $\Theta$ by $(-1)^{g+1}$ for amalgamated genus $g$, as seen on the single top.

Cut at a thin sphere separating the one-sided side $A$ from an ordinary side $B$. Select an ordered lift of $B$. Let $t$ be the height at its copy of the sphere, taken nonzero by a perturbation. Fill the cuts with balls close to those heights so the extra cap events do not meet zero. The old zero front is the disjoint union of the two capped-system zero fronts. With $m$ its given orientation, determine the marking $m_A$ by
\begin{equation}
       m=\operatorname{sgn}(t)\,m_A\otimes\Theta_B.                 \tag{5.1}\label{eq:5.1}
\end{equation}
This equation is for orientations, so cancellation of any known orientation is unambiguous. The ordinary part has even degree.

To check \sref{eq:5.1}{(5.1)}, follow the chosen sphere through zero. In the original system only a product sphere crosses the cut. In the capped calculation one copy of the sphere dies in a cap on one side and the sphere of the other cap is born. The two chosen sphere generators in the comparison have opposite outward normals, hence the composite has sign $-1$ compared to the product identification. The factor $\operatorname{sgn}(t)$ changes at exactly this time. All other crossings of zero away from the caps use separate transports. Changing the selected lift reverses the sign of $t$ as well as changing $\Theta_B$ by $(-1)^{g+1}$. The change required on $m_A$ is exactly $(-1)^g$.

For a further sphere inside an ordered ordinary part, keep the order on both sides. The two caps add one ordinary death and one birth at nearly the sphere height. Thus the product of the two new $\Theta$ orientations differs from the old one by minus precisely for a negative sphere height. This is the same factor as in \sref{eq:5.1}{(5.1)}. Consequently cutting the tree of spheres in any order gives the same formula, rooting at the one-sided factor and using the sphere height in the selected lift of each ordinary child. Independent order changes are covered by the preceding sign check. For example, let two ordered branches $B_1,B_2$ be cut from $A$, and write $\epsilon_i$ for the signs of their incident heights, in their chosen lifts. The resulting expression is $\epsilon_1\epsilon_2 m_A\otimes\Theta_{B_1}\otimes\Theta_{B_2}$, in either order, since both ordinary factors have even degree. When $B_2$ is instead a child of $B_1$, the separate death and birth contribute exactly the second factor $\epsilon_2$ in the preceding calculation. This proves the order assertion by induction over a rooted tree. A genus-zero punctured sphere piece transmits the formula as well. For a ball branch placed wholly below zero in the selected lift, the capped genus-zero piece has one more descent than an empty product, so $\Theta=-1$ on its empty cut. The incident height is negative. The factors cancel, as they must for a deletion. Above zero both factors are positive. A higher genus ball uses stabilization.

For explicit calibration of the marked model in \sref{eq:5.1}{(5.1)} one can use a single one-sided center and attach the ordinary pieces individually to it. Here is a display in which only the summing tubes have to be followed at zero. Keep the central top fixed. In the selected ordinary lift put a lower peak with the original lower body, and a product to a regular copy of the ordinary top at zero, puncturing this product by the upper sphere bottom of negative height. The other side of the regular copy leads through an upper product peak to the original upper body. Puncture the lower body of the center at the incident sphere. Use reflected copies at the other heights. After capping, the punctured ordinary product puts a redundant split and a death below zero, so $\Theta_B=\theta$ on the ordinary top copy. In amalgamation bring that split up to zero, passing the intervening ascents by the spot rule. Its mirror comes down from above. The central interchange joins that ordinary top copy to the central top by one tube. This can also be seen by compressing the neck of the intended sum and retaining the summing sphere. The two original disks on the tops and the annulus through the sphere are precisely the patch of \sref{sc:4.3}{\S{}4.3}. For several summands choose the spots on the central top disjointly.

Thus use \sref{eq:5.1}{(5.1)} and the tube rule to mark this standard model. The construction is natural for ordered matches and disjoint summands. If the local hemispheres are exchanged, the core side at the joining tube changes to the other hemisphere. This reverses the annulus generator and both disk generators in the tube comparison, giving one additional minus. Together with the order change on the ordinary cut this gives $(-1)^g$, in agreement with the direct first-homology calculation. This explains why the record relations using \sref{eq:5.1}{(5.1)} are realized by maps of the assembled marked tops. It also gives a way of computing all the signs by actual patch identifications without selecting symplectic bases. Use this fixed choice of model for a labeled set of summands. Other orders of taking the sphere cuts give its same reading by the tree calculation. When there are several one-sided summands use the general display and the availability of both signs.

\section{Completeness of the records}\label{sc:5.3}

We show that a marked system has a well-defined record component and that its value is unchanged by the comparisons of \sref{ch:3}{Chapter~3}. The input for this argument is the relative claim on the final cores, including recognition at each of the bounded genera. The induction is first on the number of boundary-bearing summands, then in an irreducible piece on the multiset of complexities $2g+b$ of horizontal exterior surfaces, and within either case on the multiset of thick complexities. The Euler genus bound is retained throughout. In applying the smaller comparisons to pieces one may compute their actual genera and use the final stabilization count. A decrease of genus in such a calculation has exactly the effect of transferring a stabilization to the global count.

Use the component of a record of an actual core splitting as given by the relative claim whenever that is the entire problem, with the elementary capped and ball cases included. For a system there take its stabilized amalgamation. Its invariance is the output assertion of \sref{ch:3}{Chapter~3} with the signs of \sref{sc:4.3}{\S{}4.3}. We give two other readings in the presence of particular visible features.

\topic{Essential sphere.} With a visible essential thin sphere cut and cap as in \sref{sc:4.1}{\S{}4.1}. Read the two smaller systems and form the sum of their records. At an ordinary part use the induced order of the indicated lift. At a one-sided part use \sref{eq:5.1}{(5.1)} if the other part is ordinary. With two one-sided parts the global sign is free. These prescriptions are well defined on classes. A comparison in a smaller problem respects the assembly by the actual summing and stabilization rules. In particular an ordinary side comparison can be made with the induced order fixed. An alternative hemisphere match is among the allowed choices.

Two marked essential spheres give the same result by cutting at both. They separate downstairs, and the tree calculation in \sref{sc:5.2}{\S{}5.2} applies. If one becomes inessential after the first capping, the intervening spherical piece contributes just its ball stabilization. A switch or cancellation off the marked sphere agrees with this reading by the smaller comparison. After capping, an ordinary cut can become redundant, precisely the ball check of \sref{sc:4.1}{\S{}4.1}. The same argument applies to an independent interchange at a redundant disk whose ball had sphere punctures, keeping the sphere cuts until the comparison. For the signs, take the sphere heights off zero. A change elsewhere can be placed off those levels. Through a change of heights across zero the cap correction in \sref{eq:5.1}{(5.1)} applies. A pair of central surgeries in a retained component uses the same local comparisons before and after capping.

A product contraction involving the marked sphere has a sphere top. The rest of that chamber is made of balls and sphere products joined into a punctured ball, so after capping it contributes an ordinary genus-zero piece. Contracting only reassociates the tree of joins. Indeed on each side of the marked sphere there was an original boundary, so among the other incident spheres on the contracted side there is one leading to an original boundary. It gives a continuing essential cut. Any remaining sphere branches empty of boundary use the ball rule. With a visible essential sphere these verifications give invariance under every move, including any other erasure, using the smaller summands. In the absence of such a sphere, inessential thin spheres can be erased first by the multiset induction and \sref{sc:4.1}{\S{}4.1}. Their balls cannot contain an essential sphere of the ambient manifold.

\topic{Exterior prefix in an irreducible piece.} Suppose a thick top has a product to a horizontal exterior component $L$ on one side and a nontrivial body $V$ on the other. We are working with no sphere branches. Peel this chamber off. If a bottom of $V$ is itself exterior, keep a short identity product there. Keep a product at any coincident fronts and, at a fixed thin met by both reflected halves, the normal bundle with its section. View the bottoms of $V$ as new exterior surfaces of the remaining pieces. In a symmetric system do this on both mates. The copy starting at the negative exterior can be first, since that is its sole bottom on the incoming side. Its mate can be last. In particular the zero cut with product continuations can be used in the comparison on the remainder.

The chamber is an initial compression at $L$ in the sense of \sref{st:1.2}{Lemma~1.2}. The remaining pieces are irreducible by disk cutting. The multiset of exterior complexities strictly decreases, since an essential separating compression splits an entry into two positive parts and a nonseparating compression lowers it by two. The case of an entire closed-top handlebody has no remaining entry. Compute the smaller readings, reattaching $V$ in their records. Further compression bodies on the new surfaces simply concatenate with $V$, giving the original maximal bodies by relative uniqueness. Any closed handlebody end absorbed in the process is the corresponding terminal part of this compression. The bottom markings are exactly those computed by composition in \sref{st:1.2}{Lemma~1.2}. Hence smaller matches relative to these markings give the same assembled component. A stabilized summand or core is handled by the transfer relation of \sref{sc:5.1}{\S{}5.1}. The determinant line can be evaluated at the zero cut with both copies of the prefix away from that cut. There is no further determinant action of a change of extension on the body.

Two eligible exterior prefixes can be taken together, leaving an identity product at their meeting front if necessary. A switch is always elsewhere because a product side has no disk. Thus it can be made in the remaining system. If it produces a ball, the ball cannot contain the prefix meeting the original exterior. A contraction incident to the frontier either leaves a product continuation or concatenates the next body to the prefix. This is equally obtained by taking the next exterior prefix in the smaller calculation. A purely transmitting product is kept until its neighboring chambers have been put in place. This includes the case in which two prefixes lead to the same identity product or the quotient leaves the section of a normal bundle. Thus this reading agrees with all the immediate reductions. If there is a ball erasure to make first the same statements hold on its capped side.

\topic{If neither reading is present.} Use any immediate reduction and the result already assigned below. The erasure and separate-chamber arguments and \sref{st:4.1}{Lemma~4.1} apply to immediate values. In comparing two such values, a first switch might have created essential spheres. Keeping these through the further interchanges is legitimate by the essential sphere reading. Every chamber to which the disjoint disk argument is initially applied has the required sphere bottoms removed. If the values disagree, or if there is no reduction, first apply only the \textbf{inner} conclusion of \sref{sc:4.5}{\S{}4.5}. Even in the presence of products to a compressible exterior, all chambers are irreducible and the internal bottom surfaces inject on gluing, including the double horizontal boundary of a fixed thin. The original manifold is therefore irreducible. This rules out the reducible case before making any use of the prefix reading. In an irreducible piece a product to an exterior component with a disk on the other side has already received the prefix reading. Thus the full conclusion of \sref{sc:4.5}{\S{}4.5} applies in the remaining case, giving incompressibility of every horizontal exterior component. This leaves precisely a core case, where invariance was built in. This proves the induction. In particular a whole handlebody with its single horizontal boundary has no other terminal possibility than the exterior-parallel model, up to the counted stabilizations.

The readings are preserved by labeled homeomorphisms. For this assertion compare the actual transported choices of sphere cuts and exterior bodies. They give the same labeled capped summands by the relative prime argument and the same maximal compression bodies up to relative isotopy. The homeomorphism restrictions at the remaining cores are among the tests of \sref{sc:5.1}{\S{}5.1}. Changes in the placement of marked circles along the vertical annuli use the product continuations. One can keep a standardized order of heights at every stage, moving the circles monotonically in those collars without turning their coordinates. The effect of a different angular choice is discussed in \sref{sc:5.4}{\S{}5.4}.

Every record is displayed by the systems just constructed. In a sole core use its actual top. Reading these displays by the prefix and sphere rules gives the original records, and the calculation above includes any of the ball stabilizations. By \sref{st:3.2}{Proposition~3.2} a display and its single-peak model have the same value. Isotopies of the top give the same value, including the marked case. Conversely every reduction used to obtain a reading preserves the output up to the indicated homeomorphism, with stabilization transfer. In the sphere and prefix readings this follows by first amalgamating the retained pieces and then making the indicated joins. Thus every input splitting matches a model. One can also see the marking sufficiency from the unmarked coverage and the two orientations included for every one-sided model. For a given input search for a PL map to any model with all the prescribed exterior data. Coverage makes this halt. Two records represent equivalent marked tops if and only if they are in the same component, by invariance and the fact that the record relations are induced by actual maps. This proves the relative classification from the core lists.

\section{Recovering the boundary actions}\label{sc:5.4}

We first work on one irreducible core $C$ with all horizontal surfaces incompressible and without disks and spheres. The following fact permits using the entire boundary description of \sref{st:1.3}{Lemma~1.3}.

\assertion{\sref{st:5.2}{Lemma~5.2}.\label{st:5.2}} A twist on a properly embedded incompressible annulus $J$ with both rims in the interiors of the horizontal surfaces has a realization with the same boundary action preserving the given splitting. It respects the ordinary order or acts with positive sign on the capped one-sided top. The realization can depend on the splitting.

\pf Descend from the splitting by the reductions of \sref{ch:3}{Chapter~3} with no strands to a terminal system, setting aside the ball stabilizations. By \sref{sc:4.5}{\S{}4.5} all the resulting thins are incompressible. For a fixed thin its horizontal double is incompressible, which suffices. Indeed a loop on its quotient trivial in $C$ lifts closed on the double and is trivial there by injection. Each ordinary thick has no weak pair, and either disks of both signs or the product description. Each fixed thick has no geometric disk.

Make the thin levels meet $J$ only in circles essential there. The levels have boundary disjoint from the annulus rims. Use innermost disks, incompressibility and irreducibility to remove trivial circles. Equivalently use the normal bundles at invariant thins and their sections. The pieces of $J$ between the thin levels are annuli. Their lifts in a nontrivial cover occur in pairs since the cover character vanishes on a rim of $J$.

In a chamber use the whole disjoint collection of these annular pieces. If at every regular position of an ordinary top there is a circle essential in that top but trivial in a testing annulus, take an innermost such patch as in \sref{st:4.2}{Lemma~4.2}. The one-parameter argument with disks of opposite signs gives a weak pair, a contradiction. In a product the top is incompressible. At a fixed peak the patch would give a geometric disk directly. Thus one can choose a position without such circles. A top-trivial circle must also be trivial in the annulus by its injection. Remove the remaining trivial circles by innermost disk replacement. For example a disk innermost on the annulus and the corresponding surface disk bound a ball, which can be used to move the disk to a copy of the annulus disk. The retained part of the connected top is outside the ball, by its boundary or by the nontrivial group image from an incident incompressible closed bottom. In the closed case a chamber without such a bottom and without exterior would be a closed component. A closed fixed quotient top cannot occur in the sphere. The same disk check applies for the thins. This argument for annuli uses only the visible case of the disk argument. Compare the methods for annuli and generalized splittings in Scharlemann and Schultens~\cite[Lemma 2.11]{SS}.

All intersections can now be made parallel core circles, with the level collars product in a small normal neighborhood of $J$. Twist there by turning the circle coordinate once across the normal interval, preserving each level. On a fixed quotient surface the intersection circles are two-sided. The two consistent normals to the intersection within the ambient manifold are provided by the annulus normal and the transverse direction in the annulus. In particular the annulus normal pushed into the surface gives a transverse field along the circle. The induced twists on the quotient surface have positive homology determinant. At paired levels the order and orientations are preserved. Hence the map respects the whole marking on the zero cut. Amalgamation and stabilizations in balls away from the annulus give the required realization. If necessary transport the splitting back by the chosen isotopy of its interior or by the rel-boundary comparison of \sref{sc:4.1}{\S{}4.1}.\qend

Apply \sref{st:1.3}{Lemma~1.3} to the underlying core with its horizontal and annular pattern. Branch on all finite matches, including the two possible determinant classes in each twisted window where both occur. Each remaining base action is generated by twists on two-sided circles by \sref{sc:1.4}{\S{}1.4}. Their vertical annuli in the interval bundles are actual annuli in $C$ with essential cores, by injection in the horizontal surfaces. If the auxiliary drilled construction was used, take the trimmed bundles in the original manifold after filling. The horizontal surfaces in use are in the original regions. Thus \sref{st:5.2}{Lemma~5.2} applies to every generator, including the two generators of a whole torus product. There is no need to make the different annuli disjoint simultaneously, since one may compose the realizations.

For the disjoint annular powers use the lattice of \sref{st:1.1}{Lemma~1.1} on the \textbf{undrilled} core. The relevant essential curves lie on the horizontal surfaces or can be moved just inside them. Thus they have nontrivial image in the core and no disk generator occurs. A difference between nonparallel classes in the lattice generators comes from an actual incompressible annulus by the same theorem of McCullough~\cite[Theorem 1]{Mc}. Its rim curves can be positioned at the two specified representatives. Differences between parallel copies can be realized by the annulus between them on the boundary pushed into the manifold. Its core too is nontrivial. Take its two ends on the prescribed sides of the seams. This accounts for the kernel of adding powers on parallel copies, including distinct marked parallel seams. A twist at a curve already trivial in the interior of a horizontal region is trivial there. All these realizations satisfy \sref{st:5.2}{Lemma~5.2}.

For clarity concerning the prescribed rim positions, a change of two distributions of a fixed total twist across an annular collar is realized by a path rotating their common circle through an integral number of turns. The same construction works with the intermediate splitting rim marked setwise. An isotopy of the boundary preserving that rim extends across a product collar of the pair, since at each depth one can use the corresponding stage of the isotopy on the boundary. It can preserve the top throughout. Thus one can put the displayed twist just inside a horizontal surface, then realize the prescribed annular representative with the same total. The prescribed circle maps themselves can be installed by the same collar procedure. A discrepancy involving a punctured surface map must first pass its own relative boundary test. Only the rim rotations and total powers in the actual intervening annuli are used here.

For each remaining finite reference find one homeomorphism of the underlying pieces with that boundary action and compare the transported splitting with the target, rel boundary by the relative claim. Include the finite determinant and order tests. If successful, \textbf{every} allowed product of the remaining variable actions works, by using the realizations for the target splitting. Conversely undo such actions on the target. This gives necessity of the finite reference test. An interior self-map with trivial boundary action but nontrivial effect on a splitting is accounted for by the relative comparison. We have used no larger splitting problem in this step.

Finally take models for the original two inputs under their own fixed exterior markings, using \sref{sc:5.3}{\S{}5.3}. For all finite component matches compare their records, allowing the fixed-boundary relations on either side. Use the just computed boundary descriptions on their core entries, with all the signs of the glued zero cut. On the exterior bodies keep exactly the ordinary extension conditions with these bottom actions. There is no further restriction in these bodies by \sref{sc:5.1}{\S{}5.1}. In detail a match with some exterior action transports a record, with its actual sum cuts and maximal bodies, to a record in the target. Relative uniqueness of the capped pieces and compression bodies puts these choices in the target description. Its entry there must be in the required fixed-boundary component by \sref{sc:5.3}{\S{}5.3}. In particular there is no need to generate words of arbitrary length in boundary actions. For each record on the source choose an entry of its finite component, and do the same on the target. Test one direct match of the displayed data between these two choices, taking the union over choices. Any preceding or following equivalence in a fixed-boundary component contributes the identity on the original boundary. Conversely such a match of the displayed data gives an actual map by assembly and the fixed-boundary relations. Thus the answer is a finite union of the required descriptions with undecorated compression bodies, rigid maps, integer variables and interval-bundle actions.

When realizing the new regions in the configurations of \sref{ch:2}{Chapter~2}, split the ambient spheres at the summing spheres too. A filled unsutured boundary sphere can first be separated off by a parallel interior sphere. Its original side and labels were recorded and its sphere mapping class has no further freedom. Each capped factor is now in its own ambient sphere with the applicable old exterior pieces still attached. This works even for a factor filled by a whole interval bundle. All the new bundle actions and the new plain pieces are realized on their indicated sides. This completes the proof of \sref{st:5.1}{Proposition~5.1} conditional on the relative claim.

\chapter{Ambient manifolds and incompressible cuts}\label{ch:6}

In the relative splitting problem an individual horizontal surface is incompressible, but the whole boundary need not be. We put the region inside a manifold with incompressible torus boundary, keeping the old boundary as part of the data. This makes it possible to measure progress by the blocks of the ambient manifold. The second task is to list the systems of incompressible surfaces which may occur as thin levels. A \textbf{covering list} contains an actual representative of every class. It can contain repetitions. At this stage we can also remove the repetitions. For splittings themselves, removing repetitions will require the arguments of \sref{ch:12}{Chapters 12} and \sref{ch:16}{16}.

\section{Finding the ambient manifold}\label{sc:6.1}

Let $C$ be a core as in the claim, with horizontal surfaces $L$ and sutures $Q$, after the elementary disk and sphere cases of \sref{sc:5.1}{\S{}5.1} have been removed. Every component of $\partial C$ has positive genus by additivity of Euler characteristic. Each complementary component $Z$ of $C$ in the sphere has connected boundary. In fact each boundary component separates the sphere with the connected $C$ on one side, so the whole opposite side belongs to a single complementary component. It is irreducible by the ball argument. If the genus of $\partial Z$ is $h$, then
\[
 H_1(Z;\mathbb Z)=\mathbb Z^h.
\]
Use Mayer--Vietoris for the two sides of $\partial Z$ to obtain freeness, and Alexander duality and Euler characteristic for the rank.

Take a basis $e_1,\ldots,e_h$. Drill from the interior of $Z$ a link with separate components in the classes
\[
 e_1,\ldots,e_h,\qquad e_1+\cdots+e_h.
\]
Use two components when $h=1$. This is effective by joining representing integral simplicial cycles by paths and using general position for circles in dimension three. Denote the result by $Z_0$.

\assertion{\sref{st:6.1}{Lemma~6.1}.\label{st:6.1}} The drilled manifold $Z_0$ is irreducible and has incompressible boundary.

\pf A sphere bounds a ball in $Z$, and no whole link component can lie in that ball, by its nonzero homology class. Thus the sphere bounds a ball after drilling too. A disk compressing the old boundary would give a disk in $Z$ missing the whole link. If the disk is nonseparating its intersection homomorphism on first homology is nonzero, impossible since it misses representatives of a basis. A separating disk cuts $Z$ into two manifolds with connected positive-genus boundaries. The two capped parts of the original boundary have positive genus by essentiality of the rim on that boundary. Thus the direct sum decomposition of first homology given by gluing along the disk has two nonzero summands. Each $e_i$ has to lie in one of them, with some in each since they span. Their sum has nonzero components in both by linear independence. It cannot have a connected representative off the disk. This is the reason for the last component of the link. For instance the two basis curves can be put in the two separate solid tori of a genus-two handlebody cut along a separating meridian disk. The additional curve rules out that disk.

The new boundary components are tori. A compressible torus boundary of an irreducible orientable manifold forces the whole manifold to be a solid torus, by compressing to a sphere and putting back the handle. Here there are several boundary components.\qend

Reattach the drilled complements to $C$ along $L$ \textbf{only}, leaving an open gap across each annulus of $Q$. Round corners. This gives a connected compact $X\subset S^3$. The copies of $L$ are fixed two-sided cuts $F$. They inject on the $C$ side by hypothesis and in the old boundaries of the drilled complements since the annuli have essential ends on all incident surfaces. On the other side now use \sref{st:6.1}{Lemma~6.1}. The normal form for a gluing of groups along injections gives injection of the $F$ in $X$. Alternatively reduce a disk for an essential loop by an innermost-circle argument. For irreducibility intersect a sphere with the gluing surfaces. Innermost circles bound disks on those surfaces by injection. Surgery at such a disk chosen innermost on the gluing surfaces gives spheres with fewer intersections, all bounding balls by induction. Rejoining the balls gives a ball, including in the nested case by the argument of \sref{st:4.2}{Lemma~4.2}. Thus $X$ is irreducible. Its exterior consists of the drilled tori and a torus for each suture, formed by its two facing annuli. There are at least two tori. Hence the whole exterior is incompressible. The desired $C$ is a region cut out at $F$. Every self-map rel its boundary extends to $X$ by the identity.

\section{Larger input class and induction order}\label{sc:6.2}

Use an irreducible ambient submanifold $X$ of the sphere with nonempty torus boundary, or a ball. Give disjoint prescribed two-sided incompressible cuts $F$, and a chosen component $C$ after cutting, possibly $X$ itself. Its horizontal boundary consists of copies of cuts, annular parts of original tori, and possibly entire tori. On a torus between consecutive cut rims there can be a string of sutures separated by horizontal annuli. A whole torus can have a cyclic list of sutures or none. All the rims on a given torus are prescribed parallel curves. The non-elementary cases use essential slopes and injective horizontal components without spheres and disks. A suture has a single rim of the ordinary output. It may have several ordered occurrences of levels of a system. Retain the orientations, all labels, and the one-sided lifting and determinant data of \sref{ch:3}{Chapters 3}--\sref{ch:4}{4}. The problem is relative to the \textbf{entire boundary of the chosen region}.

We use the following conventions when passing to a smaller problem.

\begin{itemize}
  \item At the initial embedding each participating portion of a new torus carries one suture. A splitting between incompressible fronts in a cut cell in \sref{ch:7}{Chapter~7} also has a suture continuing from one copy of each rim to the other. Further incompressible cuts can be taken. At a fixed thin take the horizontal double, retaining the normal bundle. The remaining chamber patterns are of the same form.
  \item A horizontal annulus parallel into an ambient torus can be taken toward the exterior. Inside that parallelism the ambient piece is a longitudinal solid torus. On the retained side the annulus can now be treated as a horizontal annular sector, concatenating the two neighboring strings. A parallel torus cuts off a torus product or gives a new closed exterior boundary. These operations use actual boundary identifications, including the marked copies of an annulus. For a torus product itself a region between parallel tori is a torus product with these copies as exterior and those old cuts removed. Deal with all such collars at the outset. On a solid torus a meridian disk cut leads to balls. A boundary-parallel disk spot can be kept fixed as in \sref{sc:6.3}{\S{}6.3}. A splitting region with an incompressible disk end is the relative ball of \sref{sc:5.1}{\S{}5.1}.
  \item On shortening a string containing at least three rims by two, retain its two exterior ends and at least one rim. A cyclic pattern has its own rule, including the possible odd size in the symmetric case. The operation on the ambient induction will keep the same $X$ and distinguished torus. The filling picture used to describe a move does not require running the splitting algorithm in a filled ambient manifold.
\end{itemize}

Here is an integer weight for $X$. Give a ball weight $-2$, a solid torus $-1$ and a torus product $0$. Otherwise use the sum over JSJ blocks. A hyperbolic block has weight one. For a Seifert block use
\[
                  r+l-2
\]
with $r$ boundary tori and $l$ exceptional fibers. The JSJ graph is a tree because every torus separates the sphere. The hypotheses on the blocks and the effective JSJ and type calculations are the usual ones for irreducible manifolds with incompressible torus boundary, as in \sref{sc:2.4}{\S{}2.4}, using~\cite[\S{}2, in particular Theorem 2.22]{Bar} and~\cite[Theorem 1.7.6]{AFW}.

For clarity, a Seifert block here has orientable planar base. A reversing base loop gives a Klein bottle, impossible in the sphere. Kill the fiber and the images of all boundary groups. The resulting closed-base orbifold group must be trivial, since this quotient map extends over the whole sphere by killing the complementary groups. To see the presentation, delete exceptional fiber neighborhoods and use a section over the resulting punctured base. After killing the regular fiber, the meridian relation at a cone of order $m$ is exactly $c^m=1$ for the corresponding boundary generator $c$. The genuine boundary generators are killed entirely. This uses the separate complementary sides of the block tori. Abelianization excludes positive base genus and two cone points with a common factor in their orders. With three or more cone points the group surjects onto the triangle group of any three of them by killing the remaining generators. Nontriviality follows by products of reflections in the sides of a spherical, Euclidean or hyperbolic triangle with the indicated angles. Thus $l\le2$. For a nonproduct block with incompressible boundary the base orbifold has
\[
             -\chi_{\rm orb}=r+l-2-\sum_{i=1}^l 1/m_i>0,
\]
where $m_i$ are the cone orders. In particular the weight is positive. The disk with two order-two points is excluded. We refer to each cone point and each boundary other than the distinguished one as a site of the planar base.

The induction will have the following decreases.

\begin{enumerate}
  \item In a hyperbolic block next to a distinguished end $T$, the construction of \sref{ch:8}{Chapter~8} has ball cells and cells consisting of one attached subtree plus a collar, or just a torus product at a free end. The hyperbolic block itself has disappeared in each such cell.
  \item A Seifert block incident with $T$ has $r+l-1$ sites. An annular test over a base arc splitting off one site, or two disjoint such tests at different sites, gives regions with strictly fewer sites. A region over a disk retaining any proper subset of the sites has the same decrease. With at least two sites the new weight of this block is their number minus one. The old fiber mismatches at any retained nonproduct neighbors are unchanged. With one site use a solid torus for a cone, a torus product at a free end or the attached subtree with its collar. With no sites use a regular solid torus. Thus after removing product collars the actual ambient weight decreases.
  \item In a torus product cut on a spanning annulus or two parallel spanning annuli. This gives solid tori. In a solid torus use a meridian disk, giving a ball.
\end{enumerate}

Only after this weight comes the number of sutures when shortening a boundary pattern. The fixed cuts, genus bounds and boundary data of a \textbf{smaller ambient cell} are allowed to change. The multiset and position inductions in the comparisons of actual systems are inner arguments. In particular \sref{sc:6.1}{\S{}6.1} is used just once for a new call to the relative splitting claim. We will not surround a smaller cell by a new drilled exterior.

\section{A covering list for incompressible sheets}\label{sc:6.3}

\assertion{\sref{st:6.2}{Lemma~6.2}.\label{st:6.2}} In the ambient manifolds of \sref{sc:6.2}{\S{}6.2} there is an effective finite covering list, up to orientation-preserving homeomorphism rel boundary, for disjoint systems of two-sided incompressible surfaces of prescribed bounded topology and specified exterior rim curves. Bound the number of components as well. Spheres are omitted. Components, sides and rims can have labels. One may also keep an old system of cuts fixed pointwise, with further sheets in the remaining cut regions.

We first prove the assertion \textbf{without} old cuts. We give details because a finite set of slopes alone need not be a list of surfaces. The normal-surface argument for hyperbolic blocks in \sref{sc:6.4}{\S{}6.4} concerns this simpler incompressible problem. It does not assert that only finitely many bridge positions of a splitting are needed.

An inessential rim on a torus or sphere gives a disk sheet by injection. Such disks are boundary parallel and have the nestings specified by their rims. A disk with fixed rim in an irreducible manifold is unique up to isotopy rel its boundary. One can set aside the disk collars and restore them after the other sheets. Each ball cut off has just disk sheets. On the retained side it replaces the prescribed boundary disk by a parallel disk, on which the marking can still be fixed literally. Any boundary-fixed map can be made the identity on a sufficiently thin such collar. A cycle of disk positions is not an additional freedom to move a marked spot on the new boundary.

A solid torus with meridional disk cuts gives balls. In their presence there is no other essential rim slope. Otherwise the only nondisk sheets possible there are annuli, by injection into the infinite cyclic group. They are parallel to boundary annuli. Intersect a meridian disk with the sheets, putting its boundary in minimum position. Remove circles, then take an outermost arc. A return on a sheet inessential on that sheet would give a boundary bigon, while a spanning arc gives an annular parallelism by cutting to a disk and using a ball. Repeat in the remaining solid torus. List the side and nesting choices. There is no closed incompressible positive-genus surface. In a torus product use the interval-bundle classification, as in~\cite[\S{}3, in particular Proposition 3.1 and Corollary 3.2]{Wal}. There are parallel tori, boundary-parallel annuli and spanning annuli of a common slope when present. The spanning annuli may be made vertical together up to maps fixed on the ends, allowing twists in torus collars. Equivalently use the circle fibration in the rim direction and the finite list of disjoint arcs in its annular base up to homeomorphisms fixed at the boundary.

In the other ambient manifolds first take off boundary-parallel annuli and tori. Parallelisms on their exterior sides are longitudinal solid tori or torus products. Their cuts have the elementary descriptions just given. There are finitely many nesting and placement choices with the given rim data. On the retained side keep the prescribed boundary positions and the parallel copies in collars. Similarly a torus isotopic to a JSJ wall can be put on that wall with the remaining copies beside it. Other disjoint sheets then do not cross that wall.

For the remaining system use minimum intersection with the JSJ tori. Existence of a minimum suffices for coverage. Trivial intersection circles are removed by incompressibility and irreducibility. The pieces inject since they are obtained by cutting the original surfaces at essential loops. A boundary compression into a torus must give a parallel annulus. To see this, take the boundary arc of the disk in the complementary annulus between successive rims. A return to one end is parallel into it, so there is a compression or an inessential surface arc of the disk. An arc spanning the two sides of a sole rim is excluded by the consistent side of a disk at an orientable sheet. For an arc spanning between two different rims, a neighborhood of the two rims and the arc on the sheet has a third frontier curve. This curve bounds the surrounding disk made from two parallel copies of the boundary disk and the intervening part of the boundary annulus. It compresses the sheet unless the sheet is an annulus. In the latter case cutting and using irreducibility gives an annular parallelism. The same argument applies to a sheet on its own by using its own successive rims. An innermost parallelism returning to a JSJ torus can be removed, since sheets trapped in it are annuli parallel there. This contradicts minimality. Parallelisms to the actual exterior were removed already.

Thus we may list incompressible and boundary-incompressible pieces. The negative Euler characteristic pieces have bounded total topology by additivity, since none of the others has positive Euler characteristic. On hyperbolic blocks the remaining pieces have negative Euler characteristic, by atoroidality and absence of essential annuli. Use \sref{sc:6.4}{\S{}6.4} there.

\section{A normal list on a hyperbolic block}\label{sc:6.4}

Here is a way to construct the hyperbolic part of the list independently of the large-collar argument for splittings. For background on bounded slopes see~\cite[\S{}\S{}4--5]{BJR}. We will use their \textbf{closed} normal-surface correspondence for inflations and give the check for adding a boundary torus to a proper surface.

Take an ideal triangulation with a strict angle structure. It exists by~\cite[Theorem 1.1]{HRS}. Indeed the map from first homology of the torus boundary to that of the block is onto over $\mathbb F_2$ by Mayer--Vietoris in the sphere, so the map to relative first homology is zero. Enumerate finite ideal triangulations with rational positive solutions to the angle equations and homeomorphisms of their truncations to the block. Strict feasibility of these linear equations permits rational solutions. A closed normal surface in the ideal triangulation has no positive Euler characteristic, and at zero it consists of vertex links. In the angle-area sum the triangles have zero area and every quadrilateral has positive area, and the total is $-2\pi\chi$.

Use the compact inflation construction of~\cite[\S{}4, Theorem 4.3]{JR}. The frontier of a sufficiently small regular neighborhood of the boundary is then normal. For each torus call its component of this frontier the \emph{boundary link}. See~\cite[\S{}2]{BJR} for the normal boundary convention. By~\cite[Theorem 3.5 and Corollary 3.6]{BJR} closed normal surfaces correspond bijectively with topology preserved and the vertex links correspond to the boundary links. Thus in the compact triangulation all closed normal surfaces of nonnegative Euler characteristic are unions of boundary links. The triangulation has normal boundary and is boundary-efficient. By~\cite[Propositions 4.3 and 4.5]{BJR} it is zero-efficient and annular-efficient, with one vertex on each torus. In particular all normal disks are vertex links and all incompressible normal annuli are thin edge links.

We recall the normal surface conventions~\cite[\S{}3.3]{Mat},~\cite[\S{}\S{}5--6]{Algo} and~\cite[\S{}2]{BJR}. A normal triangle cuts off a vertex of an abstract tetrahedron. A normal quadrilateral separates one pair of opposite edges. Counts of the seven disk types satisfy the matching equations at the faces and at most one quadrilateral type is allowed per tetrahedron. Parallel placement and the forced order of matching face arcs recover the surface. Sums in a common choice of quadrilateral types are taken by regular exchange, reconnecting crossing arcs in faces without an arc returning to the same edge. Both weight, the number of intersections with the edges, and Euler characteristic are additive. For the latter count polygons, edges and vertices of the induced cell structure, with the actual incidence multiplicities.

Normalize the whole remaining incompressible, boundary-incompressible system and take a normal representative of least weight, at this step allowing motion on the boundary. Here the hypotheses of~\cite[Theorem 5.6]{Algo} hold, since the block is irreducible and boundary irreducible and no disk or sphere is present in the system. The usual normalization proof minimizes intersections with the edges and then removes interior face circles. A return in a face allows weight reduction. A nondisk piece in a tetrahedron admits compression there, which can be replaced by an isotopy across a ball by incompressibility and irreducibility. A disk meeting an edge twice admits a return move across that edge, with the boundary version using boundary incompressibility. These operations are applied to the union of the surfaces, choosing innermost disks and outermost returns. No disk, annulus, sphere or torus is a component. Take any decomposition of its coordinates into compatible fundamental normal surfaces, computable by the Hilbert basis of the matching cone with the quadrilateral choices. Every summand has only essential boundary circles. A trivial normal circle on a one-vertex torus is the vertex link. Indeed in the punctured torus the normal representatives are reduced paths on the graph dual to its ideal triangles. A trivial circle on the filled torus must surround the puncture, since an unpunctured disk gives an outermost return in a triangle. Its reduced peripheral path is the vertex link. Such a summand of the boundary coordinates splits off as a disjoint vertex link also in the sum, impossible here. In particular a vertex-linking disk cannot be a summand.

There are no embedded closed nonorientable surfaces in a sphere submanifold. A Möbius band summand with essential rim is impossible in the hyperbolic block. The square of its core would be a primitive peripheral element. An element whose square is nontrivial parabolic fixes the same ideal point and belongs to its cusp group, where no primitive element is divisible by two. An annulus summand with essential rim is incompressible by injection of the torus. It is a thin edge-linking annulus about a boundary edge. The boundary circles of a thin link about an interior edge would be confined to small vertex neighborhoods and would be trivial on the boundary. By~\cite[Lemma 5.1]{BJR}, adding this annulus leaves an annular component, produces a vertex-linking component, or gives a surface isotopic to the former one. The first two cannot occur here, and the third contradicts minimum weight. For a system use the very same lemma with the whole remaining sum. Thus no proper summand of nonnegative Euler characteristic is needed.

Suppose now a boundary-linking torus occurs, so the surface is $G+T$ in normal coordinates. Put $T$ in a very thin boundary collar, by normal isotopy. It meets $G$ just in the parallel circles from the collars of the rims on that boundary. If there are none, the sum has a torus component. Otherwise use the following collar calculation. Describe the regular exchange at each intersection in coordinates
\[
     S^1_y\times S^1_x\times[0,\epsilon].
\]
The rim direction is $y$. The collars of the rims have distinct constant $x$ and the parallel torus has constant third coordinate. These coordinates need only straighten the collar picture of the intersection. In forming the normal sum the two circles of continuations at a crossing are exchanged by one of the two smoothings in the transverse $(x,z)$ plane. The choice is continuous along each intersection circle by the regular switch rule for compatible normal disks. One can use the indicated thin position in taking the sum. On a face incident with a boundary edge the arc of the thin torus cuts off a collar of that edge, crossing just the ends of the normal arcs that run to it. Inside the adjacent tetrahedra these crossings continue along the collars of the boundary arcs. Away from the boundary contacts the normal pieces miss the thin torus.

For a local check in an abstract tetrahedron the thin cuts at boundary vertices can miss $G$. At an edge with no incident boundary face in this tetrahedron the thin quadrilateral separates that boundary edge from its opposite. By compatibility the disks of $G$ hitting the boundary edge can only be triangles at its endpoints. Their cuts with the thin quadrilateral are spanning arcs between the two incident faces. At a boundary face the thin triangle is parallel to the face, and each touching normal disk meets it in one arc joining the two sides at which its boundary arc ends. Disjoint boundary simplices can use disjoint thin neighborhoods. These cases exhaust the normal-boundary intersection, since incident boundary edges not in a common boundary face would force a return on the face joining them.

At each of the two ends of an intersection arc, reconnect by the nonreturning resolution in that face. In the edge case the leg from the exterior turns toward the endpoint linked by the triangle of $G$, at both ends of the arc. For a face $ABC$ and a boundary arc cutting off $A$, a triangle of $G$ at $A$ gives a turn toward $A$ at both ends. A quadrilateral of $G$ gives a turn away from $A$ at both ends. Indeed in the adjacent face $ABD$ the leg from $AB$ must continue to the same other edge as its original normal arc, which is $AD$ in the triangle case and $BD$ in the quadrilateral case. The alternative smoothing would leave a return to that other edge. Use $ACD$ at the second end. Thus both ends give a single smoothing across the arc. Each touching disk meets the thin pieces at most once in this tetrahedron. Even with two opposite boundary edges the triangles permitted by compatibility hit only one. Consequently the local exchanges glue disks along single arcs in succession, with no cyclic gluing. They have the usual normal coordinates, by the regular switch rule for compatible disks, or by following the layers in order at the boundary edge or the three corners of the boundary face. Since the nonreturning choice is the same seen from the next tetrahedron, the smoothing is continuous all around each rim. Thus the switched circles are precisely those of this collar picture.

At each position the leg coming from the actual exterior turns in one of two directions along $T$. If both directions occur, two cyclically adjacent exterior legs turn toward each other somewhere. They join into a boundary-parallel annulus component, impossible. If the direction is uniform, all legs continue to the neighboring inner legs in cyclic order with one step of displacement. Sliding the exterior circles by that step through parallel circles and interpolating through the collar straightens the result to $G$. This is an isotopy allowing boundary motion, and contradicts minimum weight. This argument never needs a boundary-linking torus to be disjoint from a \textbf{proper} summand.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/collar.pdf}
  \caption{Sections normal to the common circle direction. The left and right margins of each strip are identified. In the first picture the two central outside legs join to give an annulus. In the second each goes on to the next inside leg.}\label{fig:collar}
\end{figure}

Only negative Euler characteristic summands remain. The bound on $-\chi$ bounds the sum of their coefficients. Enumerate these finite possibilities with the actual component and rim labels, discarding failures of the required tests. In particular we have both a finite slope list at every incident torus and a finite covering list of systems when boundary motion is allowed. This argument only uses ordinary incompressible surfaces and gives no weight estimate for arbitrary splitting positions.

\section{Seifert blocks and the gluing of the lists}\label{sc:6.5}

Use the classification of incompressible boundary-incompressible surfaces in a Seifert manifold, for instance~\cite[Proposition 1.11]{Hat}. Use it for a disjoint system. The proof by putting the system in minimum position at the fibered cutting annuli and at the solid tori about the exceptional fibers applies to the union. The pieces in a nonproduct block can be made vertical or horizontal. A horizontal component meets every fiber so the two types cannot coexist. A horizontal component has degree $d$ given by
\[
         -\chi=d(-\chi_{\rm orb}).
\]
It has negative Euler characteristic, and the sum of all the degrees is bounded. A torus or annulus in the retained system is vertical.

At any torus carrying horizontal ends, the absolute determinant of each rim with the primitive fiber direction is at most the sum of the degrees. With a vertical end this determinant is zero. A vertical annulus cannot continue as a vertical annulus at the other side of a JSJ wall because the fiber slopes there differ. Its ends thus terminate at prescribed exterior curves or continue into the negative Euler characteristic pieces. This bounds the number of vertical annuli. Vertical tori are whole components, also bounded. At a Seifert-to-Seifert wall the two bounded determinants with independent fiber slopes leave just finitely many integral vectors, by solving a nonsingular pair of linear equations. At all other walls use the finite lists from \sref{sc:6.4}{\S{}6.4}. This gives all the bounds on numbers and slopes needed for gluing.

For vertical systems enumerate the drawings of disjoint arcs and circles in the planar base with cone points and boundaries labeled. Cut at them, listing the surface components, cyclic orders, incidence and label placements. These data give finitely many drawings up to base homeomorphisms fixing the boundary and the cone points. Such homeomorphisms can be lifted, using a fixed circle coordinate after deleting cone disks, with boundary maps the identity. They can be made the identity on the cone disks before lifting. Use the required directional and component choices.

For horizontal systems take out neighborhoods of the exceptional fibers. The remaining bundle is a circle product over a planar surface. The multisection is given by a map of this base to the unordered configurations of $d$ distinct points on a circle, using total degree $d$. The space retracts to the evenly spaced configurations by interpolating the consecutive angular gaps, keeping the product of the $d$ unit complex coordinates fixed. For instance choose increasing real lifts cyclically, interpolate their gaps to equal ones and keep their sum fixed. Choosing the next cyclic start changes the sum by one full period and gives the same unordered interpolation. The product coordinate identifies the retract with a circle. On each base boundary its degree is the sum of the oriented fiber coordinates of the multisection ends, orienting them by projection to that base boundary. These data are prescribed by the slopes, including at the deleted cone disks where the caps are meridian disks. The planar base has its first homology generated by its oriented boundaries with just the sum relation. Thus one computes a representing map to the circle when the sum is zero, pulls back the evenly spaced configurations, and checks all rim, degree and component data. A homotopy of configuration maps is an isotopy of multisections with boundary motion allowed. At the cones take the prescribed meridian disks, unique in their solid tori with the boundary positions chosen. Collar adjustment extends the boundary motions at these caps. This proves finite coverage with labels by assigning labels afterwards in all ways.

For the passage to \textbf{fixed rim positions}, include all cyclic matches on the individual tori. A self-map of a torus isotopic to the identity that respects the individual matched parallel essential curves can be corrected to the identity by an isotopy preserving each of those curves setwise. It has positive direction on each curve. First straighten on the curves. In the annuli between them the twist powers add to zero. Rotate the circles through full turns in succession to remove the individual discrepancies. This works also for one curve. The adjusting isotopy extends preserving the sheet collars. Consequently each piece match obtained by free-boundary isotopy, or by the base maps fixed on the boundary used above, has a rel-boundary representative after the specified finite rim placements are included. A loop used in this correction can produce a nontrivial torus collar homeomorphism. The assertion is about rel-boundary homeomorphisms.

Use the actual torus gluings of $X$ and draw a common family of standard parallel curves for the two sides of each occupied wall. The same adjustment of positions on the walls permits the piece matches to glue literally. Include the placements of parallel tori and annuli set aside earlier. This finishes the unmarked covering list. In all enumerations discard wrong topology or labels, and test the incompressibility of the resulting sheets. One can first require irreducible complementary regions, since an interior ball bounded by a sphere cannot contain a closed incompressible component. Use the clean disk tests at the two horizontal sides. Injection in the glued manifold follows by the ordinary normal form theorem.

\section{Keeping the old cuts pointwise}\label{sc:6.6}

Here is the boundary-action calculation for a cut region $B$. Distinguish its horizontal copies of the old cuts. Prescribe the maps on the vertical annuli of original boundary between their rims and on any original whole tori. All old cuts are labeled, with their sides fixed as required. Disk caps are handled as in \sref{sc:6.3}{\S{}6.3}. Then there are only finitely many effective choices of maps on the horizontal surfaces \textbf{modulo products of annulus twists with both ends in those horizontal surfaces}. The annuli used for this statement are actual incompressible annuli of $B$.

Indeed use \sref{st:1.3}{Lemma~1.3} for the underlying pieces with this pattern. First impose any whole torus maps. A product of closed tori then transmits a prescription at one end to the other. The other variable torus powers are shears with prescribed totals, handled by the integer calculation. After these tests any unconstrained bundle actions with nonannular horizontal base are supported on the remaining horizontal surfaces. Separate the finite determinant signs. The remaining base maps are products of annulus twists by \sref{sc:1.4}{\S{}1.4}. In applying this observation to a difference of two realizations with the same finite data, take all vertical annulus maps literally fixed. Remove the variable actions just described. What remains on the horizontal surfaces is a product of twists at frontiers and rims, relative to their rims. The possible rotations when making a vertical map exact just contribute to these rim powers. For instance a loop of maps of a vertical annulus rotates its two ends with equal windings. Its effect on the horizontal surfaces is the pair of opposite peripheral powers. A total twist prescribed in a vertical annulus can first be moved into an adjacent horizontal collar to find a reference.

Now test the difference powers on the horizontal surfaces \textbf{alone}, putting the identity on the prescribed rest. \sref{st:1.1}{Lemma~1.1} yields generators by pairs on actual annuli, with differences at parallel circles supplied by their parallel annuli. A disk generator at an essential horizontal curve is excluded by injection. The same reasoning works for annular horizontals. This avoids using a twist moving a prescribed original torus merely because it occurs in a generating set for the larger unmarked problem. It proves the finite alternatives. Every step uses boundary actions and needs no generators of the subgroup invisible on the boundary.

Every such product of annulus twists has a realization preserving any given \textbf{further} incompressible sheets in $B$. These sheets either have rims on the prescribed exterior or are closed. Their rims are therefore off the twist rims. Clear the trivial intersection circles with one twist annulus by the innermost disk and ball argument, using incompressibility on both surfaces. All remaining circles are essential in the annulus and can be made parallel cores. Make the twist in a product collar and transport back. It preserves the sheets with their labels and sides. Repeat for each generator, using the same original sheet system.

For each unmarked model containing the old and new cuts as labeled parts of the union, take the region $B'$ corresponding to the chosen $B$. For every successful finite boundary alternative for $B'\to B$ take an actual map and transport the new sheets. Any other map with the same finite data differs on the boundary by the products just described. Compose with an inverse realized preserving the new sheets on the target. Restore literal equality of the two boundary maps by the relative collar isotopies, preserving the new rim positions. This gives an equivalence of the new sheets by a map rel $\partial B$. When using several cut regions the argument works independently on them. The final comparison maps glue by the identity on the old cuts, even though the reference maps used to produce lists separately need not glue. This proves \sref{st:6.2}{Lemma~6.2}.\qend

\section{Recognition and extra decorations}\label{sc:6.7}

To compare two systems cut along all the new sheets. Try the finite label and incidence matches. Put a product across each matched sheet with the indicated identifications at its two copies. A single map on that sheet is required. The prescribed maps on the rest are the actual markings. This is the independent incompressible case of \sref{st:2.1}{Proposition~2.1}, since every such variable surface injects on both sides. In particular it gives an exact comparison even with the old cut copies pointwise fixed and with arbitrary coincidences of component types. An equivalence in a finite list supplies an actual map by positive search.

For a one-sided thin keep the horizontal double and the normal bundle between its two local sheets, with the vertical annuli and center rims labeled. To test matches with the section present, require the twisted bundle rule of \sref{ch:2}{Chapter~2}. We explain why in the list construction the standard section of any such designated bundle suffices under maps rel boundary.

First recognize the underlying marked bundle by comparing to the model with the prescribed horizontal and annular boundary pattern. The horizontal cover and number of rims determine the possible base type, and a model can be built by the orientation double cover. Its horizontal boundary injects. In a fixed such model over a nonorientable base of negative Euler characteristic, a map of the marked boundary extending to the bundle induces a horizontal class commuting with the deck map up to isotopy. Indeed inclusion identifies the horizontal surface group with the index-two orientation subgroup of the base group. Conjugation by the other coset gives the deck outer automorphism. Preservation of this subgroup gives the asserted commutation, by the surface homotopy theorem on the punctured surface. Use the equivariant surface construction of \sref{sc:2.2}{\S{}2.2} to match this punctured action by a bundle map. The remaining boundary action is a product of peripheral powers in the collars of the vertical annuli. Its total power at each such annulus must vanish. A nontrivial power would by McCullough's theorem~\cite[Theorem 1]{Mc} require a disk or an annulus joining two different core classes. These project to nontrivial distinct boundary classes in the base, no two freely homotopic even after reversal, as seen using a hyperbolic metric with geodesic boundary. Redistribute the zero totals by rotations of the intervening rims. This adjustment can preserve the middle circles setwise and extend over the collar of the section. Consequently every allowable boundary action can be realized preserving the standard section. For a Möbius band the bundle is a solid torus with a rim meeting a meridian twice. Matrices preserving both slopes have just the two simultaneous signs, realized by bundle maps. The same rim adjustment works. An ordinary product with a marked middle level has the corresponding product assertion, by the homotopy of its two end actions through the product and the same rim calculation. For a disk product use the ball directly.

There is an elementary qualification for an \textbf{annulus} product. The two vertical rim classes are parallel in the solid torus, so vanishing is required only for the combined shear. Write the product as $S^1\times Q$ for a square $Q$, with the section over the segment joining the midpoints of two opposite sides. Its prescribed rim circles and the corner circles are fibers. On the boundary first isotope a given pattern map to preserve the circle fibration, keeping all these labeled circles in their prescribed positions. On each intervening annulus straighten its end maps, realize its integer turn by rotations of the fibers and use the annulus isotopy theorem rel the ends. The resulting base map of $\partial Q$ extends over $Q$ carrying the segment to the segment, by extension on the two disks. Its family of fiber maps along $\partial Q$ lies in one component of the homeomorphism group of the circle. Its winding is zero, since a meridian maps to a meridian with no longitude term. Thus this family extends over $Q$, by retraction of that component to rotations or reflected rotations. This gives the required extension preserving the section. Undo the initial isotopy in a boundary collar, preserving the two section rims and their collars. In particular a pair of opposite nonzero annular powers has not been discarded.

Two choices of bundle structure with the required type have an isomorphism taking the one section to the other. Correct its boundary action by the preceding paragraph on the target. This gives coverage by the standard section rel boundary. Include the two determinant choices where needed and impose the requested sign in an actual comparison. A map used in the comparison near a one-sided surface can be straightened on a normal interval neighborhood by the collar theorem, so this use of bundle maps suffices.

Finally suppose a region between the listed cuts is to have a splitting from an \textbf{already smaller} ambient problem. Use its relative lists up to the stated genus in constructing the models. For comparison with the neighboring pieces, use \sref{st:5.1}{Proposition~5.1} on this region. The horizontal surfaces inject into the region, so \sref{sc:5.4}{\S{}5.4} needs just the available relative solver there. The returned maps can be imposed by the independent incompressible calculation of \sref{ch:2}{Chapter~2}. An identity-boundary map in the smaller region extends by the identity over the other regions. No new call of \sref{sc:6.1}{\S{}6.1} is made. For an input which is to be transported to a finite list, the initial identification with a listed cut region may use arbitrary allowed boundary data. After taking one such map, run the smaller relative test on the listed region. It is also possible to use positive search among the covering models whenever only one transport is needed.

The proof of this chapter gives covering and comparison of the stated arrangements. Equivariance when a \textbf{test} used to make the cuts moves will need additional arguments. In particular the placement of cuts in the list has not been assumed unique up to isotopy.

\chapter{Local comparisons by smaller splitting problems}\label{ch:7}

There may be infinitely many ways to make the first compression. To get a finite graph we need to compare all their effects by finitely many relations. The strategy is to surround a sheet by the compression bodies visible in a small cell. A first move there extends to the original surface. We carry out the rest of the local reduction inside the small region, replace its endpoint by a listed model and verify that the comparison stays strictly below the original global complexity once the first move has been made. We describe the local construction now, before explaining how a position with bounded data is found. Throughout the chapter use the relative splitting claim only on \textbf{smaller} ambient manifolds, in the order of \sref{sc:6.2}{\S{}6.2}.

\section{The statement used in the graphs}\label{sc:7.1}

Consider a given thick level, ordinary or fixed. Some smaller cells have been specified, each a manifold of \sref{sc:6.2}{\S{}6.2}. A cell may already be cut by prescribed incompressible sheets, including pieces of the thin levels. The pieces of the thick level in the cut cells will be called sheets here. Use $H$ for the global ordinary top, $N$ for a fixed quotient top. We assume the following.

\begin{itemize}
  \item The cell types and the topology and exterior patterns of the sheets are bounded by effective finite lists. In particular all boundary curves are prescribed on the actual cell boundaries, up to the indicated placements. There is a bound on the number of sheets. All other parts of the marked system needed in a comparison have corresponding finite descriptions. Any claimed match of descriptions must respect all the surrounding data. In making lists we can always use cell maps rel boundary and rel old cuts. The extension by the identity of any such map used here is allowed in the global comparison.
  \item An ordinary disk in a cell has boundary essential on its sheet and interior off all sheets. We work up to the boundary classes with sides specified. At an ordinary peak the signs are the signs in the ambient chamber. At a fixed peak ordinary disks are \textbf{geometric} disks, with simple boundary on the sheet itself, and have no global sign. At a two-sided sheet of such a peak we can temporarily distinguish its two local sides. At a one-sided sheet the disk is in the cut-open body with simple projection of its boundary. The disks represented here are actual disks of the corresponding global top. Disjointness comparisons made in a cell give the comparisons of \sref{st:4.1}{Lemma~4.1}.
  \item The sheets are obtained as subsurfaces of the top, trimming collars. They inject into the top punctured at the auxiliary strands, when used. In particular an active nondisk sheet has no rim capped by an unmarked disk of the complementary surface. The occasions for this assumption will be cutting at proper arcs away from the punctures, and cutting at essential circles after pruning trivial disks as in \sref{ch:14}{Chapter~14}. A whole closed top contained in a cell is allowed if it has nontrivial fundamental group image there. Otherwise all sheets reach the cell boundary. No sheet in a disjoint closed ball system is being retained.
  \item The comparison of ordinary disks uses only the weak pairs in the cells at this level, or individual geometric disks at a fixed level. They have values from the systems after these first global changes. The conditional assertion is that these values are invariant under further reductions and allowed transports below the original global multiset. In making the actual finite relations we need only a terminating search for \textbf{one} representative value at each specified smaller system. The later graphs give this search first, without assuming uniqueness of its answers.
\end{itemize}

In the case of a closed top the group hypothesis is useful for a simple reason. In the applications a chamber at an obstruction has a nonempty bottom, and a closed top has only closed bottoms. A closed ordinary top missing $K$ has no strands at all in its chamber by the two body descriptions. The inclusion of the top surjects on the group of either body, hence its image in the ambient drilled manifold contains that of an incident incompressible positive-genus bottom. The top cannot lie in a ball there. The same argument works without strands. A whole closed one-sided top is impossible. We will use just these conclusions, with the conditions on the thins checked in the corresponding applications.

We use a name for a position to mean a vertex representing its actual marked output, with equality of names imposed by edges of the comparison graph. The finite constructions below are subject to all the indicated topology and marking checks. One can identify repetitions by marked comparison. The term \textbf{jump} at an ordinary position with both signs means the increment from a negative disk to a positive disk. One may regard increments as elements of the free abelian group on components, with a vertex standing for the basis element of its component. Opposite traversal changes the sign and like signs contribute zero. This convention will also be used with a single integer coordinate of the group. A jump is represented by one vertex, even though the collection of increments is written additively. If there is an opposite edge we require it to equal the value at every such edge. If there is none, the jump may be a new name at this position. At a fixed position use one reading, equal to the value at every geometric disk if any exist. We need the latter name also when no disk exists.

\assertion{\sref{st:7.1}{Proposition~7.1}.\label{st:7.1}} Under these hypotheses finite models and finite relations suffice to give these jumps and readings for ordinary cell compressions. There are covering lists of the positions with both signs and no opposite pair, and of the empty-disk positions. No test deciding absence of all projected geometric disks at an arbitrary one-sided surface is required. More precisely, suppose actual lower readings are available as specified above. There is a finite set of marked models and relations, computable from the smaller lists and one-witness searches, with the following property. If the lower readings are invariant as assumed, all actual negative-to-positive pairs in a given ordinary position give the same jump in the graph. At a fixed position every actual geometric disk gives the same reading. On the no-pair and empty-disk models, respectively, a vertex supplies the missing value. These choices respect the required matches. The assertions extend to the indicated strand bridges under the band hypotheses of \sref{sc:7.6}{\S{}7.6}. The new relations only equate actual equivalent outputs.

A bound on the data of a position includes the untouched parts of the system and the identifications on the cells. It can also refer to a bounded portion of a calculation used with a separate comparison for the other cases. A finite relation for an active sheet alone, ignoring a second varying sheet elsewhere in the system, would not prove this proposition for marked positions.

\section{Locating the sheets which can need comparisons}\label{sc:7.2}

Let $D$ denote the full collection of ordinary compression disks at these sheets, before adding bridges. Two disjoint ordinary boundary curves on different sheets, or on the same sheet with the indicated sides, can be used with disjoint disks. Remove intersection circles by innermost surgery. This also works for a simplex of boundary data. The complement of the sheets in the cut cell is irreducible. Indeed in the ambient cell any sphere bounds a ball, which cannot contain an entire sheet reaching the exterior or an injective closed old cut of positive genus. Use the image hypothesis for the whole closed top case. Thus a given boundary class and side in the cut region determine a disk class. For a projected disk use the cut-open side with its lifted boundary. At any two-sided sheet the disks of one sign are connected by disjointness, by the surgery in \sref{st:4.2}{Lemma~4.2}. The disks from different sheets consequently contribute a join to the disjointness calculation.

At an ordinary peak use the directed increments of \sref{st:4.2}{Lemma~4.2}, distinguishing two different values by an indicator if necessary. When $D$ has both signs but no opposite pair, just one sheet has disks and it has both signs. When two actual pair values differ, there is a loop with nonzero integral by the same-sign paths. If there are two nonempty sheet factors with one connected, every loop in their join has integral zero. Indeed a path of length two between vertices in the connected factor via an outside vertex can be replaced by a path inside the factor, using triangles at that vertex. Edges in the remaining factors can be coned to any vertex of the connected factor. Loops within the connected factor can be coned to a vertex of the other one. With three nonempty factors use two as the connected factor. A disconnected single factor has exactly the two sign components. Thus the only possibilities for disagreement are

\begin{enumerate}
  \item just one sheet with disks and a disagreement of ordinary pair values on it,
  \item two sheets, each with disks of both signs but with no opposite pair on that sheet.
\end{enumerate}

In the second case at most two values occur, according to which sheet supplies the positive disk. For each choice move the two disks along same-sign paths on their respective sheets, with the other disk fixed. Every step is an equality by a triangle. It suffices to compare one pair of each kind for each marked model. Such a comparison remains a valid relation if the model in fact has extra pairs.

At a fixed peak a single disjointness edge identifies the two disk values. Thus if two sheets have disks all values agree. With just one two-sided sheet having disks, a disagreement requires both signs and no disjoint opposite pair. Compare one disk on each side. With a single one-sided sheet having disks the possible disagreement is on that sheet. Any other sheets have empty geometric disk collections. We must list those sheets even if their horizontal doubles have compressions.

In these arguments a peripheral compression of a nondisk sheet gives a cone. Its boundary can be kept disjoint from the other ordinary curves, one simplex at a time. This rules out the empty or two-sign no-pair case on that sheet and makes the integral around every loop zero, or identifies all geometric readings. An innermost contractible nondisk rim on the cell boundary supplies precisely such a compression. Move the capping disk off any intervening disk sheets by using their ball collars. Old cuts are treated by the same disk convention or by innermost surgery. The same cone applies if a disk appears at a rim on a compression front below. This will exclude meridional disk fronts when they would be used for an expansion.

\section{Exposing incompressible fronts}\label{sc:7.3}

Take the maximal relative compression bodies on \textbf{all horizontal copies} of the sheets, in the regions left after removing their small normal bundles. At a one-sided sheet $P$ use its entire horizontal orientation cover. These are ordinary maximal compressions, by \sref{st:1.2}{Lemma~1.2}. Disks for that cover are not required to project simply. Include every sheet in this construction at a fixed peak. At an ordinary peak a sheet with no disks just needs its product collar.

For each $P$ the normal bundle and its incident bodies give a region $Y_P$ with a splitting at $P$. This is an ordered ordinary splitting using both horizontal copies, or a one-sided splitting using the single double. Actual rim annuli continue between the compression fronts through the vertical boundary of the bundle. Keep disjoint interiors for these regions. The fronts inject on the remaining side by maximality. Every ordinary disk under consideration for $P$ is represented in $Y_P$. Indeed in the cut region put it off the new fronts by innermost surgery and irreducibility, with the boundary fixed. In the one-sided case it is the original geometric disks we are representing this way. A disk with the required projection in $Y_P$ is equally available in the cut region.

The useful alternatives are as follows.

\begin{itemize}
  \item an ordinary sheet without disks, with both signs but no opposite pair, or with differing values for actual opposite pairs on that sheet,
  \item a two-sided sheet at a fixed peak without disks or with both signs but no opposite pair,
  \item a one-sided sheet without geometric disks or with differing geometric readings.
\end{itemize}

The fronts inject \textbf{inside} $Y_P$ too, and $Y_P$ is irreducible. Apply \sref{st:4.2}{Lemma~4.2} to this one chamber with no strands. For a two-sided diskless sheet use the product description. The local pairs or geometric disks carry the given values, with the triangle or disjointness rule. These rules and their transports hold for the testing argument inside $Y_P$, since the test isotopies are fixed off that region and the disk readings are read back on the original sheet. At a fixed peak this proof uses only the absence or discrepancy of \textbf{geometric} disks. In particular geometrical incompressibility was not used as a substitute for injection of the orientation cover.

When these alternatives hold for all sheets, the new fronts inject after gluing the cell by the normal form theorem. Keep also the old cuts. At a disk front of an active proper sheet a disk pushed along its vertical collar would give the peripheral compression in \sref{sc:7.2}{\S{}7.2}. Such a disk front is therefore unnecessary at a genuine obstruction. Inactive disk sheets are left in place using \sref{sc:6.3}{\S{}6.3}. All other fronts used for expansion have nontrivial rims in the cell, since each is an incompressible nondisk. In particular this applies when the cell is a solid torus. The case of a disk and suture giving an entire ball is the elementary product case and need not be expanded.

These observations give finite covering lists in the cases requiring comparisons. Use \sref{sc:6.3}{\S{}6.3}--\sref{sc:6.7}{6.7} on the fronts, the inactive incompressible sheets and the fixed cuts. Insert the ordinary and one-sided splittings on the $Y_P$ from the smaller relative solvers. There are bounds on these data from the original sheet topologies by elementary compression. We can test the assembled data for the actual incidences, the indicated bodies and relative front conditions. Include the cases of a normal bundle with its section. Label any lifts and determinant data used in the problem. The list may contain extra models. For example we do not need to test whether a listed splitting actually has no pair. The models have to be genuine \textbf{positions}, with actual disks at any change which is used. The two-surface comparison in \sref{sc:7.2}{\S{}7.2} and the two-sided case at a fixed level need only ordinary disk tests on the two sides. An empty ordinary two-sided graph is simply a collection of incompressible sheets and uses \sref{st:6.2}{Lemma~6.2}.

\section{Expansions on one sheet}\label{sc:7.4}

We describe the finite relations for the remaining cases. At an ordinary level use one sheet $P$ with disks of both signs, no other disks and the incompressible front conditions just established. Include a name for that marked model. At a fixed level use a name for each of the models with the front conditions, even if it actually has geometric disks. For each two-sided sheet at the fixed level relate the name to the lower readings of one disk on each side having a disk. A whole sign is handled by this one choice. At a one-sided sheet use the following construction, just as at the single ordinary sheet. Names are identified on matching models under the indicated maps. Maximal relative compression gives the intrinsic fronts for the matches, and \sref{sc:6.7}{\S{}6.7} gives the necessary decorated comparison.

Write $Y=Y_P$. The local calculation in $Y$ has \textbf{no strands}. In the ordinary case put $\bar P=P$, $p=g(P)$. In the one-sided case put $\bar P$ equal to its orientation cover and $p=g(\bar P)=a(P)-1$. Use the analogous notation upstairs for local systems, with the ordinary case read on just one copy. Require the following in enumerating the local systems.

\begin{enumerate}
  \item the prescribed exterior of $Y$, ordinary or reflected as appropriate, and a stabilized output equivalent to $P$ rel boundary at its Euler genus,
  \item incompressible thin surfaces, including the horizontal doubles of fixed thins, with sphere branches and interior product erasures absent,
  \item for each actual lifted thick $R$,
\begin{equation}
                 2g(R)+b(R)<2p+b(\bar P).                         \tag{7.1}\label{eq:7.1}
\end{equation}
\end{enumerate}

For the first condition use the smaller solver on $Y$ itself, retaining the sign when prescribed. The stabilization and local-to-global sign conventions are those of \sref{sc:4.3}{\S{}4.3}. A formal thick added to express the normal bundle of a fixed thin is not needed for \sref{eq:7.1}{(7.1)}. In fact all genuine thins and exterior continuations satisfy the strict bound too. In a body the sum of the bottom genera is at most the top genus and all their rims continue to the top.

Here is an effective bound on the size of the lists. Use the connected graph of chambers upstairs and count a fixed thin as one edge before adding an artificial product. If $m$ is the number of exterior components in this calculation and $p'$ is the actual ordinary amalgamated genus, we have $p'\le p$. With $g_v$ the thick genera and $g_e$ the thin genera, put
\[
 d_v=2g_v-\sum_{e\ {\rm incident\ at}\ v} g_e .
\]
Each $d_v$ is nonnegative by the separate body inequalities on the two sides. Also
\[
         \sum_v d_v=2(p'-\beta_1)\le 2p,\qquad \beta_1\le p .
\]
At most $m+2p$ vertices meet the exterior or have a positive charge. Every other vertex has degree at least three. In fact at a leaf or a source or sink of degree two all the rims would be absent and equality on the empty side forces genus zero, giving forbidden sphere edges. At a degree-two vertex with one edge on each side and no exterior the equal genera and matching rims give products in both directions. A contraction would be possible. This counts fixed vertices too since a product on one side there has its reflected product. For a connected graph the sum of degrees minus twice the number of vertices is $2\beta_1-2$. Thus $2m+6p+1$ is a sufficient vertex bound, including a single vertex, and $2m+7p+1$ an edge bound. In detail, when there is an edge every exceptional vertex contributes at least $-1$ to the degree sum after subtraction of two, and every other vertex contributes at least $1$. Thus the number of other vertices is at most $m+2p+2\beta_1-2$. Each genus is bounded by $p$ by the front estimate of \sref{sc:3.3}{\S{}3.3} and each rim count by $b(\bar P)$. No disk level can have a rim bounding an actual disk in $Y$, by the nontriviality of the retained suture cores. Closed sphere thins were removed. This proves the required topology bounds.

All the ordinary thins and the doubles at fixed thins inject in the original cell. Indeed $Y$ and its complement are glued along the incompressible fronts. Thus $Y$ injects by the normal form theorem, and the thin surfaces inject in $Y$. This is essential for the induction. The entire calculation uses these surfaces as additional old cuts in the same smaller ambient cell. It does not require a new weight estimate for a manifold obtained by drilling around $Y$. Use \sref{st:6.2}{Lemma~6.2} with the exterior of $Y$ fixed and use the smaller relative lists in all the resulting chambers. A chamber at a chosen lifted order is an ordinary chamber in the quotient or a one-sided chamber with its normal-bundle data. Put the systems in all allowed orders and check the covers. Test the stabilized amalgamations by the smaller relative solver. Arbitrary representatives rel the chamber boundaries suffice since their maps extend by the identity. We impose no test that these listed local systems are terminal. The hypotheses of the comparison, the specified gluing and \sref{eq:7.1}{(7.1)} are finite checks.

\topic{Expansion.} For each candidate continue its levels through the rest of the original top by products. More precisely trim the cell collars first so that the smaller region is away from the strands and the portions of $P$ touching the cell boundary continue to the new vertical annuli. In the ordinary case write $U$ for the closure of $H\setminus P$ after this trimming. Put $U\times I$ beside $Y$, matching the annuli along the rims of $P$. All the strand crossings are in this continuing product and are vertical. The body stages remaining at the lower and upper ends are available by cutting the original bodies on the ordinary disks defining the maximal bodies. These co-cores give actual top disks by the assumed injection and are off the strands, so \sref{st:3.1}{Lemma~3.1} applies. Absorbed ball branches give ordinary minimum or maximum conventions. In the one-sided case make the same construction upstairs using $\bar P$ in the orientation cover of $N$, and the inverse image of the complement as $U$. The continuing product may therefore descend to a twisted one. The exterior compression body downstairs is cut at the ordinary disks of the \textbf{horizontal double} to obtain the residual bodies. For this cutting their boundaries need not project simply on $N$. They are actual disk boundaries on its lifted top. The associated mirrored cuts can be used to define the two outer body stages, each in its own half. We do not interchange an arbitrary such disk with its mirror.

Glue using the actual negative and positive copies of these bodies and of the local systems. One can build the reflected cover afresh. A rel-boundary map of $Y$ matching the local outputs sends the chosen lift of its exterior body to the corresponding lift and hence matches all its incident bottom occurrences. It glues to the identity on the signed residual copies in this construction. The cover on forgetting the grading is forced by the prescribed rims. This check avoids imposing arbitrary independent names for the two lifts of each boundary component in advance. The actual glued cover, chamber incidences, bodies and directed order can also be tested on every proposed expansion.

The expanded output after the appropriate stabilization is equivalent to the original one. Reorder the local handles first, keeping the continuing products. A rel-boundary identification on $Y$ extends by the identity, and each local stabilization is an ordinary stabilization of the global top. For a one-sided replacement a map of $P$ rel rims has the same determinant on capped and uncapped first homology. Extending by the identity on the complement gives that same determinant on the entire surface by the exact sequence for gluing along the rims. Alternatively one can use the graded line at the actual glued zero cut and the local rules of \sref{sc:4.3}{\S{}4.3}. When a local stabilization gives the two signs, the global stabilization does also.

Here is a more explicit check of the gluing condition in the reflected case. Take a reference orientation of the local line and choose the corresponding global orientation by the following fixed rule. In the quotient zero section of the enlarged region write $Z$ for the local zero cut, including all the continuations to the local sutures, and $U_0$ for the unchanged outside part, with the original exterior rims capped. The latter is allowed to be nonorientable. Along the common circles $J$ use their actual order and directions. With the notation of \sref{sc:4.3}{\S{}4.3} the line of the whole capped cut is identified with
\[
 \Delta(Z)\ \otimes\ \Delta_0(U_0)\
     \otimes\ \bigotimes_{j\in J}\Delta_0(D_j^2)^{-1}.
\]
Indeed first glue along the circles and then substitute the formula for capping $Z$ along these same circles. The circle factors cancel. Use one fixed graded order, making the same permutations in both comparisons. The outside factors are fixed. Thus one may start with the prescribed global orientation and select the corresponding orientation on $Z$, or use the reference and compare the two possible signs. The distinction between separate caps and a glued exterior introduces no free sign.

For this formula at later regular zero cuts the residual body stages are kept strictly below and above zero. Every change of $Z$ through zero uses a patch in its interior. Choose cellular bases first outside that patch, including the seams, then on the patch. The comparison of \sref{sc:4.3}{\S{}4.3} on the two relative patch complexes is exactly the same before and after the addition of $U_0$. Both complexes have even Euler characteristic, so passing them through the outside factors gives no permutation sign. Birth and cancellation have the same property. This proves commutation of the line identifications along the actual local descent and the expanded one. For a change of model take the lift sending the exterior body on the chosen side to the corresponding body. Its map on the lifted horizontal bottoms is the lift specified there by this choice and the identity on their projections. On the adjoining lifted suture strips it agrees with the same identity by continuation. No independent lift change at one seam is being used. These verifications concern the orientation of the whole line and the two possible lifts of the \textbf{same} local map.

Use a candidate only with a genuine global expansion strictly below the old global multiset. For each such expansion join the marked name to \textbf{one} resulting lower value, found by the stipulated descending search. We next verify why this finite procedure reaches all the values which have to be identified.

\section{Why every required first move is included}\label{sc:7.5}

Start with any opposite pair of ordinary compressions on $P$, or any geometric compression on a one-sided $P$. Represent it in $Y$ by \sref{sc:7.3}{\S{}7.3}. Perform the corresponding switch locally and continue by the ordinary or symmetric reductions with no strands until terminal. After the first move \sref{eq:7.1}{(7.1)} holds. A separating essential compression divides the complexity into positive parts and a nonseparating compression lowers it by two. Subsequent switches and erasures maintain the bound. By \sref{sc:4.5}{\S{}4.5} the terminal thins meet the required incompressibility condition, since the exterior fronts inject. The local output is the prescribed $P$ up to the counted stabilizations and sign transport. Thus the terminal system is represented on the list.

We need the comparison between that expansion and the original first move \textbf{below the old global maximum at this chamber}. Use upstairs notation throughout the check. Write $H_0$ for the old global top there. At a regular local front, including any collection of simultaneous local peaks, let $l$ be the number of local components, of genera $g_i$. Take the whole front, including all the continuations of unaffected components and of the exterior data. Then
\[
              \sum_i g_i\le p
\]
by \sref{sc:3.3}{\S{}3.3}. All the rims of $\bar P$ continue, and the unchanged outside part $U$ keeps every original exterior rim and puncture once. If there are $c$ extended components, Euler characteristic gives their sum of genera as
\begin{equation}
          g(H_0)-p+\sum_i g_i-(l-c).                              \tag{7.2}\label{eq:7.2}
\end{equation}
Indeed one has replaced the connected $\bar P$ by $l$ surfaces with the same total boundary and kept $U$ unchanged. Every component of $U$ meets a rim of $\bar P$, since $H_0$ is connected. For a closed $\bar P$ the outside part is empty. Thus $c\le l$. To obtain \sref{eq:7.2}{(7.2)} directly, the change from the old top to the extended front adds
\[
  2(l-1)-2\left(\sum_i g_i-p\right)
\]
to Euler characteristic. The number of exterior rims stays constant, and the number of connected components changes from one to $c$. Substitution of the formula for Euler characteristic gives \sref{eq:7.2}{(7.2)}.

If $l>c$ the total extended complexity is strictly smaller than the old one. If $l=c$, each extended component contains just one local component. Two positive extended complexities already force each strictly below the old one. The only zero complexities are unpunctured spheres. No such component can be made by attaching $U$ to a local sheet with rims. Such a local sheet is a nondisk, and an unmarked disk in $U$ would cap an essential rim of $\bar P$ on the old punctured surface. All the unmarked parts being glued thus have nonpositive Euler characteristic. So if only one positive entry remains it contains the local surface with all the rims, or is the only nonspherical local level in the closed case. The strict bound on that local component, valid also on incident thin and exterior copies, now gives strictness in \sref{eq:7.2}{(7.2)} for this entry. Zero entries themselves are harmless. Equivalently one may erase the ball branches before making the count. The possible expansion is therefore strict even with independent products repeated. The outside parts of the original system have not changed. For a paired ordinary peak use the calculation separately at its two mates.

Here is the ordering check for the entire local descent.

\begin{itemize}
  \item A schedule for the local vertices takes at each active time one or more incomparable vertices. Read the ascending and descending stages there, with product continuations on the other components of the regular front. The two residual stages are ascending at the very beginning and descending at the end, so they need no additional active peak. Through the attached $U$ several local peaks can make one connected simultaneous peak. The full front used in \sref{eq:7.2}{(7.2)} applies at this time.
  \item Separate a tied time into two times by passing the descents of the first group before the ascents of the second. In the tied picture those events use distinct local components. Their supports miss one another even after gluing the continuing product. Use adjacent interchanges of an ascent followed by a descent, which are downward switches or the redundant and product rules of \sref{sc:4.1}{\S{}4.1}. The common tied peak was already strictly lower than the old peak. Consequently all these comparisons can use the induction at smaller multisets. Any two compatible orders are related by such ties and separations. With symmetry interpolate the heights antisymmetrically. At a tie at zero reorder the independent blocks with their partners. A central interchange of reflected events uses disjoint supports from separate lifted components, so the projection of the indicated disk is simple. A stationary fixed block may remain at zero during the separation.
  \item Give a local switching peak its own time, with its reflected time when appropriate, except for other peaks forced to be at zero. Choose the desired last ascent and first descent at that time. The continuation through $U$ gives those very events at the full top. They still give essential operations when used on nondisk pieces joined along rims to the indicated outside parts. This follows from injection after gluing at essential rims on the punctured surfaces. A redundant event in the formal comparisons uses \sref{sc:4.1}{\S{}4.1}. After a switch read the newly independent components together first, then separate their times as above. At the first switch the expansion is precisely the prescribed global change. The extra first and last stages just belong to its two old bodies.
  \item For a local product contraction put the two ends of its edge at consecutive times. This can be done by first ordering the contracted graph, since the product side has only that bottom. The two adjoining blocks then just concatenate ascents or concatenate descents. In reflection use the two contractions or the central string of products of \sref{sc:4.1}{\S{}4.1}, leaving the section at zero when needed. Copies on other components cut at the same time merely subdivide products. A ball of a deleted sphere branch lies wholly inside $Y$, has no attaching rims and is disjoint from $U$. It gives the same global ball deletion and stabilization.
\end{itemize}

Here is the detail when several local fixed peaks must remain at zero. In the full front the pieces may be connected through $U$. Write $D,d$ for the ascent and reflected descent to be switched, and $A,a$ for all stationary ascents and their reflected descents. Order the ascents with $D$ last, so the central part of the word is $A,D,d,a$. After the central switch it is $A,d,D,a$. To recover the expansion with the stationary blocks at the central level, move $d$ to the left of $A$ and $D$ to the right of $a$. This gives $d,A,a,D$ by paired switches. Their supports are disjoint because the stationary events are in different local components. A redundant switch is interpreted by \sref{sc:4.1}{\S{}4.1}. Before the first local reduction there was just the given connected $P$, and in every later use the tied front already satisfies the strict estimate. Thus the additional interchanges do not require a comparison at the original bound.

This compares every stage of the expansion after the first move using only smaller global systems. The placement of the terminal local system can be changed by the rel-boundary maps in \sref{sc:7.4}{\S{}7.4}. At that stage one need not preserve the original $P$ as an extra embedded surface. It has been replaced and the relative map is the identity on the entire attaching boundary. The lower invariance assumption now proves that the initial value equals one of the values assigned to the name. This establishes the ordinary-compression part of \sref{st:7.1}{Proposition~7.1}, with the following convention on evaluation.

At any given occurrence with both signs search for an actual opposite pair and in parallel for a match to a one-sheet model with its name. The latter suffices when no pair exists. If there are different pair readings the two-sheet or one-sheet construction identifies them. In a one-sheet model with actual pairs the expansion argument applies to \textbf{all} of them. At a fixed occurrence search for a geometric disk or a match to a model. If none exists the empty case on the models is guaranteed. If there is a disk at a model use the prescribed two-sided choices and the expansions to identify its value with the name. Matching two eligible models for the same occurrence identifies the two names by the marked front comparison. For these searches a positive match suffices and all the no-pair and empty cases requiring such a match are covered. This is why a list with extra models is permissible.

\section{Removing interval disks from the local comparison}\label{sc:7.6}

The same argument has to allow certain disks meeting the boundary of a cell. Cutting at such a disk is the inverse of adding a band near a known interval on the boundary. We specify the data needed to use this observation. On the abstract cell boundaries allow a finite collection of intervals between successive intersection points. An interval disk has one surface arc and one such interval, and interior off the system. The intervals are disjoint except for shared endpoints or coincident copies, with orders of germs recorded. Disks can be used together when disjoint off these intervals with the permitted parallel germs. Include only disks for which the ambient interpretation, disjointness and triangle rules hold. Use the finite bound also for boundary surgery at one disk and at two adjacent disks, with these orders retained. These are elementary modifications of the exterior curves in narrow boundary strips. The ordinary global disks at a restored position are still read by the rules above. In \sref{ch:10}{Chapter~10} there will be an additional interpretation at certain \textbf{boundary} intervals. Its ambient compatibility has to be proved separately.

Denote the position in the cells by $F$ in this paragraph. Write $D(F)$ for its ordinary compression collection, $F_d$ for the result of boundary cutting at an interval disk $d$, and $F_{de}$ for cutting at two compatible ones.

\begin{enumerate}
  \item Disks of one sign are connected under disjointness in an ordinary problem even with the interval disks included. For two interval disks separate the intervals by parallel copies and put the surface arcs in general position. Do this in the abstract cells before making endpoint identifications. Remove circles of intersection. An outermost subdisk on the second disk can be taken off its interval since the interval is a single subarc of its boundary. Use it to surger the first disk, retaining the piece with the original interval. Push slightly apart and continue with fewer intersections. Along a shared interval the two close copies can return to that interval in their order at the ends. The disjoint interiors of the strips preserve the same order along its length. At a solitary shared endpoint use disjoint end germs. The surgery gives consecutive disks disjoint off the stated intervals. Between different cells use their independent representatives.
  \item If there is an ordinary compression of the sign of an interval disk $d$, one of that sign is disjoint from $d$. Do the same surgeries on an ordinary disk using subdisks of $d$ off its interval. At each stage at least one resulting compression is essential. This also joins an ordinary disk to the same-sign interval choices in part 1.
  \item The ordinary disks available disjointly from $d$, or from $d,e$, are read on $F_d$ or $F_{de}$. Indeed perform the boundary surgery away from those ordinary disks. A curve essential before the cut is still essential on its cut sheet. In reverse, restore the bands very close to the boundary, away from an ordinary compression of the cut sheets. Attaching a band along boundary intervals injects the fundamental group of each component. This also preserves a simple projected boundary on a one-sided sheet. The assertion holds for simultaneous ordinary disk choices and disjointness paths in the cut picture. Before restoration keep any coincident interval copies slightly separated with the indicated order. Their little tubes can be shrunk back after the surgery. Only boundary classes and their actual disjoint representatives are needed.
\end{enumerate}

For a finite enumeration of such \textbf{marked} disks use the following observation. Push a neighborhood of the cutting disk out to its interval. The remaining sheet is the boundary-compressed one and to reverse the move one puts a band in the prescribed narrow boundary strip. For two disks do this on disjoint small neighborhoods with the prescribed germs. Thus the cut sheets with those strips marked suffice to list the occurrences up to the allowed maps. An arbitrary surface arc on an unknown sheet is never enumerated. Test all the actual body and pattern requirements \textbf{after} restoring the bands. For the cut picture alone we need only the incompressible and ordinary no-pair models of \sref{sc:7.2}{\S{}\S{}7.2}--\sref{sc:7.3}{7.3}, or the empty-geometric alternatives there. These do not require the boundary-compressed sheet to give a global splitting. A sheet cut by arcs still injects on each component of the punctured surface. A new closed top cannot be created by cutting along proper arcs. Use the actual closed top hypothesis if one was already present.

Use the following relations. All jumps and disk readings refer to the \textbf{uncut} position unless otherwise specified.

\topic{Both ordinary signs occur.} Take the ordinary jump of \sref{sc:7.2}{\S{}\S{}7.2}--\sref{sc:7.5}{7.5}. If $d$ has a weak pair with an ordinary disk, then $D(F_d)$ has both signs by parts 2--3. If there is an ordinary opposite pair in that link, a triangle relates its value to the value at $d$ against the opposite ordinary member. Same-sign paths in the link do this for every opposite ordinary disk there. If no such pair is in the link use the finite one-sheet no-pair models after the cut. At each such restored model equate the ordinary jump with the reading against one opposite ordinary disk in the link, using the actual sign tests. The path argument applies here too. At an opposite pair of interval disks $d,e$ any ordinary disk of $F_{de}$ gives a triangle to a treated pair. Otherwise use the two-band restorations of the empty ordinary systems, equating that pair reading with the ordinary jump. In the absence of any opposite pair the uncut ordinary no-pair model already supplies the jump.

\topic{Just one ordinary sign occurs.} Suppose it is positive. For a negative interval disk $d$ give it the reading against one ordinary disk in its link if any, and otherwise use a marked name from restoring its band to an empty ordinary system. All ordinary disks in the link are positive and their same-sign paths prove independence. The negative interval disks form a connected graph by part 1. At a disjoint pair $d,e$ of these disks, one ordinary disk of $F_{de}$ identifies their two readings by a triangle. If there is none, impose this identification at the finite two-band restorations, evaluating each reading by the one-disk rule. The resulting common reading is the jump when both full signs occur. For an opposite pair of interval disks the very same triangle or a two-band relation equates its value to this jump. If there is no opposite pair then every negative interval disk has the indicated empty ordinary link and one such mark supplies a vertex. Interchange the signs in the other case.

\topic{No ordinary disks occur.} Use a name for the uncut incompressible picture. Each opposite interval pair comes from a two-band restoration of an empty ordinary system by part 3. Relate it to that name. When a vertex requires actual interval disks of both signs these can be detected using the one-band lists separately. Any such disk cuts to an empty ordinary system. Match the restored incompressible pictures to the uncut one. This does not require the two witnesses to be disjoint.

\topic{Fixed top.} Use the uncut ordinary reading of \sref{sc:7.2}{\S{}\S{}7.2}--\sref{sc:7.5}{7.5}, where ordinary means geometric compressions only. A geometric interval disk $d$ with some ordinary geometric disk in its link already has that reading by disjointness. If there is none the cut sheets are on the list covering the empty geometric cases. Restore one band, relate the actual interval disk reading to the uncut ordinary reading, and do this also on surplus models where both required readings are available. Evaluation of the ordinary reading uses the two searches in \sref{sc:7.5}{\S{}7.5}. If the uncut ordinary graph is empty, every cut at one such interval has empty ordinary graph too. Thus no two-band test and no decision procedure for arbitrary absence of geometric disks are needed here.

All constructions retain the actual matched bands through restoration. For example in the one-sign case one need only recognize a negative mark with empty ordinary link by matching its boundary-compressed sheets and the specified strip. Equality of the readings at two different marks of the same unmarked picture follows from the two-band relations and connectivity. When a specific lower move occurs in a relation use one terminating descendant search after that move. Every identification made above is between values representing the same actual output. The additional input for an interpretation by a shorter boundary procedure will be specified at that use. This proves \sref{st:7.1}{Proposition~7.1}.

\chapter{Geometry at a hyperbolic component}\label{ch:8}

Use the input of \sref{sc:6.2}{\S{}6.2}. Fix one exterior torus $T$ of $X$ and suppose its JSJ block $V$ is hyperbolic. We call $V$ the root. Only $T$ is marked for the geometric construction, even when other exterior tori carry prescribed rims. All the other ends of $V$ will be left inside individual cells. We need three properties of the construction. The cells admit the smaller algorithms, most of the data of a straight surface are bounded by its topology, and a suitable subgroup of homeomorphisms of the chosen cut region can be accounted for while using these same cells.

\section{Partial ideal cells}\label{sc:8.1}

\assertion{\sref{st:8.1}{Lemma~8.1}.\label{st:8.1}} There is an effective ideal decomposition with the following data.

\begin{itemize}
  \item The open edges have both ends at $T$ and are essential relative to it. The faces are ideal polygons, triangulated by diagonals. The ordinary cells are ideal polyhedra. For each other end there is a cell with a torus as its attaching surface, with an ideal polygon tiling on that torus. The cell is a collar of the end and its attached subtree, or a torus product at a free end. These cells and the polyhedra will be called the old cells.
  \item In each cell take interior dihedral angles $\theta$, positive and less than $\pi$ at original edges, and $\pi$ along added diagonals. They sum to $2\pi$ around each edge. The angles can be taken to be rational multiples of $\pi$.
  \item A simple loop on the abstract attaching surface, meeting each triangle in arcs between different sides and bounding a disk in the cell, has
\[
             \sum_{\text{occurrences}} (\pi-\theta)\ \ge\ 2\pi .
\]
Equality occurs only for the link of one vertex. All incidences, including repeated corners, are counted in their own abstract cells.
\end{itemize}

\pf Use the Epstein--Penner decomposition of the complete hyperbolic structure with prescribed disjoint horoball neighborhoods~\cite{EP},~\cite[\S{}\S{}1 and 4]{GS}. We use its dual description. At a vertex of the Ford decomposition the nearest horoballs determine an ideal cell whose vertices are their ideal centers. Compare Guéritaud and Schleimer~\cite[\S{}4.1]{GS} for the small-cusp construction with generic assumptions. Here are details allowing polygons and several small ends.

Fix a horoball neighborhood of $T$. At a chosen lift of one of the other ends put its ideal point at infinity in upper half-space. Modulo its translation lattice the diameters of the horoballs of $T$ have a positive maximum $d$, with a gap below it. They are bounded by disjointness from a fixed neighborhood above, and only finitely many in a fundamental region exceed any fixed positive lower bound, by disjointness. The centers on the horizontal plane for the maximum sites form a periodic discrete set of finite covering radius. Shrink all the unmarked horoball neighborhoods. In these coordinates the chosen horoball at infinity is now above a large height $H$. All the finite unmarked horoballs have diameters uniformly less than a fixed cutoff below $d$. Indeed their original diameters were bounded and shrinking acts by a common factor at all the finite lifts of a given end. There are only finitely many chosen cusp lifts at which to impose the conditions.

Use the planar Delaunay tiling on the maximum sites, taking each maximal empty circle with at least three sites on it as one polygon. The hyperbolic pyramids with these bases and apex infinity are the incident three-cells. For a direct check, at horizontal circumcenter $u$ and height $z$, the exponentials of signed distances to a finite horoball of diameter $d'$ based at $w$ and to the horoball at infinity are respectively
\[
         \frac{|u-w|^2+z^2}{d'z},\qquad \frac H z .
\]
Equality for the sites of a polygon of radius $r$ occurs at $z^2=dH-r^2$. This is positive for sufficiently large $H$. The radii are bounded, so by the gap every smaller ball is strictly farther there. The other maximum sites satisfy the empty-circle test. This gives the dual ideal cell of the Epstein--Penner construction. The sections of these cells already tile a horosphere near infinity. Thus there are no other incident cells, and no cell uses two unmarked ends, including different lifts of the same end.

Merge all the pyramids about each unmarked end at their vertical faces. Their lower faces form a strictly convex polyhedral boundary along each retained side. Indeed the region above them is the intersection of the exterior half-spaces of the hemispheres over the empty circles. At horizontal position $x$ the active squared height is the greatest of the numbers $r^2-|x-u|^2$. After adding $|x|^2$ these are affine functions and the regions of agreement on the upper envelope give the common sides of the Delaunay polygons. Strictness uses the full polygons on each empty circle. Modulo translations the resulting region is a torus collar with its indicated ideal boundary. Attach the farther submanifold there. All the remaining real edges, as well as all flat diagonals used in consistent polygon triangulations, run between distinct ideal lifts of $T$. Such arcs are essential in $V$. Gluing the subtrees along incompressible tori preserves this fact by the normal form theorem.

For the inequality disregard diagonals first. An arc going through a polygon exits at a different original side from where it entered. This follows because the dual of its triangulation inside the polygon is a tree and the walk does not immediately backtrack. No whole loop can lie in that polygon. In an ordinary cell take the resulting reduced cyclic walk in the dual graph. In a torus cell it lifts to a closed walk in the periodic plane, since the attaching torus injects into the cell. A reduced closed walk contains a simple circuit. On a finite ideal polyhedron the sum of exterior angles on such a circuit is at least $2\pi$ with equality only around a vertex, by the necessary direction of Rivin's criterion~\cite{Riv}, in the form~\cite[Theorem 1 and its converse]{Gue}.

For the periodic boundary take a finite collection of polygons containing the circuit and the full stars of their vertices. Form the convex hull in hyperbolic space of their ideal vertices and infinity. The desired faces are still faces by their supporting empty circles, with the same angles at the edges of the circuit. The same criterion applies. A vertex in the equality case has its whole star present, and cannot be infinity since no edge used has that endpoint. Extra steps on original edges all add strictly positive exterior angle. Restoring the unique arcs across the triangulated polygons gives exactly the vertex link in the equality case.

For effectiveness one can search for the finite combinatorial data with rational angles. Include the PL identification of the truncated construction with the given $V$, the end collars and all incidences. Check the sums and vertex equations, and a guessed positive rational lower bound $\epsilon$ for the exterior angles in units of $\pi$ on original edges. Check reduced circuits of length at most $2/\epsilon+1$ in each original graph or its periodic lift. For the latter there are finitely many modulo translations, obtained by recording integral translations across the sides. Require strict inequality except for actual vertex links. The longer circuits satisfy it by the lower bound. This finite test can alternatively use all reduced closed walks of the indicated length. To see termination, fix for the moment the combinatorics supplied by the geometric construction. Choose a positive rational $\epsilon$ strictly below its minimum normalized exterior angle at an original edge. There are now finitely many relevant circuits, and the given real angles solve the rational equalities and strict inequalities. Rational solutions exist by row reduction and density in the resulting rational affine space. Enumerating the combinatorics, bounds and witnesses simultaneously therefore suffices. The PL identification is for the compact truncation, so the finite search of \sref{sc:0.9}{\S{}0.9} applies.

One can certify essentiality of the edges in the search. Close an edge by a path on $T$ to give an element based on this cusp. It is peripheral exactly when it commutes with a fixed nontrivial element of the cusp group, by the centralizer of a parabolic in a torsion-free finite-volume hyperbolic group. Indeed any commuting element preserves the unique fixed ideal point and so belongs to its rank-two cusp stabilizer. Conversely that group is abelian. Compare~\cite[Theorem 2.5.8(1)]{AFW}. Noncommutation can be witnessed in a finite quotient by Malcev's residual finiteness theorem for finitely generated linear groups~\cite[Theorem 13.4]{Algo}. Here the holonomy embeds the group into the real linear group of Lorentz transformations, and a finite triangulation supplies finitely many generators. Enumerate these witnesses with the other data. The geometric construction ensures existence, so this avoids having to decide equality of approximate dihedral angles.\qend

\section{Separating the vertices and prescribing the slope}\label{sc:8.2}

Use a compact cellulation. Separate the old corners at $T$ into boundary vertices. Between the two occurrences of a triangulated face put a triangular prism. Its three short edges are on $T$. At an old edge fill the tube left between these prisms by the product of its transverse polygon with an interval, with both polygon ends on $T$. On $T$ one sees the dual cellulation of the end link, with one vertex per old corner, one short edge across each face corner and one polygon round each old edge end. Locally these operations thicken the old identifications, as seen on the link and on cross sections of edges. The old cells meet $T$ just at the resulting vertices.

Divide each face prism into three tetrahedra by a staircase subdivision. For the edge tubes put a central vertex in each end polygon and join it to every side. Use corresponding radial divisions at the two ends. In each vertical radial quadrilateral choose the diagonal from the center of one end to the outer vertex of the other. The two radial choices and the already given outer diagonal are acyclic on each base triangle, so each of these triangular prisms has a three-tetrahedron subdivision respecting them. Keep separate occurrences even at repeated sides. Every added nonboundary edge is homotopic to an original edge with short boundary paths adjoined at its ends. The new tetrahedra meet $T$ in one boundary edge, two opposite boundary edges, or a boundary face, with the remaining vertices on $T$ as well.

We record the closed normal-disk calculation in this thickening. In a face-prism tetrahedron a normal loop missing the short boundary edge permits two triangles, at the opposite two vertices, and the quadrilateral linking the short edge. Each of these disks transmits one of the three corner arcs on the entering triangular section to the corresponding arc on the exiting section. In a triangular prism of an edge tube the first and last tetrahedra have a boundary face, permitting just the triangle parallel to that face. The middle tetrahedron has opposite boundary edges, permitting just their linking quadrilateral. Their counts agree across the prism, and at one edge occurrence a disk of continuation is filled in around the old crossing. There is no independent closed contribution supported only in the thickening.

If rims occur on $T$, take the primitive integral cohomology class dual to their oriented slope, using a common auxiliary orientation for the placement. Find a simplicial cocycle in this class minimizing the sum of the absolute edge values. There is a finite search up to the norm of any one solution. It gives a map $x:T\to\mathbb R/\mathbb Z$ affine in local lifts, zero on vertices. Every nonintegral level is a \textbf{single} essential circle. Indeed each edge meets the level always with the same crossing sign on that edge. The algebraic crossings of the oriented level give the cocycle. A contractible component could be removed to decrease the norm. Two oppositely oriented parallel components could likewise be removed. Each component meets some edge. Primitivity leaves just one. The nonintegral band is a product by the affine sections on triangles, and the complement of a closed subband has annular closure.

Divide the triangles along the integral levels of the local lifts and triangulate the resulting polygons. An integral constant triangle needs no change. All new vertices are at integral levels. Each nonconstant triangle now has values at two consecutive integers. Put the ordered rims at distinct nonintegral levels. Each boundary edge misses all of them or crosses each exactly once, and inside a nonconstant triangle all use the same two edges. Choose the gap with all the vertices by choosing the cyclic start of the list. One may put the vertices in a gap outside the chosen region if there is one. If there is no pattern, no slope subdivision is required. We can ensure two distinct boundary-edge intervals across an empty annular sector. For example subdivide an equal-value edge of a nonconstant triangle and cone to the other vertex, using the same subdivision at both incident triangles.

Extend a subdivision of a boundary face by coning to the opposite vertex. In the tetrahedra with just a boundary edge or with two opposite ones use the join of the subdivided edge and the opposite edge, subdivided too if required. The induced choices agree, preserve the indicated boundary types, and preserve the relative homotopies to old edges. The closed normal-disk calculation is unchanged. In the cone on a divided boundary face the triangles about the opposite vertex have one common count. At subdivisions of a boundary edge each step transmits the same two triangles and the quadrilateral between the successive triangular sections, or the single quadrilateral for opposite boundary edges. This also gives the correspondence for formal matching of nonnegative integral counts.

Write $K$ for the nonboundary edges continued to $T$. Open faces are the triangles outside the exterior. A position is \textbf{straight} if it cuts these triangles in arcs joining distinct sides, without circles, with the prescribed boundary pattern on $T$. Use actual separate germs in the following sense. Truncate a tiny half-ball at a shared boundary vertex. Its link disk on the new boundary separates the incident interior endpoints. On a shared boundary edge one can also spread the incident face copies in a thin boundary strip by taking the frontier of a small neighborhood of the edge. Each becomes a separate longitudinal arc there in its incident order. At the ends use the same order on the link disks. These are collar modifications of the manifold. The surfaces avoid the vertex disks and continue by the prescribed products over the strips. For counts, collapse these collars again to the original vertex and edge incidences. The shapes and arcs in the abstract cells are unchanged up to truncating the corners. This implements the distinct-endpoint convention of \sref{ch:3}{Chapter~3} and allows the interiors of all the truncated faces after drilling $K$ to be disjoint proper disks with separated boundary germs. All transverse motions at actual rims keep these small collars standardized.

\section{Bounding the trace data without an index assumption}\label{sc:8.3}

\assertion{\sref{st:8.2}{Lemma~8.2}.\label{st:8.2}} For a connected straight surface $S$ of bounded topology with a bounded number of rims at $T$, all the boundary traces and piece topologies belong to computable finite lists up to adding multiples of one vector, the link of $T$. More precisely, the exceptional pieces have bounded total trace length and topology. All other pieces are ordinary corner disks in the old cells and normal disks missing the boundary edges in the thickening. Their counts admit bounded remainders after subtracting multiples of the link. When $S$ has no rim on $T$, its counts themselves are bounded. The statement uses the quotient surface also in a one-sided position. It is about counts and piece topology, with no assertion that the embedding inside a torus cell is determined.

\pf A surface wholly inside one cell is treated separately, using the given topological and other exterior data. Otherwise each piece has a trace on its attaching surface. Count all incidences in the abstract cells. In an old cell use the area
\[
 A(P)=-2\pi\chi(P)+\sum_{\text{trace corners on }P}(\pi-\theta)
\]
and let $A$ be its sum over old pieces. It is nonnegative by \sref{st:8.1}{Lemma~8.1}. If $P$ is a disk, equality means a corner disk. Such a disk is standard by irreducibility even in a torus cell. Every nondisk has positive area, since each trace loop crosses an original edge. A loop can cross only boundedly many added diagonals between consecutive original edges.

There is a complication in the inserted tetrahedra. They are combinatorial products subdivided into tetrahedra, with no strict geometric angle condition. The next count separates the contributions that pass through these products unchanged from the exceptional contributions.

In a thickening tetrahedron $\Delta$ designate one boundary edge $ab$ and call the other vertices $c,d$. For a boundary loop $\lambda$ of its pieces let $p(\lambda)$ count its arcs in the face $acd$, and $m(\lambda)$ its hits of $ab$. If $m=0$ then $p=1$. For a proof use the dual graph of the triangles as a spine of the four-punctured sphere. A straight loop gives a cyclically reduced walk. A simple loop missing $ab$ is, in the complement of a small disk neighborhood of that edge and the other two vertices, a curve in a pair of pants. A contractible loop is excluded by reduction. The three possibilities are the two triangles around $c,d$ and the linking quadrilateral, as the reduced cyclic walk in each free homotopy class is unique. Each meets $acd$ once. When $m>0$ the loop length is at most $4(p+m)$. Remove the dual vertex of $acd$ and the dual edge across $ab$ from the tetrahedral dual graph. The remaining graph is a path of length two. Break the walk at the visits and traversals just removed. Between breaks there are at most two more traversals besides arrival and departure.

Write $S_\Delta$ for the surface in $\Delta$, $p_\Delta$ for the total $p$, and $r_\Delta$ for the number of loops meeting $ab$. Then
\begin{equation}
\begin{split}
 D_\Delta&=p_\Delta-\chi(S_\Delta),\\
 D_\Delta+r_\Delta
 &=\sum_{m(\lambda)>0}p(\lambda)
   +\sum_{P\subset S_\Delta}(|\partial P|-\chi(P)).
\end{split}                                                        \tag{8.1}\label{eq:8.1}
\end{equation}
Here the last sum is over the pieces. Its terms are nonnegative and vanish only at disks. The total of $r_\Delta$ and the total of the $m(\lambda)$ are bounded by the prescribed boundary crossings with the incident valences.

Consider the expression
\[
             L=A+2\pi\chi(S)+2\pi\sum_\Delta D_\Delta .
\]
This is linear in the face arc and edge occurrence counts. The Euler terms of the old pieces and all tetrahedral pieces cancel. More explicitly start with the sum of piece Euler characteristics. Add one per abstract arc and subtract one per abstract corner, then subtract one per final glued arc and add one per final glued corner. Exterior terms with just one copy cancel. This is cellular Euler characteristic and does not depend on how a trace loop is filled in the cell.

Use the linear matching equations for the nonnegative integer counts of the three arc types on face occurrences and the counts at edges, with the same endpoints on incident copies. There is no need for a condition on how loops on a torus attaching surface are filled. We claim $L=0$ on every matching solution with no boundary crossings. In fact the ordered normal arcs can be drawn on the triangles and matched in order at each edge. In the tetrahedra of the thickening fill their loops by the normal disks of \sref{sc:8.2}{\S{}8.2}. At this point compatibility is automatic. A loop avoiding the chosen boundary edge is one of the three types in the preceding paragraph, so only one quadrilateral type is available. Their $p_\Delta$ counts are precisely the disk counts. Across the face prisms these fillings transmit the old arcs without change, and the edge tubes fill one disk of continuation per crossing. On the old attaching surfaces use \textbf{abstract} disk fillings of the loops, whether or not such disks could be put into the manifold. The Euler characteristic is then the one from just the old fillings with their face arcs glued. At an old crossing with $s$ corners the sum of exterior angles is $(s-2)\pi$. This is exactly the Euler correction for $s/2$ gluing arcs and one vertex. Thus the sum of the old areas is $-2\pi\chi$ for the abstract calculation. Since the interior Euler terms canceled in $L$, this proves the claim on counts.

Compute a Hilbert basis of the matching equations. In a decomposition of actual counts the coefficients of generators carrying any boundary crossings are bounded by the given exterior data. The others contribute zero to $L$. This gives a computable upper bound on
\begin{equation}
       A+2\pi\sum_\Delta(D_\Delta+r_\Delta)
       =L-2\pi\chi(S)+2\pi\sum_\Delta r_\Delta.                    \tag{8.2}\label{eq:8.2}
\end{equation}
All terms on the left are nonnegative. There is a positive lower gap on nonzero old areas from the rational angles. Since $\chi(P)\le 1$, the positive-area pieces have bounded total genuine corner count, hence bounded total trace length and bounded topology. For the tetrahedra \sref{eq:8.1}{(8.1)} bounds all nondisk topologies and numbers of rims. It bounds all $p$ for loops hitting the designated edge, so the length estimate bounds those loops. All the other loops have length at most four. Disks meeting any other boundary edge have bounded number too.

There remain the old vertex disks and ordinary normal disks missing every boundary edge in the thickening. With all bounded exceptions removed from the counts, the unknowns solve a finite family of inhomogeneous matching problems. Their nonnegative homogeneous solutions are exactly multiples of the link of $T$. Each old corner count passes through every adjacent face prism, and the edge tube counts are forced. The corresponding corners are connected in the link of the single marked end. There is no further contribution in the thickening. Homogenize each problem with one extra coordinate equal to one. A Hilbert basis decomposition has one member with that coordinate one, and all the other terms are multiples of the primitive link. Thus one can use
\begin{equation}
                      n\,\ell+R,\qquad n\ge0,                     \tag{8.3}\label{eq:8.3}
\end{equation}
with $\ell$ the link vector and $R$ from a bounded list. One may equivalently subtract the maximum possible number of whole link vectors from the disk counts.

We detail the last assertion when $S$ misses $T$. In the thickening all trace loops then have ordinary normal shapes, even those on nondisks. In each old vertex star the loops parallel to its corner occur in an initial stack. Indeed any loop closer than a corner loop is confined to its disk side and is also a corner loop, by straightness in that vertex star. In a new tetrahedron the two vertices or the edge and vertices of a boundary contact have their usual nested layers given by the normal shapes. At opposite boundary edges the same quadrilateral type can be read from opposite ends of the stack. Give the layers ranks starting at the end in question. For instance the first $\lfloor n/3\rfloor$ ranks from each side of any common stack are disjoint when $n$ is large, by \sref{eq:8.3}{(8.3)}. In the face and edge prisms the ordinary shapes pass each of these ranks unchanged, by matching the initial parallel arcs in their actual order. The same assertion holds at opposite ends of any open edge, with two ordered initial segments. A rank using actual disks everywhere is therefore a whole link component. Only boundedly many ranks can be interrupted by a boundary loop belonging to a nondisk, by \sref{eq:8.2}{(8.2)}. This gives an effective bound on $n$ by connectedness, including the case of a single link itself. In particular a closed straight surface with traces has $\chi\le0$, by \sref{eq:8.2}{(8.2)} with $L=r_\Delta=0$. A closed torus in that situation has only disks of the zero-area and normal continuation types, so it is a link.\qend

The residue statement for surfaces \textbf{with} rims at $T$ is weaker. Subtracting a vector is an operation on counts. There may be no torus component to remove. \sref{ch:11}{Chapter~11} deals with the unbounded part of \sref{eq:8.3}{(8.3)}.

\section{The fixed cuts and the position of the walls}\label{sc:8.4}

Apply the collar conventions of \sref{sc:6.2}{\S{}6.2}. In particular omit exterior-parallel annuli and tori of $F$ using the indicated sector or smaller-region interpretation. When the working region has both sides of a nonseparating cut, one can take two close parallel copies, leaving their open product outside that region. The region with its boundary identification is unchanged up to collars. In particular, when $F$ meets $T$ one can arrange a gap outside the working region for all the vertices of \sref{sc:8.2}{\S{}8.2}. Put the prescribed cut rims and any working rims at the chosen parallel positions in that construction. If instead the entire $T$ belongs to $C$ and it carries a cyclic pattern, put the vertices in one horizontal annular sector, keeping track of the choice. When there are no rims no choice is necessary.

Put $F$ in straight position with a minimum number of open-edge crossings relative to its rim positions. Here are the details needed from this normalization. A compression of its punctured surface off $K$ would either compress $F$ or give a disk replacement reducing crossings. In the second case the disk on $F$ and the compression disk bound a ball. The retained surface cannot lie in it by its boundary or its injective positive-genus group, and no other component lies inside. A bridge along $K$ likewise reduces the number of crossings. Apply these arguments to the disjoint union. In a triangular face an innermost loop gives a compression as in \sref{sc:4.4}{\S{}4.4} if essential on the punctured surface. Remove trivial loops by the innermost-disk argument. An innermost return at an open edge gives a bridge. A return to a boundary edge joins different rims since there is at most one crossing per rim. It gives a spanning boundary compression between successive rims and thus a parallel annulus by \sref{sc:6.3}{\S{}6.3}, excluded here. Hence the straight position exists. In the individual cells its pieces inject since they arise from the punctured surface by cutting at proper arcs. In a thickening tetrahedron they are normal disks. Indeed for a disk meeting an edge twice take a shortest interval between repeated visits to one disk. Each other disk separates the ball and meets this interval evenly often, hence not at all by minimality. There is an interval disk in the cut ball, a forbidden bridge or boundary compression. Thus each disk meets every edge at most once.

After cutting at $F$, use just the portions of $K$ in $C$. All their ends are on horizontal surfaces. Those surfaces are incompressible in the drilled manifold and have no bottom bridge. At copies of $F$ this was just proved. At a whole $T$ or one of its punctured annular sectors a loop essential on the torus cannot compress. A disk on $T$ containing punctures would have to cut off a ball containing the strands at these punctures on the inside of the manifold. This follows by pushing the disk and the putative compression slightly into the interior and using irreducibility. Such a ball cannot contain a complete essential edge from $T$ to itself. Neither can it contain a strand reaching a different horizontal boundary off the disk. A bridge with both ends there would itself make the corresponding open edge inessential. The other torus sectors and ends use just their injection. Thus the exterior condition for \sref{sc:4.5}{\S{}4.5} holds. Irreducibility after drilling follows because every strand reaches the boundary.

For the algorithm one need not recognize the global minimum used in this proof. Search among isotopic positions with the specified rims for straightness, the indicated disk and product properties and the wall position below. The punctured compressions are ordinary disk tests after drilling. At a surface where a surrounding disk of a bridge is essential this rules out bridges too. For the original $F$ there is no sphere. The existence proof supplies a successful position.

At each unmarked end put an interface torus $J_j$ parallel to the attaching torus \textbf{inside} its old cell. Use such an interface also for a short collar of any free end. The part on the $T$ side is still a copy of $V$. Push the interface past the disk caps of $F$ and the annuli returning parallel into the attaching torus. These parallelisms are nested or disjoint, using an innermost one first. Each such disk or annular region contains only parallel disks and annuli on its parallel side, by incompressibility in a ball or longitudinal solid torus. One can thus enlarge the boundary collar over it keeping the other trace circles in place. The new torus remains inside the cell and meets just the continuing rims. A closed torus in the cell parallel to the interface can be left beyond it. The remaining intersections with $F$ are essential on both by injection.

Every component of $F\cap V$ now has nonabelian group. Here is the check. Disk ends at an interface have been excluded, and an annulus between different tori of the hyperbolic manifold is impossible by the cusp subgroup theorem. An annulus returning to $T$ would have been exterior-parallel. For a proposed annulus with both rims on the interfaces there is an additional angle argument. It has no rim at $T$. Continue its two interface circles through the short collars back to their old trace loops. The portion being considered includes all disk caps and returning annuli passed in the push. Complete the two trace loops by a single formal annulus with those two attaching traces. The closed angle calculation of \sref{sc:8.3}{\S{}8.3} now applies. The area equation uses only the matching, the Euler characteristics and the actual corners, so this formal annulus need not exist inside a cell. Its contribution is strictly positive because each trace loop crosses original edges. All other areas are nonnegative. This contradicts the zero total for the abstract closed surface of Euler characteristic zero. A closed torus in $V$ meeting faces would be a link of $T$ by \sref{sc:8.3}{\S{}8.3}, already excluded. A closed torus wholly inside an unmarked-end cell was left beyond its interface. All remaining components of $F\cap V$ inject there by the essential cuts on $F$. They have negative Euler characteristic, proving the assertion.

If $V$ misses the chosen region, it is possible to work directly in the corresponding smaller subtree with its collar. In the following calculation restrict attention to regions meeting $V$.

\section{The group needed at the root}\label{sc:8.5}

Let $G$ be the group of orientation-preserving homeomorphisms of $C$ rel boundary, up to rel-boundary isotopy. Extend over $X$ by the identity, fixing the old cuts pointwise. The JSJ theorem gives the action on $\pi_1 V$ up to conjugation since the block of $T$ is distinguished. This is well defined as a map to $\operatorname{Out}(\pi_1 V)$. In the Bass--Serre tree of $X$ the nonabelian vertex group fixes precisely its vertex, as edge groups are abelian. Its normalizer is itself. The extra interfaces at free ends can be ignored in using this tree. The image is finite by hyperbolic rigidity~\cite[Theorem 1.7.1]{AFW} and finiteness of the isometry group. One can also see the finiteness by using cusp neighborhoods of equal sufficiently small volume in the Epstein--Penner decomposition. The isometries permute a finite set of cell flags faithfully, since an isometry fixing a cell and its ideal vertices individually has a lift fixing the vertices of a three-dimensional polyhedron. Call the kernel $G_0$. Membership of an actual map in $G_0$ has a positive certificate, namely simultaneous conjugacy in $\pi_1 X$ on a finite generating set of the vertex group. Search for conjugators and proofs of the equalities.

\assertion{\sref{st:8.3}{Lemma~8.3}.\label{st:8.3}} Up to isotopy the kernel is generated by the following maps.

\begin{itemize}
  \item Use maps in the parts beyond the interfaces in the cells, fixed on their attaching and exterior boundaries and on all the prescribed cuts. Extend by the identity. More generally every map in an unmarked-end cell fixed on its boundary and on the prescribed data, supported in the chosen region, belongs to $G_0$.
  \item At a whole exterior torus of the root in the chosen region one can also use collar twists given by translation loops of the torus through integral periods. At an unmarked free end these may already be taken in its cell.
\end{itemize}

The possible cosets are effectively represented by a finite list of maps of $C$ rel its boundary. If $F\cap V$ is nonempty then $G=G_0$.

\pf Membership of the displayed maps follows by using a copy of the block with the appropriate collars shortened. For a cell map make it the identity in a small attaching collar for this group check. Translation loops act trivially in the outer group. The issue is the converse.

Assume first $F\cap V\ne\varnothing$. Base the group at a point of one of its components $P$. The subgroup of $P$ is nonabelian and fixes just the vertex of $V$. Every extending map $h$ acts identically on this subgroup, so it preserves the actual based vertex group since its conjugate has to contain the same subgroup. Its restriction to the based vertex group is the identity. Indeed by Mostow--Prasad rigidity an automorphism of that group is induced by an isometry of hyperbolic space normalizing it. Here the isometry preserves orientation by the oriented block action. An orientation-preserving isometry centralizing a discrete nonabelian subgroup of this torsion-free group is trivial. The subgroup is nonelementary and has loxodromics with distinct endpoint sets. Fixing those endpoints individually suffices. Also the centralizer of $\pi_1P$ in $\pi_1 X$ lies in the vertex group by the tree argument, so is trivial.

Any path in $V$ between specified points on $F\cap V$ is preserved up to homotopy rel ends in $X$. For different components, conjugate the whole nonabelian subgroup at the second point along the path to the first. The path and its image give the same conjugation by the based identity just proved. Their difference lies in the trivial centralizer. This proves the path assertion, including for a single component.

Use $D$ for a region of $V$ cut by $F$ lying in $C$. Each such region meets one of those nonabelian pieces since $V$ is connected. We next isotope $h$ in $C$ rel exterior to fix the portions of the interfaces there. These are annuli between cuts or entire tori.

\begin{enumerate}
  \item For an annulus take a spanning arc. Its image is homotopic rel ends to that arc by the path assertion and injection of $C$ into $X$. The boundary is fixed. Extend the homotopy across the remaining disk by $\pi_2 C=0$. By~\cite[Corollary 5.5]{Wal} the two incompressible annuli can be matched by isotopy rel exterior. Their parametrizations then agree up to isotopy rel rims, since a twist discrepancy on the spanning arc would be nonzero by injection of the core. Match them successively, working in the manifold cut at the already fixed annuli. Its groups still inject, its components are irreducible, and the arc homotopies therefore hold there. The side at each fixed annulus is prescribed by the orientation and exterior.
  \item For a closed interface torus use a path through the incident $D$ from its specified boundary basepoint and the two torus generators carried along that path. The based identities give homotopic maps of the torus in the remaining cut manifold. Use injection to compare the loops via the two paths there and asphericity to extend over the two-cell. The paths can be chosen disjoint from previously aligned walls in their interiors. Apply the same isotopy theorem. Each torus separates and the side containing the basepoint is retained.
\end{enumerate}

If $F\cap V$ is empty and $V\subset C$, base the group at $T$ instead. The external cusp subgroup fixes just this vertex, since in a hyperbolic block it has trivial intersection with conjugates of the other cusp groups. Thus the vertex group is preserved as a based subgroup. For $h\in G_0$ its based action is conjugation by a peripheral element of $\pi_1 T$. Indeed the conjugator lies in the vertex group by its normalizer and centralizes $\pi_1T$ since $T$ is fixed. Correct by a collar translation loop at $T$. The preceding path argument now matches all the closed interfaces. There are no annular interfaces in this case.

We have maps preserving each $D$, fixed on its cut boundaries and with trivial action on its group based at the specified point. For a path from this point to a closed torus on $\partial D$, the discrepancy after applying the map normalizes the corresponding peripheral subgroup inside $\pi_1V$. This follows by applying the based identity to the two torus generators. Peripheral self-normalization makes the discrepancy a torus element and shows that the induced torus matrix is the identity. Isotope to the identity on an internal torus, then correct the path discrepancy by an integral translation loop of that torus, extending the isotopy on its farther side too. At an actual exterior torus use the allowed collar twist. Use paths in $D$. The homotopies then hold there by injection of $D$ in $V$ and $X$. For points of the other boundary components the path assertion on $F$ already gives the required homotopies, extending along the fixed boundary as necessary.

There remains on $D$ a map fixed on its boundary inducing the identity on the based group and the required paths to each boundary component. By asphericity it is homotopic rel boundary to the identity. Use the chosen paths and generators on the one-skeleton relative to the boundary and extend over higher cells. Apply~\cite[Theorem 7.1(a)]{Wal} to obtain isotopy rel boundary. The sufficient-largeness condition with nonempty boundary is~\cite[Lemma 1.1.6(a) and Definition 1.1.7]{Wal}, including the case of compressible boundary. A ball uses the ball theorem directly. This proves the kernel assertion.

When $F$ misses the root, compute the finite list of block symmetries, for instance by the strongly simple piece calculation of~\cite[Proposition 2.18]{Bar}. Retain the required orientation and the identity class at $T$. For the indicated matching of the closed inner interfaces and their matrices, ask whether the corresponding farther pieces of $C$ admit the required matches on the interfaces and the identity on the rest of the prescribed boundary. Use \sref{st:1.1}{Lemma~1.1}. This condition is sufficient by gluing. For necessity compare an actual $h$ with the block symmetry giving its outer action, correcting by a path at $T$ to agree on the based vertex group. Use the paths and torus generators of step 2, now to the proposed target interfaces. The same successive isotopies match the images in $C$, and peripheral self-normalization gives exactly the matrices of that symmetry. Thus every required coset is realized on the list.\qend

We will first calculate with $G_0$, using the full rel-boundary groups \textbf{inside} the unmarked-end cells. Shortening the cyclic pattern at $T$ keeps the same kernel convention. A translation along the rim slope of $T$ preserves the product rim collars, and with no rims both translations can be supported off the top. The transverse translation in the presence of rims is dealt with in \sref{ch:11}{Chapter~11}. After obtaining effective classes for $G_0$, act on them by the finite successful coset maps. This is well defined by normality. Recognition, or positive search among the classes with the kernel certificate, computes each image. Taking the orbits then gives the answer for $G$.

\chapter{Localization with a graph}\label{ch:9}

The system has a strand set $K$ from \sref{sc:8.2}{\S{}8.2}. In each chamber we will compare choices of reductions by moving its thick level, transversely to the strands. The inner triangular faces provide many testing disks of the kind used in \sref{sc:4.4}{\S{}4.4}. At some positions \textbf{none} of these tests has a witness. What is needed at just those positions is a comparison within the individual cells.

The aim here is a criterion for the correctness of such a comparison. In particular the conclusion includes agreement for a named position even if the system could have been reduced further. We use a construction with disk paths and parameter squares. For related localization ideas see Johnson~\cite[\S{}\S{}10 and 24]{Joh}. The argument below needs to keep track of the actual effects of weak pairs.

\section{The tests and their readings}\label{sc:9.1}

Keep the exterior cuts and the thin surfaces straight. Cut the triangular faces further at their arcs. We use \textbf{all} the resulting polygons as tests in the relevant chamber. At each of the original three edges there is at most one interval on a polygon, because the straight cuts run between different edges. The thick level misses the sides from cutting sheets. Its arcs end on at most three ordered edge intervals. On an interval of a boundary edge of $T$ they have the fixed rim positions. We work with the whole system in the quotient, choosing the order for an ordinary chamber, and use individual geometric disks at an invariant chamber.

A disk can be a compression off $K$, a strand bridge, or a spanning disk to an available exterior annular sector, as detailed in \sref{ch:10}{Chapter~10}. The last kind is allowed only at a sector between successive rims of the top, empty of strand ends. It is included to handle returns to an edge of $T$. We will need the following properties.

\begin{enumerate}
  \item At an ordinary peak the disks have signs. Opposite disks disjoint with the specified interval conventions give a weak pair and have a reading. This includes the reading at two adjacent spans. Readings on opposite edges of a triangle satisfy \sref{st:4.1}{Lemma~4.1}. At a fixed peak every disk has a reading, and disjoint disks have equal readings, with the same conventions on intervals.
  \item An ordinary bridge or span has a disjoint surrounding compression, and disks of either one sign can be joined by disjointness paths of that sign. For spans the surrounding disk cuts off the indicated annular product. We omit the elementary product and sphere exceptions, as in \sref{sc:4.5}{\S{}4.5} and \sref{ch:10}{Chapter~10}.
  \item Positions are taken by transverse ambient isotopies rel the exterior, fixing the other levels. One can read disks by transport back to the given surface. For a bridge keep its interval. For a span keep its sector with the two endpoints free on the specified rims. The values on actual weak pairs, or on individual geometric disks, are invariant under this transport, with the marking carried too. When a reading comes from a smaller system this uses the induction hypothesis on that system.
\end{enumerate}

The disk and incidence assertions for spans will be verified in \sref{ch:10}{Chapter~10}. We check here the representative conventions concerning faces. An interval disk in an \textbf{abstract cell}, using the portion between two consecutive hits, gives the corresponding global disk. A repeated hit on a boundary edge is at a different rim since that edge crosses a rim only once. The subinterval cannot pass a thin or an exterior cut. If its ends belong to the same ordinary chamber top, the intervening sector is a whole annular bottom there. To see this, follow the level collars from the first rim toward the second. There is no intervening level. In a given lifted suture an individual lifted top occurs at most once, and a path across the interval at the top lifts in the indicated chamber. Hence it cannot give two distinct occurrences on just that one lifted suture. Nor can the interval run across the gap containing the boundary vertices. The actual boundary-edge copies are the separated strips of \sref{sc:8.2}{\S{}8.2}.

A straight position of the thick level has a \textbf{local} collection of disks. Use the pieces of the surface in the individual cut cells, with ordinary compressions there and interval disks at their edges. Disks in separate cells can be used together. Cut the punctured surface along its proper face arcs, truncating the punctures to small circles. Each resulting piece injects by the elementary reattachment of bands. Thus an essential local compression is genuine. At interval copies use the order of the different cell germs around the edge. For two disks at exactly the same boundary interval the regular half tube along the edge is a rectangle of directions. Disjoint strips in it preserve their order at the two ends. Displace their feet on the rims in this order to obtain parallel spans. At adjacent intervals use distinct germs at their common end. For strand intervals use the parallel or angular convention of \sref{sc:4.2}{\S{}4.2}. This proves compatibility with the local conventions in \sref{sc:7.6}{\S{}7.6}, including different occurrences of a single edge of the manifold.

In reading a disk in the global chamber it suffices to follow its boundary class with the indicated side. In the case of a bridge this includes the surface arc with no specified tangent at a puncture. To check this assertion drill the strand, straighten the surface arc and compare the remaining two arcs across the resulting annulus. A discrepancy of $n$ turns would make the $n$th power of the annulus core trivial in the drilled body. A bridge itself gives a dual disk there, so this forces $n=0$. For a span the annular bottom group injects in the body, with the same conclusion after adjusting the ends on the rims. Use irreducibility for the resulting disks with identical boundaries. Two arc germs at a common puncture can be straightened together, taking the turns at the two distinct far ends. We will also use the concrete simultaneous placements below. Once choices have been made in a cell the local disk has its actual boundary interval there.

Assume henceforth that the drilled chamber is irreducible, and a whole closed top missing all tests and strands cannot lie in a ball there. Assume the corresponding cut-cell condition of \sref{sc:7.1}{\S{}7.1}. The first conditions follow at the intended occurrences by cutting at the injective thins, or directly from the sphere and image checks in \sref{ch:12}{Chapter~12}. Exclude a closed unpunctured genus-one ordinary top with opposite compressions meeting once. In the applications such compressions in a chamber with no sphere bottoms would give two solid tori. Their union would be a whole closed component. These conditions will be used only for cleaning circles and testing the frontier of a punctured torus.

\section{The local data sufficient for comparison}\label{sc:9.2}

In an ordinary chamber work in an abelian group, for example the free abelian group on the components of the comparison graph. Regard the reading of an opposite pair as an increment directed from negative to positive, use its negative in reverse, and use zero between equal signs. Edges here are disjointness edges with the above conventions. The sum around every triangle is zero.

Suppose the following local data are supplied throughout the transverse class being compared.

\begin{itemize}
  \item At each straight position with both local signs there is a jump $J$. Every actual local opposite edge has increment $J$ from negative to positive. If neither or just one sign occurs we need no $J$.
  \item The jump is carried under cell isotopies and the single changes in \sref{sc:9.3}{\S{}9.3} which identify cleaned pictures. In one particular situation, the slide in \sref{sc:9.4}{\S{}9.4} with no remaining disk, the two jumps must agree.
  \item At a fixed peak use one reading $R$ at each straight position. When there are geometric local disks this is the reading of each of them. When there are none one may use a name for the position. Require the single-change transport of $R$ as for $J$.
\end{itemize}

The statements are for the full marked context, with untouched levels left in place. In the ordinary case local disks of each sign are connected among themselves by \sref{sc:7.6}{\S{}7.6}. Thus if one only knows that the sum on each local loop is zero, all the local opposite increments already agree. Indeed use paths of like signs to complete any two edges to a loop. There remains the independent problem of assigning some jumps in the absence of such edges. \sref{ch:7}{Chapter~7} supplies the bounded comparison, subject to the slide test, and \sref{ch:11}{Chapters 11}--\sref{ch:12}{12} will supply the other cases. The criterion to be proved is this.

\assertion{\sref{st:9.1}{Lemma~9.1}.\label{st:9.1}} Under the preceding conditions the following assertions hold.

\begin{enumerate}
  \item At an ordinary peak all global weak pairs have one reading. If there is any global pair, every jump at a straight occurrence with both signs equals that reading. If there is no global pair but both global signs occur, such a straight occurrence exists, and all its possible jumps agree throughout the transverse class.
  \item At a fixed peak all global geometric disk readings and all straight readings agree. With no global geometric disk, all positions can be cleaned and the resulting straight positions are related by the single-change comparisons.
  \item For existence alone in the no-pair case with both global signs, or the empty geometric case, the assertions about straight positions do not require any prior assignments of $J$ or $R$.
\end{enumerate}

For the first assertion about actual pairs one can equivalently localize a discrepancy. If the integral on the cycle obtained from two different pairs is nonzero, the local comparison or a slide comparison fails somewhere. It is the comparison of \textbf{readings} in \sref{st:9.1}{Lemma~9.1} that will matter.

\section{Visible disks and cleaning}\label{sc:9.3}

In a regular position call the surface active if there is a return to one edge of a face polygon or a circle on a face essential in the punctured surface. Use a patch bounded by an innermost essential circle, or the cap of an innermost return without essential circles in its interior. Inside such a cap no other arc can occur. A patch with only trivial interior circles gives a \textbf{visible disk} by the surgery of \sref{sc:4.4}{\S{}4.4}. As there, at a geometric peak the local side along a circle is supplied by the disk itself. A set of disjoint patches gives simultaneous disks by the same surgery. The intervals, arc or loop classes and signs give their readings.

When inactive, remove all circles. At a circle innermost on a face the face disk and the disk in the punctured surface bound a ball off the strands and exterior. The retained surface cannot be in this ball, by its boundary or the assumption on a closed component. Replacing the surface disk by a parallel copy of the face disk is a transverse isotopy. The choice of side is forced at the circle by the retained part. This process terminates. On the abstract punctured surface it deletes the outermost of the disks bounded there by the trivial circles, and caps on the side of the retained sheet. Remaining arcs cannot enter any of the deleted disks since their ends are at edges. This describes a straight \textbf{cleaned} picture.

We record two facts about these operations. They include the marking of the actual surface.

\topic{Single changes.} Two inactive positions separated by at most one center or saddle change have the same cleaned picture up to cell isotopies and the regular motion of the arcs. First, two distinct straight arcs cannot be switched to a straight system. The endpoints on at most three intervals determine the nonreturning arc pairing uniquely, by order on each interval. A switch on two arcs changes their partners.

Here is a detailed disk check for all the other changes. Hold the surface still and take two close levels of the moving face, agreeing with a product away from the event. The trace in the slab consists of product strips and annuli and one of the following patches.

\begin{itemize}
  \item A center gives a disk.
  \item For three circular boundaries of a saddle the patch is a pair of pants. All three circles bound disks on the punctured surface. Exactly one of the three disks contains the patch, with the other two disks capping it on the other side. This follows by separation on the surface, since capping on all three outside sides would give a whole unpunctured sphere.
  \item For a saddle on an arc and a circle, including the reverse change, the patch is an arc strip with one hole, filled by the disk of that circle on the punctured surface. That disk cannot contain an arc reaching the boundary of the punctured surface.
\end{itemize}

This list works at an invariant top too. In particular there cannot be an additional saddle changing one arc to one arc, or one circle to one circle, with no other component. Cut a little disk about the saddle out of the test polygon. A returning strand between two of the four germs in the remaining annulus separates off a disk on the inner boundary. It cannot pair opposite germs if the other two have to be paired to one another or continued to the outer boundary. A pair of opposite germs leaves one of them on each side. Thus in the one-arc case the returning strand joins adjacent germs, and one resolution has a circle. In the closed case the two return pairs are adjacent and one resolution has two circles. The test being a disk matters here. The separate annulus calculation in \sref{sc:15.8}{\S{}15.8} has a different exception.

In the first two cases use the disk containing the change, enlarged by a small collar. For an arc use the filled strip terminating on short unchanged portions of the arc at both ends of the change. Other trivial circles can be pruned in both positions. If a larger unchanged disk contains the entire change, use that disk instead. In the arc case no such disk can contain the surviving arc. Equivalently take the outermost disks on the surface among the indicated disks and the unchanged trivial-circle disks, with small collars for their seams. Apart from strips of regular motion, the two cleaned surfaces agree off these disks. Within each of them the cleaned surface has no face arc, or just the one arc joining the prescribed ends of the strip. It has no circle. The arc can be aligned on the face by isotopy missing the unaffected arcs, by the ordering just proved.

In each cell the remaining comparison is of disk fillings with the same boundaries. The unchanged part can be thickened a little leaving these disks proper in its complement, with parallel seams where needed. That complement is irreducible. A sphere in it bounds a ball in the cell, and could contain only a whole component of the unchanged part missing the cell boundary. Such a component could acquire only disk caps in the cell and so would give a whole closed top with trivial group image, excluded as in \sref{sc:7.1}{\S{}7.1}. In the arc case the unchanged ends are still at the face. Thus the fillings agree by disk uniqueness, using the argument for a disjoint disk system. This argument also gives independence of the cleaning order at a single position. One can take nested face caps at successively smaller distances to the face as required. Any additional changes of the marking on the abstract top are in disks away from punctures, with their attaching data fixed, and hence trivial. In particular the actual local readings correspond under these single changes.

\topic{Offsets.} Suppose an inactive position has a neighboring active witness on a parallel level of a face, pushed through one or two tangencies so that the parallel level misses the original open faces. Regard its patch as lying in an incident cell, tapering near an edge. Its essential boundary or surface arc is disjoint from the face intersections of the inactive position. It cannot lie in a deleted disk. In cleaning, take the new caps sufficiently close to the original faces, with suitably thin collars at their rims, so the boundary of the witness is retained. Any trivial intersections still in the witness patch after this are trivial in the cell sheet itself by injection after cutting at the proper arcs. Clear them there. This gives a genuine local disk in the cleaned picture with the original global reading. For several disjoint offset levels do the surgeries on their union. The same argument includes an already local disk with interior off all faces. An actual disk so placed can be retained, making all other changes off it. This proves the simultaneous version needed below.

For neighboring active positions use the parallel levels of \sref{sc:4.4}{\S{}4.4}. In a square of independent events direct both so as to push each face in a chosen normal direction, the same choice at both events on a common face. Join the corner before both pushes to the one after both. The three levels on either triangle can be ordered disjointly. In a chart use successive small normal offsets in the required order on the two event patches and interpolate monotonically across the rest of the face. With different faces take their separate collars. Keep the boundary strips and ordered angular germs throughout. Thus the active choices give disjoint disk representatives on an active triangle. On a triangle with just one inactive corner the two active choices are local simultaneously after cleaning there. On a single edge with an inactive end the active choice likewise gives a local disk there. These assertions allow coinciding disk classes.

\topic{Counting the changes.} Give the edge from an inactive to an active position the weight of the active witness in the cleaned picture. The potential is zero on negative disks and $J$ on positive disks if both signs occur, and is zero on every disk in the one-sign case. Use the opposite weight in reverse. Between active positions use the actual increments, and between inactive positions put zero. One may choose any visible witness per active vertex. The sum around a triangle with one inactive corner is zero by the offset assertion. With two inactive corners joined by a single change it is zero by the single-change assertion, since the active sign has the same potential at both. Three active corners use the triangle rule. This leaves one case, a square in which the chosen diagonal joins two inactive corners and both intermediate corners are active. If just one intermediate corner is active, the other connects the two inactive ends by single steps, so their potentials already agree.

\section{The exceptional diagonal}\label{sc:9.4}

Hold the surface fixed. Suppose the face configurations before and after both pushes are inactive and each individual push gives activity. There is just one face involved, since an active choice on a separate face would persist under the other push. A center does not give this behavior. View the saddles as two disjoint bands with distinct feet on the initial curves of that face. This description can be obtained in an arbitrarily thin slab about the crossing of the two event parameters, with the strips of regular motion suppressed. Each individual change gives activity in just one of two ways.

\begin{itemize}
  \item The band joins two different straight arcs. It changes the endpoint pairing and gives a return.
  \item It pinches a straight arc or a trivial circle to produce an essential circle. In a self-pinch of a trivial circle the two new circles are either both essential or both trivial. This follows from the product relation in the pair of pants.
\end{itemize}

A join of two trivial circles gives a trivial circle by the same relation. A join of a trivial circle to a straight arc gives just an arc with the original ends. These observations apply also to the reverse view from the final face. Write $P,Q$ for the inactive ends and $D,E$ for the selected active witnesses, read by transport. By offsets each of $D,E$ is available separately at each of $P,Q$. Write $p_P(D)$ for the potential of $D$ there, and similarly for the other three values. Traverse the square as $P,D,Q,E,P$. Its total weight is
\[
 [p_P(D)-p_P(E)]-[p_Q(D)-p_Q(E)].
\]
Thus the goal is equality of two differences. It would be insufficient to know only that both ends have signs available. When the signs differ, a single path of local disjointness edges common to the two ends, with the same global readings on the path, proves the desired equality by telescoping.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/diagonal.pdf}
  \caption{The exceptional square. One face has two saddle events in disjoint patches. The diagonal is directed by the chosen normal to that face. Only the mixed case without a remaining local disk requires a separate slide relation.}\label{fig:diagonal}
\end{figure}

\topic{Two joins.} The two bands must join the same two arcs. A third arc involved at just one change would have one of its ends paired differently after both. In the polygon the two initial arcs run to a common edge. Along that edge the two relevant ends are consecutive, since another straight arc starting between them would separate the two arcs where they are joined. Thus each single change gives a return there with the same interval. It has the same sign. In fact in either one-change face every visible return is of that sign. The two sides of the saddle cap region are in the same complementary side, or one can follow the strip joining the two returns when there are two. To check the latter statement take a band between parallel straight arcs. The two return regions on the face are on opposite ends of the rectangle between the old arcs, separated only by the little saddle strip. Before the surgery they belong to the same side. Away from the strip their signs cannot change. Unchanged trivial circles can be ignored by taking points just inside the edge intervals. Consequently both differences are zero.

\topic{Two pinches.} They must occur on the same original arc or circle. The two pairs of feet alternate there. Indeed a second pinch outside the portion pinched off leaves an essential circle. A pinch wholly on that portion gives at least one essential circle, by the product relation in reverse. For a circle the first pinch gives two essential circles and a second pinch lying on just one of those leaves the other one intact.

At the initial cleaned face the two visible compressions are local on the side toward the pushes. Their curves can be drawn with just one intersection. To see this, draw both disjoint bands using the two disjoint saddle neighborhoods and their strips to the initial face. Close the two bands along the initial arc in a thin rectangular neighborhood on the surface, or on the disk capping the initial trivial circle. These two joining chords cross once for alternating feet. The cap in the circle case is on the retained drawing of the cleaned sheet. In the original surface an essential pinched circle cannot have been made by a strip in the disk of that trivial circle. Thus it is the disk on the other side from the strips that is replaced by this cap. The two possible choices of a new circle at a pinch of a circle give parallel boundary classes after capping. The rectangle or cap can be chosen nearer to the face than the strips, with no other intersections. The same construction works at the final face using the two reverse pinches. Extra trivial circles are pruned as in \sref{sc:9.3}{\S{}9.3}. This is a drawing of the two actual boundary classes of the offset witnesses at each end.

The two signs are opposite, since boundaries of disks on one side have even intersection modulo two. Let $c$ be the frontier of a regular neighborhood of the two curves meeting once. It bounds a once-punctured torus in the common cell piece. It is essential on the punctured top, the only exception being the closed unpunctured torus excluded in \sref{sc:9.1}{\S{}9.1}. Compress the little torus using the first disk, and then in a separate copy use the second. This gives disks on the two sides at $c$. They and the two original disks give a path of disjointness edges between the original two choices, first going to the opposite disk at $c$, then between the two copies at $c$, then to the other original disk. Use small parallel boundaries wherever necessary.

The path has the same global readings at both ends of the diagonal. The ordered pair of curve classes meeting once determines $c$ up to isotopy on the punctured surface. For example align the first curve, cut there and align the single crossing arc of the second by the arc isotopy theorem, allowing its endpoint to slide around the first curve. The simultaneous crossing point can be carried along that slide. The signed disks are determined by their boundaries. Hence along the path the integrated potential differences agree. In a version using nonalternating representatives with two disjoint curves, their common opposite edge alone suffices.

\topic{A join and a pinch.} Write $s,t$ for the two arcs joined. The pinch must use one of these arcs, say $s$, and enclose the foot of the join between its two feet on $s$. Otherwise the pairing could not be restored. The join leaves $s$ to the outside of the disk between the pinch band and $s$, since that disk cannot contain the other arc $t$ reaching the polygon edges.

We specify the resulting \textbf{tube slide}. At the pinch-only face there is a circle $\ell$ and the two arcs, now denoted $s',t$. The two ways to obtain the inactive faces join $\ell$ to $s'$ and to $t$ by bands. The bands are on opposite sides in height of this middle view and their lines in the face are disjoint outside $\ell$. At $\ell$ there is a disk $D$ in the face. At the join-only face take the return disk $E$ toward a common edge of $s,t$. Ignore unchanged trivial circles, which can be pruned from the part under consideration. The arc of $E$ crosses the circle of $D$ once. Indeed its passage from $s$ along the join leaves through the portion between the two feet of the pinch. The curve closing the pinch separates this foot from the end on $s$ along the strip of the old arc. In particular $D,E$ have opposite signs, also seen from the parity of disk intersections in one body. The two possible returns at parallel arcs have the same sign as in the first case.

Compress at $\ell$ and cap it on either side. After cleaning this gives one common straight system $F$ at the two ends. The two original systems there are obtained from $F$ by joining small spots beside $s$ and $t$ with a tube parallel to the face, first in one incident cell, then in the other. Here are details ensuring that the tube used in this description is prescribed. In the slab make the pinch first and the join second. This is possible by changing the order of the independent pushes. Between them use a disk in the face bounded by $\ell$. There are no other retained arcs in the disk. In either half of the slab the band from the circle to the relevant arc now carries a \textbf{capped disk}. The union of the band and cap is a disk flap on the arc strip. Slide this flap back to the strip, keeping the center spot of the cap. Its track can be taken along a radius of the cap and the middle of the band. This is the elementary disk move of \sref{sc:9.3}{\S{}9.3} for the arc and trivial-circle saddle. Perform it at both bands, keeping the two radial lines apart except at the center. On reversing the compression the joining arc therefore follows these two tracks and the short interval between the cap centers. It is parallel to the embedded arc through the face disk and the two bands, from one of the remaining straight arcs to the other. More explicitly, away from the two saddles the tracks are in the product strips of regular face motion, and at a saddle they run down the center of its rectangular attaching strip. The radial intervals fill the part between the strips in the disk of $\ell$. Pushing to either extreme section of the slab puts this whole arc just on its indicated side. The restored tube has $D$ as transverse disk and the strip from the tube toward the common edge gives $E$. The drawing is made on one face with its incident \textbf{occurrences} and applies also at a self-identification of cells. It realizes the same two global readings of $D,E$ at the two ends, by the given transverse transport. No exterior rim has been moved through an edge.

If $F$ has any local disk $B$, choose it off the tiny spots on the two strips. In each picture insert the tube in a sufficiently thin face collar. The interior of $B$ and its open boundary curve or arc can be taken clear of this collar except at prescribed edge germs. To check the assertion at an end, first truncate the edges to tubes, using half tubes at boundary edges. The face strip ends in a rectangle on the tube, with its angle in an arbitrarily small neighborhood of the face direction. A retained interval disk in a cell has its open interval in the interior of that cell's angular sector. Put its end germ there also. For a repeated occurrence take the prescribed side of the very same face direction. Shrink the rectangle so that the germ and the strip of the disk avoid it. On a boundary half tube this uses a small displacement of the spanning arc on the exterior annulus and the corresponding movement along the two rims. A retained ordinary curve can be kept in the interior of its cut sheet. Compactness away from these germs now allows the entire slide neighborhood to avoid the chosen disk. On filling the tubes one recovers the common-interval or consecutive-end convention even when the intervals coincide or have one end in common. Thus $B$ lifts to the same globally marked disk disjoint from $D,E$ in both pictures. An essential curve remains essential on restoration of the tube. In fact cutting back along its transverse circle and capping takes a nullhomotopy off that circle by the disk criterion on the original surface, since the transverse circle is essential. The path through $B$ gives the same difference of potentials at both ends, as required.

If $F$ has \textbf{no} local disk, use exactly the extra slide comparison of \sref{sc:9.2}{\S{}9.2}. Both signed choices exist locally at both ends by offsets. Their potentials then have the same difference. For the finite comparison one can make this relation on all such $F$ with empty ordinary compression collection. In particular there is no need to verify absence of arbitrary interval disks. In the bounded case the sheets of $F$ are now incompressible in their cut cells, including possible disks. A new whole closed piece in the interior of a cell cannot have been cut off here. Both ends of the removed tube are on pieces reaching the face, and every unaffected part still has its old contacts. Keep the actual face strip between the two arcs. In a polygon with its other arcs that strip has finitely many choices up to isotopy, by cutting the polygon at the arcs. Use \sref{st:6.2}{Lemma~6.2} on the pieces, restore the tube on each side and retain only valid marked systems with the indicated disks. This produces the bounded slide relations used later. For the unbounded case \sref{ch:11}{Chapter~11} must give the same comparison.

This completes the exceptional-diagonal test. It used the simultaneous active choices only through their actual global boundary classes, their signs and the indicated local paths. Thus the entire square has zero sum. If the two inactive corners of a square are the ends of the other diagonal, both active disks were already placed together in the two triangles of \sref{sc:9.3}{\S{}9.3}.

\section{Squares with prescribed end disks}\label{sc:9.5}

We prove the weak-pair and fixed-disk assertions of \sref{st:9.1}{Lemma~9.1}. A disk can be made local on a transverse isotope of the top by the shrinking construction of \sref{sc:4.4}{\S{}4.4}, now with a whole collection of face germs. For a compression choose an interior point off the faces. For a bridge choose a sector off all face directions at its interval, first adjusting the strip there. An incident sector along the edge gives the same abstract cell all along the subinterval. At a consecutive pair sharing an endpoint choose separate small sectors and take any needed angular turns at the two different free ends. The shrinking isotopies have disjoint moving supports and leave sufficiently short end germs fixed.

For a span first move the spanning strip on the empty sector to one of the boundary edges across that sector. Its endpoints are free on the two rim circles. For adjacent spans use distinct boundary-edge strips, available by \sref{sc:8.2}{\S{}8.2}. The ordered pair of distinct feet on the shared rim can be moved to the desired pair since the space of such ordered pairs on a circle is connected. Correct any winding by taking turns at the \textbf{other} feet, which are on two different free rims. In the interior of the transverse half disk at a boundary edge the directions form an interval. Adjust a strip to a chosen incident cell sector, interpolating along the boundary edge and moving the end germs on their surface half disks. Shrink toward this strip keeping the exterior itself fixed. One can leave the short product germ at the boundary fixed by making these choices on the original disk. The two disks therefore have disjoint moving supports. A span paired with a compression or strand bridge off its rims uses the same choices separately. The triangle and turn calculations use exactly these freedoms of representatives.

For two global weak pairs make a disk cycle with these two crossings and paths of like signs joining their respective endpoints as in \sref{st:4.2}{Lemma~4.2}. Use a surrounding compression at each bridge and span when beginning a path to another disk. The two prescribed crossing pairs can therefore have their strip representatives chosen first. At every occurrence of a disk choose a shrinking into a cell, disjoint in moving support from the neighboring shrinkings. A compression used between two other disks has its shrinking in a sufficiently small neighborhood of itself. At changes by surgery choose the successive representatives actually disjoint. Choices at a repeated disk need not coincide.

Use one square for each consecutive pair as in \sref{sc:4.4}{\S{}4.4}. The edges at the initial position glue along the shrinking axes, giving a disk of squares. On the two outer sides of a square one prescribed disk is local throughout, with both consecutive disks local at their outer corner. Take generic shrinkings for the open faces, regular at their ends. The independent supports give the rectangular grids and the prescribed diagonal rule of \sref{sc:9.3}{\S{}\S{}9.3}--\sref{sc:9.4}{9.4}. All global disk data are read by the square isotopies back to the original marked top, agreeing on the axes. Each little rectangle has sum zero.

For precision, on every outer side adjoin one vertex, its already local prescribed disk. For a step from an active position to this vertex use the actual edge increment. The visible witness and the prescribed disk miss one another off the edge conventions. At an inactive position use the potential there of the prescribed disk. Consecutive positions along that outer side give triangles with this vertex. Two active positions use the parallel levels clear of the prescribed disk, two inactive ones use the single-change identification, and a mixed step uses the simultaneous offset and local disk in the cleaned position. Each sum is zero. At the outer corner attach the edge of the two prescribed disks with its actual increment and use the same triangle argument. Summation gives zero on the given cycle of disks. Its integral is the difference of the two global pair readings, proving their equality.

Suppose there is a global pair and we have a straight occurrence with a local disk of each sign. Start at the local negative disk, use a negative path to the negative disk of an actual pair, take the opposite edge and return by a positive path to the local positive disk. Use the same construction on this \textbf{path}, taking the first and last shrinkings constant. Even a local span can be retained in place by starting its like-sign path with a surrounding compression. The resulting fan of squares has its two free axes constant at the given straight position. Its outside sum on the original disk path is the global pair reading. At the two ends of the fan the potential difference is the specified jump $J$. All interior sums being zero proves equality with $J$. The argument at this occurrence did not require that any other thick level be irreducible under the reductions.

At a fixed peak use just a path from one shrunken geometric disk to the original position and out to another shrunken disk. At active positions all visible readings agree by disjointness. The same is true on an active step by the parallel levels. At an inactive position use $R$. Consecutive inactive positions have the same reading, and on a mixed step the offset disk is local at the inactive end. At the endpoints a prescribed local disk is available, disjoint from active choices or retained at cleaning. Thus the two prescribed readings agree. The identical argument with a path beginning at any straight position identifies $R$ there with an actual reading whenever one exists. If there is no geometric disk all regular positions are inactive. Cleaning and single changes identify their pictures. This proves the fixed assertion.

The same one-parameter construction proves existence in the ordinary case with both signs but no global opposite edge. Use a disk of each sign separately. Every active position has just one visible sign, constant through an active step. At an inactive position next to an active one the neighboring sign is available locally by offsets. On an inactive subpath the cleaned pictures correspond. At either end the shrunken disk provides its sign, which must agree with a visible sign if active. Thus somewhere there is an inactive position with both signs locally after cleaning. No choice of jumps has yet been used for this existence assertion.

\section{Comparison in the absence of a global pair}\label{sc:9.6}

Consider two straight ordinary positions with both signs locally, and a transverse isotopy between them. Assume there is no global weak pair. We construct two paths, each homotopic to that isotopy with the endpoints fixed, one bearing a positive witness throughout and the other bearing a negative witness. At a regular position of such a path a witness can be a visible disk or a local disk of the stated sign.

For a given sign choose one local disk at either end. Use an ordinary compression of this sign to carry along the isotopy, with like-sign disjointness paths at the ends connecting it to the chosen disks. For each successive change of disks shrink the next one into a cell while the first is still local, then undo the first shrinking. These are the other two sides of the square of independent shrinkings. At a chosen endpoint the local disk needs no shrinking. Use the surrounding compressions as before.

Along the original isotopy transport a neighborhood of the carried compression and shrink the disk in this neighborhood about a moving interior point. Take a continuous family of shrinkings. The point can be chosen to miss the edges and cross open faces transversely, one at a time. Away from the finitely many crossings the small disk is in a cell. Near each crossing take coordinates flattening the face. Arrange the shrunken disk parallel to the face, with the surface forming a short transverse cylinder at its boundary. At the crossing the section of this cylinder in the face bounds the small disk in the face, an essential visible witness of the given sign. The local neighborhood of the compression is free of other sheets. For a short time interval about the crossing the visible witness persists. On either side one may turn the disk as needed while in the cell. These choices use the ball and boundary collar of the shrinking, and interpolate to the original configuration at zero shrink parameter. The entire path, including the changes at its ends, is consequently homotopic rel endpoints to the given isotopy. There is an open cover by the two witness conditions, so the path can be perturbed to be generic. This proves the construction for each sign.

Join the paths by the homotopy. Use a generic two-parameter family here. We no longer have independent square parameters. Keep the edge and rim collars transverse and standardized, so all tangencies occur in compact parts of the open faces. For completeness we give the discriminant calculation. Near a tangency write the moving sheet as a graph with signed height $f(x,y;q)$ over the face, where $q$ has two parameters. Tangency is
\[
 f=f_x=f_y=0 .
\]
These are three independent jet conditions on a four-dimensional domain. The ordinary solutions form curves with a center or saddle in the surface variables. A singular Hessian adds a condition. At the resulting isolated points the Hessian has corank one and the third derivative in its null direction is nonzero, since the other cases add still another condition. Two tangencies at distinct points give isolated crossings in the parameter domain. The count is six equations in two pairs of surface coordinates and the two common parameters. Higher coincidences have excess codimension. These uses of transversality are the local form of~\cite[Chapter II, Theorems 4.9 and 4.13]{GG}. In the multiple-point count include equality of the parameter coordinates on the separate jets, or vary the two height functions independently in disjoint charts at the same parameter. Bump functions times polynomials realize the required jets, leaving the end collars fixed. Small changes preserve the embeddings and witness conditions on the specified paths.

To check the local picture at a degenerate point, choose $f_{yy}\ne0$, solve $f_y=0$ for $y$, and let $g(x,q)$ be the restricted height. At the event $g=g_x=g_{xx}=0$ and $\lambda=g_{xxx}\ne0$. Put $U=(g,g_x)$. The matrix $U_q$ is invertible by transversality of the three zero conditions. Hence the change curve is parametrized by $q(x)$ with $U(x,q(x))=0$. At the event,
\[
 q'=0,\qquad U_q q''=(0,-\lambda),\qquad (U_q q''')_1=2\lambda .
\]
Indeed the first component of $U_{xq}q''$ is $-\lambda$, and the third derivative formula has three such mixed terms. The second and third derivatives of the curve are independent. This is an ordinary cusp. In coordinates with the tangent as first axis, that coordinate has a nondegenerate extremum and the transverse coordinate separates its two branches to third order. There are just two local complementary regions. The implicit function theorem at ordinary points, this description at a cusp and compactness give a finite division by curves, with only ordinary crossings and cusps.

The weights of \sref{sc:9.3}{\S{}9.3} have zero sum on a circuit about any point of this division. Regular paths preserve the relevant data. At a smooth event the two crossings cancel. At a cusp there are just the two adjacent regular regions, each connected on the little returning circuit between its two crossings. The active sign is unique wherever present by the absence of a weak pair. Thus the two weights again cancel, using the same cleaned data on the inactive region if any. At a transverse crossing of two event curves use \sref{sc:9.3}{\S{}\S{}9.3}--\sref{sc:9.4}{9.4}, since the two patches are disjoint and can be ordered on the face levels. Subdivide, or push a generic circuit across these elementary circuits. The two witness paths have equal total weight.

On the negative witness path every active sign is negative, since a local disk of the other sign misses a visible witness and would give a weak pair. The weights there are zero. On the positive witness path every active sign is positive. Over each intervening inactive interval the cleaned picture is transported by the single changes, and the two weights at its ends cancel. The initial and final intervals give precisely $J_{\rm initial}-J_{\rm final}$. With no active interval the two jumps already agree. This proves the last ordinary assertion of \sref{st:9.1}{Lemma~9.1}.\qend

\section{Transport of the thin surfaces}\label{sc:9.7}

We finish with a marking issue for the use of the lemma. Suppose two straight systems of punctured thins, injective after drilling the strands, are related by transverse isotopies and allowed cell maps rel their boundaries. Exterior cuts are fixed. A fixed thin may be taken as its actual one-sided surface. Its punctured group injects when the group of its horizontal double injects, since an element of the kernel would have square trivial in a torsion-free surface group. We need to align the thins first by cell maps, then compare the thick surfaces in the fixed chambers by transverse isotopies.

Blow up the strands to annuli. At the ends use the separated strips and disks of \sref{sc:8.2}{\S{}8.2}. Prescribe the ordered crossings at the same heights on each strand in both systems. Any end transport can be made rel the boundary of this drilled manifold. Here are details for the tube annuli. The transverse isotopy may first be straightened near the strand endpoints, which are fixed at the exterior. It carries an ordered family of normal circles, with a motion along the interval and rotations of the circles. Its end map has total twist zero rel the two ends since it was obtained by this isotopy. The cell maps can be fixed in small collars of their boundaries for this calculation. Flatten the surface germs near their crossings. Adjust the motion along the interval to the prescribed heights and undo the end annular map preserving the marked circles setwise. Indeed on making the circles pointwise fixed, twists on the intervening subannuli have sum zero. Choose integral rotations at the circles successively to absorb these twists, starting and ending with zero. The remaining corrections are isotopies rel the circles. These are actual collar adjustments allowing rotation of the flat puncture disks. At exterior rims use the prescribed product collars throughout.

The face disks in this drilled manifold are disjoint proper disks, including after cutting at fixed exterior sheets. Their images have exactly the target boundaries. Within a face disk the arcs of the target thin system and those of the transported face disk on that same system have identical endpoint pairing. In the two disks this follows from straightness with the same ordered endpoints on at most three edge intervals. The two arcs of each pair are homotopic rel ends in the drilled manifold since each is homotopic to the same subpath of the common disk boundary. By injection they are homotopic on the thin surface itself. Match them there by isotopy rel the rims, simultaneously by bigon removal for arc systems. At a one-sided surface use the actual arc isotopy and the normal interval neighborhood. This motion extends over collars.

Now cut at the thin surfaces. The remaining parts of the face disks are disk systems with the same boundaries, with the two local sides at an arc specified. The matching on the little normal strips can be made first, since the transverse arc germs on the two sides continue to the prescribed endpoints. In the irreducible cut manifold match the disk systems rel boundary using disk uniqueness. Make the map on each face the prescribed one using isotopy of a disk with its arc system, and undo the strip separations in order. The resulting map is a cell map with the required boundary markings. No assumption about the mapping class group of a whole cut region was used.

After the thins have been carried to their target the corrections preserve them setwise. Their effect on the other levels can be taken by transverse isotopies in the respective chambers, since a sufficiently small collar of the thins stays off all the other levels, and the strand motions preserve order. If desired first straighten the moving collars at the cut surfaces and then extend into the complementary open chambers. This proves the required transport, with the lifted orders and determinant carried by the actual maps. In particular a homeomorphism of a cell containing an unmarked end is still part of the comparison. It need not be isotopic to the identity there.

\chapter{Annular boundary moves}\label{ch:10}

In the construction of \sref{ch:8}{Chapter~8} a return to a boundary edge can represent a disk spanning an exterior annulus. Treating it just as a compression fails when two such disks run over neighboring annuli. We give this configuration a reading by a \textbf{shorter boundary problem}. This chapter is in the hyperbolic-root setting unless a local product is explicitly specified. In particular $T$ is incompressible, including for a boundary calculation made in $X$ before cutting at $F$. Keep the same group $G_0$ of \sref{sc:8.5}{\S{}8.5} at shorter problems.

The reason for introducing this second recursion is that the two arcs at adjacent annuli can be disjoint while the surrounding compression disks intersect. Filling the rim circles temporarily turns the two arcs into the familiar cancellation of a pair of excursions at a bridge. On redrilling, the operation takes away two sutures and preserves the genus. The apparent choice of where to put the pair back is analyzed in \sref{sc:10.2}{\S{}10.2}.

\section{Boundary occurrences and the local move}\label{sc:10.1}

Consider one string or the cyclic list of sutures at $T$. A \textbf{sector} is a horizontal exterior annulus between successive sutures. An empty sector has no ends of $K$. In a whole cyclic pattern the sector with all the ends is called occupied. For a string the ends were placed outside, and we do not wrap the string around through a cut. A rim on a suture is an actual occurrence of a level, in its given order from one end of the suture to the other. Sectors reaching a level are continued to it by their strips of suture. For a sector to reach a thick top \textbf{directly} at both rims there must be no intervening level at either end. It is then an annular bottom of that chamber.

Use a \textbf{span} over an empty sector reaching a top directly. It is a disk joining a spanning arc of this annulus to an embedded arc on the top, with its interior off all levels, strands and exterior. The arc on the top is in the quotient, even at a fixed peak. At an ordinary peak use the sign of the side containing the annular bottom. Cutting the bottom at the spanning arc and putting two copies of the disk on the slit gives a surrounding compression. Its boundary on the top is the extra frontier of a small neighborhood of the two rims and the arc, a pair of pants. The disk splits off the annular product with the two specified rims. Indeed thicken the spanning disk onto the bottom annulus. This gives the product with its single attaching disk at the frontier just described. The boundary of the disk is essential on the punctured top except at an unpunctured annular top. At such a top, in the absence of sphere branches, the bodies are products. Disk bottoms would cap an essential rim, and the genus and endpoint counts leave only an annular bottom and no additional handle on either side. At a fixed top the annular neighborhood and the strip along the spanning arc have a consistent side supplied by the disk. The extra circle is two-sided and cannot cap off on the nonorientable top.

The ends of a span used here are at distinct rims. In a cyclic list of length one the only sector is occupied. In length two there is only one empty sector. For two consecutive sectors reaching a given top, with the same middle rim, work from a lift of that rim. At a paired peak all three occurrences must be on the same lifted top and the successive sectors lift along a single portion of the lifted boundary torus. At cyclic length two this torus lifts trivially, since the character is dual on $T$ to two parallel rims. The two outside occurrences would be on the same lifted suture, hence the same rim. This precludes the three-distinct-rim model below. In particular an arc crossing a separating co-core just once cannot start and end in its annular part. At length at least three the three sutures are distinct. Four successive occurrences at an ordinary peak can have the first and fourth on the same suture in cyclic length three, but they must be \textbf{different occurrences}. The torus lifts in a connected double cover in odd length, so those lifts are on different lifted sutures and cannot be the same point of the chosen lifted top. At a fixed top we will only require the three-rim test.

We say there is a \textbf{turn} at two adjacent empty sectors if they reach three consecutive rims on a thick surface and there are spans over them with disjoint open surface arcs and disjoint interiors. At the common rim one can bring their two feet together. The arcs then use the two opposite incident sides. At an ordinary level the two signs are opposite. At a fixed level this describes the local sides at the shared rim.

\assertion{\sref{st:10.1}{Lemma~10.1} (removal of a turn).\label{st:10.1}} Ignore $K$ for this operation. A turn can be removed, leaving an ordinary or one-sided system of the same amalgamated Euler genus, with two fewer sutures on the specified string or whole torus. Its output recovers the original output by insertion at the resulting suture. Insertion and removal compare the determinant by the disk identification after capping. This assertion holds with intervening levels on the two outer sutures of the triple.

\pf For a local description temporarily attach a solid torus with meridian the rim slope, or a tube $D^2\times I$ along the corresponding annulus of a string. Mark the core. Cap the rims by cross-sectional disks. Extend both spans to bridge disks to the core, choosing radial intervals at the caps. Push the two successive parts of the core near the two surface arcs by the disks. Their union through the middle cap follows a single simple interval on the capped top. The three cap centers are distinct. On a disk about this interval the core is locally a graph with three ordered simple zeros and two opposite excursions. Replacing this graph by one with a single crossing is the operation. It can leave the crossing at either end, the two choices differing by a slide in the disk. Reversing it inserts two crossings. A neighborhood of a simple interval is a disk also on a one-sided surface. Only this local construction is made in the filling. No recognition or irreducibility statement about that manifold is needed.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/turn.pdf}
  \caption{A section of the capped disk chart. The horizontal segment is the surface and the curve is the core. Cancellation preserves the two end germs. The inverse is an insertion, which can be carried along a bridge by \sref{st:10.2}{Lemma~10.2}.}\label{fig:turn}
\end{figure}

Here is a description keeping track of all the bodies. Take a ball about the interval in the disk, meeting the temporarily attached core in a trivial subarc through the three crossings. One may take it before the push by including the neighborhoods of the bridge disks. In the unfilled manifold the ball becomes a longitudinal solid torus $R$. Three vertical annuli lie on the old exterior, and there is one new vertical annulus $U$ on its inner interface. In $R$ the top is a disk with three open caps removed, its remaining rim on $U$. On the rest of the chamber the new portion of the exterior is $U$. The old patch and $U$ are the two longitudinal annuli in the boundary of $R$. Thus deleting $R$ amounts to pushing in a boundary collar, with its end circles retained. Use the resulting identification with the underlying manifold for the shorter problem. On the two sutures at the outside of the triple continue $U$ through the unchanged collar strips, to the next lower exterior on one and next upper exterior on the other. In order, on the new suture one now sees the old lower part of one outside list, the retained top once, and the upper part of the other list. All intervening level collars simply continue by products. This description also allows one to stop at intermediate transverse sections of the outside lists and concatenate the strips later.

In the original chamber each annular bottom in question has its product cut at the given spanning arc. The neighborhood on that side in $R$ is exactly its product with one joining handle. The remaining attaching spots are off this model. For a direct verification cut at the surrounding disk described above, using \sref{st:3.1}{Lemma~3.1}, and keep the collar of the slit. The annular end becomes a disk end at this slit, and omitting this ball and its joining handle leaves the body on the remaining side. In the capped picture this is removing a trivial bridge with its product neighborhood. The two operations use opposite sides of the interval disk and fit along that disk. Equivalently the uncut picture is obtained by adding to each side of the shortened body the new annular product and its joining handle. The continued strips are ordinary product collars. This proves the body assertion in both directions.

The same construction respects the cover. The character is zero on the core of $R$ since it is a rim, so $R$ has two copies, and the two replacements on them are interchanged by reflection. The lifts of the retained collar strips specify the incident bottoms. Heights on the unchanged parts still work, since the concatenation passes through the retained thick time. Product copies may be kept for the calculation. In particular different occurrences of a paired surface along one suture do not require identifying their collars.

One can now amalgamate the remaining system first. Along $U$ the height is increasing in the selected lift. Use the product extensions of all the levels there. The nonproduct operations of $R$ are the one ascending and one descending join at the designated thick time, in that order. All other handle spots can avoid the strips and $U$. Thus one can sort the other operations independently and commute them past these two while retaining this order. Do this on the two copies for the reflected case. After amalgamation $R$ gives precisely the insertion at the resulting single rim. On a capped surface the local replacement is on a disk, giving the same genus and the natural identification of its homology orientation. This also follows by the chain rule of \sref{sc:4.3}{\S{}4.3} applied off the disk. Stabilizing balls may be kept elsewhere. This proves the lemma.\qend

Three successive disjoint spans through \textbf{four distinct occurrences} have the analogous model. In the capped top the neighborhood of the chain of three arcs is again a disk. Cancel either consecutive pair of excursions. In the rectangle the remaining two crossings have the same order and the signs on the three complementary intervals agree. Align the zeros in order and interpolate the graph heights with those signs. This proves equality of the two shortened models with the intervening labels taken in order. If the first and fourth rims are at different places in the same suture, cut the model in the untouched interval between them and keep its other occurrences in order. The description with partial continuation strips just given still applies. For example in length three the chain runs through all three sectors, so this case is needed only when the strands in the occupied sector can be forgotten. In the filling take a point in the unused open interval of the common suture, off all the levels. Based there, the portion of the core through the chain is a proper interval with four distinct crossings, including its distinct first and last crossings. In lifted order the first and third have the same crossing direction and the second and fourth have the same crossing direction. Both cancellations leave the same ordered pair of directions. All the occurrences outside the chain lie on the unchanged return interval. After drilling, the now single suture contains their original ordered list between the two retained occurrences. The interpolation of the two graphs is fixed near the ends of the interval. This gives the same correspondence on the marked copies, even in this length-one result.

\section{Insertion positions and shorter symbols}\label{sc:10.2}

We need the freedom to insert at different positions on the same boundary list. In a single splitting after forgetting $K$, every exterior annular bottom has an ordinary product disk on the \textbf{cut-open side}. Take a spanning arc off the finitely many attaching spots of its product. In the filled picture a core subarc between the consecutive crossings is thus a trivial bridge on this side. For a one-sided splitting its projected arc on the capped top may have self-intersections.

\assertion{\sref{st:10.2}{Lemma~10.2}.\label{st:10.2}} Insertion can be moved from one end of this bridge to the other, respecting all unaffected positions. This comparison is by a boundary-fixed map in $G_0$ with the indicated assignment of the ordered expanded rims. For a single crossing on a cyclic list it gives the shift of the three expanded positions by two.

\pf Move the bridge by its product disk into a small collar of an embedded arc on the side cover of the capped top. The endpoints are the indicated lifts of the two cap centers, different lifts of the same center when there is just one crossing. The other core arcs can be kept out of the thin collar along the moving arc, apart from their prescribed end germs. The disk misses them and the compact part of the lifted arc away from its ends lies in the interior of the top off all cap centers. Take regular projected end charts and a generic projection of the lifted arc to the surface. At a single crossing of a closed core use a smooth joining of the two germs at that crossing. Away from the ends the projected arc is immersed with finitely many transverse double points. At every double point its two chosen local normals are opposite, since its lift is simple.

In the normal direction given by the moving lift take the core as a positive height graph in the interior of the interval, zero at the ends. Introduce a very short negative excursion with two simple zeros just inside the first end, move its support to just inside the last end, and compare in the two embedded end charts. There is always an embedded core during this motion. Use supports shorter than the separation of the two parameters of every double point. Take the magnitude of the negative excursion less than half the least original positive height at the finitely many double-point preimages, whenever there are any. The other strand at a double point is then unchanged at that point and on its own positive side. The two heights in a common normal coordinate cannot agree. Interpolate in the end charts by the elementary disk graphs. In the one-crossing case the two end charts are opposite subintervals of the same crossing chart. The old crossing is now at the other end of the inserted triple, giving the stated shift.

The slide is an isotopy of the core transverse to the capped surface. It extends with the surface preserved, first in crossing charts by motion of the points on the surface and in transverse coordinates, then along the remaining subarcs. It preserves the determinant. To see the boundary framing, compose creation, slide and removal of the dip, allowing tangency to the surface during creation and removal. This loop of embeddings of the parametrized core contracts. Multiply the height changes by a number going from one to zero, using the same double-point inequalities. The changes in the end charts may also use graphs with this contraction. The preliminary motion to the collar and its reverse cancel. Here is why contractibility supplies the required relative comparison. Denote the insertion motions of the core by $a$ and $b$ and the sliding motion by $s$, so the loop is $a,s,b^{-1}$ in time order. Transport the two transverse pairs back to the original drilled manifold by the inverses of the motions $a,b$. The end comparison on that manifold is consequently the end map of an ambient extension of this loop. The slide preserves the capped surface, while the two transports specify the models of the inserted surfaces.

Lift the contraction of the loop to ambient isotopies starting at the identity. In smooth charts this follows directly by extending the velocity along the moving arc or circle to a time-dependent vector field in a thin tube, using a cutoff. For a family of arcs fixed near their ends take the field zero there. Local extensions in the parameters and space can be combined by a partition of unity, since their values along the moving core already agree. Integrating the fields gives continuous ambient lifts. At the constant path use the zero field. If the original ambient extension was specified, its difference with the lifted extension is a path fixing the parametrized core, starting at the identity. During contraction the end maps also fix that core. This proves that, after forgetting the surface, the comparison is isotopic to the identity with the core preserved. Equivalently trivialize its normal disks over the parameter disk. In particular there is no meridional shear on the drilled boundary. For a string the tube can be kept fixed at both outside ends, giving total twist zero there.

After drilling and matching the ordered expanded positions, a residual torus map isotopic to the identity and preserving the individual ordered parallel circles can be corrected to the identity in a collar preserving the final splitting. Straighten on the circles. Twists on the intervening annuli have sum zero, so successive changes of the integral lifts of circle rotations absorb all twists. The same proof uses zero rotations at the outside ends of a string. Loops of the entire torus of translations are permitted boundary-fixed collar maps. Thus the comparison after collar correction belongs to $G_0$, by \sref{sc:8.5}{\S{}8.5} or by the free-torus isotopy just described. This verifies the marking statement.\qend

Here and below take all changes of labels together with their actual collar maps and lifts. In particular a shift around one torus is not permission to exchange the lift assignments at unrelated boundaries. If one uses explicit labels in the cover, do the slide on the chosen lift and its image and use the continued upward and downward strips to read the result. A whole circuit can produce the lift of a torus translation loop, which is included in the actual kernel action.

Suppose the shorter classification is available for the same target Euler genus. For a string of $b\ge3$ sutures use one symbol $P$ for each resulting class on that \textbf{specified string} with $b-2$ sutures, all other patterns retained. Interpret it by insertion. For a cyclic list of length $b\ge3$ take the shorter classes modulo shifts through two positions, realized by cyclic relabeling and the corresponding boundary collar identifications. To check the count, let $i$ record the inserted position in the shorter list of length $d=b-2$, and $j$ the start of its triple on the expanded list. Advancing along a bridge changes $(i,j)$ to $(i+1,j+1)$ with the orders retained. After $b$ advances the expanded start is fixed and the shorter assignment has advanced by two. After $d$ advances the shorter assignment is fixed and the expanded start has changed by $-2$. For an even list use the given alternating signs. For odd length the step of two generates all cyclic shifts, with the same lift convention. On a string there is only the order-preserving correspondence when the start is specified. This proves that each symbol has a well-defined expanded class. No injectivity of insertion is presumed.

On different strings include the finite relations given by inserting both turns on a class with the two shortenings, in either order. On a single list successive insertions have the same last symbol independently of the places of earlier insertions by the preceding argument at shorter lengths. For two turns in different chambers their local models can be taken separately. Indeed a shared outside suture can be cut between the two distinct occurrences and its product strips concatenated after both cancellations. The two turns use different sectors, since each sector reaches only one chamber directly. In cyclic length four two different chambers cannot use up all four sectors by two such pairs. On a component of the lifted torus the first chamber would precede the second at one of the two shared sutures and follow it at the other. Both triples lift to their individual chamber occurrences along this torus, contradicting the strict order. In length three two disjoint pairs of sectors are impossible. Thus whenever both cancellations are needed in different chambers there is room for the shorter comparison. This verifies agreement of their symbols, also if they are turns only after forgetting strands. All the symbols used at a given length can be formed by the smaller classification and the indicated finite operations.

\section{A product calculation and the longitudinal solid torus}\label{sc:10.3}

We give the two elementary classifications used for boundary collars. For the first the reductions are just the disk and erasure changes of \sref{ch:3}{Chapter~3} with the strand set. In particular no shorter reading at an exterior turn is needed.

\assertion{\sref{st:10.3}{Lemma~10.3}.\label{st:10.3}} Let $A$ be an annulus. Use $A\times I$ with its ends as opposite bottoms and its two side annuli as sutures, with any finite number of vertical strands over distinct interior points. A system of ordered splittings there reduces to the product, disregarding the counted stabilizations in ball erasures. The same conclusion holds with a connected orientable base having nonempty boundary in place of $A$ when the rims are essential and each vertical annulus is met at most once by each level.

\pf Reduce to a terminal system. The exterior bottoms inject after drilling, with no bottom bridge. Use \sref{sc:4.5}{\S{}4.5}. Subdivide the base into triangles with vertices at precisely the interior strand points and additional vertices on the boundary. Such a subdivision can be obtained by cutting the surface into polygons by arcs between boundary vertices, triangulating the polygons, then inserting the interior points. Use the vertical rectangles and triangular prisms. A level meets each vertical boundary edge at most once, so no return to such an edge is possible. In each interior rectangle its arcs have ends just on the vertical edges. Put the punctured thins straight using the disk and strand tests, eliminating trivial circles. At a boundary rectangle use the prescribed spanning arcs.

Each proper piece in a prism is a disk. Its group injects on the punctured thin by cutting at arcs and the prism adds no group in the drilled product. More explicitly a boundary loop of a nondisk gives the outermost disk compression in a ball, using disk caps of any inner circles, as in \sref{sc:7.2}{\S{}7.2}. A trace runs once around the vertical annulus of the prism. At every rectangle a nonreturning arc goes through to the next edge. Thus a trace is an embedded covering of the circle of directions, hence has degree one in absolute value by order. A closed thin missing all the rectangles and strands cannot occur in a ball. Even if a closed thin missing the strands meets the rectangles, its group would inject into the free group of the drilled product. This excludes positive genus. A subgroup is free by taking the corresponding graph cover, whereas a closed orientable surface of positive genus is aspherical with nonzero second homology. Spheres without punctures have been erased. Matching the disks in order through the prisms gives parallel horizontal copies. Indeed ranks in the vertical intervals agree over the base, and disjoint disk systems in each ball are standard. In particular every connected thin is one copy. The successive chambers, including the two exterior ends, are therefore marked products again.

In one such chamber both sides of a nonproduct terminal top must have disks and there is no weak pair. A product to an inner surface would have been erased, and a product to an exterior with a disk opposite would contradict the exterior test. Use the one-parameter existence argument of \sref{sc:9.5}{\S{}9.5} with the rectangles. It uses just nonreturning arcs on two edge intervals, with no boundary spans needed. It gives a straight position with both signs locally and no local opposite pair.

In the balls a nondisk sheet gives an ordinary peripheral compression. At least one such sheet is necessary, since with just disks each disk visits a vertical edge only once in its abstract prism, so there is no interval disk. There cannot be ordinary disks of opposite signs, since the peripheral curve can be taken off every other ordinary boundary curve. Hence there is a local interval disk of the other sign. Cut at it. If any nondisk remains there is an ordinary disk in that cut picture, giving by restoration an ordinary disk disjoint from the interval disk, by \sref{sc:7.6}{\S{}7.6}. All ordinary disks had the first sign, a contradiction. Thus the cut pieces are disks. Restoring the single band gives exactly one annulus as nondisk, by orientability. In the original picture compress that annulus at its core instead. This leaves all the original traces in place and gives disk pieces throughout. Matching now gives horizontal copies again. The two disks obtained from the annulus are in the same prism and so belong to \textbf{different} horizontal copies. The original connected top therefore had at least two rims on each vertical boundary annulus. This contradicts the occurrence condition. Hence each chamber is a product, proving the lemma.\qend

For later use the same prism argument in a marked product with \textbf{closed} base and at least one vertical strand gives the last contradiction when the base has positive genus and the top is required to have just the base genus. Restoring the tube between the two copies adds their genera. One can triangulate with the specified vertex set allowing identified corners, by a one-vertex polygon presentation followed by subdivision at the other specified points. If there are no strands and the genus is unchanged, both bodies of a splitting between these two ends are products by the handle count when the ends are on opposite sides. The use for chains of product passages in \sref{ch:12}{Chapter~12} only requires the calculation on the single chamber in question.

\assertion{\sref{st:10.4}{Lemma~10.4}.\label{st:10.4}} In a solid torus with $m$ longitudinal sutures, $m>0$ even, and alternating annular bottoms, the ordered splittings of each genus are obtained from the annular product by successive insertions and stabilization. They form one class rel the boundary.

\pf A longitude here is a primitive generator in the solid torus. Reduce an ordinary system, with no strands, to a terminal system. The exterior annuli are incompressible. Thus the thins inject, and are longitudinal annuli. Closed positive-genus surfaces cannot inject into the cyclic group and spheres have been erased. A proper one has group a subgroup of the cyclic group and no disk rim is possible. Each annulus separates and is parallel to the exterior. For a direct check use a meridian disk meeting its two rims once each. Remove circles and use the spanning arc of intersection. A subdisk cut off by it gives the product to the corresponding boundary annulus, by cutting at the span and using disk uniqueness in the ball. This works successively for the disjoint system of annuli. Its regions are solid tori with longitudinal sutures. On either side of a thin annulus the exterior interval it cuts off has an odd number of sectors, since the sectors at the two ends must have the same sign relative to that annulus. Alternatively the new solid torus has one more sector, the cut annulus, and the signs alternate.

For $m=2$ use \sref{st:10.3}{Lemma~10.3}. At a single terminal chamber with $m\ge4$, use one meridian disk meeting each top rim once and each exterior sector in a spanning arc. Each side has a disk since it joins at least two annular bottoms. At every regular position of the top there is a witness in the meridian disk. Use an innermost essential circle or an outermost arc, with trivial loops cleared as in \sref{sc:4.4}{\S{}4.4}. Such an arc cuts off a single sector and is a span, with its surrounding compression. Shrink one ordinary disk of each sign separately off the meridian disk and use the path between the two positions. Neighboring witnesses are disjoint off their boundary data by the parallel-level argument. Equal sectors give equal signs. At opposite signs there must be either a genuine weak pair, using surrounding disks when the rims are separate, or two spans on adjacent sectors. At the two shrunken ends one can use the prescribed disk too. The genuine pair is excluded. Thus there is a turn.

Induct on $m$. In this last case \sref{st:10.1}{Lemma~10.1} and the shorter result suffice. If there are thin annuli, none can cut off a single sector on one side. The product calculation would reduce that subsystem to the product and erase the cut. Thus every remaining chamber has fewer sutures than $m$. Indeed a first cut off $r$ sectors gives lengths $r+1$ and $m-r+1$, and further cuts never increase either length. Apply induction and amalgamate back. A standard piece with one designated annular bottom for amalgamation can be obtained from the two-suture product, retaining that bottom, by inserting at its end collars. To see this begin with the product between the designated annulus and the other annulus. Insert on the other side by adding two sectors successively along an end of the designated annulus, leaving it as the incident annular bottom. Any prescribed ordered positions are obtained by collar matching. Amalgamation across the designated annulus first extends the corresponding product and then inserts the turns at its rims, by the strip argument of \sref{st:10.1}{Lemma~10.1}. Reattach an outer piece at a time. All stabilizations can be carried in balls. \sref{st:10.2}{Lemma~10.2}, whose comparison is local in the filled picture, gives independence of the insertion positions. For a boundary-fixed homeomorphism of the solid torus itself the meridian disk and the ball trick also give isotopy rel boundary. This proves the assertion.\qend

\section{An annular thin level giving a shorter reading}\label{sc:10.4}

Call an ordinary thin annulus \textbf{protected} when, forgetting $K$, it cuts off a parallelism to an interval of $r\ge3$ consecutive sectors on $T$. Use actual occurrences at the two ends. The parallelism is a longitudinal solid torus. There is no second choice on the other side, by incompressibility of $T$ in $X$. No other fixed exterior sheet can intervene inside such a parallelism. It would be an incompressible surface in this solid torus with longitudinal rims, hence a parallel annulus as in \sref{st:10.4}{Lemma~10.4}, removed from the exterior cut description in \sref{sc:8.4}{\S{}8.4}.

The outer piece has $r+1$ sutures, the inner one has $b-r+1$ in the given list. In the latter the cut annulus supplies one sector, so the two ends of the affected interval still have their correct adjacent strips. The cover over the outer piece is trivial because the core is a rim. Thus the outer calculation is ordinary and $r$ is odd. In the cyclic case one can have $r=b$ for odd $b$ with the two outside occurrences distinct on the same suture. The inner length is then one. A zero-length interval along just a single suture would give two occurrences of the same lifted level on a single lifted suture and cannot arise from an annular parallelism there.

Amalgamate on the inner piece. Use the class obtained by stabilizing to the target genus, inserting $(r-3)/2$ turns in this shorter problem and taking the symbol for the last turn. This is the reading of the protected annulus. Indeed \sref{st:10.4}{Lemma~10.4} gives the outer splitting, and its annular product and turns amalgamate as in that proof. The annulus is separating with genus zero and no extra cycle, so all the genus on the outer piece contributes to stabilization. Apply the construction on the reflected copies for the symmetric case. With no stabilizing contribution the marked comparison after capping uses the successive disk identifications of \sref{st:10.1}{Lemma~10.1}. With a stabilizing contribution use \sref{sc:4.3}{\S{}4.3}.

Here are the compatibility properties needed for induction on the full thick multiset. All claims about the shorter problems use their completed classification. Whenever the system reached by a reduction still has a specified mark, we use its reading there by the induction for that smaller system.

\begin{itemize}
  \item Two protected annuli have nested or disjoint outer pieces, allowing parallel copies and different occurrences on a shared suture. Cut at one first. Inside its outer piece the other annulus separates by the longitudinal calculation. Its outer parallelism must use the subinterval there, since the other side contains the nonproduct remainder through to the rest of $X$. Equivalently the two exterior products cannot cover this side and its opposite by gluing through a product of longitudinal annuli, which would compress $T$. In the inner piece the first parallelism is either contained in the second or disjoint from it. Thus remove maximal intervals and read both descriptions by successive insertions. The last symbols agree by \sref{sc:10.2}{\S{}10.2}, using the relations between different strings when needed.
  \item A turn on a thick level, including a turn only after forgetting $K$ in the marked configuration of \sref{sc:10.6}{\S{}10.6} below, is on one side or the other. The sectors reaching its chamber lie on that side. When on the outside, cancellation leaves the standard longitudinal form with two fewer positions by \sref{st:10.4}{Lemma~10.4}. When on the inside, make that cancellation and then the exterior insertions. Both give the same symbol. A shared end suture is handled by stopping the product strips at the annulus before continuing them.
  \item Ordinary switches, strand changes and ball deletions keep the annulus and have the same reading by amalgamation on each piece. An interior ball cannot contain the annulus, which reaches the exterior. Sphere stabilizations are counted as above. The same argument works for product erasures away from this annulus.
  \item If a product erasure removes the annulus, the incident top is also an annulus, possibly punctured by strands. On its other side the genus and rim count force a single annular bottom with these rims, possibly also spherical bottoms. A disk bottom would cap an essential rim. After capping ball branches and forgetting $K$ this side is another annular product. Sphere contributions are stabilizations in the ordinary calculation even when those branches have strands. The annular bottom must continue the mark to an interior thin. Indeed an exterior sector on the outer side cannot account for $r\ge3$. An exterior sector on the opposite side giving the other product would compress $T$. A prescribed exterior cut there would itself be exterior-parallel. A horizontal double of a fixed thin in the form of an annulus would bound the interval bundle of a Möbius band. This also gives a solid torus and a compression of $T$ after adjoining the parallel collar on the other side, impossible. Thus the ordinary mark transfers across the erasure, with the same shorter reading. The continuing annulus cannot be a second incidence of the deleted thin in the same chamber downstairs. The parallelism cuts off a separate side of that thin. In particular the reflected deletion does not remove the continuing annulus at the same step. If sphere bottoms occur at the annular top, their sides away from that top are ball branches since the top reaches the exterior. Cap just those branches for this comparison. All rims already continue from the single annular bottom, and every joining handle to a capped sphere gives a redundant ball join. This verifies the product assertion even if those spheres met strands before forgetting.
\end{itemize}

A thin annulus parallel to just \textbf{one} sector with vertical strands in its product has a different use. The product calculation applies to the whole outer subsystem with its actual strands. There is no need for a shorter symbol there. A terminal system cannot have this cut. In a comparison of immediate reductions inside that product, each can be continued to the product and the erasure, leaving the same other system with its boundary collar extended. The lower induction therefore identifies their readings. There is no three-rim turn inside the two-suture product. For a discrepancy elsewhere use a reduction in the product and the separate-chamber rule. If the product is already elementary use its erasure. This reasoning also applies to an empty product with zero strands.

In particular consider an innermost return of a punctured-injective thin to a boundary edge when straightening the thins. Its ends are on different rims since the boundary edge crosses each rim just once. The intervening interval passes no other thin or exterior cut. It cannot join two occurrences on a single suture \textbf{inside} that suture. Lift the cap. Its arc on the sheet stays on one connected lift and its other arc in that case would stay on one lifted suture, contradicting \sref{sc:3.2}{\S{}3.2}. The boundary interval avoids the gap with the vertices. The corresponding subannulus of $T$ therefore has no strand ends. Importantly, the interval can include $r\ge1$ sectors, since the thicks are not being used in this normalization.

The cap supplies a spanning disk to this entire subannulus, clearing trivial loops as in \sref{sc:4.4}{\S{}4.4}. Its surrounding circle on the thin must bound a disk there off the punctures by injection. At a fixed thin use the actual section. The cap arc on it lifts on the side supplied by the cap, and the surrounding circle lifts on the horizontal double. The same disk conclusion holds by injection on the section. Thus the thin would be an ordinary unpunctured annulus. It has a product to the subannulus off the strands. Indeed thicken the spanning disk and subannulus, then use the ball between the two disks at the surrounding circle. This ball misses the strands, and the annular part reaching the exterior stays outside it. Now $r$ is odd by the outer-piece calculation of this section. For $r\ge3$ the thin is protected. For $r=1$ this is the one-sector product. Consequently no such return obstructs straightening at a terminal or discrepancy still needing comparison.

\section{The ordinary triangle rule with spans}\label{sc:10.5}

For this and the next two sections use the induction conventions of \sref{ch:4}{Chapter~4}. A genuine switch or cancellation has the reading of its smaller system. For every new agreement asserted by carrying a mark through a change we assume the agreement of that mark \textbf{on the smaller system}. The immediate reading of a turn at neighboring empty sectors is the symbol of \sref{sc:10.2}{\S{}10.2}. It does not use a reduction at the same boundary size.

At an ordinary peak add spans to the disk graph, with the following rule for opposite edges. Off shared rims replace a span by its surrounding compression and read the genuine pair. With two spans sharing a rim, use the turn. These are all possibilities since two sectors reaching the same rim on opposite sides are adjacent. There is no span in this graph across an occupied sector. Disjointness and the interval convention are those of \sref{sc:9.1}{\S{}9.1}.

\assertion{\sref{st:10.5}{Lemma~10.5}.\label{st:10.5}} These readings obey the triangle rule of \sref{st:4.1}{Lemma~4.1}. They also obey the agreement rule for a different chamber and for erasures.

\pf If the sectors in a triangle have no rims in common one can take all the small surrounding disks for them at once. The original triangle rule suffices, including when another disk is a strand bridge. Consider adjacent spans $d,e$ and a third disk $G$ opposite to $d$ missing both sets of rims. If it is a span use its surrounding compression. Switch $G$ with the surrounding compression of $d$. On the new peak cut just at $G$ the two spanning strips are still available. More precisely the annular component isolated by the first surrounding compression leads by a product across the other new peak and thin to the original annular bottom. Contract these product copies. The joining handle at the annular end again gives $d$ and $e$ is off $G$ on the opposite side. We can read the turn at this smaller system. To see the agreement \textbf{after shortening}, remove the piece $R$ of \sref{sc:10.1}{\S{}10.1} first. The surrounding compression was the join belonging to $R$ on its side. Removing $R$ leaves only product continuation there, while $G$ acts on the remaining system. Thus before and after the switch the shortened ordinary amalgamation is the same, including its marking. Product subdivisions may be retained until this comparison has been made.

If the third span uses the other rim of $d$, there are three consecutive spans. Use the four-occurrence chain of \sref{sc:10.1}{\S{}10.1}. The corresponding insertions on the shortened boundary are identified by \sref{sc:10.2}{\S{}10.2}. It remains to allow two spans on the \textbf{same} sector in a triangle.

Take the intervals of these two spans in parallel order on the sector, separating coincident germs as in \sref{sc:9.1}{\S{}9.1}. There is no additional ambiguity from winding. If two disjoint top arcs are specified, their completed disk boundaries are nullhomologous in the body and have algebraic intersection zero on its boundary. The only crossings that remain are between the two spanning arcs of an annulus. Shortening the arcs in its strip cover rel their separated endpoints makes all such crossings have the same sign, so they disappear. The two disjoint surface arcs with the two rim collars have a neighborhood with two more frontier circles. The first band joins the collars to a pair of pants. The second band is attached to its non-rim frontier, with compatible normal supplied by the annular side of the two disks, and splits that frontier into two. Each intervening rectangle on the sector joins the two disks to give an ordinary disk at the corresponding frontier, after a slight push. If a frontier is inessential on the punctured top, the disk it bounds there lies away from the rim collars. Thus the two arcs are isotopic with their ends free, across the strip on the top. The two disks, rectangle and this strip bound a ball on the cut-open side by irreducibility there. The choices agree. A third opposite span incident at a shared rim has to leave by the other frontier since its other rim is different, and the strip isotopy can avoid it. If both frontiers are essential, use the disk at a frontier missing the third disk. A third disk away from the rims misses a sufficiently small neighborhood. A span incident at one rim leaves by just one frontier, taking the neighborhood narrow about the original arcs. The other frontier supplies a compression disjoint from all three disks. Compare each of the original pairs to the pair with this compression by the cases already proved. Use the ordinary common-interval rule of \sref{sc:4.2}{\S{}4.2} for two bridges at a strand.

These cases cover a triangle, since two like-sign spans sharing a rim must use the same sector. A genuine change in a different chamber keeps the two strips, and erasures use the product continuations of \sref{sc:10.1}{\S{}10.1}. A chamber with a turn cannot have a product side, since both surrounding disks are essential. The marked region reaches the exterior, so a ball deletion cannot erase it. A turn elsewhere agrees by the separate-removals calculation of \sref{sc:10.2}{\S{}10.2}. Protected readings were compared in \sref{sc:10.4}{\S{}10.4}. This proves the lemma.\qend

\section{The mark at an occupied sector}\label{sc:10.6}

This comparison is distinct from an ordinary opposite edge. Label three consecutive rim occurrences $q_0,q_1,q_2$ at a thick surface. Let $A$ between $q_0,q_1$ be an annular bottom, possibly occupied, and let $B$ between $q_1,q_2$ be empty. Require that both reach the top directly. Consider the following data.

\begin{itemize}
  \item A separating compression $D$ cuts off the product on $A$, with all its vertical strands. Write $Z$ for the annular part of the top after cutting and $W$ for the rest. The former before cutting is the annulus minus one handle spot, attached by the tube to the latter.
  \item A span $E$ on $B$ crosses the boundary of $D$ once from $q_1$ toward $q_2$. The arc and the annular part have this description in the quotient.
\end{itemize}

Call this an \textbf{annular mark}. At an ordinary peak use signs with $A$ negative, reversing all signs if necessary. After forgetting $K$ take a span on $A$ missing the strip of $E$ to the spot except at the common rim. It exists in the annulus minus that spot by cutting along the strip from the rim to the spot. Its product continuation and $E$ give a turn. Use the resulting symbol $P$. The surrounding disk of this span is parallel to $D$ after forgetting the strands. Its additional frontier in the annulus minus the spot is parallel to the scar. If $A$ itself is empty this is already an ordinary turn. The arc of $E$ in the punctured top and the actual disk on the $A$ side, before forgetting, are part of the mark.

We describe also the effect of shortening as a \textbf{deletion}. Compress at $D$ and omit $Z$ on its product side. Keep $W$ with its scar filled, continuing its rim on $B$ to the short suture of \sref{sc:10.1}{\S{}10.1}. The collars of any other levels at the outside suture of $A$ are attached by the concatenation there. This gives the same shortened ordinary system up to the product and collar identifications. Indeed in $R$ the disk $D$ cuts off the joining handle to that annulus. The other spanning disk puts this handle parallel to the strip in $B$. On cutting and deleting, only the disk of the retained crossing is left in the capped picture, exactly the new disk of the three-crossing cancellation. One can see the parallelism directly by following the two parts of the arc of $E$ from the scars to the two rims. Slide the two spots along these parts. The disk $E$ makes the intervening tube parallel to its spanning arc in $B$. Thus away from an extended boundary collar the kept surface after shortening is just $W$. The neighborhood used to carry out the slides on the kept piece is a disk running to its rim. In particular the kept system can be specified by cutting and omitting the annular piece without retaining paths to the spot on $W$. Changes on the capped disk preserve the determinant. This also describes the same transverse tube placement \textbf{before} forgetting $K$ when only the slide to $B$ is being made. The disk and both scar paths avoid the strands.

The following argument about agreement uses prior agreement of the genuine immediate readings at the given peak. We isolate the order because the mark is \textbf{not} available as an extra ordinary pair in proving that prior agreement.

\assertion{\sref{st:10.6}{Lemma~10.6}.\label{st:10.6}} At an ordinary peak assume immediate agreement for genuine reductions and turns at empty sectors. If any such reading is available in the system, the annular mark agrees with it. Two annular marks also agree on a system with no such reduction or turn. At a terminal with an occupied mark there is a representative made of two product copies and a tube along the particular empty sector, with the other levels kept in their chambers.

\pf For erasures, other chambers, and protected readings use the arguments of \sref{sc:10.2}{\S{}\S{}10.2}, 10.4--10.5. The co-core and the other surrounding disk are essential, so the marked peak has no product side. We can assume the system has no sphere or product erasure. Consider changes at this peak.

First suppose the negative body at $W$ after the cut has another event. A nonproduct there gives an ordinary compression $G$, using the surrounding disk for a strand bridge if necessary. The component has a rim and cannot be a disk or a two-point sphere. The scar of $D$ and the part of $E$ from it to $q_2$ fit in a disk on $W$ meeting the boundary in one interval, off all punctures. Move the compression boundary off this disk and use the disk on that cut body. We have a negative disk disjoint from $D,E$, still essential on restoring the handle. Switch $G$ with the positive compression surrounding $E$. The peak cut just at $G$ still has the annular mark, after restoring the annular product branch at $B$ as in the triangle proof. The three rims remain together, since the untouched strip and annular part connect them. After forgetting the strands the same deletion can be done before the switch. The event $G$ is off the disk neighborhood and the event at $B$ is just the join in $R$. Thus the smaller mark gives the original symbol. The prior agreement now suffices.

In the other case the negative body consists of two products and the one joining handle. There are no negative strand bridges, and $D$ is its only ordinary disk class. To check uniqueness, after cutting at $D$ a disjoint essential compression must enclose the one scar on one of the punctured product tops, since the product top injects. Such a disk is parallel to the co-core. Use the connected path of disjoint compressions of this sign to reach every other one.

If a genuine weak pair exists, use $D$ and an opposite ordinary compression $G$ disjoint from it. A bridge or a span off the relevant rims can use its surrounding compression. A positive compression on the $Z$ part essential after the scar is filled would pass through the product to compress the punctured exterior annulus. A disk parallel to the co-core on the opposite side would give a sphere with the proper rims of $Z$ and $W$ on opposite sides, impossible for a sphere bounding an interior ball. A disjoint ordinary disk whose boundary is inessential on the filled part must be this parallel case, since it was essential before filling the scar. Thus $G$ is on the $W$ part. It can be taken disjoint from $E$. Remove circles and then surger at outermost subdisks of $E$ off its boundary interval. The surface segment between any two hits of $G$ stays in $W$, since $E$ crosses the co-core only once. Keep an essential output. It still misses the co-core and has fewer intersections. Switch $D,G$. The level cut just at $G$ retains the same mark after the product on $A$ is restored. As before its deletion has the same symbol by the disjoint-strip comparison. This gives agreement with all immediate readings in this case.

There remains the case of no genuine weak pair at this peak. Any negative span for a turn must have its surrounding disk parallel to $D$. If only one of the two products leads to a negative exterior annulus available for a mark, deletion of that annular copy and the tube gives just $W$. It is independent of the choice of span on $B$ by the deletion description above. If either neighboring positive sector can be used, the two outside rims of $A$ both reach those sectors directly. There are then no other level occurrences on these two sutures, and deleting the two rims and joining the outside annuli gives the very same shortened pattern on $W$. Use the position identifications of \sref{sc:10.2}{\S{}10.2}.

If both negative pieces are exterior annuli available for turns, there are four distinct rim occurrences. A positive span in a marked pair joins the two annular pieces, crossing the unique co-core once. After forgetting $K$ choose a span in each annulus missing its arc to the spot. The three successive spans give the chain of \sref{sc:10.1}{\S{}10.1}. Thus the two deletions agree. The same proof includes a turn using two empty sectors, by taking its negative surrounding disk as the co-core before this comparison. The argument on a single chosen annular copy then covers the other choices of positive span too. This proves agreement of the marks.

Finally, when terminal, the extra-event argument forces the two product copies. The slide to $B$ puts their joining tube along that empty sector. Use the actual product on the occupied annulus and a parallel copy of the other bottom, continuing all the vertical strands. If the other bottom is also an exterior annular sector, it is empty and the chain just described gives an empty turn already. If the other bottom is an exterior cut, retain its specified parallel copy just as for an inner thin. These descriptions give the asserted representative.\qend

\begingroup
\linespread{1.005}\selectfont
\section{The fixed chamber}\label{sc:10.7}

At an invariant thick use the actual one-sided surface $N$ and the geometric disks of \sref{sc:4.2}{\S{}4.2}. Give a span on an empty sector the reading of the symmetric switch at its surrounding compression. No extra immediate assignment from a pair of adjacent spans is needed at this peak.

\assertion{\sref{st:10.7}{Lemma~10.7}.\label{st:10.7}} Disjoint geometric readings agree with the interval conventions of \sref{sc:9.1}{\S{}9.1}. At an annular mark with its simple projected arc, the symmetric switch at the co-core and that at the surrounding compression of the span both have the shorter reading $P$.

\pf Spans on disjoint rim sets and comparisons with ordinary disks or strand bridges use the surrounding compressions. On the same sector use the two-frontier argument in \sref{st:10.5}{Lemma~10.5}. The consistent normal there exists even on $N$, since both bands use the same annular side. A frontier disk is then an actual geometric disk, or the strip isotopy suffices.

For the marked assertion let $D$ cut off $A$ and $E$ be the span on $B$. Lift so that $D$ is negative and $E$ positive at the shared rim. The annular part with its spot lifts to two disjoint copies. The lifted arc of $E$ leaves the first through $\partial D$ and misses the other. Its projection crosses the separating curve just once, and its third rim belongs to neither annular part. Consequently it misses $jD$, also in the body by using disk surgery. Switch $D,jD$. The positive-height peak cut at $jD$ still carries $D,E$ on the retained component. The negative product at $A$ continues through the annular component of the other peak and the intervening thin. Contract those product branches, doing the reflected contraction as well. We now have the ordinary annular mark, or an empty turn, at a paired peak. Its reading on the smaller system is $P$. To check the shortened output, after forgetting the strands use the auxiliary span on $A$ in \sref{sc:10.6}{\S{}10.6}. The switch put one join of $R$ at a different time from its reflected copy. On deleting $R$ the remaining word is unchanged up to product collars. This is the same disk identification of the capped marking.

For the other switch use the compression surrounding $E$. Its small three-holed neighborhood meets $\partial D$ in a single cross strip and the reflected neighborhood misses that lift of $\partial D$. Cutting at the reflected surrounding disk leaves $D$ and its product on the retained peak. The restored annular product at $B$ supplies $E$, with the same simple projected description. The previous calculation of the shorter output uses the same $R$ with the roles of the two joins interchanged.

For a check on the marking, postpone the product contractions and keep the summing disk charts of $R$ after capping the rims. At the new paired peak the two joins in one copy of $R$ are consecutive, and their mates are in the other copy. To compute the actual amalgamation \textbf{with the patch still marked}, first interchange the central descent and ascent back. Their supports are disjoint lifts of the original surgery. This is an allowed first inversion in \sref{sc:3.3}{\S{}3.3}. It restores the original central surface, including its two spanning strips after forgetting the strands. The orientations on the zero cut are identified by the inverse of the very same tube identification of \sref{sc:4.3}{\S{}4.3}. The two disjoint copies project to a single surgery on one quotient patch. Project all the remaining spots off the patches. This order is also permitted in the marked amalgamation of \sref{sc:10.1}{\S{}10.1}, since it does not reverse the order of the two joins \emph{within} either copy. Cancellation of the turn on the amalgamated top is now the original disk replacement. Thus neither an orientation choice on a separately capped annulus nor a new sign is inserted in the comparison. The same argument works with the opposite choice of which join was switched.

Two disjoint spans over adjacent empty sectors are included by taking $D$ to be the surrounding compression of the first span. The second crosses its frontier once at the shared rim when the neighborhood is chosen thin. Thus both readings equal this same shorter symbol. This proves the disjointness rule also for this last case.\qend

Thus the rules of \sref{ch:9}{Chapter~9} use prior ordinary comparisons only at smaller multisets or through specific verified lower readings. At a fixed top the annular co-core gives an actual move.
\par\endgroup

\chapter{The large collar}\label{ch:11}

The link coefficient in \sref{eq:8.3}{(8.3)} can be arbitrarily large in the presence of rims. We have to deal both with representatives and with \textbf{marked reductions}. Simplifying a representative by changing the positions of strands need not carry a given weak pair to a weak pair. The distinction will determine which disk comparisons are necessary in the collar.

In this chapter use the following assumptions, verified for the graph in \sref{ch:12}{Chapter~12}.

\begin{itemize}
  \item There are bounds on the number and topologies of the connected levels downstairs. Use the straight cuts of \sref{ch:8}{Chapter~8} and straight punctured thins, with disk fillings at their peripheral loops, as in \sref{sc:10.4}{\S{}10.4}. At a fixed thin one can use its actual section. The two close sides when needed for a cut are counted as copies of that same thin.
  \item Sphere and product erasures have been made, and protected thins and the marked single-sector products of \sref{sc:10.4}{\S{}10.4} have been dealt with. When comparing readings at one working thick, every other ordinary nonproduct thick can be taken straight with both local signs and no opposite edge, and every other fixed thick with empty geometric graph. We also specify below a variant with a given clear collar and actual sign witnesses, for use after immediate agreement has been proved.
  \item At the chosen target and boundary data, use the conclusions about values at smaller multisets of thick complexity. These include agreement with insertion, defined in \sref{sc:11.2}{\S{}11.2}, when the \textbf{result} of that insertion has smaller multiset. At shorter boundary lists use the completed classification. No assumption is made about uniqueness at the present system.
\end{itemize}

It helps to distinguish two operations that both change a collar picture. The insertion of \sref{sc:10.1}{\S{}10.1} changes the number of sutures by two, with no auxiliary strands in the question. The operation $I_{AB}$ below keeps the sutures and changes which sector contains the ends of the strands. Its two directions will be compared on systems in the presence of the strands. In particular we cannot replace a comparison of two shortened systems by the assertion that their images under the first insertion agree.

The finite trace and order bounds in this chapter are on the whole system. In particular it will be possible to choose one threshold $W$ on the \textbf{total} number $w$ of crossings of all actual levels with $K$ downstairs. A transverse isotopy keeps $w$ unchanged.

\section{The leading layers of traces}\label{sc:11.1}

Place all rim occurrences over $T$ in order. Include the fixed exterior cuts if there are any. Write the list starting after the gap with all the strand ends as
\[
                         p_1,\ldots,p_m .
\]
With a whole torus each of the $b$ sutures contributes a consecutive block, alternating thick and thin and beginning and ending thick. A paired component could occur twice on one suture downstairs. The restriction of one occurrence is on a given \textbf{lifted} level on a given lifted suture. We use literal occurrences, including the two places of such a component. Write $M$ for an upper bound on $m$. The case with no occurrences is bounded by \sref{st:8.2}{Lemma~8.2}.

\assertion{\sref{st:11.1}{Lemma~11.1} (trace order).\label{st:11.1}} Above an effective threshold the only case needing attention is a whole cyclic pattern without exterior cuts on $T$. There is an integer $\alpha$ with $0\le\alpha\le m$. Write $\beta=m-\alpha$. In a prescribed finite initial portion of the collar the following is the rule if one draws each of its peripheral trace loops as a disk patch.

On going from one end to the other of the strip of nonconstant boundary levels of \sref{sc:8.2}{\S{}8.2}, the first $\alpha$ layers from its initial end lead to $p_1,\ldots,p_\alpha$, in order. The first $\beta$ from the final end lead to $p_m,\ldots,p_{\alpha+1}$, in order. Layer $\alpha+i$ on the first side continues as layer $\beta+i$ on the second. Outside this strip layers continue with no shift. The same rule holds about the entire rim circle. The two lengths cannot be equal above the threshold.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/layers.pdf}
  \caption{Cross sections of the ordered traces, with $m=5$. Depth increases downward. The two ends of each rectangle represent the same occupied sector. In the mixed picture the first layer on the left meets the first layer on the right through that sector. They form the outermost annular cap, before any tubes are restored.}\label{fig:layers}
\end{figure}

\pf Add the vectors of \sref{sc:8.3}{\S{}8.3} and the fixed data. Write $n$ for the total link coefficient. Since all remainders have bounded trace length and number, $w$ large implies $n$ large, with effective conversion. Each old corner has a large stack of link loops. Any loop closer to the vertex lies in the vertex disk and is another corner loop, by straightness. These statements concern traces only.

In a thickening tetrahedron with a single boundary edge $AB$, many quadrilaterals linking $AB$ occur. On the four-punctured sphere every disjoint straight loop is a vertex triangle or the same quadrilateral type. This follows by cutting at one such quadrilateral into two pairs of pants and using uniqueness of a reduced normal trace. The same argument works with two opposite boundary edges. Thus a loop meeting $AB$ goes toward $A$ or toward $B$ as a triangle there, with the $A$ triangles first when $AB$ runs from $A$ to $B$. At a boundary face $ABC$ label the opposite vertex $D$. Suppose the prescribed rim arcs cut off $A$ from $B,C$. They miss $BC$, so the three normal shapes missing $BC$ are the only possibilities, by \sref{sc:8.3}{\S{}8.3}. The arc at a rim belongs either to the triangle at $A$ or to the quadrilateral linking $AD$. In the two adjacent internal faces it then runs toward $A$ on both crossed edges, or toward $B,C$ on both. Triangles at $D$ miss the rim arcs. The analogous rule holds for the reverse boundary direction. Thus on each boundary edge every incident cell gives the same choices by matching the arc ends. The choices are consistent around the rim and the two sorts occur in order, giving $\alpha,\beta$.

Read ranks along the open-edge germs, from the exterior in. In the tetrahedron with edge $AB$ the incident triangles stop at the rim arcs, and the quadrilaterals pass through with exactly the indicated shift. In a tetrahedron with boundary face the triangles at $A$ and the quadrilaterals linking $AD$ supply the two stopping lists. The triangles at $D$ then continue the remaining layers, as seen on the faces $ABD,ACD,BCD$. With no rim between two corners the matching is simply in order. This proves the rule on all charts, including the old vertex disks. For example, at a transverse crossing let $a$ arcs stop on one side and $b$ on the other. The matching of through arcs is an increasing bijection of the remaining ordered sets, so the $i$th unstopped member of one stack meets the $i$th unstopped member of the other. There is no extra permutation from going around the rim. A change in the side of a given stop would change the face arc on their common edge. In particular the net change of rank on one complete traverse in the indicated direction is $\beta-\alpha$.

Here is a precise collar interpretation. As in \sref{sc:8.2}{\S{}8.2} separate the vertices by small link disks, and the incident boundary edges by narrow strips. On this boundary the part belonging to an abstract corner is a disk. The part at an edge contact is a strip with end patches, and that at a face contact is its polygon with the end and edge patches attached. All these are disks at the individual abstract contacts. Their union is the torus, tiled in the prescribed order. Take the small germs of $K$ vertical. The nonintegral part of the original cocycle is an annulus foliated by the level circles. Outside a slightly smaller annulus containing all the rims there is a second annulus with no rim positions, including the polygonal zero set. Use product coordinates also on this second annulus. One can put the finitely many strand ends on its middle circle at distinct circle coordinates by isotopy rel its outer circles. Fix this choice. Thus one can draw the above rule in product charts in $T\times[0,\text{depth}]$. On each disk chart draw the ordered patches as graphs over all of the chart or the portion between the relevant end and a stopping rim. They meet on the shared strips by the rule just checked. The graph coordinates can be adjusted in the annulus without rim positions, since the ranks agree there. At a corner occupied only at the original point this is the usual truncation to its link disk. Collapsing the little separations recovers the original incidences. When the actual patches are disks their simultaneous placement in these charts follows by disk uniqueness, with the traces matched first. In an old torus cell use the disk sides of the corner loops. The parallelisms contain only the intervening disk patches. Other parts of the system meet the exterior beyond them or have nontrivial image as in \sref{sc:7.1}{\S{}7.1}.

If $\alpha,\beta>0$ the first $\min(\alpha,\beta)$ ranks at the occupied gap give nested annular caps, pairing $p_1,p_m$, then $p_2,p_{m-1}$ and so on, in this trace drawing. If $\alpha=\beta$ the ranks beyond those caps give many whole tori. Only boundedly many such ranks can be broken by a trace loop on a nondisk, by \sref{sc:8.3}{\S{}8.3}, and there are only boundedly many level components. This excludes equality. If there are exterior cuts at $T$, the two flanking occurrences can be made prescribed cuts by choosing the starting gap outside the working region, duplicating a cut as in \sref{sc:8.4}{\S{}8.4}. A first cap would then be an actual annular component of a cut parallel into $T$, excluded there. In the single-direction case the first cut would continue repeatedly around $T$, giving more crossings than its fixed vector. Thus no unbounded case remains with such cuts.

For effectiveness, the initial depth can be requested in advance. Keep ranks from the two ends of a common stack disjoint, for instance within the first $\lfloor n/3\rfloor$ after allowance for the bounded errors in \sref{eq:8.3}{(8.3)}. At one crossing of the nonconstant strip the change of index is at most $m$. To follow $N$ trips from starting ranks through $s$ reserve at least $s+(N+2)M$ ranks in every chart beyond the bounded errors. In the above exclusions use more ranks than the total number of exceptional loops and level components or the prescribed crossing counts. All these quantities are bounded. This gives a finite choice of threshold and proves the lemma.\qend

We call the case of one zero length \textbf{coherent}, choosing the cyclic direction so $\alpha=m$, and that with both positive \textbf{mixed}. These terms refer to the ordered traces, independently of the fillings. Straight arc pairings are determined by ordered endpoint data. In particular the rule and the labels on its patches are the same at straight occurrences of one transverse class.

\section{Changing the occupied sector}\label{sc:11.2}

Use each of the finitely many choices for the occupied sector on the whole cyclic torus, transferring the ordered exterior data to the original problem by collar identifications. Fix the circle coordinate along the rims and a direction across them. The ends at the occupied sector have different circle coordinates as in \sref{sc:11.1}{\S{}11.1}. For adjacent sectors $A,B$ with intervening suture $q$ define an operation
\[
                              I_{AB}.
\]
Move the position of the ends from $A$ to $B$ across $q$, adding to each strand a short initial part traversing the levels on $q$ from $B$ back to $A$. Equivalently keep $K$ fixed and move the level collars in the inverse direction. Use a collar translation which dies out monotonically with depth. At one suture on the whole torus $A,B$ are the same sector with two different rims in the cut-open description. There are still two directions for this operation, which we call \textbf{insertion of an excursion}. It is different from the ordinary insertion of \sref{ch:10}{Chapter~10}, which changes the boundary list.

Varying the depth of this short collar gives transverse isotopies. Use the same fixed transverse direction and the separate little strips of the circle coordinates of the ends. The rim placements in each block may be retimed by monotone interval changes. These choices give the same construction up to transverse transport. One can straighten a given transverse isotopy on the exterior collars first. A cell map rel boundary can be taken to be the identity on the tiny collars and edge germs used for insertion, by straightening it within each cell. Thus insertion is well defined for the system transports being used, allowing the conjugate maps after the boundary identification. On forgetting $K$ it preserves the ordinary output under those identifications. A complete circuit across the full list gives the transverse translation loop of $T$ in \sref{sc:8.5}{\S{}8.5}. The other generator acts along the rims and preserves their product collars.

\assertion{\sref{st:11.2}{Lemma~11.2}.\label{st:11.2}} Insertion gives a system, raises the multiset of thick complexities strictly, and carries an ordinary genuine reduction to the corresponding reduction on the inserted system. Here genuine means a switch or cancellation at the original disks and strand bridges, sphere deletion or interior product erasure, using the symmetric versions when necessary. Inserting and then inserting back across the same suture gives a system which reduces to the original one up to the product and erasure conventions.

\pf Every intervening strip through the block of $q$ supplies vertical strands in its product collars. At $A$ the previously vertical strands join the new portions to become trivial bridges. In the product over $A$, choose disjoint paths from the points of those strands to the incident rim, in the indicated strips. Their rectangles up to the top are the bridge disks. For this choice it is enough to use the first product stage of the body. Put the new births there, making the other handle spots avoid the paths by taking small spots and perturbing their centers. Put the old bridge births later as in \sref{sc:3.1}{\S{}3.1}. The new vertical ends at $B$ likewise lie in its bottom product. When $A=B$, move the start of each old tail slightly toward its departing rim in the little collar. Use the part from that rim to the old point for the bridge and from the new point toward the other rim for the new vertical strand. These have disjoint projections after the slight displacement of the bend. Different ends use disjoint strips. Thus the body conditions hold in this case too. Every occurrence of a thick on $q$ gains crossings and none are lost.

A genuine disk change can be supported off an arbitrarily thin exterior collar. A disk at an old bridge uses an interior segment of the strand. A shared end between old and new strand events requires no change of the old disk except a choice of short germ. The old events still occur at the new top, and the extra strands follow the ordered collars when the switch is made. In particular any new intermediate level at $q$ acquires just its new vertical continuations. This gives the same result as first switching, then inserting. A product to an inner level is traversed on both members of that product whenever it is traversed at all. The new strands there are vertical. Ball branches to be erased can be kept off the boundary. These checks include reflected products and the invariant section, and give a strict decrease on the inserted system when a genuine move was specified.

\topic{Opposite excursions.} Consider a single end. There are now two consecutive additional traversals parallel to the suture from $A$ to $B$ and back before the old tail. For the moment order $q$ from the negative $A$ to the positive $B$. Over $A$ there is an additional ascending birth $s$ using the return to the old strand. Over $B$ there is an additional descending death $d$ between the two new traversals. The latter disk can be taken between the two parallel strips next to $q$, disjoint from the old tail. The end returns can be taken in the end product stages by the preceding construction. The added death is first in the descending block at the last peak. Move it toward the first peak.

At a peak other than the first, its two points are continued vertically from the preceding thin. The small strip between them misses the old ascending disks in a presentation there. Switch the last ascent with this descent, then the next, through the ascending block. With disjoint components just reorder their stages. These are decreasing interchanges. Now there is a product toward the preceding thin at the extra peak carrying the descent. Contract it and put that descent first in the previous descending block. This is also the description if the intervening ascent block is empty. No preliminary insertion of a peak at the original complexity is required. Old product subdivisions may be collapsed on both calculations, and redundant events use \sref{sc:4.1}{\S{}4.1}. At the first peak put $s$ last in its ascending block. The two disks for $s,d$ have one common strand crossing. Cancel them. Their rectangles give exactly the isotopy back to the original single traversal at that end. Work in separate small strips for all ends. Reversing heights gives the other possible direction.

In a reflected system work on one lift of $q$ and make the reflected movement at the same time. The two suture collars upstairs are distinct even if a chamber and its mate both occur along the chosen suture. If moving $d$ toward $s$ crosses the center, its mate $\bar d$ moves the other way. On an invariant peak the strip between the added traversals projects simply, so passing $d$ before $\bar d$ is an actual fixed switch. On different incomparable components the operations commute. More explicitly take a compatible antisymmetric order of the old peak times. Move the two events toward their cancelling partners through this order, leaving a product on an unchanged regular component implicit. In the ascending direction the reflected moving event crosses descents, in the descending direction the moving event crosses ascents. Operations at a time and its negative can be done together until the two moving events are adjacent at the center or one reaches its cancellation. At a zero tie take the regular front, with all its unchanged components. At a paired component of this front the moving events are on distinct components exchanged by reflection. Reordering is free there. At a fixed component the two little strips use the two distinct lifts of the suture and their cores are exchanged, so one uses the fixed switch. Then continue on the opposite sides of zero. This checks the case in which both members of a paired chamber occur along the same lifted suture. The strict height order applies to their distinct occurrences. At an invariant thin the two peak products adjacent to it contract symmetrically to its invariant section before that switch. If the first and last events are at the fixed peak itself, use the order
\[
          s,\bar d,d,\bar s\quad\longmapsto\quad s,d,\bar d,\bar s
\]
there, with the other events kept earlier or later in their respective blocks. The two cancelling pairs can now be used on the exchanged peaks. The added strip disks have distinct lifts, with the sole shared crossing inside each cancelling pair. If no center crossing is required just use the two reflected cancellations. In the case of one suture, the two new parts crossing it and the part going into the body are distinct arcs in a cross section. Separate them by a small displacement of their bends, as above. The strip for $d$ runs between the two new parts. It does not enclose the old tail. The strip for $s$ has one end on the second new traversal, counting from the new exterior endpoint, and the other end on the old tail. Its end on the second traversal gives the common crossing. Thus the cancellation does not require exchanging the order of two points on a strand. These moves involve only strand events and products and give the isotopy identification on the filled determinant. This proves the lemma.\qend

Here is the effect on the additional boundary readings. A protected thin is unchanged as an ordinary parallelism. A turn over two empty sectors persists if both avoid $B$. If $B$ is one of them, the crossed suture can only be an outside suture of the triple. The old span there now has a surrounding co-core cutting off the product with the new vertical strands. Use parallel copies of the span off the end strips, with the points of the new strands on the slit annulus between them. The span at the other sector crosses the co-core once. This gives the annular mark of \sref{sc:10.6}{\S{}10.6} with the same ordinary deletion.

For a terminal with an occupied mark at $A$, use the two product copies of \sref{st:10.6}{Lemma~10.6}. Write $B_0$ for the empty sector of the mark. The old vertical strands in the copy of $A$ now return by bridges toward the departing rim. There is a span on $A$ off these bridges and the path from the common rim with $B_0$ to the one handle spot. Make the following choices before insertion. Project the old strands to their points in the product and choose two small adjacent angular intervals missing those points. On $B_0$ take the spanning arc of the mark in the first interval, carrying its feet along the rims. Both feet are free, so one can undo an integral turn at an end before making the arc straight. The movement of the feet extends on the surface in the rim collars, which contain no old punctures. Then use the disk of \sref{sc:10.6}{\S{}10.6} to put the tube beside this arc. On the $A$ side use the product over $A$ to position the spot at that same rim end of the tube. Only the strip running to the spot needs to be moved, using its path disjoint from the old punctures. In particular no prescribed ordering of the old punctures has to be changed to bring a spot past them. The new bridge strips in the product from the points toward their departing rim have disjoint small angular widths and can miss both free intervals. A spanning arc over $A$ in the second interval now has the required disk. This makes no change to the marked points of the exterior. If the newly occupied sector is $B_0$, the surrounding co-core on that side gives the reverse annular mark with the new span on $A$. Otherwise the two empty sectors give an actual turn. These comparisons all use the same ordinary cancellation after forgetting the strands. They use no invariance at the as yet unproved complexity.

\section{Which patches need their actual fillings}\label{sc:11.3}

Let $D_0$ denote all ordinary local compressions of the working thick, with geometric compressions meant for a fixed thick. We use the comparison logic of \sref{sc:7.6}{\S{}7.6}, without invoking any finiteness of the family of traces in the collar. Recall that an innermost contractible rim of a nondisk sheet on an abstract cell boundary supplies a peripheral compression. In taking innermost one can ignore disk sheets on the disk side, using the ball collars of those sheets. One can also work through the pre-existing cutting sheets. Disk interiors are freed of the other cuts by the disk and injectivity argument of \sref{sc:7.2}{\S{}7.2}. For the leading loops in particular the earlier thin patches are disks in order, and any interval used lies in the actual cut region. A peripheral compression is disjoint up to isotopy from every ordinary curve, including for each simplex. Thus it is a cone for the ordinary comparison.

We list exactly the occasions when detailed fillings are needed.

\begin{enumerate}
  \item If $D_0$ is empty, or it has both signs but no opposite edge, or there could be two different \textbf{ordinary} pair values, there is no peripheral nondisk. A cone in the second case would already give a pair, and in the third would make every loop integral zero. Likewise at a fixed peak any discrepancy on the ordinary geometric disks excludes such a cone. Hence all leading loops on these occasions are filled by disks.
  \item In the remaining uses of \sref{sc:7.6}{\S{}7.6} one marks one interval disk $d$ such that the sheets after cutting at $d$ have no ordinary disk, or have both ordinary signs but no ordinary opposite pair. Or one marks two compatible interval disks $d,e$ such that after both cuts there is no ordinary disk. This includes a same-sign comparison in the one-ordinary-sign case. At a fixed top just the one cut with empty ordinary geometric collection is needed. In all these cut pictures any contractible rim again bounds a disk sheet.
  \item At a straight position with both full signs but no local opposite edge a peripheral nondisk implies that just one ordinary sign occurs. Every interval disk of the other sign cuts to an empty ordinary collection, giving the single mark of part 2. Without a peripheral nondisk the leading patches are already disks. The empty fixed case has only such disks. At the extra slide of \sref{sc:9.4}{\S{}9.4}, if there is no surviving disk in the compressed picture, that picture has no peripheral nondisk.
\end{enumerate}

Here and below empty ordinary collections and lack of pairs are used as mathematical alternatives in the proof of completeness. The large positive search will use actual placements and witnesses.

\assertion{\sref{st:11.3}{Lemma~11.3} (restoring the marks).\label{st:11.3}} In the needed initial layers, the marked pieces of part 2 are the disk drawing with at most two short tubes joining patches, next to their specified intervals. A single mark touching these layers gives just one such tube. Two cuts between the same two loops give a single annulus with two spanning marks. Distinct abstract cells can of course have different tubes at copies of the same interval.

\pf Work with separate edge germs. At an old vertex each corner loop meets each germ once. If the same edge returns to that vertex there is a long intervening stack between the two germ portions, so a specified interval there cannot reach the other end from the initial layers. In the thickening the leading loops meet each abstract edge at most once. The two patches met at a specified open-edge interval are neighbors. At a boundary edge the interval runs between two successive rim occurrences. Even the interval between the two packets of \sref{sc:11.1}{\S{}11.1} uses patches within the first $m$ at the boundary. The rank changes through two such incidences are bounded by the changes in \sref{sc:11.1}{\S{}11.1}. Reserve the extra neighboring layers from the start.

Use a graph for this argument only. Its vertices are the trace loops before the marked cuts, and a marked cut gives an edge between the two loops it joins. There is no edge from a loop to itself. A loop untouched by the cuts, bounding a disk after them, already bound a disk before them. Its whole rim lay on the uncut sheet and a nullhomotopy after cutting gives one there. One edge merges two rim boundaries into one contractible curve on the cell boundary. Two edges joining three loops in a tree likewise give a contractible curve. This can be seen by taking a neighborhood of the two or three bounding disks with the indicated strips, using parallel displaced disks for nested loops. In a torus attaching surface every such cluster in this range lies in the disk about one abstract corner. This is why opposite ends of a returning edge had to be separated by many layers. A joining interval across the two different boundary packets is in a thickening tetrahedron. If the two cuts connect the same pair of rims, the surgery gives two contractible loops. Indeed the two original loops in a ball lie on a sphere, and in a torus cell they and the strips lie in the same corner disk. In that disk or sphere the two strips join the same complementary sides of the two loops, so after the first surgery the second splits its circle. Ordered coincident germs use the same argument with parallel strips.

All these resulting loops bound disk sheets by the hypotheses of part 2. They are the standard simultaneous disk fillings, by irreducibility with all other sheets retained. In particular, if the two cuts join the same rims, the two disks after cutting belong on restoration to one annulus. To see the marked placement explicitly, make small tubes between the original disk patches next to the indicated intervals, using separate feet on a common patch. An interval and a little transverse line across the tube give the indicated spanning disk. In the same-pair case take one tube and the two spanning cuts of its annulus on the side of the intervening strips. The annular region between the two disk boundaries on the attaching surface has the two intervals as spanning arcs. Its product toward the tube gives the two cuts, or use two parallel copies at a repeated interval. Cutting these models gives the same disk fillings with the same surgery strips. The restoration in \sref{sc:7.6}{\S{}7.6} therefore gives the actual marked placement. In the same-pair case the two marks have the same sign at an ordinary top, as can also be seen on that annular region. This proves the assertion.\qend

We call a tube in this description an \textbf{opening} between the corresponding layers. The marked strip runs lengthwise through the annulus of the tube. Its disk is the boundary surgery disk of \sref{sc:7.6}{\S{}7.6}. Its co-core is an actual local ordinary disk, with the meridian curve on the annulus of the tube. In a two-opening picture the meridian of the other opening remains an ordinary disk on cutting a marked strip through the first one. For the three-loop tree this follows by doing the two short tubes with separate feet. For the annulus with two marks on just one tube there is no second meridian left by a single spanning cut. These statements concern only the portion of the picture being restored. They place no restriction on the topology of the more distant sheets.

\section{Coherent traces and the inverse operation}\label{sc:11.4}

Take the coherent direction $\alpha=m$. Make the circumference of the transverse coordinate $x$ equal to $m$, with rims at $j-\tfrac12$ modulo $m$ and the ends of the strands at $x=0$ with distinct coordinates $y$ along the rim direction. In a collar of actual disk patches write $z$ for depth. The sheets are the portions
\begin{equation}
             x+z=j-\tfrac12,\qquad z\ge0,\quad j\in\mathbb Z,
                                                        \tag{11.1}\label{eq:11.1}
\end{equation}
with $x$ read on a lift. This equation is used to a specified finite depth. To obtain it from \sref{sc:11.1}{\S{}11.1} use ranks at the contact charts. Over each contact disk the patches continuing across it are full graphs, and the stopping ones are graphs truncated at the appropriate rim. The numbers and the orders on every shared side are those of \sref{eq:11.1}{(11.1)}. In the small annulus around the zero set of the original cocycle one may spread the product coordinate slightly, keeping it between the two nearest rim values. No graph starts or ends there and the order is unchanged. The contact disk charts and disk fillings therefore realize \sref{eq:11.1}{(11.1)} with those standardized coordinates. One can place the surface transverse to the exterior in a shorter vertical collar at $z=0$ if desired. Use the same coordinate convention throughout changes of the ordered positions. We call a collar clear to a given depth when these are actual disk patches there, without openings.

Let $q$ be the first suture, $d$ the length of its entire block of level occurrences. This includes any thins. To shorten, move the surface collars by
\begin{equation}
              (x,y,z)\longmapsto (x-d f(z),y,z),                  \tag{11.2}\label{eq:11.2}
\end{equation}
where $f(0)=1$, $f$ decreases to zero, vanishes at depths at least $3(M+1)$, and $z+d f(z)$ is strictly increasing. Use piecewise linear slopes of absolute value less than $1/d$ in the decreasing part. At an end of $K$ one now meets the sheets at $z+d f(z)=j-\tfrac12$. The first $d$ crossings have disappeared and all others occur in order. The next sector is now occupied. The increasing coordinate $z+d f(z)-d$ gives the same model with the starting block shifted. Conversely insertion from the newly occupied sector back across $q$ recovers the original transverse system. Indeed take the inverse shear. Concentrating that insertion in a still thinner collar changes the end function to $z+d f(z)-d f_0(z)$ with another decreasing cutoff $f_0$ equal to one initially. This remains strictly increasing throughout interpolation from $f$ to $f_0$. In fact if $h$ is the interpolated decreasing cutoff, $z+df(z)$ is strictly increasing and $-dh(z)$ is nondecreasing. Their sum has the same range endpoints throughout. Matching each crossing at its parameter value in these monotone intervals gives the transverse transport.

Here are two checks on this description.

\topic{Bodies.} Delete the vertical strands on the intermediate products of the first block. At the last top of that block the next hit on each open germ is on the same top. The intervening exterior sector belongs to a single annular bottom of its chamber. The two hits therefore form a return there. In the gap between those layers a rectangle to a spanning arc of the bottom identifies the return as a small push of that arc continued to the two rims. These rectangles are disjoint, at the different $y$ coordinates. The shortening removes the return as a bridge and keeps just the portion from the new end on that bottom to the retaining rim. One can first delete these trivial bridges in the body, leaving its ordinary handles, bridges and other vertical strands unchanged. Use the rectangles to place the retained strands vertically in the new bottom product. Indeed the relevant segments can be slid along the spanning arcs into the product collar of the retaining rim, and one may take the ordinary attaching spots off these small strips. This is the reverse of the product construction in \sref{st:11.2}{Lemma~11.2}. When there is just one suture the annulus at which a return is changed is the starting annulus too. Delete the old vertical prefixes and the corresponding returns for \textbf{all} ends first. In a section at one of the separate circle coordinates the only old end in the strip on coming around again has then been deleted. The deeper points are beyond the retaining sheet. For more detail use the strip coordinates at the start of \sref{sc:11.5}{\S{}11.5} with $j=d$. The return at the chosen angular coordinate is the full fiber at $r=d$, and a rectangle over $0\le r\le d$ takes it to the exterior spanning arc at $r=0$. For $0<d<m$ no intervening complete fiber in this strip belongs to $K$, since $d-r$ is not a multiple of $m$ for $0\le r<d$. For $d=m$ the sole possible interference is the removed prefix at the initially occupied end. One can use these rectangles in the body \textbf{cut open at its top}. In the single-occurrence case the two boundary tracks can project to overlapping parts of the same collar on the one-sided top. They have opposite incident normals at an overlap and hence lie on separate sheets of its horizontal double. No simple projected compression is asserted here. Replacing the return by a vertical interval to its retained end now amounts to keeping the strip at that end in the product over the new exterior. This gives the very same vertical construction. The resulting system is valid and has strictly smaller multiset.

\topic{Continuation.} The other direction of insertion on a coherent collar extends the disk stacks instead of shortening them. For the suture just before the initial gap, of block length $d'$, take $x\mapsto x+d' f(z)$. Now $z-d'f(z)$ is strictly increasing, beginning at $-d'$, so there are precisely the additional crossings of that block. Retiming at the changed boundary and matching the graphs by ranks gives a straight representative. Equivalently put the extra link disks into the charts of \sref{sc:11.1}{\S{}11.1} according to the shifted indices and match them to the unchanged deep patches. This gives the same equations on all shared faces. Inverting the new first block returns the old system. None of these constructions uses a chosen isotopy of a torus translation \textbf{rel} its exterior.

In a clear collar assign the value of the shortened system to the position. A local pair supported beyond the changing part has this value. In fact it is available on the shortened system too. An essential curve there cannot have lost essentiality by the removed punctures. Each such puncture had a path through the cleared sheet to its rim disjoint from the curve, so no disk bounded by that curve could contain the puncture away from the rim. Undeleted intervals in the interior are unchanged. Perform the move downstairs in complexity, then insert back. By \sref{st:11.2}{Lemma~11.2} this gives the result of the original move. That result has strictly smaller multiset, so the smaller insertion and invariance assertions identify the value with the shortened one. This works equally for a geometric disk. In a clear collar there is no local interval disk across a boundary edge or involving its initial patches, since those patches are separate disks meeting each relevant germ just once.

Here and in the next section support away from the change can be tested in the separate cell occurrences. Leave several complete undisturbed disk patches beyond the support at each boundary contact. A patch spanning the entire contact separates off its boundary collar. For an edge contact a linking quadrilateral does this, for a boundary face a triangle parallel to the face, and at an old or isolated vertex a corner disk. Use the stacks at both ends of a common stack. The innermost part on which the shear is supported lies on the collar side of such a separating patch in each chart. No further component of that cut cell on the deep side of the patch has to enter the collar. In particular an ordinary disk with boundary on one of the remaining pieces can be used off it. The same holds for a short interval or a disk in a one-cut picture with its boundary off the initial layers. If an opening has been placed beyond these separating disks it does not interrupt them. This is why one reserves extra entire layers and uses actual cell disks here.

\section{Carrying marks past the shortening}\label{sc:11.5}

We give the comparison of the required \textbf{actual} marked readings in the coherent case.

Between two successive sheets of \sref{eq:11.1}{(11.1)} use the two coordinates of the intervening gap, lifting the direction across the annuli. Its interior continues deeper in one direction, by $m$ each time around the torus. The other direction reaches the exterior strip between consecutive rims. The strand intervals through the gap lie over isolated points, one for each incident germ in each circuit. A short opening has the position of a little disk in this strip of parameters. The two feet are on the two faces of that gap. The area in which we make this description is finite, with additional available depth as specified below.

Here are explicit parameters for this strip. Lift $x$ to the line. In the gap between sheets $j$ and $j+1$ of \sref{eq:11.1}{(11.1)} use
\[
 x=j-r+(1-\lambda(r))s,\qquad z=r+\lambda(r)s,\qquad
 \lambda(r)=\min(r,1),\qquad -\tfrac12\le s\le\tfrac12 .
\]
Use $(r,y)$ for the site, with $r\ge0$. Here a site is the position of the small attaching disk in the two-dimensional parameter strip. The coordinate $s$ runs across the gap. In particular a short tube is specified by a disk of sites, with its boundary crossed with the interval of $s$ values. The coordinate $x+z=j+s$ gives the fiber parameter, and for fixed $s$ the depth is strictly increasing from zero as a function of $r$. The two sides are the two incident sheets. At $r=0$ the fiber is the spanning arc over the exterior sector. At $r\ge1$ a strand germ of coordinate $y_0$ occupies the complete fiber when $j-r$ is a multiple of $m$ and $y=y_0$. The only extra strand portion for $r<1$ is at the initially occupied gap, an initial segment from the exterior to the first sheet. We need no exterior mark there, and can take all paths there at $r\ge1$. Elsewhere the exterior marks can enter through $0\le r<1$. For instance, for $0\le r<1$ the distance of $x$ from $j$ is at most $(1+r)/2<1$. In each use truncate the strip before the end of the reserved collar.

Across a shared sheet the change of site coordinates preserves $y$ and equates $r-\lambda(r)/2$ on one side to $r'+\lambda(r')/2$ on the other. Thus away from the initial part it is translation by one in the depth coordinate of the sites. Copies of a gap with indices differing by $m$ are identified. For $m=1$ the two feet on the same sheet must avoid one another under this translation. More generally a short forbidden slit on a sheet has just its corresponding short preimage on the other incident strip. These coordinates can also be used after rounding the corners. The arguments require a topological product only.

Slide the opening along a path in the strip avoiding all the indicated points and the other finitely many small sites. One may shrink the sites first. This is an isotopy transverse to $K$, obtained by moving the disk and its interval of attachment in the product across the gap. With no marks it puts the opening beyond the support of the shear. For a \textbf{marked} strip ending at a strand, start the path at that strand position and end next to a deeper strand position. For a mark at a boundary interval start at its spanning arc on the exterior and go into the same gap. Use the original short spanning strip as the first part of the path. The rectangle of gap intervals along the path has two halves at the tube. At an intermediate placement these give disjoint spanning disks from that tube toward the two ends of the rectangle, using opposite parts of the waist for their surface arcs. In surface coordinates the arcs run along the two sides of the rectangle on the sheets and over the waist toward their respective ends. They can be separated, and the two disks have the same sign at an ordinary top. Move the tube at the end next to the deeper strand, in a little sector of one cell. The new disk to that strand is short and local. A transported co-core travels as a small disk throughout.

More precisely take an embedded path of sites, with a narrow rectangular neighborhood outside the end disks. Over a small disk $D$ at a moving site remove the two attaching disks and put in $\partial D$ times the fiber interval. The two parts of the path up to $\partial D$ times that interval give the two spanning disks just described. At their contacts with the tube they use different points of $\partial D$. As $D$ moves, the first disk lengthens from the given short mark and the second shortens to the new short mark. These are actual transports of each marked disk on its respective subpath. One can extend them by an isotopy of a narrow strip, fixed at the appropriate end and off the chosen neighborhood. On a common sheet keep the translates of that neighborhood disjoint as below. In particular no identification of two disks on a tube merely from their winding numbers is required.

Several details concerning the choices will be useful.

\begin{enumerate}
  \item An end farther inside can be chosen at a different circle coordinate, using any of the open germs after further circuits. With more than one occurrence the two footprints travel on distinct continued rim collars. With exactly one occurrence on the entire torus these are two portions of the same annulus shifted by one circuit. This is a fixed peak. In this case take the path with strictly varying circle coordinate in an interval of length less than a full circle over the finite number of circuits. The two shifted traces are disjoint. Perturb the strictly monotone path off the finitely many other sites. A specified short end germ can be arranged inside a very small end disk. To check this last freedom, a monotone track and its translate by one in $r$ are disjoint compact arcs, hence have positive separation. Changes in the end disks and the widths of the transported strips can be taken smaller than this separation. There are at least two distinct angular germ coordinates. Only one opening on this annulus is needed for a fixed comparison.
  \item With two distinct openings put both first next to their indicated intervals, so each spanning strip is as short as desired. Move one while avoiding the other opening, its co-core and the small slit on a common sheet occupied by its strip. If the intervals are consecutive at a shared endpoint, start with a separate germ on the free side at that endpoint. At a boundary interval move along it to a free point if necessary. The rest of the path in the parameter strip can avoid the finitely many points, sites and short slits. The two footprints on a shared sheet use the same strip coordinates with a possible shift of the depth parameter as in the formula above. Include the corresponding translated obstacles too. An interior point with a short radial slit, or a slit from a boundary to a small disk just inside it, does not separate the rest of the strip. One may choose the routes to free points first and then make the sites sufficiently small. In different gaps the interiors stay separate. Repeat with the second opening after the first one is in a deep position. An opening on an unaffected level has its own chamber gap.
  \item If the old spanning mark was paired against a disjoint opposite disk which misses this rectangle, the new mark has exactly the same reading against that disk by \sref{st:10.5}{Lemma~10.5}, using the two halves of the rectangle. This includes the original reading of a cancellation at a shared endpoint or of a turn at adjacent exterior sectors. At a fixed peak use disjointness of the two marks and \sref{st:10.7}{Lemma~10.7}. When the third disk is a co-core at a different opening, it can indeed be kept small and away from the rectangle. Ordinary disks on other parts of a one-cut comparison use the cut sheets. Their boundaries lie away from these disk patches and they can be chosen away from the collar. A mark not at an initial patch can be kept off the changing part. To arrange a common choice of depths one can move the openings touching the changing region first, taking short slits at any other specified opening. No assertion about sliding an arbitrary complicated boundary arc on an uncut sheet is involved.
  \item For an unmarked tube the placement beyond the shear is independent of these choices up to transverse isotopy after shortening. Disk sites in the continued deep part of a given gap are connected by paths avoiding the remaining finitely many points and sites. There is no framing on the tube. Its two small attaching disks move by the gap product. A loop of such slides returns the labeled pair of feet and on capping the tube cuts is a motion of spots isotopic to the identity. On restoring the tube the determinant identification is natural by \sref{sc:4.3}{\S{}4.3}. The circle direction has no side reversal in the cover, since the character kills the rim. The single-occurrence argument in part 1 also permits unmarked slides without an identification of coincident feet. Thus going to a deep drawing by different such paths gives the same marked comparison.
\end{enumerate}

Every use of this description can be made in a fixed finite depth. For example take $L=10(M+1)$. Use \sref{eq:11.2}{(11.2)} below depth $L/2$, require disk patches through $L$ for a clear certificate, and send any initial openings needing new sites to depths between $3L$ and $6L$, with several spare circuits. Reserve disk drawings through $10L$ in the trace rule, including the neighbors for two specified cuts. To implement this reserve use the ranks in \sref{sc:11.1}{\S{}11.1} with, for example, $s=N=20L$, enlarging for the other exclusions there. One can always demand the larger clear region when producing a terminal certificate. Marks just outside an indicated range are either off the changing region altogether or use the reserved neighboring patches. For other levels kept fixed in a comparison a clear collar through $L$ suffices. A chosen route along a gap through further ranks uses only the two adjacent patches of that gap. If both belong to the working top there is no intermediate level there. Outside sheets can be kept off these patches by taking their product collars first on the particular strips, or one can keep the other levels clear throughout the larger reserve when using a certificate. Below we use this latter convention, with further spare depth for one continuation.

We explain in detail why the above comparisons give all the coherent jumps of \sref{sc:9.2}{\S{}9.2}. In particular we do not assign the shortening of an arbitrary unmarked complicated position.

\begin{itemize}
  \item With ordinary compressions of both signs, if there is no initial peripheral nondisk all the ordinary pair readings are off the changing portion, so give the shortened value. If there are no pairs this also prescribes a jump. With a peripheral nondisk the ordinary cone proves uniqueness for the ordinary pairs. There is a pair with that cone, so this gives the ordinary jump without shortening the unmarked surface. In a marked restoration needing a comparison with this jump, use a co-core and one opposite ordinary disk. With one opening made from a one-cut ordinary no-pair picture there are ordinary disks of both signs off the restored opening. With two openings of opposite signs use the two co-cores. If just one of two marks is in the initial region and there is an ordinary opposite compression, use a representative off the disk patches or at the second mark. Indeed the co-core can be taken at a peripheral rim. On its other side the two patches joined by that single tube are disks after cutting the spanning strip. An ordinary opposite disk can be surgered off the strip by \sref{sc:7.6}{\S{}7.6}. Its representative in the cut system is off those patches. If both openings are on the same side and cutting both leaves no ordinary disk, an ordinary compression of their spanning-strip sign is impossible by these surgeries on both disjoint strips. These observations give a pair with the common ordinary value that can be carried off the shortening whenever comparison with such a value is required.
  \item Use now the one-cut comparisons from both ordinary signs and the two-cut comparisons from an empty ordinary collection. The actual reading against an opposite ordinary disk in a one-cut link can be taken on the remaining parts, and for two distinct openings the other co-core is available in the one-cut link. Same-sign paths there justify using these choices. When the marks themselves are opposite they and the preceding chosen disks use the rectangle and co-core placements of parts 1--3. In each single marked model put the openings deep in their respective gaps. Each required actual reading thus agrees with the value of that same shortened system, by \sref{sc:11.4}{\S{}11.4} and lower invariance. In particular each of the identifications required by the both-sign case of \sref{sc:7.6}{\S{}7.6} holds. If all the marks lie away from the first layers, the empty or no-pair condition \textbf{after} their cuts implies the initial layers already have disk fillings.
  \item With just one ordinary sign use as in \sref{sc:7.6}{\S{}7.6} the value of a strip of the other sign against a remaining ordinary disk, and if there is none give it the value of the unmarked shortening of its one-cut model, restoring its tube deep when necessary. To identify two markings with a common ordinary disk use the triangle rule. With no common ordinary disk the two-cut models apply. If there are two different initial tubes, a one-cut comparison there has the other co-core available. If two markings restore one annulus, they have the same sign and the unmarked deep placement of that tube is the same. Indeed both spanning strips are in the annular portion of the cell boundary between the same two trace loops. At an old corner these are consecutive nested loops in its disk. In the thickening they enclose the same interval of ranks, allowing a stopping rim at each end. The boundary annulus between them in this one contact chart is connected, and the cuts in \sref{st:11.3}{Lemma~11.3} use this annulus. One can move the tube between their sites before following the continuation of that gap. In particular using a second edge interval does not select an unrelated gap. The same reasoning works for a mark away from the initial layers with the other one restored there. Whenever the one-cut link is empty one can use the two-cut drawing to perform that one-cut shortening. Cutting just its marked strip leaves no peripheral nondisk, and restoration is in the same strip. Thus the postulated equalities along the same-sign paths and with actual opposite edges follow, including the case of a formal jump with no opposite edge. When there are no ordinary disks the initial fillings are disks and all actual readings are off the changing part.
  \item At a fixed peak a peripheral compression identifies the ordinary geometric readings. Any remaining comparison with an interval disk uses one cut to an empty ordinary geometric collection. There is at most one opening. Its co-core travels with it, and its spanning strip has the same reading as the deeper one. With no initial opening all ordinary disks are away from the change. If the entire local collection is empty use the shortened value.
\end{itemize}

The choices for a single marked cut or for the disk drawings are invariant under the cell identifications of \sref{sc:9.3}{\S{}9.3} and \sref{sc:9.7}{\S{}9.7}. Indeed match the traces first, straighten the consecutive disk fillings on both systems and restore in the same narrow strips. In the initial collar a map matching the disks can be made the identity there. Straighten on the disk patches relative to the ordered boundary arcs, and then on the product regions between them, which in each abstract contact chart are balls. One can keep the narrower standard prefix and taper on the additional available layers. This leaves a residual cell map on the unchanged portions, usable also after shortening. If a marked cut was used, carry its restored tube to the same deeper site on both sides. The cell maps after straightening are the identity where the shear acts, and the comparison between shortened systems is therefore an allowed one. The comparison at a shorter system is available because the removed block contains a thick occurrence and every open-edge end has lost its crossing there. This proves the assertion for a given marked description. Independence of the choice of a strip in a one-sign picture follows from the preceding two-cut and path argument. It is unnecessary to compare arbitrary presentations of an unmarked sheet having a cone.

At the slide of \sref{sc:9.4}{\S{}9.4} with no surviving disk, the compressed drawing has all the initial disk patches. If the slide misses the shortening collar it is still a slide after shortening. If it touches those layers, use the single restored tube. The two placements lie in the same gap, joined across the common face by the slide. Both can be moved to the same deep site. The jump there is the value of that shortening. In detail the indicated spanning mark cuts the restored tube to disk patches, leaving the other sheets of the compressed picture unchanged there. The two patches in the leading range came from separate disks. Thus in this case the one-cut assignment applies, or one can use an actual pair by the preceding comparison. Part 4 gives the same unmarked value on the two sides. This proves the required slide equality.

At an ordinary terminal needing an initial opening the deep placement also \textbf{exhibits} a straight position with local disks of both signs. Place the short tube immediately by the selected deeper open-edge interval in one incident cell. Its co-core and the spanning strip are local there. A fixed terminal with no geometric disk has no such opening. The placements can be made together for all chambers, because the gaps used for the tubes have both incident sheets on their own level. This gives a clear initial collar with any of the indicated finite reserves by increasing the threshold in advance.

\section{Mixed traces and the first cap}\label{sc:11.6}

Suppose $\alpha\beta>0$. Write $A$ for the occupied sector and $Z$ for the first annular cap of \sref{sc:11.1}{\S{}11.1}, read for the moment with disk fillings. Its rims are $p_1,p_m$. They are on the same thick top $H$ of the chamber incident at $A$ since the connected exterior bottom reaches that chamber. In an ordinary chamber choose its negative sign at $A$. The layer from $A$ to $Z$ is a product with the strands vertical.

If $Z$ has all its disk patches intact, it is a whole annular thick. Its body on the $A$ side is a marked product. A disk on the other side is excluded by the punctured exterior test, and a nonproduct would have such a disk. The remaining alternatives are an erasure or an entire annulus product. The latter would compress $T$. Thus in the uses at issue at least one of the loops of this first cap belongs to a nondisk. The peripheral cone applies to the ordinary collection there. In a required marked description \sref{sc:11.3}{\S{}11.3} gives one or two openings at this cap.

An opening at $Z$ goes out on its positive side. For one at a strand germ the first gap is between ranks one and two. It continues to the exterior sector between $p_m$ and $p_{m-1}$ when $\beta\ge2$, or on the other side between $p_1,p_2$ when $\alpha\ge2$. At least one of these inequalities holds since equal packets were excluded. A tube across the gap has both patches on $H$. The second occurrence on the chosen side is therefore on $H$, and cannot be the thin next in a suture block. The block at the shared rim consists just of this thick occurrence. So the gap continues to an \textbf{empty} annular sector $B$ next to $A$, directly incident to the level. This proves in particular that a tube to the first open interval cannot be justified just by skipping over a thin. A tube at a boundary interval already reaches such an empty sector. This includes the interval between the two packets when one packet has length one. In that case the boundary interval need not be the extension of the open-edge gap. With one suture a second position in the same block would have been thin, and with two sutures the three distinct lifted occurrences are impossible by \sref{sc:10.1}{\S{}10.1}. In a mixed calculation involving this mark one therefore has at least three sutures, including for one-sided splittings.

Let $E$ be a designated strip through such an opening. Continue it to a span $E_0$ over $B$, using the two halves of a gap rectangle as in \sref{sc:11.5}{\S{}11.5}, or take $E_0=E$ at a boundary interval. For the open gap the rectangle here only has to run out to the end sector on the chosen side. There is room to avoid the other small sites and slits. In particular it can be made disjoint from a co-core at another opening. For two such tracks when needed choose disjoint small strips to available rim positions. In the parameter annulus or rectangle a slit from an interior site to a boundary can be avoided by a track from the other site, with free destination. If both sites start at the same interval use the distinct germs. Use distinct angular positions for two destinations on the same sector. As in the coherent case this controls the actual disk comparisons, before any ordinary simplification forgetting the strands.

With a single opening at $Z$ the co-core $D$ cuts off the annular product with all its vertical strands, and $E_0$ crosses it exactly once. Thus there is an annular mark of \sref{sc:10.6}{\S{}10.6}. The shorter reading $P$ is given by deleting $Z$ and this tube. If the gap permits a span to either neighbor, the same deletion works on the two sides. Both affected rim blocks at $A$ are then singletons, and both procedures simply join the surrounding exterior annuli on removing $A$.

If the first cap is at an unaffected ordinary strong peak, there is only one opening by part 3 of \sref{sc:11.3}{\S{}11.3}. Its mark is available. Every actual reduction at the working peak retains this mark, so the smaller induction gives its value $P$. For another turn or a protected reading use \sref{sc:10.2}{\S{}10.2} or \sref{sc:10.4}{\S{}10.4}. Assign the same $P$ as jump or empty reading at the working peak. A fixed peak with no geometric disk cannot supply this first cap. We give the argument at $H$ itself next. In particular it must not assume agreement of actual reductions at $H$.

\subsection*{One opening in a required comparison}

We use two facts about actual readings, with the mark just specified.

\begin{enumerate}
  \item A pair of $D$ with any positive ordinary compression disjoint from it has reading $P$. Indeed a positive compression cannot lie on the annular part by punctured injection of $A$, and the parallel-on-the-other-side possibility gives the sphere contradiction of \sref{st:10.6}{Lemma~10.6}. On the remaining part surger the positive disk off $E_0$ as in that lemma. The surgeries give a path of positive disks disjoint from $D$ and hence the same reading throughout by triangles. Switch the resulting pair and restore the product at $A$. The mark is on the top cut at the positive disk, at a strictly smaller system. Its deletion is unchanged. The same conclusion holds for a strand disk or a span off the two rims of $A$ by the surrounding compression. In particular a chosen reading involving a positive strip elsewhere with $D$ still available can be made this way. A span disjoint from $D$ cannot leave its annular part from just one of its rims.
  \item Suppose a negative disk $G$ is paired with the spanning mark $E$ and can be chosen away from the opening and its continuation to $B$. Compare with $E_0$ by the two strips and the triangle rule. For a compression or strand bridge on the remainder use the switch with the surrounding compression of $E_0$. The annular product at $B$ restores on the top cut at $G$. The product at $A$ and its co-core are unchanged, so this smaller system has the same annular deletion. A span on a nonadjacent sector uses its surrounding disk. If a negative span uses the sector adjacent to $B$ on its far side, the actual turn with $E_0$ has the same symbol by the chain of three strips, using the span on $A$ after forgetting $K$. That span can miss the other two. The four-occurrence assertion in \sref{sc:10.1}{\S{}10.1} applies to a paired level. All these uses of agreement with a mark were after a genuine switch at strictly smaller multiset, or used the ordinary chain directly.
\end{enumerate}

Here is the application to the marked cases in \sref{sc:11.3}{\S{}11.3}. With both ordinary signs a peripheral compression on the cap already makes the ordinary reading unique. In a one-opening model the co-core and any opposite ordinary compression give that reading by part 1. In a required one-cut comparison cutting the strip at the opening leaves disks there. The needed remaining ordinary disks can be taken off those patches. Use part 2. In a two-cut comparison with one opening at $Z$ and another on the remainder the second co-core or its indicated strip can be kept at its own small site. If the two cuts join three rims of one piece, the two feet use separate little disks on the common patch, by \sref{sc:11.3}{\S{}11.3}. The short-slit construction leaves room for the continuation to $B$, including the separate germs at a common endpoint. Hence part 2 applies, with its adjacent case for a boundary strip at the far rim of $B$. A positive strip not through the opening and leaving $D$ available uses part 1. An opposite pair missing the opening altogether cannot figure as a two-cut case with empty remaining ordinary collection, since the compression at the cap would remain.

With just one ordinary sign it is negative. For a positive strip through the opening with empty one-cut link give it the deletion symbol $P$. For the comparisons where that link has disks use part 2 with the remaining negative disk, chosen as above in a required marked model. A positive strip on the remainder has $D$ available. Two cuts using the same tube through the cap have the same sign. If both one-cut links are empty, use the common deletion. It is the annular part itself with its one tube removed in the simultaneous model, so does not depend on a choice between those strips. As in \sref{sc:7.6}{\S{}7.6}, independence among arbitrary marks then follows by the path of positive interval disks. Along that path the only extra comparisons needed are the two-cut ones with empty ordinary link. In particular this argument only makes a geometric assertion about disks in the specified one- or two-cut descriptions.

\subsection*{Two openings incident to the first cap}

There is one additional calculation. The openings are distinct tubes and use both marks. Call their co-cores $D_1,D_2$ and the positive strips $E_1,E_2$. This is a two-cut model with no ordinary disk left. There is no positive ordinary compression. If one existed, one could surger it off the two disjoint positive strips and retain an essential positive compression after cutting both, by \sref{sc:7.6}{\S{}7.6}. Each strip has the other negative co-core in its one-cut link. In particular it is a comparison of two lower systems. The two readings to be equated are
\[
                       (E_1,D_2),\qquad (E_2,D_1).
\]
Continue $E_i$ to its empty sector $B_i$ as above. The other co-core is disjoint throughout, so the reading agrees with that of the continued span. Switch its surrounding disk against $D_j$ for $j\ne i$. On the level cut at $D_j$ there is just the \textbf{one} remaining opening at $Z$ in this calculation, with its span to $B_i$ after restoring the annular branch there. This gives a shorter symbol by the lower mark agreement.

We must compare the two shorter splittings. Insertion at a suture has not been proved injective, so equivalence after insertion would not justify identifying two shorter readings. Forget the strands. The span over $A$ can be chosen in its product avoiding both spots of the two tubes and the two slits to them from their rims. Cutting at those disjoint slits to distinct little disks leaves the annulus available for a spanning arc. For the comparison using $E_i$ it is enough that this disk and the continued strip miss $D_j$. The ordinary turn they make can be read \textbf{before} switching with $D_j$. Indeed the switch uses the surrounding join over $B_i$ within the three-crossing model and $D_j$ off that model, precisely the separated calculation of \sref{st:10.5}{Lemma~10.5}. Both give the same shortened amalgamation.

When $B_1,B_2$ are different we now have three consecutive strips, on $B_1,A,B_2$. The four-occurrence comparison gives the equality of the symbols. In particular for three cyclic sutures the outside occurrences, though at the same suture, are distinct by the lifting check. In an ordinary ordered chamber the same three rim points could not face an odd cycle with alternating sides.

When $B_1=B_2$, place the two tubes next to that one interval of the exterior along the indicated tracks, with their spans in parallel little strips, now disregarding the strands. The two destinations can be at opposite angular coordinates. Up to the product coordinate choice we have two identical placements along this annular interval. A half rotation in the circle direction exchanges them. For a detailed support description, first carry the two small tube sites up to the interval together along disjoint tracks. Away from the sites the two bordering sheets have product rim collars all around the circle. Use the half rotation there, tapering across the ends of these rim collars and in depth outside the two sites, where the sheets are just parallel collar strips. The original ordinary system is recovered with the two tube marks exchanged. The comparison on the exterior preserves the ordered circles and is corrected on the product collars as in \sref{sc:10.2}{\S{}10.2}. It is supported by an isotopy in these annular charts, with trivial outer action at the root. The span over $A$ for the second calculation can be the transported span for the first, since each comparison with the prior switch works for any such span off the other spot. Thus the two ordinary cancellations have matching shorter outputs. One can also see the same remaining handle by carrying the spot of $D_j$ on $Z$ through the kept opening before deleting. The resulting arc goes from the remaining rim out along one of the two parallel intervals and back along the other, joined by a short arc between their feet on $Z$. Interchanging the placements reverses that same arc. All comparisons are in an ordinary paired chamber or an ordinary ordered chamber. The motion preserves the capped determinant in the reflected system. One may place the paired blocks off height zero, keeping the zero section on the other levels while exchanging the two little sites. This proves equality of the two shorter readings without treating $Z$ as an annular product still cut off by just one co-core before the switch.

\subsection*{Fixed top, jumps and slides}

At a fixed top a peripheral meridian already equates the ordinary geometric readings. For the one additional comparison in \sref{sc:7.6}{\S{}7.6} a marked interval cuts to an empty ordinary geometric collection. By \sref{sc:11.3}{\S{}11.3} there is just one opening at $Z$, since a peripheral disk otherwise remains. Carry its strip to the neighboring empty sector by the gap rectangle. The two strips have disjoint representatives. In the case of a strand strip it is disjoint also from the small surrounding disk of the boundary span, since all shared germ data have been separated. Thus it has the same reading. The co-core and the exterior span have the same reading by \sref{st:10.7}{Lemma~10.7}. A fixed top with empty geometric collection cannot have been $H$ here.

For an ordinary jump with no local opposite edge there is just one opening at the first cap, as in part 3 of \sref{sc:11.3}{\S{}11.3}. Use its annular deletion. The two-cut argument has shown independence of the necessary marked choices. At a single inactive change the matched cell pieces and intervals carry all the drawings and readings. At a slide with no remaining local disk the compressed leading patches are disks. If the restored tube supplies the first opening, both placements across the face have the same ordinary deletion. Indeed removal of the tube and $Z$ gives the very same straight sheets and the shortened collars, and the tube passes in their common gap. The spanning mark cuts that opening back to disk patches, as for the one-cut comparison. If the first opening is at a different level its deletion can be retained through the slide. Likewise a slide away from an unaffected mark is a transverse change after its deletion. This gives the mixed slide rule. Across all these uses the precise one-cut or two-cut description can be taken with the marked location first. There is no need for a preferred shortening of a complicated unmarked picture before making the comparisons.

\section{Conclusions for the graph}\label{sc:11.7}

For clarity we summarize the size conventions and the resulting conditional assertion.

\begin{itemize}
  \item At a possible discrepancy or a true terminal take the bounds on levels from \sref{ch:12}{Chapter~12}. Apply the numerical estimates of \sref{sc:8.3}{\S{}8.3} to each level. The number of required exceptional loops, the number of levels, the rim list length and the crossings of the fixed cuts all have effective upper bounds. Use \sref{sc:11.1}{\S{}11.1} with a reserve for \sref{sc:11.5}{\S{}11.5} and for the terminal and continuation placements. For example one may require clear certificates through $10L$, use sites past $30L$ for the original terminal, and reserve charts through $100L$ in \sref{sc:11.1}{\S{}11.1}, increasing $s,N$ there accordingly. The bound needed counts loops, even when the initial fillings are unknown. An upper bound on $w$ for $n$ below this reserve is obtained from the finite remainders in \sref{eq:8.3}{(8.3)} and the one link vector. Choose $W$ at least this large. The same estimates apply in a grid with one level moving, at \textbf{every} straight position, because \sref{st:8.2}{Lemma~8.2} had no local-index assumption. The total $w$ and ordered crossings are unchanged.
  \item For $w>W$, under the stated lower inductions, the preceding arguments supply the jumps and fixed readings of \sref{sc:9.2}{\S{}9.2} at the working level in an immediate-discrepancy comparison, with the other terminal levels at their stated positions. To see the logical order, first equate the ordinary readings using the cone or the ordinary clear collar. Then perform precisely the link and triangle calculation of \sref{sc:7.6}{\S{}7.6}, with the marked one-cut and two-cut comparisons just proved. If no edge is available the indicated mark or clear collar supplies the jump. In the mixed case a mark in a different chamber supplies it throughout. A single system with all its levels in these terminal positions thus has the same prescription whichever chamber one is about to vary. In the coherent case take all initial openings deep, and in the mixed case use the first-cap symbol.
  \item After immediate agreement is known at the present multiset, the same argument compares a \textbf{given} large clear coherent representative with an actual reduction, even if other levels have reductions. Require the numerical bounds on level counts, local thin disk conditions, the stated reserve of disk patches and both local signs on ordinary nonproduct peaks. At a position with an actual opposite edge or geometric disk its reading is already the common one. At a position of the working level lacking that edge or disk use the clear or one-opening computation, with the unchanged levels still clear. The slide check applies as before. All this is in the same transverse class so the ordered packets stay coherent. At the clear representative itself all actual local readings are off the changing collar or there is the assigned shortened reading. The fan or fixed path of \sref{sc:9.5}{\S{}9.5} therefore identifies that reading with the immediate one.
  \item A terminal with a given occupied mark can be displayed as in the last part of \sref{st:10.6}{Lemma~10.6}. Put its annular copy in the first link patches over $A$, take the parallel copy of the other bottom, and join them by a little tube next to the chosen empty boundary interval. The first patches alone use triangles at an end of a boundary edge and the indicated triangles and quadrilaterals at a boundary face. They can be taken closer to $A$ than any other sheet. The second copy has the straight traces of its bottom, taking the close side if necessary at a fixed thin. These choices give a straight position with co-core and opposite strip. In the large case it has the first cap with precisely the given deletion. In the bounded case the same display gives a finite extra relation.
  \item A coherent terminal can be placed clear through the required reserve by \sref{sc:11.5}{\S{}11.5}. Its insertion continuing the collar is still large. Use the spare depth for the witnesses so that the inserted representative is also clear and has the same witnesses beyond the shear. Its prescribed inverse returns the original terminal. Insertion in the opposite direction is insertion following the inverse shortening, with the two operations across the same suture in cancelling order, as made precise in \sref{sc:12.5}{\S{}12.5}.
\end{itemize}

The comparisons above use a lower induction on the thick multiset for actual changes and a separate shorter-boundary induction for annular deletions. No descent by an arbitrary isotopy across the graph was used.

\chapter{The first finite graph}\label{ch:12}

We now construct the graph for the hyperbolic case of the relative splitting assertion. The vertices, including the auxiliary ones, represent actual splittings. We first give instructions for drawing the edges using positive searches. We prove that every search returns a vertex and that all the edges preserve the true equivalence class. Only after fixing the graph do we compare the possible answers to a search. This is where the paths of \sref{ch:9}{Chapter~9} and the analysis of the collar in \sref{ch:11}{Chapter~11} enter the argument.

Assume that a distinguished boundary torus $T$ of the ambient $X$ has a hyperbolic JSJ block. Use the convention on $F$ and the working region $C$ in \sref{ch:8}{Chapter~8}. The block weight of \sref{sc:6.2}{\S{}6.2} is positive. Assume the claim at smaller ambient weights, with arbitrary admissible cut, rim and genus data. For the same $X,F,C,T$ assume the following calculation at shorter suture lists on $T$. We will first calculate classes for the group $G_0$ of \sref{sc:8.5}{\S{}8.5}. The shorter calculation is needed for this same group.

Fix the target Euler genus $a_*$, the ordinary or one-sided type and the necessary exterior, order, lift and determinant labels. Use all the admissible assignments in the symmetric case and test which ones are realized. Stabilize outputs to $a_*$, with the conventions of \sref{sc:3.3}{\S{}\S{}3.3} and \sref{sc:4.3}{4.3}. The vertices in the finite graph will have actual outputs. Its components will serve as values.

\section{The systems to be counted}\label{sc:12.1}

Use the full family of systems of \sref{ch:3}{Chapter~3} with the strands $K$ in $C$. When there are exterior cuts at $T$ choose the external gap of \sref{sc:8.4}{\S{}8.4}. On a whole cyclic list include the finitely many choices of the occupied sector. Within a choice, system transports are generated by

\begin{itemize}
  \item transverse isotopies of systems, after the usual ordering of positions on the sutures and with the markings transported,
  \item maps of the cells rel their boundaries fixing all prescribed cuts pointwise, used on the cut region in question and extended by the identity.
\end{itemize}

All give allowed maps for the underlying problem by \sref{sc:8.5}{\S{}8.5}. The insertions of \sref{sc:11.2}{\S{}11.2} relate different choices of sector. They will be accounted for by a separate assertion in the induction.

The immediate readings are the reductions of \sref{ch:3}{Chapter~3}, the equivalent use of a span with its surrounding compression, the assignments for two adjacent empty spans of \sref{ch:10}{Chapter~10}, and the protected thin readings. We consider the annular mark at an occupied sector \textbf{after} immediate agreement, except for its use on lower systems. Use the following terminology here. A terminal has no genuine reduction, empty turn or protected reading. A possible discrepancy means two different immediate readings with the lower invariance hypotheses in force.

Erasures and distinct chambers, and the protected and one-sector cases, have the agreements of \sref{ch:4}{Chapters 4} and \sref{ch:10}{10}. Thus to bound the remaining discrepancies and terminals suppose that all these preliminary cases have gone. At a discrepancy all changes are in one orbit of chambers. At every unaffected ordinary peak there is no global weak pair, spans included, and at every unaffected fixed peak there is no geometric disk. Apply \sref{sc:4.5}{\S{}4.5}. At an ordinary discrepancy the hypotheses of the testing argument are still valid with spans. Indeed if the only differences involved turns the same cycle of disks and visible tests can be used. The shrinking at a span off an interior bottom test uses its strip at the exterior annulus, disjoint from that test. For genuine tests of the \textbf{exterior} itself we already have the disk exclusion in \sref{sc:8.4}{\S{}8.4}. Below we need the testing lemma at inner boundaries, with the additional spans on exterior annuli only. At a fixed discrepancy the extra disk readings are already those of genuine geometric disks. Thus all punctured thins inject after drilling, without strand bridges, including the horizontal double at a fixed thin. A true product side to an exterior surface and a disk on the other side would contradict the exterior test by continuation through the product. Hence an ordinary nonproduct chamber has both signs as required.

Put all the thins straight simultaneously. Use the face argument of \sref{sc:8.4}{\S{}8.4}, now with the exterior cuts fixed. The only extra possibility, a return to a boundary edge, was handled in \sref{sc:10.4}{\S{}10.4}. For fixed thin surfaces one can work with the actual sections using injection from the horizontal double. A projected simple return has its lift on a consistent side and gives a bridge at that double. In the cells the pieces inject by cutting at proper arcs. In each thickening tetrahedron these pieces are normal disks by the no-return and shortest-interval argument of \sref{sc:8.4}{\S{}8.4}. No closed thin sphere meeting the faces survives, even punctured by strands, by the closed straight case of \sref{st:8.2}{Lemma~8.2}. A closed sphere missing the faces and $K$ has been erased. There is no disk level with an actual exterior rim since that rim is essential in $X$. When counting in the quotient we can replace a fixed thin by its two local sides, that is, the horizontal double of its small normal bundle. This gives an ordinary two-sided cutting sheet. Its two local section maps remain linked. The artificial product around it can be omitted in the system graph upstairs.

A closed whole top contained in a cell satisfies the nontrivial-image condition of \sref{sc:7.1}{\S{}7.1}. It has no rim or strand there, the chamber has no strand, and some positive-genus bottom exists since the entire manifold has boundary and there are no thin spheres. That bottom injects in the drilled manifold, and its image lies in the image of the top by the body presentation. The closed one-sided case is impossible in the sphere. All complementary regions for the cleaning arguments are irreducible. A sphere in the drilled manifold bounds a ball there, and an injective closed component of positive genus cannot lie in it. The other levels reaching exterior or tube rims cannot be in it either.

\section{An effective bound on the number of levels}\label{sc:12.2}

\assertion{\sref{st:12.1}{Lemma~12.1}.\label{st:12.1}} The number of levels needed at these terminals and discrepancies is bounded effectively in terms of the given finite data and target, independently of the number of intersections with $K$.

\pf We first bound the number of complementary regions of the simultaneous thin system and the exterior cuts that can fail to be interval bundles with the actual intervals of $K$ as fibers. The estimate concerns the marked product structure. No assertion that the puncture numbers are bounded is used.

\topic{Local bound.} In a thickening tetrahedron there are just normal disks. All regions between successive disks of a single normal type are prisms. There are at most seven stacks and at most eight other regions, by keeping the count after omitting the interiors of these prisms. The same observation applies to a face, with the three types of arcs. Flag pieces meeting regions of a face outside the strips of consecutive equal arcs. There are at most four such regions per face.

In an old ball all the sheets are disks. In an unmarked-end cell the whole boundary consists of incompressible tori. The nondisk two-sided sheets with boundary are boundary-incompressible there unless they are annuli parallel into the boundary. To see this, all their rims on one torus are essential and parallel. In a proposed boundary disk a return to a rim in the intervening annulus is parallel into that rim, giving an ordinary compression or an inessential surface arc. If both sides of that annulus are copies of the same rim, the disk cannot run from one side of the rim to the other. Its surface arc lies on a two-sided sheet with a consistent choice of normal. A span between different rims gives the surrounding compression of \sref{sc:10.1}{\S{}10.1} unless the sheet is an annulus. In the latter case cutting at the span gives the boundary parallelism. A contractible rim on an attaching torus bounds a disk sheet by the peripheral-disk argument, and likewise at an exterior torus. Use actual horizontal doubles of one-sided thin pieces for these assertions.

For the incompressible and boundary-incompressible sheets, including closed positive-genus sheets, use the normal surface proof of Haken--Kneser finiteness in a fixed compact triangulation of the cell. See~\cite[\S{}1]{ES} for the boundary hypotheses. Here is the version of the count we need. Normalize the disjoint union simultaneously, allowing the exterior pattern to move for this argument~\cite[Theorem 5.6]{Algo}. In each tetrahedron keep the prisms between successive disks of one type as above. Mark the at most eight other pieces, and the parts incident to a face region outside the parallel strips. A whole complementary component assembled from the unmarked prisms is an interval bundle. On a common strip match the interval fibers between the two horizontal sides and use the interval itself at the ends on edges. Around an edge the interval coordinates agree since they can be fixed on that edge first. The vertical boundary is on the exterior of the cell. A twisted bundle is allowed. Pull the conclusion back by the normalizing isotopy. Thus, for example, eight times the tetrahedron count plus eight times the count of face occurrences, with an extra one for an empty collection, bounds the number of exceptional local components at this stage.

Put back the boundary-parallel disks and annuli. For a disk in a ball choose its disk side on the attaching sphere consistently by avoiding one basepoint. Use its disk side on a torus. For a parallel annulus take its annular interval on the torus. At an attaching surface we have the following restrictions.

\begin{enumerate}
  \item A straight disk rim encloses a vertex in its disk side. In a disk with no vertex an outermost arc of the triangulation gives a return of the trace, or the entire curve lies in one face.
  \item The annular interval cut off by a boundary-parallel annulus also contains a vertex. Otherwise use an innermost such interval. No disk can be nested there by part 1. In its longitudinal solid torus every other sheet would have to be a longitudinal annulus, as in \sref{st:10.4}{Lemma~10.4}. Thus there are no intervening sheets. The edges in the vertex-free interval cannot return to their own ends there. An outermost such return would give a bigon and a return arc of the straight trace in a face. Some edge therefore spans the annular interval. It gives a forbidden strand bridge on a single thin or exterior sheet, with no intervening hit. This uses the ordinary horizontal double for the bridge test at a fixed thin.
  \item At a \textbf{different exterior torus} of the same cell use marks in the horizontal sectors instead of vertices. Put marks just on either side of the finitely many exterior cut rims as well. One may choose the actual points in the available gaps of the system being counted. Their number is bounded by the exterior data. An annulus parallel into that torus is an entire sheet there. An interval missing all these marks would join two occurrences of that sheet on a single suture. The parallelism lifts trivially, and would join them on a single lifted suture of the same lifted level, impossible. For a horizontal double one may view it as the two intermediate levels upstairs immediately on either side of the fixed section. The one-occurrence rule holds for each. A prescribed exterior sheet can also simply be counted with its own two rim marks.
\end{enumerate}

The indicated disk and annular parallelisms form a nested or disjoint family. For the annular assertion, if a second annulus is inside the first parallelism its own product is to the subinterval there, by the longitudinal solid torus calculation. A product also on the other side would compress the torus of the cell. A disk inside an annular interval uses its disk side there. A disk side cannot contain an essential rim. These arguments apply to simultaneous placements since the sheets separate off their indicated product sides. The only possible intervening sheets in a ball or such a solid torus are the parallel ones being counted.

The leaves of the nesting forests are bounded by the number of vertices and marks. Between successive copies of like type in a nonbranching chain one has a product. A change from annulus to disk occurs at most once on a chain. The regions at leaves, branches, changes of type and the components incident on the outside of the roots therefore have a computable bound, as do the regions containing a vertex or exterior mark. For instance with $u$ vertices and marks one has at most $u$ leaves and $u$ nodes with two or more children, at most $2u$ chains after suppressing single-child vertices, and at most one type change in each. Allowing $12(u+1)$ extra exceptional components per cell suffices. The same disk-side count in the old balls starts with just one uncut component. The bounds can always be increased for the finitely many prescribed pieces.

\topic{Assembly.} Flag also the local parts incident to any remaining vertex or nonstrip face region of the \textbf{actual} cellulation. In the unflagged portions each vertical boundary annulus of a local product on the attaching surface is cut into strips joining its horizontal ends. Indeed it contains no vertices and an edge returning to one side would give an innermost bigon as in part 2. There can be an annular twist in this description, since the preceding normalization of the cell did not constrain the boundary. This does not obstruct choosing the product fibers. A family of crossing strips specifies an interval coordinate between the two sides, with an available real lift of the total turn. Adjust the fibration near that annulus, allowing a twist of a collar of its rim on one horizontal end. In coordinates translate in the circle direction along the fibers, from zero at one end to the prescribed integral number of turns at the other, tapering across a collar of the base rim. This works on the collar of a base rim in a twisted bundle too. Isotopies on the annulus then match the actual strips. There are no prescribed identifications of the horizontal ends for this product test.

Choose the interval coordinates on $K$ first, then extend across each face strip and the vertical boundary annuli as just described. Gluing these products gives an interval bundle, with the strand intervals fibers. This follows by gluing their base patches across the corresponding boundary arcs. At the strand intervals the disk-link neighborhoods glue in cyclic order with the same interval coordinate. All actual exterior horizontal components can be flagged independently by flagging their incident chambers. Thus outside a computable number of components we have marked interval bundles. Take the sum of the local exception bounds and the bounds on newly flagged face and vertex incidences, enlarging to include exterior incidences, as $B$. A possible full complementary component with a nonproduct local part is counted by at least one of the flags. This bound downstairs also applies with twice as many flags upstairs. Artificial interval bundles about fixed thins serve just to identify the two sections of their neighborhood.

\topic{Counting chambers.} Work upstairs for the reflected case and in the original order otherwise. Let $p$ be the target orientable genus there and $m_0$ the number of exterior horizontal components. For the connected graph of chambers use
\[
  \beta_1\le p,\qquad
  d_v=2g(H_v)-\sum_{e\text{ at }v} g(S_e)\ge0,\qquad
  \sum_v d_v\le 2p
\]
by \sref{sc:3.3}{\S{}3.3}. Flag vertices with exterior ends, positive $d_v$, any of the preceding exceptions, or the one possible working orbit of a discrepancy. At most $N=m_0+2p+2B+2$ are needed. Every leaf must be flagged. A leaf without exterior ends would have no rims and its positive-genus incident edge would force $d_v>0$. The same argument with the sum on one side excludes an unflagged source or sink of degree two. There are no sphere edges. By the degree sum and the bound on cycle rank there are at most $2p+N$ vertices of degree at least three. Flag these too.

The remaining chains of unflagged vertices have one incoming and one outgoing thin at each vertex. They are directed, and directed circles are excluded. An ordinary paired chamber projects homeomorphically to its quotient chamber. An interval bundle there with two horizontal ends is a product, since a twisted interval bundle would have just one connected horizontal boundary. A zero-charge top between its two ends has the same genus as the base. With a proper base use the prism argument of \sref{st:10.3}{Lemma~10.3}. With a positive-genus closed base use its closing observation. In the absence of strands the equal-genus body count already gives products. The vertical sides have one rim of this top on each applicable annulus. Thus a strong ordinary top there is impossible after the product erasures. The only other possibility on a chain is a fixed vertex. By the strict antisymmetric height order there can be at most one fixed vertex or invariant edge on each directed chain. We have used neither a classification of arbitrary splittings of a twisted product nor a bound on the number of fixed levels before making this chain count.

Suppress the remaining degree-two vertices. There are at most $2N+2p$ flagged vertices and thus at most $2N+3p$ edges in the suppressed graph, allowing a single isolated vertex separately. Each edge can require at most one additional vertex by the preceding argument. Taking $4N+5p+2$ vertices and $4N+6p+2$ edges is sufficient. Artificial central products for fixed thins can be counted once more per edge if drawn. The genus of any component is bounded by $p$ upstairs, and its rim count by the total number of lifted sutures. This proves the lemma.\qend

Choose these bounds also for surplus representatives. Now fix $W$ by \sref{ch:11}{Chapter~11}. With no rims or with exterior cuts on $T$ take it large enough to include all the straight pictures at issue, by \sref{sc:11.1}{\S{}11.1}.

\section{The finite construction}\label{sc:12.3}

We describe all the names and identifications of a finite undirected graph. It is permissible to repeat a representation several times. All tests and all positive searches in the construction are specified independently of the component partition being computed.

\topic{Bounded positions.} Keep $w\le W$. With the bounds of \sref{sc:12.2}{\S{}12.2} there are finitely many possible ordered edge crossings, rim positions up to the collar convention, straight face arcs and sheet topologies. In fact the number of cuts at proper arcs is bounded by the edge and rim counts times the finite face valences. Cutting at an arc increases Euler characteristic by one and produces at most one extra component. A whole closed component missing the faces is kept with its cell. The same elementary bounds with a finite increment apply after one or two band cuts or a single tube removal. Use the actual cell metrics only to specify topological charts. There is no search for a bound on the coordinates of arbitrary compressing curves.

In each old cell list the injective pieces of the thins with the fixed cuts by \sref{st:6.2}{Lemma~6.2}. A one-sided thin is marked using \sref{sc:6.7}{\S{}6.7}. For a piece in a ball use its disk system. Include the normal cutting disks of the thickening. Match the traces and test the punctured thin injections in the drilled manifold. One can test the ordinary disks on cutting open, using the horizontal double at a fixed thin. There are no closed sphere exceptions among the retained thins. A strand bridge would give a surrounding compression, so it too is excluded. In a cut tetrahedron keep the actual available intervals. A normal cutting disk separates and meets each edge at most once, so an edge interval with ends on the same cut region cannot exit and reenter that region. These observations allow the local calculations with the actual cut cells throughout.

With these thins in place, use the following marks for each ordinary nonproduct thick. As before $D_0$ denotes the local ordinary compression collection, excluding every interval disk. Require actual local disks of both signs in the full collection.

\begin{enumerate}
  \item If $D_0$ is empty use the incompressible model of \sref{ch:7}{Chapter~7}. The availability of both signs of interval disks can be tested. Cutting at any one leaves the ordinary collection empty. Match the systems restored from the one-band lists to this incompressible model, separately for the two signs. There is no requirement that the witnesses be disjoint.
  \item With both ordinary signs use the one-active-sheet models of \sref{sc:7.3}{\S{}\S{}7.3}--\sref{sc:7.4}{7.4} with the prescribed maximal bodies and incompressible fronts. The other sheets are incompressible. Require the two ordinary sign tests. The two-active-sheet case is needed in comparisons only, since it already has actual opposite edges.
  \item With exactly one ordinary sign specify an interval disk of the other sign which cuts to an empty ordinary collection. Mark the disk, using the one-band restoration and the indicated ordinary tests. This is a mark on that occurrence. Comparison of marked occurrences can use the \textbf{cut} sheets with the band before restoration.
\end{enumerate}

At a fixed thick use the ordinary geometric models of \sref{sc:7.3}{\S{}7.3} with their maximal bodies, including the calculation on the horizontal cover at a nonorientable sheet. Require the stated front and splitting conditions. We do not test absence of all geometric disks. In particular the list can include a surface with further reductions. An elementary product on both sides of an ordinary thick continuing to the exterior has the product mark. A whole such system can equivalently be checked by the drilled product test and represented by the copy close to its specified bottom. With a whole cyclic pattern on $T$ a chamber constituting the entire manifold as such an annular product would compress $T$ and does not occur.

Combine the marks into \textbf{tuples}, one in each chamber. Include all order, lift, permutation and determinant choices as applicable. Test the actual topologies, disjointness, bodies by \sref{st:3.1}{Lemma~3.1}, chamber incidences, compatible order, exterior, genus and markings, and absence of erasures. A protected thin or the one-sector marked product of \sref{sc:10.4}{\S{}10.4} can be detected by cutting there. For the former test the indicated solid torus with longitudinal slope and its prescribed side, ignoring the strands. For the latter use the marked product test. Omit these positions from the ordinary tuple list, using their earlier rules. The tuples with these checks are vertices.

For simultaneous matching include the thins and exterior assignments in the marked cut comparison of \sref{sc:6.7}{\S{}6.7}. In the various cells record the negative fronts of active pieces with their intervening splitting regions, the inactive sheets and the thins. For a band mark use its cut sheets with the indicated strips and restore after matching. A map respecting an original sheet can respect its maximal body by \sref{st:1.2}{Lemma~1.2}. A map on a smaller splitting region is imposed by the calculation of \sref{sc:6.7}{\S{}6.7} with the smaller solver there. Independent maps fixing the chamber boundaries used when choosing lists extend by the identity. To test action on the thins themselves use the whole simultaneous comparison, with a common map on the two copies wherever required. All face and exterior data of these cell maps are relative to their specified boundaries. Join matching tuples.

We spell out the finite marking checks. A body in the order cover occurs in two exchanged copies. At a two-sided level specify which incident copy corresponds to the chosen side. At an invariant section the matching is by its orientation cover, and the ambient orientation determines the normal lift of a local surface map. Propagate these choices across all gluings. This is a finite check on incidences, signs of oriented pieces and the permitted global lift. One can construct the cover by gluing the two copies of each body in exactly this manner. Thus no unspecified subgroup test is required on its interior. For the orientation line of the zero section use the determinant of the gluing exact sequences, including seams, rim and puncture caps and the marked bands. The actions on the circles and the corresponding permutations are specified. Two realizations with the same local determinant signs and same boundary permutations have the same total sign by applying the determinant identity to their quotient. Where an orientation comparison on a one-sided piece is required, impose it as in \sref{sc:1.4}{\S{}\S{}1.4} and \sref{sc:6.7}{6.7}. One can use a PL witness for each successful combination to evaluate the actual resulting sign. Through the other blocks use \sref{sc:4.3}{\S{}4.3}. When further stabilization is used include both signs as there. Explicitly connect the two markings of any otherwise identical such vertex for a one-sided problem. The interchange of the stabilizing ball in \sref{sc:4.3}{\S{}4.3} verifies this edge in $G_0$. In a lower system of smaller genus, even when it is not on the list, one can use either marking throughout the search after this point. The remaining moves cannot increase its genus and the other path with the opposite orientation uses the same moves. Thus the edge at the eventual vertex identifies these two readings. The shorter list, when reached, has the same convention.

\topic{Shorter names.} Include the symbols $P$ from \sref{sc:10.2}{\S{}10.2}, with the shifts and simultaneous insertion relations there. Include exactly the labels furnishing the prescribed expanded data. These are actual ordinary outputs at the target, one-sided when required, obtained by insertion from shorter lists for $G_0$. The input group and the fixed ambient cuts used for these shorter calls are unchanged. Other placements of the occupied sector use the common symbols under the stated collar identifications.

\topic{Comparisons in the bounded range.} In each instruction keep the full context, choosing a tuple of the indicated marks at all \textbf{other} thick levels. Require the same geometric tests for the actual system as above. The working thick may be a comparison model instead of a vertex mark. Its candidate is obtained by the lists of \sref{ch:7}{Chapter~7} with the same bounds on the original data. A relation to the value at a genuine change means an edge to \textbf{one} vertex obtained by a successful descent from the resulting system as in \sref{sc:12.4}{\S{}12.4}. Use the actual symbol in the case of an adjacent turn.

\begin{itemize}
  \item Impose all the ordinary compression relations of \sref{st:7.1}{Proposition~7.1}. At a single ordinary active sheet use the name of the marked tuple and all successful strict expansions of \sref{sc:7.4}{\S{}\S{}7.4}--\sref{sc:7.5}{7.5}. At the two-sheet models use one opposite pair of each cross-sheet type. Test both disks on each required side and the front conditions. For an ordinary jump at a specified model with both ordinary signs, search simultaneously for an actual opposite pair and a marked one-sheet match. One of these searches succeeds by the proposition.
  \item Apply \sref{sc:7.6}{\S{}7.6}. With both ordinary signs, in a one-band restoration of a two-sign ordinary no-pair model equate the ordinary jump to the reading against a chosen opposite ordinary disk in the cut picture. Require the indicated available signs, without requiring a negative test for all opposite pairs. In a two-band restoration of an empty ordinary system equate an actual opposite pair of marks to the ordinary jump. With just one ordinary sign evaluate an opposite strip by a remaining ordinary disk if available and by its marked tuple otherwise. Equate two such evaluations in the two-band restorations with empty remaining ordinary collection. Equate also the actual opposite strip pair readings there with the prescribed evaluation on the opposite-to-ordinary strip. With no ordinary disks use the uncut tuple, equating actual opposite interval pairs to it from the two-band list. These are the relations of the three ordinary cases there, including coincident or consecutive interval orders. Only real pairs are read.
  \item At a fixed peak use its model name for the ordinary geometric list. On every two-sided piece join this name to one disk reading on each side having a disk. For the one-sided sheets use all successful strict expansions. At a one-band restoration from the fixed models for the cut picture equate the actual geometric interval disk reading to the uncut ordinary reading. To evaluate the latter use the parallel searches for a geometric disk and a model match of \sref{sc:7.5}{\S{}7.5}. Use the surrounding disk for a span.
  \item For the remaining slide of \sref{sc:9.4}{\S{}9.4} take the ordinary incompressible lists for the drawing with the tube removed. Use the face strips of that section and restore on each side. Verify the actual slide, disks and marked positions. Equate the two jumps, evaluated by the preceding rules. The existence of disks of both signs for this evaluation is witnessed by the slide itself. It suffices that the removed-tube case with \textbf{no} surviving local disk be covered. An extra valid slide on an ordinarily incompressible drawing having interval disks is harmless.
  \item Relate the explicit occupied model at the end of \sref{sc:11.7}{\S{}11.7} to the symbol of its ordinary deletion. This is a finite construction, choosing the sector, its neighboring interval and the two product copies. Use the actual thin placements or the indicated exterior copies. Test the product structure, ordered strands and marked pair. The co-core and opposite strip give both local signs. Use the computed jump at that model.
  \item For each bounded tuple at a whole cyclic pattern insert in each of the two directions of \sref{sc:11.2}{\S{}11.2}. Join the tuple to one descendant of each result. This is a finite operation even if an inserted system is above $W$.
\end{itemize}

The names for a working occurrence in these instructions can be represented by the applicable tuple or the actual reading when available, as specified by the searches. All comparisons are on the restored \textbf{whole} system. For instance a mark with empty ordinary link is matched by the cut list with the band in that chamber. Such a match avoids the unmarked comparison of two arbitrary weakly reducible tops. Marked representations can be repeated and identified on the simultaneous data. The cone, link and expansion proof of \sref{ch:7}{Chapter~7} makes all required choices agree under the lower invariance hypothesis.

One last set of relations is convenient. For \textbf{each name}, including each shorter symbol, take its actual underlying splitting at the target. Choose a system adapted to $K$ for this splitting from scratch by \sref{st:3.2}{Proposition~3.2}, with the prescribed marking. To see that this can be done effectively, first take a single splitting and choose the ordinary critical points below and above it according to its two body presentations. Use the reflected choice upstairs in the one-sided case. Take the function generic on the family of strands, preserving the strict separation of the ordinary critical points. The marked extrema give the extra stages of \sref{sc:3.3}{\S{}3.3}. Forgetting the strands leaves the original splitting up to isotopy and the specified transport of the marking. Thus one can enumerate systems, with their product and body certificates, in parallel with witnesses for an ordinary isotopy from their amalgamation to this particular splitting. The existence just proved guarantees success. In particular this search makes no use of a recognition procedure at the current weight.

Join the name to one descendant of the new system. This finite step ensures that a name used only in auxiliary comparisons, or a shorter symbol never reached by a terminal, does not give an extra output class.

\section{The descendant search and soundness}\label{sc:12.4}

The preceding instructions use just one descendant per call. The following is the search, defined before any decisions about graph connectivity. Use finite paths with the allowed transports, and any of these steps.

\begin{enumerate}
  \item Make a genuine decrease. Keep the output convention on stabilizations and signs.
  \item Stop at a matching bounded tuple or elementary product, or at a shorter symbol supplied by an actual adjacent turn, annular mark or protected thin. The latter marks use the stated geometric descriptions and the completed shorter solvers. A mark read after forgetting the strands is used only with the required actual co-core and strip or parallelism.
  \item At $w>W$ one can use a clear coherent representative and its inverse insertion in \sref{sc:11.4}{\S{}11.4}, then continue from that strictly smaller system. Require the level count and numerical reserves of \sref{sc:11.7}{\S{}11.7}, locally injective straight thins with the specified global thin conditions, absence of erasures, absence of the protected and one-sector product cases of \sref{sc:10.4}{\S{}10.4}, and a clear initial collar through the stated depth. Require actual local disks of both signs for ordinary nonproduct thicks. At fixed peaks require the same clear collar, with no negative disk test. One can include the inverse and forward collar identifications and check the resulting bodies directly.
\end{enumerate}

A statement of presence of a particular disk, marked position, map, isotopy or path of moves has the positive witness interpretation of \sref{ch:0}{Chapter~0}. A straight position with a given ordered family of actual disk patches in a finite collar can be witnessed by the disk systems and their product charts. The other tests in these instructions are the specified disk and product tests, marked list comparisons and completed smaller algorithms. Search in parallel over all finite certificates with these decrease conditions. No decision about nonexistence of a path is needed.

\topic{Existence.} Use induction on the thick multiset. With a genuine decrease use its result. A shorter reading when available is enough. Otherwise we are at an actual terminal. The straight thin and count arguments apply. For each ordinary nonproduct chamber use the one-parameter existence part of \sref{st:9.1}{Lemma~9.1}, which uses no graph assignments. The two signs exist and there is no global pair. For a fixed thick use the empty case of the same lemma. Choose all these positions in the cutting chambers. They are simultaneous since the thins are fixed. In the bounded range the marks of \sref{sc:12.3}{\S{}12.3} cover them. At large weight the mixed case gives the annular mark of \sref{sc:11.6}{\S{}11.6}. The coherent case has the deep placements of \sref{sc:11.5}{\S{}11.5}, and gives the strict step in part 3. This proves existence without assuming any uniqueness. It applies also to every actual system submitted to this search by a comparison model or a strict expansion, even if that system itself has none of the bounds on a terminal.

\topic{Soundness.} Each possible stopping rule gives a vertex with the ordinary output of the starting system modulo $G_0$. For genuine moves use \sref{ch:3}{Chapters 3}--\sref{ch:4}{4}, for collar changes \sref{sc:8.5}{\S{}\S{}8.5} and \sref{sc:11.2}{11.2}--11.4, and for the shorter interpretations \sref{ch:10}{Chapter~10}. The separate choices of real lower readings in the graph construction therefore preserve ordinary outputs. Even additional links from expansion models use the actual smaller classification and a matching relative output in the local region, extending over the rest by \sref{sc:7.4}{\S{}7.4}. Band restorations, slides and model matches were checked on actual configurations. The final relations from newly adapted systems use the ordinary output itself. Thus no edge can join different output classes, whatever successful choices are made. This completes the justification that the graph can be formed by terminating procedures.

\section{Uniqueness}\label{sc:12.5}

Use the free abelian group on the components of the graph just made. Regard a name as the basis element of its component. In particular the only way two such generators become equal is by graph connectivity. A difference of increments in \sref{ch:9}{Chapter~9} can equivalently be tested one coordinate at a time.

At each multiset of thick complexities, prove the following in order.

\begin{enumerate}
  \item All certificates of \sref{sc:12.4}{\S{}12.4} for a system $U$ at this multiset give the same generator $c(U)$, invariant under the system transports. This includes every eligible realization in a stopping or shortening rule.
  \item For every insertion whose \textbf{result} has this multiset, $c(I_{AB}U)=c(U)$.
\end{enumerate}

In part 1 both statements are already available at every strictly smaller multiset. This is simultaneous induction over all actual presentations, irrespective of $w$ and of whether they are listed in the finite graph.

\topic{Immediate agreement.} At an immediate genuine move read the already determined smaller value. Read turns at neighboring empty sectors and protected thin annuli as in \sref{ch:10}{Chapter~10}. Suppose two readings differ. The erasure and separate-chamber rules, \sref{sc:10.4}{\S{}\S{}10.4}--\sref{sc:10.5}{10.5} and the one-sector product calculation reduce to a single working peak. The other levels have the genuine terminal positions of \sref{sc:12.1}{\S{}12.1}. The thin and count results apply. Put the thins straight and take one straight mark for each of the other chambers, using only the existence part of \sref{st:9.1}{Lemma~9.1}. Transport to this position is legitimate since actual lower readings transport by the smaller assertion and shorter labels by their ordinary construction. In particular one is testing the same two different readings.

At $w\le W$ the comparison relations of \sref{sc:12.3}{\S{}12.3} give exactly the hypotheses of \sref{sc:9.2}{\S{}9.2} at all straight positions of the working top. In detail, apply \sref{st:7.1}{Proposition~7.1} first to the ordinary compressions and then with the allowed intervals. Each actual relation which that proof requires at a marked model is imposed on true smaller readings by the lower induction, since one successful descendant in making the relation sufficed. A two-sign position with no local edge has its jump from the covered vertex alternatives. If there is a local edge the jump is its reading and agrees with any applicable name. For a fixed peak use the analogous geometric statement. All jumps and readings transport through the single changes by matching the marked pictures and, where needed, by the two-band comparison of distinct marks. The extra slide relation is included explicitly. At $w>W$ use \sref{sc:11.7}{\S{}11.7} in place of the bounded comparison, with both lower assertions available. In particular the mixed case used the annular mark on smaller systems without assuming immediate agreement at this peak.

Now \sref{st:9.1}{Lemma~9.1} equates the two different readings, a contradiction. This proves immediate agreement. Its common value, if present, transports because each such choice transports. Include the occupied mark now by \sref{st:10.6}{Lemma~10.6}. At a fixed top use \sref{st:10.7}{Lemma~10.7}. Separate marks and the protected cases have their own simultaneous comparison. Thus every available shorter reading at a system with an immediate choice already has the required value.

\topic{Extra realizations with immediate choices.} A system with a genuine erasure uses the preceding agreement, since no tuple or large certificate requiring absence of erasures can be present. The protected and one-sector product cases have been excluded from the tuple calculations as in \sref{sc:12.3}{\S{}12.3}. The large clear certificate likewise excludes them. We explain the continuation use below.

Consider a bounded tuple admitting an immediate reading at an ordinary peak. Fix the other chamber marks exactly as in this tuple. At the working chamber the tuple has a local disk of each sign, even if the two are not disjoint. There is an actual global pair, possibly an adjacent turn, with the common immediate reading $v$. The fan in \sref{sc:9.5}{\S{}9.5} identifies the tuple jump with $v$. In applying the fan one can either use the same bounded comparisons as before or immediately give every local edge its now known increment $v$. With no edge the assigned jumps and the slide relation are still required. At a fixed chamber with a genuine disk the path to that shrunken disk equates the model name with $v$. This proof allows the other chambers of the tuple themselves to have further moves. It proves the agreement of every bounded stopping rule on the system.

For a large clear coherent certificate use the third conclusion of \sref{sc:11.7}{\S{}11.7} at a chamber with the actual pair or geometric disk. The other levels can be kept in the given clear positions. The jump at the indicated representative is the value after its specified shortening, giving the same agreement. Thus even a surplus large placement cannot give a second answer by stopping its descent early at the inverse insertion.

\topic{Terminal agreement.} It remains to compare the realizations when there is no immediate choice. For equivalent systems first match the thins by cell maps using \sref{sc:9.7}{\S{}9.7}. The remaining changes of thicks may be made by transverse isotopies in their respective chambers. The relevant counts and ordered list data agree throughout. At a fixed top with no geometric disk the cleaned positions agree by the single-change part of \sref{st:9.1}{Lemma~9.1}. At an ordinary nonproduct top with both signs and no global pair use the two witness paths and circuit calculation of \sref{sc:9.6}{\S{}9.6}. In the bounded range the jump is the generator of the tuple, with other marks retained while this top is changed. In the large case use the common prescription of \sref{sc:11.7}{\S{}11.7}. If a terminal position uses an early tube, use its indicated unmarked deep placement for this prescription. This is legitimate for all the unaffected terminal chambers at once by \sref{sc:11.5}{\S{}11.5}. The product case uses the copy close to the specified end.

These comparisons also identify changes of a mark at a single straight drawing. Change one chamber at a time. The preliminary cell transports of all the thins and chambers preserve the bounded names by the simultaneous matching. In the coherent range they preserve the shortened value by the initial disk and residual cell-map argument of \sref{sc:11.5}{\S{}11.5}. In the mixed range they preserve the ordinary mark. A prescribed terminal occupied mark has the explicit straight representative of \sref{sc:11.7}{\S{}11.7}. At bounded weight it has the relation in \sref{sc:12.3}{\S{}12.3} and at large weight it has exactly the first-cap deletion. Consequently the comparisons include every such shorter reading. This proves part 1 of the induction.

\topic{Insertion into this multiset.} Write $V=I_{AB}U$ at the multiset now under consideration. If $U$ has a genuine reduction, carry it across the insertion by \sref{st:11.2}{Lemma~11.2}. Both reduced systems are below this multiset and the inserted reduction has that smaller multiset at its result. By part 1 at $V$ and both smaller statements we obtain $c(V)=c(U)$. For a turn on empty sectors use the turn or the new occupied mark on $V$ from \sref{sc:11.2}{\S{}11.2}. For a protected annulus its ordinary symbol persists. The one-sector product case already has a genuine decrease or erasure. With no genuine decrease and an occupied mark on $U$ use the reverse mark or the actual empty turn of \sref{sc:11.2}{\S{}11.2}. All use part 1 at $V$, already proved.

For a remaining bounded terminal take its representative tuple. The insertion relation of \sref{sc:12.3}{\S{}12.3} and part 1 at $V$ give equality. For a large remaining terminal a mixed position would give an occupied mark. Take instead its coherent clear position. If the insertion is opposite the continuation, write $U=I_{BA}U_0$ by the inverse shear with $U_0$ the shorter system. Here $U_0$ is allowed to have reductions. We have $c(U_0)=c(U)$ by the smaller assertions. The pair of opposite insertions reduces back to $U_0$ by \sref{st:11.2}{Lemma~11.2}, giving the required equality. If the insertion continues the coherent collar, \sref{sc:11.4}{\S{}11.4} gives a clear representative of $V$ with its inverse returning to $U$. The weight $w$ has increased. Use the spare depth of \sref{sc:11.7}{\S{}11.7} for all required witnesses. If the continued representative satisfies the certificate conditions, part 1 gives the conclusion directly.

There is a qualification to this last argument. We have not assumed that global punctured injectivity of the thins is preserved by insertion. Here are details for the continued representative even without this assumption.

\begin{itemize}
  \item The continued thins are still straight with the old pieces away from the change and standard initial disk layers. In particular the local thin injection and disk conditions, the layer and level bounds, and the indicated local witnesses hold. The same marked systems can be put in place by retaining the witnesses away from the new initial stacks. No unpunctured sphere or inner product erasure is created. At a nonproduct side an old disk persists off the change. A product to an exterior alone is still incident to the exterior. Products on two sides continuing to inner levels would have given a prior contraction. The ordinary parallelism condition for protected thins is unchanged. A new marked product over one sector, if present, has a genuine reduction inside it or an erasure by \sref{st:10.3}{Lemma~10.3}. It therefore causes no exception to the following actual-reduction comparison.
  \item If $V$ has no actual reduction or turn, its own terminal result supplies global thin injection. The clear certificate applies. If it has an actual choice, it can be taken at an affected peak. The unchanged chambers have none, unless an exterior strip has changed availability at their boundary, in which case the top also meets $T$. In particular the working thick has rims. Its cleanings and the fan or fixed path take place with the actual thins fixed.
  \item In this last comparison the proof of the third assertion in \sref{sc:11.7}{\S{}11.7} only used the locally standard thin patches, actual lower readings, and the given witnesses on the other levels. No recognition of a globally injective isotopy class of thins is needed. The ball conditions for cleaning still hold. A sphere off the strands cannot contain a whole proper level and closed thin components disjoint from the strands have their old nontrivial images. The working thick reaches the exterior. Inside the cells the same argument applies to whole closed components, which have not been changed at the torus. Thus the fixed-chamber argument of \sref{sc:9.5}{\S{}9.5} and the large coherent comparison equate the actual reading to that of the indicated inverse, even if we did not use it as a search certificate. This is $c(U)$.
\end{itemize}

This proves part 2 and finishes the induction.

\section{Output classes and recognition}\label{sc:12.6}

\assertion{\sref{st:12.2}{Proposition~12.2}.\label{st:12.2}} Subject to the smaller relative calculations, the finite graph of \sref{sc:12.3}{\S{}\S{}12.3}--\sref{sc:12.4}{12.4} gives the classes of the stated splittings for $G_0$ at this hyperbolic root. It gives recognition and, by the finite coset action, the relative classification for $G$.

\pf Any ordinary or one-sided splitting at the target admits an adapted system. Use a height function for its bodies, odd on the orientation cover when necessary, and put the marked arcs in generic position as in \sref{st:3.2}{Proposition~3.2}. Take any of the successful descents to compute its component. By \sref{sc:12.5}{\S{}12.5} this answer is constant on every genuine move and its reverse and on the allowed system transports. \sref{st:3.2}{Proposition~3.2} therefore makes it independent of ordinary isotopy and the choice of adaptation, respecting the order and determinant. The cell maps and the torus translations generate $G_0$ on the underlying manifold by \sref{st:8.3}{Lemma~8.3}. For the translation across a cyclic pattern use the complete circuit of insertions and part 2 of \sref{sc:12.5}{\S{}12.5}. A translation parallel to the rims preserves the collars. When there are no rims on a whole $T$ one may support the translations off the underlying splitting. This proves invariance on the required kernel classes.

Conversely every graph edge preserves the actual target output modulo this group, by soundness in \sref{sc:12.4}{\S{}12.4}. Taking an actual output of a vertex of a component is thus a well-defined inverse on the image. It is an inverse on every component by the last relation of \sref{sc:12.3}{\S{}12.3}. This is condition 4 of \sref{st:0.10}{Lemma~0.10}. The existence and soundness arguments of \sref{sc:12.4}{\S{}12.4} supplied conditions 1 and 2, and the induction of \sref{sc:12.5}{\S{}12.5} together with the transport argument supplies condition 3. Hence the shorter symbols introduce no extra classes, and the weight cutoff loses none.

This computes representatives and recognizes a supplied splitting. A match can also be realized by PL search using the positive certificate for the kernel in \sref{sc:8.5}{\S{}8.5}. For the full relative classification apply the finite successful coset maps there to the representatives and recognize their images by the just-completed calculation. Take the orbits. Normality of $G_0$ ensures this is an action on the computed classes. The shorter calculation kept the same kernel before taking this final quotient. This proves the proposition.\qend

A distinguished torus lying instead at a Seifert component requires a different comparison. There we will use no auxiliary strands. Since the essential disks in a complementary piece need not be visible in any fixed test, it will again be necessary to keep their actual readings.

\chapter{Moving annular tests}\label{ch:13}

We turn to the remaining possibilities for the ambient manifold of \sref{sc:6.2}{\S{}6.2}. There will be \textbf{no} auxiliary strands. Instead of moving a thick level transversely to a graph, test it against an annulus or disk and integrate increments on paths of positions. The tests can have infinitely many images under the maps permitted in a comparison. In this chapter we reduce their action to finitely many changes between disjoint tests. In the following chapters these particular changes must be shown to give consistent answers.

\section{Position of the stationary surfaces}\label{sc:13.1}

Let $X$ have incompressible torus boundary and a distinguished end $T$ whose Seifert JSJ block $V$ has at least two sites in the sense of \sref{sc:6.2}{\S{}6.2}. The base is a disk with one site for every other boundary and one for every exceptional fiber. A site at another boundary can carry an attached subtree. Write $f$ for the regular fiber. We also need $X=T^2\times I$ and a solid torus, treated in \sref{sc:13.6}{\S{}13.6}. A ball is elementary.

Let $P$ consist of the prescribed exterior cuts $F$ together with all the incompressible thins in a comparison, using the bounding horizontal double of the small normal bundle of each one-sided thin. Mark those bundles and the sections in them. There is no moving thick inside such a bundle. Use the relative list of \sref{ch:6}{Chapter~6}, fixing a representative of the entire thin arrangement and retaining incidences and lifted orders. A relative map of the original region extends over $X$ by the identity, in particular fixing $F$ pointwise. We need to account for its possible action after matching to the representative. It suffices to consider self-maps of the arrangement $P$ with all admissible permutations and side choices. A comparison of two different placements can first choose one match, reducing the other possible matches to these self-maps.

Put aside annuli and tori parallel into the exterior. An annular parallelism cuts off a longitudinal solid torus. The boundary intervals of these products are nested or disjoint, by the same argument as in \sref{sc:12.2}{\S{}12.2}. Replacing the strip on the exterior torus by the inner annulus amounts to taking off a boundary collar. In the removed products the other cuts are longitudinal annuli. A stack of parallel tori at an end gives torus products. Peel these regions off in order, retaining their marked pieces separately. For a torus the side toward the designated end is unambiguous outside a torus product. In a product distinguish the two actual ends. The remaining ambient manifold is still of the indicated type with its replacement boundary. In the description of tests on that part we use $X,T$ also for this retained copy. The chambers in the separated pieces have the solid torus and torus product calculations below.

A map preserving $P$ can be taken to induce the identity on the replacement of $T$. For the outermost annular replacement it is already fixed on the old exterior strip. On the new annulus an extra twist rel its circles would change the meridian of the removed solid torus. Indeed a spanning arc of the old strip joined to one on the new annulus can be taken as a meridian and the annular core is longitudinal. Thus the relative twist vanishes. On a torus replacement the identity matrix follows through the intervening product. Each adjustment to the identity is by isotopy on the indicated annulus rel ends, or on the torus, extended to both sides. Repeat for the inner replacements. When the horizontal piece is already prescribed pointwise nothing needs changing on it. Preserve the order and positions of rims on actual exterior portions throughout. Loops in a boundary adjustment can implement real collar maps. We use the resulting map of the manifold, without declaring those loops trivial rel its boundary.

One can retain the same convention at the other ends. For the remaining $P$ use minimal intersection at the JSJ tori. A component of $P$ parallel to a JSJ torus can itself serve as that wall, choosing the representative on the side closest to $T$ in its stack. Use the other parallel copies with their products. The order is intrinsic by separation toward the distinguished end. For the rest, the incompressible intersection argument and \sref{sc:6.5}{\S{}6.5} put $P\cap V$ either in vertical position or in horizontal position. The empty system is counted as vertical. In particular a horizontal system is a finite multisection, and a vertical one projects to a finite disjoint system of arcs and circles. The relative labels on the old cuts can be carried along when making these initial positions. An isotopy on a cut during a comparison, rel its prescribed exterior, can be undone in a very small collar of that cut, disjoint from the actual thick levels. Thus a calculation performed up to such an isotopy of a horizontal boundary map gives the required calculation in its chamber. All motions of exterior rim positions here are in their ordered product collars.

\section{Retaining JSJ walls while preserving the cuts}\label{sc:13.2}

\assertion{\sref{st:13.1}{Lemma~13.1}.\label{st:13.1}} For comparisons with a minimal $P$ as above, a self-map preserving $P$ can be adjusted by isotopy preserving $P$ as a system, rel exterior, to preserve the JSJ walls with their required matches. Restrictions to old pointwise-fixed cuts during this isotopy undergo only isotopies rel exterior.

\pf Align the walls already represented by components of $P$ using their ordered stacks. The other wall tori, after removing redundant products, are canonical in the remaining regions. None is parallel to a component of $P$. Ignoring $P$, apply JSJ uniqueness to isotope their images back as a disjoint system. We show that the two resulting minimal positions are related by isotopy preserving $P$ setwise. We only need to match the images of the tori. No parametrization of a wall has been fixed.

Hold $P$ still and take a generic isotopy of the moving tori. At a regular position a circle trivial on either system is trivial on both by injection. Clear these circles on the moving tori by replacing the disk at an innermost disk of $P$ by a parallel cap. The replacement uses an interior ball by irreducibility, and the other moving tori cannot lie in that ball by injection. Disjoint replacements commute, and with nested disks on the moving torus the outer replacement absorbs the inner one. As in \sref{sc:9.3}{\S{}9.3} one can equivalently discard the outermost disks on the moving system and cap at their actual circles on the side of the retained sheet. The disjoint disk fillings in the manifold cut on $P$ are unique. Thus the cleaned position is well defined up to isotopy respecting $P$.

A center changes nothing after this cleaning. A saddle is a band surgery both on a moving torus and on a stationary sheet, with the two resolutions read in opposite order as appropriate. Each surface has a consistent normal across the patch. On the torus the surgery joins or splits, since it is the oriented boundary surgery obtained by crossing a cooriented sheet. Two essential circles of intersection on the torus are parallel. A join of them has trivial result, since its class would otherwise be twice a primitive class. A join with a trivial circle leaves the class of the other circle. A join of two trivial circles is trivial. Thus after removing disk changes the only essential change inserts or deletes \textbf{two} essential circles. For a saddle only affecting trivial disks use the pair-of-pants disk check of \sref{sc:9.3}{\S{}9.3}. With one persisting essential circle the trivial circle slides a strip of that circle over a disk. One uses the same disk-and-strip argument with a short unchanged subarc on the essential circle. The disk fillings compare in the irreducible cut manifold, and the stationary trace has only undergone an isotopy on $P$.

At the two-circle change there is an annulus on each system between the two circles. To see the actual product, look from the side with the trivial circle. Cap the trivial boundary of the saddle pants on each surface. The capping disk is on the side away from the strip, since a strip in the disk could only create trivial circles. In the cleaned picture the moving disk can be drawn as a parallel copy of its cap on $P$ before putting in the band in the small saddle neighborhood. The cap with that band is therefore a parallel annulus. Other trivial circles in the drawing are pruned first. An unchanged larger trivial disk cannot enclose this entire change, since the new circles would then be trivial. The annuli have no other essential intersections in their interiors. Between them is an empty product, a solid torus with the two annular strips on its boundary and longitudinal circle direction. The change is precisely a push across this product. We call removal of the two circles a deletion.

We verify uniqueness of the result of making all possible empty deletions, up to isotopy through maps preserving the stationary system.

\begin{itemize}
  \item For disjoint pairs the empty products are disjoint. The annular strips on each system have no further intersection in their interiors and are whole components between their two boundary curves. Interiors of empty products are complementary components. Hence these changes commute.
  \item With one common circle the two strips on the moving system are consecutive and pass to opposite sides of $P$ at that circle. The stationary strips also extend in opposite directions. Choose the circle coordinate on the common circle and continue it out over each longitudinal product, with no parametrization required at the other circles. In the transverse rectangles the two moves straighten the very same three-crossing arc to a one-crossing arc with its ends fixed. The results are isotopic preserving the stationary strip as a set. For example move the remaining crossing along the strip and isotope the two subarcs on its two sides. The circle products of this adjustment agree on their common boundary.
  \item If both circles are shared and the strips agree on both systems there is just one move. If only the stationary strip agrees, the two longitudinal products along that strip give a solid torus bounded by the moving torus, contradicting injection. With only the moving strip the same argument contradicts injection of the stationary torus. When both strips differ, the stationary component is a torus too and these two tori are parallel. Indeed the two complementary annular strips on each torus use the two products in cyclic order. Push across one product, leaving a disjoint parallel copy along that strip. The remaining strip runs parallel through the other product. The interval structures agree along the two seams by taking the actual common longitude coordinates there, varying the choices over the annuli. They give the product to the stationary torus. This is the parallel case set aside at the beginning.
\end{itemize}

The number of circles decreases, so these checks prove uniqueness by induction. It follows that cleaning and reducing are invariant through the generic isotopy. At the original two ends there is no deletion by minimality, proving the required matching. Throughout the resulting isotopy $P$ is preserved as a system and the exterior can be kept fixed. This proves the lemma.\qend

This proof also justifies an effectiveness point. A cleaned configuration with no empty deletion is minimal, since one can compare it by the same argument to a minimum. In the positioning search, test pairs of circles and the annuli between them on each system. Require no other intersections in the open strips. At the corresponding corners of the cut complement check for a solid torus with exactly these boundary strips and their circle slope longitudinal. Such a torus is the empty product by a meridian disk. This is a finite test. The positioning may therefore use positive search for the stated minimal arrangement with the indicated vertical or horizontal description. The extra prescribed maps on old sheets which were moved only within themselves can be restored by the collar correction of \sref{sc:13.1}{\S{}13.1}.

\section{The annulus and its images}\label{sc:13.3}

In the planar base choose a simple arc $a$ with ends on the outer boundary cutting off just one site. Its endpoints lie in a small interval of allowed positions on that circle. With vertical rim positions use a gap between them. For nonvertical parallel rims choose linear coordinates on $T$ with the rim circles and the fibers straight. Use the actual levels at their prescribed places. Write $A$ for the vertical annulus above $a$. It separates the site side from the rest, and cutting at it gives the smaller ambient manifolds of \sref{sc:6.2}{\S{}6.2}. Take the parts in the various chambers, using all the portions of $P$ in the cutting. In particular, when $P\cap V$ is horizontal its intersection with $A$ consists of spanning arcs. When vertical, use minimal intersection with the projected system. The intersections there are fiber circles.

We show that after a permitted transport of the arrangement $P$, the test can again be taken vertical, up to isotopy preserving the stationary system, with a controlled action on the base.

\topic{Vertical cuts.} First use \sref{st:13.1}{Lemma~13.1}. The map of $V$ preserves the fiber class, by~\cite[Theorem VI.18 and Lemma VI.19]{Jac} and the hypotheses on the base. The orientation of the fiber is fixed by the map on $T$. Straighten the other peripheral maps through maps preserving their vertical traces to be fiber preserving. On a torus this can be done by aligning the marked fibers first and then treating the annuli between them. Relative twist powers are themselves fiber preserving. Do the same on the vertical annuli and tori of the cut system, extending on collars so the adjustments match at their intersections with the wall tori. Now cut at these sheets. On each resulting Seifert piece the boundary map is fiber preserving. A straightening fixed on the prescribed fibered boundary is~\cite[Lemma 2.7]{Bar}. We detail the relative step because the boundary will be used on both sides of a cut. Apply~\cite[Lemma VI.19]{Jac}, also in a product or solid torus, to get the isotopy rel a fiber.

Extend the inverse of the boundary motion over a collar during the isotopy, keeping the map on the actual boundary unchanged. At the end this leaves a collar map given by a path of torus maps with fiber-preserving endpoints. Choose product coordinates on the boundary tori. The endpoints have the same integral matrix, hence can be joined by a path of fiber-preserving maps. Indeed deform the base circle maps and the fiber circle maps to their linear models, using increasing lifts after fixing orientations. The residual circle of rotations over the base has prescribed degree from the matrix. Adjust the path by a loop of translations to make the two tracks of one point homotopic rel ends. These translations also preserve the circle fibration. Now the two collar maps are homotopic rel boundary. For example lift the paths of maps to the plane with identical initial lifts. Equivariance uses the same matrix and the track condition makes the final lifts identical, so straight interpolation descends. They are isotopic rel boundary by~\cite[Theorem 7.1(a)]{Wal} on the torus product. Replacing the collar map in this way completes the relative isotopy. Glue back. The adjusted map on $V$ induces a base map respecting the projected arc and circle system and all sites, with the outer positions fixed.

\topic{Horizontal cuts.} First make the image of $A$ vertical by isotopy ignoring the cuts in $V$, rel $T$, by the same fiber theorem applied to the whole block. We show this change of the test can also be realized respecting the cuts. Denote the two annuli by $A_1,A_2$ and orient the horizontal sheets by projection, with the positive normal along $f$. The intersections on each annulus are spanning arcs only, with the same sets of endpoints. Compare the two arcs from the same initial point. Each has relative intersection zero with the oriented union of the sheets using a small consistent positive offset. Indeed one can push along the sheet, using its positive side and shifting the endpoints slightly in the same fiber direction. On identifying the annuli by the first isotopy the two paths differ, up to homotopy, by a path on the terminal boundary fiber with possible integral turns. On that fiber every successive passage through a horizontal sheet has positive sign in the chosen direction. The signed count between the two positively displaced endpoints can vanish only for the same endpoint with no extra turn. Thus the arcs have the same pairing and are homotopic rel endpoints in $V$.

Injection gives homotopies of the arcs on the horizontal sheets. Use simultaneous arc isotopy there and extend it. Cut on the sheets. The remaining rectangles of the two annuli are proper disks with the same boundaries. Match by disk uniqueness in the irreducible cut manifold, as in \sref{sc:9.7}{\S{}9.7}. Thus the test has the required replacement even though no fiber-preserving representative rel an entire horizontal leaf was asserted.

If one of the horizontal sheets is part of an \textbf{old pointwise-fixed cut}, one can take the original test itself. Indeed choose one spanning arc of that sheet on $A$. Its image is homotopic rel ends to it in $X$, since the adjusted map on the old cut differs from its original map by an isotopy rel exterior. The endpoints of the old sheet at the designated end lie on the retained original boundary. The homotopy holds in $V$ by injection. With this one matched spanning path, the two annuli with their two prescribed boundary fibers have the same relative homotopy. One can see it by cutting at that path and using asphericity on the remaining disk. Use this relative identification of the path classes on the annuli in the signed-count argument for all the other arcs. The arc and rectangle comparison now matches the image test to $A$.

The conclusions concern positions of the tests in the chambers, allowing the boundary adjustments in \sref{sc:13.1}{\S{}13.1}. The induced map of a thick level and its markings is still that of the original transport up to the permitted isotopies. When correcting an isotopy of an old cut one can support the correction arbitrarily near that cut. It is disjoint from the thick position and its finite test events. In particular images of supports on the thick surface are unaffected by this final correction.

\section{Finite transport data on the base}\label{sc:13.4}

We now bound the necessary changes of the test. This is a statement about images of the test and available lifts of generating maps. We do not require a complete presentation of the stabilizer of a splitting.

For vertical $P\cap V$ use the pure oriented base maps fixing the boundary, site disks and projected cuts pointwise. Remove small disks at cone points. With a section on the remaining base, lift such a map as the identity in the circle coordinate. Representatives may be chosen fixed near the site boundaries, so extend by the identity there and outside $V$. The lift preserves the stationary system and is the identity on old cuts. The base maps have an effective finite generating list. Cut the planar surface at the projected arcs and circles, and use generators rel boundary on each component. For example view an oriented planar component as a disk with holes. After capping the holes by marked disks the pure point motions are generated by pushes of one point about the others, by successively forgetting the last point. Indeed the isotopy after forgetting it records a loop of this point, and undoing the push along this loop gives an isotopy with that point fixed. The loops around the other points generate the fundamental group of the punctured disk. This is the point-pushing argument in~\cite[\S{}4.2.1]{FM}. With zero or one point to start with one can contract disk maps rel boundary by the Alexander trick, taking the point as center in the latter case. Representatives fixing the small disks pointwise need in addition the individual boundary twists~\cite[Proposition 3.19]{FM}. Disk and annulus cases give the trivial and cyclic groups. Gluing the generators suffices, since a map fixed on the cuts can be straightened on their collars.

For the possible images of the test, this pure group has only finitely many further cosets to consider. List the site permutations, actions on the projected cuts with their orders, directions and sides, and corresponding boundary permutations. Surface classification on the cut planar pieces supplies one reference base map for each successful choice. The difference of two maps with the same data is isotopic to the identity on the projected drawing and can be made pointwise fixed there by extension. Site boundaries can then be adjusted as well. A motion on the site boundary can be confined to a collar missing the test. At the outer boundary the positions were fixed. Thus this gives the required coset description up to isotopy of the test preserving the stationary drawing. It is harmless if some of the reference base maps have no global lifts. They only supply positions of tests for the calculation below.

For horizontal $P\cap V$ with an old horizontal cut use the last assertion of \sref{sc:13.3}{\S{}13.3}. Otherwise use the equally spaced description from \sref{sc:6.5}{\S{}6.5}. In the circle product after removing the cone disks write the multisection as
\[
                              z^d=u(x),
\]
where $d$ is the total degree, $x$ in the base and $z$ a unit complex number in the fiber. Choose the boundary coordinates for the prescribed parallel positions first. For an oriented base map $s$ fixing all boundary circles pointwise and fixed near the site disks, the function $u(sx)/u(x)$ has a real lift $\delta_s$, with the convention that its exponential is $\exp(2\pi i\delta_s)$. Indeed the boundary degrees are zero and the base is planar. Choose $\delta_s=0$ on the outer boundary. Its constant values at the other boundary circles are integers, invariant under isotopy rel boundary and additive under composition, since the labels are fixed. Require them to vanish modulo $d$. Then
\[
          (x,z)\longmapsto
            \left(sx,z\exp(2\pi i\delta_s(x)/d)\right)
\]
preserves the multisection and is fixed near the sites, extending over them by the identity. It extends over the other blocks too. There is no old horizontal cut in this part. These congruences give an effective finite-index subgroup of the pure base group. Evaluate the integers on generators by lifting on paths from the outer circle. List the image in the finite group of residues, keep a representative of each residue, and use the generator steps between these representatives to obtain generators of the kernel. Include the finite site permutations in the remaining reference list. The base map supplied by the horizontal argument of \sref{sc:13.3}{\S{}13.3} was allowed to be any such candidate before this factorization.

In both constructions the actual lifts may be used with all their induced finite permutations and signs. Alternatively take the subgroup fixing those finite data by one further finite-index rewriting. At an interval bundle representing a fixed thin, correct on its inside to preserve the chosen section by \sref{sc:6.7}{\S{}6.7}. All the tests in use for thicks are outside that bundle. The sign of an induced map on the section can be computed on the invariant real homology of its orientation cover, or directly on the corresponding bundle map. This correction does not require a claim that a map rel a whole horizontal leaf can be deformed to preserve the fibration on $V$.

We obtain the following form of the transport assertion. It is sufficient to compare $a$ to its images by a finite list of generators with actual lifts and a finite list of reference maps. Indeed a possible image is, up to the positions already allowed, of the form
\[
                              s_1\cdots s_k r(a).
\]
Each prefix made of the $s_i$ lifts to a permitted actual map of the stationary arrangement. One can therefore use the comparison for a generator moved by the preceding prefix and finally the comparison for $r$ moved by the full prefix. Equivalently apply the invariance for each lifting map to one whole system at a time. After those factors, a residual actual map need only take the test to the position of a reference. In this use a relation under a reference \textbf{map} is not postulated. It is the change from one actual \textbf{test} to the other in the same chamber that has to be verified.

\section{Disjoint changes}\label{sc:13.5}

We connect any two of the required tests by a finite chain of the following elementary comparisons. Consecutive annuli are disjoint and isolate \textbf{different} sites. The middle region has lost those two sites and the two outer regions each have just their own site. In particular all regions of the joint cut are smaller by \sref{sc:6.2}{\S{}6.2}.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/sites.pdf}
  \caption{Two disjoint tests on the base of a Seifert block. Each isolates one site. Thickening the dashed paths gives the test arcs as the inner frontiers. The four starts of the arcs lie in a single allowed interval.}\label{fig:sites}
\end{figure}

Represent a base arc as the outer frontier of a thin neighborhood of a simple path from the allowed open interval of the outer circle to its isolated site. Use small holes at the sites, with their endpoints free. The frontier includes the site on the side of the short interval between the two starting germs. For two paths in general position follow the second from its start to its first interior crossing with the first. Continue to the site along the first path. A slight push to the indicated side gives a path disjoint from the first with fewer crossings with the second. Indeed the initial segment has no intervening hit, and the continued part omits at least the crossing just used. Repeat. This connects the paths by successive disjointness.

If two consecutive paths go to the same site, take an intervening disjoint path to a different site. Cutting the disk with holes at the two paths to the same hole gives regions each accessible from the outer circle. The part between the two starts and the complementary part both contain available points of the original open interval, since the starts can be made distinct in its interior. At least one other site exists. This proves the assertion also for two parallel paths. Take sufficiently narrow neighborhoods at disjoint paths to different sites. Their two short starting intervals can be kept disjoint.

In the vertical case use minimal intersections with the projected cuts. Two disjoint arcs can be put in this position simultaneously. Remove bigons with the stationary arcs and circles, choosing innermost disks, or straighten in a hyperbolic metric on the planar surface with the sites removed. Individual minimal realizations with the same isotopy class and endpoints in the same allowed gaps are related preserving the cuts setwise. For a direct check lift the cuts and the arc in the universal cover. A minimal arc crosses no lifted cut twice. The separating lifts between the endpoints give exactly the crossings and their order. One must check the order along the cuts as well. Fix a lift of one cut. The translates of the chosen arc crossing it are characterized by separation of their prescribed endpoints. They are pairwise disjoint. Of two such translates, which comes first is forced by which side of the first contains the endpoints of the second. Equivalently compactify the covering disk by its ideal ends and use separation by the two arcs there. For a closed essential cut the order on its lifted line is periodic under its stabilizer. The increasing correspondence of the marked intersections commutes with this stabilizer, so it is realized by an increasing homeomorphism of the line commuting with the period translation. Interpolate it from the identity, keeping the period. This projects to the required isotopy of the circle and allows a whole turn if the matching of the lifted points requires one. On a proper cut use the corresponding interpolation fixed at the two ends. Extend these motions on the cuts by collars. The two families of complementary subarcs now have the same lifted endpoints in the same regions of the cut cover, hence are homotopic there rel ends. Apply the arc isotopy criterion in the complementary pieces simultaneously~\cite[Theorem 3.1]{Eps}. Here the sites are removed before taking the cover. A projected stationary circle bounding a disk without sites would have a compressible inverse-image torus and is excluded. This also gives the assertion for a single arc considered successively with its two neighbors in the chain. The finite chain and the required minimal drawings can be obtained by surface operations or positive search.

The small endpoint motions on the outer interval miss vertical rims. With a nonvertical rim direction one can move the fiber circles there preserving all the parallel rim circles setwise. In coordinates with base parameter $x$ and fiber parameter $z$ the map for a small increasing change $x\mapsto h(x)$ is
\[
             (x,z)\longmapsto
             (h(x),z+\lambda(h(x)-x)),
\]
where $\lambda$ is the slope in these coordinates and a small lift of the change is used. Extend this motion in product collars. A horizontal multisection there continues by spanning arcs. A vertical stationary system avoiding this end can be kept beyond the motion. The endpoints on the rims keep their orders. As in \sref{sc:13.1}{\S{}13.1} one can correct the exterior parametrization in a thinner collar preserving the final top. Motions of a test by these isotopies are equivalent to the inverse motions of the thick surface, which will be allowed in the comparison. A meridional twist of a marked torus has not been introduced.

For each representative of $P$ this gives a finite family of one- and two-test diagrams. It includes the intermediate tests in the chains for all the designated generators and references. One may use the tests in different chambers separately. For example when changing one test, leave the others at any of the finite positions required by their comparisons. There is no requirement that every mixed choice across chambers come from one global annulus.

\section{Torus products and solid tori}\label{sc:13.6}

The following variants complete the transport data.

\topic{Torus product.} Remove exterior parallelisms as in \sref{sc:13.1}{\S{}13.1}. A parallel torus stack can give several product regions. The matrices at the two ends of each are the identity for the self-maps in question, by propagation from the fixed outside ends. A remaining spanning annulus of $P$ has its slope at both ends. Such annuli can be made vertical simultaneously, by the product classification or by cutting at one and using the longitudinal solid torus. A spanning annulus cannot coexist with a disjoint intermediate torus. We can thus work in a product with the spanning annuli vertical, or in the separate products without them.

Choose the fiber slope agreeing with the parallel rims of one end if there are any, using the spanning-annulus slope if present. If neither end has positions to keep, choose any primitive slope. Use the vertical annulus over a spanning path in the annular base as test, avoiding the prescribed rim positions at the chosen end. No arc of a moving thick runs across this test from one end to the other. Each test cuts the torus product to a solid torus, and two disjoint tests give solid tori. The vertical argument of \sref{sc:13.3}{\S{}\S{}13.3}--\sref{sc:13.4}{13.4} applies here, using the specified fiber slope and both outer boundary circles. Spanning paths in the annular base are connected by a sequence of disjoint changes. In the strip cover change winding by one at a time, making small endpoint changes in opposite orders at the two ends. Straighten against any projected cuts simultaneously as above. Thus only a finite family is needed. The regions for the single and paired tests have base disks without sites.

\topic{Solid torus.} Use the ball and meridian-disk conventions of \sref{sc:6.2}{\S{}6.2} first. In the remaining case the rim slope is nonmeridional and the horizontal annuli inject. A two-sided incompressible cut with these rims is an annulus parallel into the boundary. Indeed it has cyclic fundamental group and a boundary compression is obtained from an outermost spanning arc on a meridian disk, after circle removal and removal of inessential arcs in minimum boundary position. Equivalently use the solid torus annulus classification of \sref{sc:6.3}{\S{}6.3}. Peel the parallelisms first, retaining their labeled sides. The resulting ordinary pieces are solid tori. Use a meridian disk meeting every given parallel rim minimally in a chosen resulting solid torus. The test cuts to a ball.

For the self-maps in this step the meridian disk can be retained \textbf{rel boundary}. Here is a check even if a longitudinal cut has a product on both sides. The original exterior of the solid torus is fixed, after the replacements of \sref{sc:13.1}{\S{}13.1}. In particular every rim of a remaining cutting annulus is individually fixed. These rims specify the annulus and distinguish its two sides by their neighboring exterior strips. On a side where it is parallel to the exterior strip, take the entire solid torus between the annulus and that strip, ignoring any intermediate cuts for the moment. A twist of power $n$ on the cutting annulus, rel rims, sends the meridian on the boundary of this solid torus to the meridian plus $n$ times a longitude, up to the choice of sign. The exterior strip is fixed. The meridian has to be preserved, so $n=0$. This argument uses a product side separately for each cutting annulus, and gives zero on every one even if parallelisms are nested. Thus by disjoint collar adjustments one can fix all these annuli pointwise. The adjustments extend in both directions, preserve any already fixed exterior data and can be taken off the moving thicks. At a normal bundle of a fixed thin the adjustment on its exterior annulus extends over the bundle collar off its section. This also applies to a solid torus separated off by one of the earlier annular replacements, whose two boundary strips were already made fixed in \sref{sc:13.1}{\S{}13.1}.

Now the candidate image of the chosen meridian disk in each resulting piece has exactly the original boundary. Use disk uniqueness to match it by isotopy rel the boundary of this piece. This isotopy carries the thick with it. Hence there is no need for a comparison between intersecting meridian disks. In a comparison of two different thin arrangements make the initial identification with the chosen representative first as in \sref{sc:13.1}{\S{}13.1}.

We have proved the following reduction.

\assertion{\sref{st:13.2}{Proposition~13.2}.\label{st:13.2}} For the given thin arrangement the necessary transports of tests are covered by a finite list of actual lifts, finite reference positions and paths of disjoint changes. The incident manifolds of a single test and of each disjoint change have smaller ambient weights. In a chamber missing a test use its containing smaller region, with empty test there. The restriction of the other fixed cuts to the smaller ambient regions is by proper arcs or essential-circle cuts on those sheets and retains injection. The intersections with boundary tori and the new vertical strips are actual marked data. In particular the transport argument has supplied finite changes of test, without asserting that the splitting readings are invariant under those changes. That is the remaining comparison.

\chapter{Comparison without auxiliary edges}\label{ch:14}

We work in the setup of \sref{ch:13}{Chapter~13}. All the thins in a comparison have been positioned, including the doubles bounding normal bundles at fixed thins. In this chapter and the next we consider one working chamber and its top. Keep the other chambers, including the choices of representatives in them, fixed. At a paired chamber work on just one copy.

Our test in a chamber is the restriction of a test of \sref{ch:13}{Chapter~13}. It consists of a disjoint system $A$ of disks and annuli called faces. The annuli inject in the ambient manifold. Rectangles at a spanning cut count as disks. There may be no faces. For certain comparisons use two disjoint tests $A,B$. The end positions of the rims of the top, including their crossings with the face boundaries, are prescribed. Take ordinary motions fixed there and in a small collar. We prove the comparison first subject to bounded marked relations, describing those relations precisely. We analyze two different sources of unbounded data in \sref{sc:14.5}{\S{}\S{}14.5}--\sref{sc:14.6}{14.6} and \sref{ch:15}{Chapter~15}. The implementation and application to the whole system are in \sref{ch:16}{Chapter~16}.

\section{The disk collection of a position}\label{sc:14.1}

Write $H$ for the top, using the \textbf{one-sided quotient} when the chamber is fixed. A compression in the fixed case always has simple projection on $H$ unless explicitly called a compression of the horizontal double. Let $v$ be a regular position of $H$ transverse to the faces. An edge $e$ is an elementary center or saddle change. Use also a square $s$ of two independent events in disjoint neighborhoods, with both events unresolved in the middle. These pictures describe the changes of transverse position in an isotopy and at the double points of the discriminant in a generic homotopy. Isolated cusps will be considered separately. They follow by the transversality and local calculation of \sref{sc:9.6}{\S{}9.6}, applied in the normal coordinate of a face. The moving patches are embedded and the perturbations can be taken in local product charts. No boundary events occur. Moving one test past the other is \textbf{not} an event in this construction.

At a corner, edge or square let $\Gamma$ be the trace of the faces on $H$ at the indicated simultaneous position. Use the actual singular graph, retaining the regular arcs and circles away from the events. In comparing two tests use the union of the two traces when so specified. Use $G$ for the collection of \textbf{global} disks of the top with boundary which can be taken disjoint from this graph. Disks have their usual sides and boundary classes, with disjointness tested on $H$. A collection using a specified support can be given by representatives on that support. The disk condition itself makes no reference to a cut manifold. In particular a homeomorphism of the chamber carrying $H$ and the trace gives the same disk calculation even if the face which induced the trace is forgotten.

Small neighborhoods of the events on the top have the two resolutions read off on opposite sides of a thin face collar. In a saddle chart use the levels of $xy$ at offsets of the central plane. A little circle and the empty picture occur at a center. Away from these charts the traces are products across the collar. Consequently a curve off the graph can be carried on the pieces \emph{outside} this collar. At a resolution the curve survives. In the markings of a small family we have
\[
                    G(s)\subset G(e)\subset G(v).
\]
Use this also for the comparison of tests, by forgetting a subset of the faces.

At an \textbf{ordinary} chamber a known lower value of a genuine disjoint pair will be denoted by a basis element in a rational vector space $E$. The augmentation $\epsilon$ is one on every basis element. The lower values are assumed invariant under the permitted transports and subject to the triangle rule of \sref{ch:4}{Chapter~4}. At a fixed chamber use just the names of components, assigning the lower value at an actual disk. Values of disjoint disks agree there. All new marked names in use are for genuine outputs of the system, with their orders, stabilization and signs. The eventual basis of $E$ consists of the connected components of the graph of names. We are allowed to identify two names only for the same output class.

\assertion{\sref{st:14.1}{Lemma~14.1} (supports).\label{st:14.1}} For regular or simultaneous positions the following alternatives suffice.

\begin{enumerate}
  \item A disk circle at an outside cut supplies a common compression, disjoint from all the other supported classes one at a time. At a regular corner this settles any ordinary jump between signs or any fixed reading there. With both signs on an ordinary edge it identifies the two endpoint jumps. At a square a single common compression will suffice.
  \item After disk pruning use the ordinary compression calculation of \sref{ch:7}{Chapter~7} on the outside pieces. Disjointness on those pieces gives the required relations. Maximal neighborhoods of horizontal doubles, when required, can also be taken there. The supports and the test for carrying essential curves on them can be recovered from the graph on $H$.
\end{enumerate}

\pf Take the two outside cuts of each collar. Suppose a circle on one cut bounds a disk there and is essential on $H$. Use an innermost such circle. Interior circles of intersection in its disk are trivial on $H$. Clear these by disk surgery, using innermost disks of $H$ and pushing the new subdisks off $H$. Equivalently use an innermost compression from the face disk as in \sref{st:4.2}{Lemma~4.2}. Push the boundary just outside this cut. It avoids the graph and can be taken disjoint from every given supported curve. The directed edge readings to this vertex from disks on the opposite side all agree. In fact the latter disks, disjoint from the fixed boundary, are connected by same-side surgery \textbf{on the global top} away from that boundary, whether or not the intermediate curves are supported. Triangles at the vertex give the equalities, and any other opposite edge can be compared to one of these by a triangle. At a fixed top use disjointness directly.

Otherwise on each outer cut a circle bounds a disk in the face exactly when it is trivial on $H$, by face injection for the converse. At a regular position the usual disk pruning is by replacement at an innermost face disk. The ball for a replacement is empty of the rest of the top. Its exterior rims cannot lie there. If the top is closed it has nontrivial group image, as in \sref{sc:7.1}{\S{}7.1}. The chamber is irreducible, by cutting at the incompressible thins. The caps do not affect supported boundary classes. A curve can be moved off a finite family of disks in its capped support, and disks in the discarded parts of the top support no essential curve.

There are two small details of this argument at events.

\begin{itemize}
  \item If a connected part of the singular graph lies in an open disk of a face, all the circles at its little neighborhood on $H$ are trivial on $H$. Here and below use a whole component, and the offsets supplied by the collar. Either that neighborhood lies in a disk of $H$ or $H$ is closed with only disks on the other side of its boundary circles. This follows by taking the disk sides of the disjoint circles. In the latter case the graph generates the image of $\pi_1 H$, contradicting the nontrivial image assertion. Other trace components in the disk on $H$ miss the exterior and have trivial image. On an annulus a graph with trivial image is contained in a disk, by cutting outside its regular neighborhood and using classification of subsurfaces of the annulus. Thus these changes take place in disks which carry no essential curve, at all the resolutions. They will have the identity convention of \sref{sc:14.3}{\S{}14.3}. Isolated centers are included here.
  \item Retain the components which meet a rim or have an essential cycle on a face. No such component can lie inside a disk circle being pruned, either in the face or on $H$. Its band neighborhood in $H$ reads the outside cuts. A trivial outside boundary circle of this neighborhood has its disk in $H$ on the \textbf{away} side, for the graph component cannot lie in such a disk. After removal of irrelevant components this is a disk piece of the outside surface itself. At a boundary arc the same collar description uses half strips and the prescribed endpoints. There is no need to mark the position of a new small hole on an undetermined outside sheet.
\end{itemize}

The remaining nondisk pieces inject in $H$. This follows by cutting along proper arcs and essential circles, or by thinning the support collars to use just interior essential boundary curves. A disk carried in a piece can be put in its cut region. An intersection circle of the disk with an offset face is trivial on that face by injection. Its face disk cannot contain an essential trace or a proper trace arc. Remove cap disks from the way first, then use innermost disk surgery. More explicitly, a cap in an offset face bounds on the cut side the ball between its disk sheet and the disk in the face, after taking innermost such parallelisms. One can push the face disk around the cap using that collar. Equivalently remove the ball collar in doing the surgery, keeping the boundary curves on the nondisk pieces. Apply this to an entire disjoint disk system. To do it on the horizontal double first take a very small normal bundle on the corresponding sheet. Use the two parallel copies of the trace at each offset, with the same cap parallelisms. An intersection disk of an exterior disk with the offset cannot contain an essential trace of those copies. The identical procedure in the exterior gives maximal systems there, without any condition on how the disks project. Hence the maximal relative regions of \sref{ch:7}{Chapter~7} can be extracted in the cut cells.

Finally, for curves on the retained supports a bigon on $H$ can be taken off the essential cuts and proper arcs. For instance after thinning to essential circle boundaries none can lie in the bigon, and the curves can be kept slightly inside. A parallelism across a removed annulus only identifies peripheral classes. If one such class compresses one has the peripheral cone of \sref{sc:7.2}{\S{}7.2}. Otherwise one may calculate separately on the supports, using disjoint representatives on distinct supports. In particular an ordinary sign on a support is detected in the cut-open chamber at that subsurface. This proves the lemma.\qend

\section{What is required of the path calculation}\label{sc:14.2}

The following formulation avoids an artificial choice of a disk when there is none. At a regular position take an endpoint for each actual sign in $G(v)$. Several disks of the same sign give the same endpoint. Give a negative endpoint the number $0$ and a positive endpoint the number $1$. Use also a reference endpoint, for which we give a number $r(v)$. With one sign it is that endpoint, and with both signs it is their affine midpoint, with number $1/2$. At a position without disks a reference still has to be specified, and the number need not be $0$ or $1$.

A cost from one endpoint to another is an element of $E$ whose augmentation is the difference of their numbers, final minus initial. Costs at one position are differences of potentials, meaning they add under concatenation and are zero for identical endpoints. In the presence of both signs denote by $J(v)$ the cost of a change from negative to positive. Require it to be the actual lower value at every ordinary weak pair in $G(v)$. For an affine endpoint take affine combinations in the cost formula.

Give each directed elementary edge a cost from any starting endpoint to any finishing endpoint, negated on reversal with endpoints exchanged. Require the following properties.

\begin{itemize}
  \item Changing either endpoint gives exactly the corresponding additional cost at that position. In particular only the cost between the two references has to be specified. A common disk in $G(e)$ passes at zero cost from its actual sign to its actual sign.
  \item A regular motion transports these data, with zero cost between corresponding endpoints. This includes motion of a diagram by permitted maps matching the test data. A reversal of the two signs complements the numbers and negates costs in the carried direction. We have required a positive increment from the \emph{new} negative to the \emph{new} positive at a pair. Paths of regular motions with the same endpoints give the same transport of these costs.
  \item On going around a square the total is zero. The same holds at a cusp. In a change between two tests the vertical comparison at a regular position is an edge, using common graph off their union. Across an event of one test, with the other regular, the consistency requirement is a rectangle, using the graph off their union at the event. The vertical edge has no motion of $H$.
\end{itemize}

For a \textbf{fixed} peak omit numbers, signs and costs. Give a regular position a single reading, equal to the actual reading at every geometric disk in $G(v)$. Require equality over any edge and any regular motion, also over a vertical comparison, carrying the determinant convention. There is no square condition.

\assertion{\sref{st:14.2}{Lemma~14.2} (paths).\label{st:14.2}} These conditions imply equality of all actual immediate weak-pair readings on the working top. With ordinary disks of both signs globally, the cost of a path from a locally available negative sign to a locally available positive sign is independent of the chosen witnesses, positions within the isotopy class, path and permitted change of tests. It has augmentation one and is the actual common lower value if a weak pair exists. At a fixed top every reading equals the common reading at all geometric disks if there are any. Otherwise it is constant in the isotopy class and invariant under the same changes of tests.

\pf The square and cusp conditions make ordinary costs invariant under homotopies of paths with given endpoint data. One way to see this is to divide a generic parameter disk as in \sref{sc:9.6}{\S{}9.6}, using references at corners of a subdivision. The reference adjustments cancel on the internal arcs. An elementary circuit is either regular, crosses one event twice with opposite senses, or is a circuit of the specified square or cusp type.

Given an isotopy between positions bearing actual disks of the same sign, there is a homotopic path rel its ends bearing that sign throughout, of zero cost. Use the shrinking construction of \sref{sc:4.4}{\S{}\S{}4.4} and \sref{sc:9.6}{9.6} without strands. Transport a compression along the path and shrink in a small neighborhood of it into a ball about a moving interior point. Near a transverse passage of the point through an open face use a small cylinder of the moving top with a short transverse direction through that face, and the disk as a section parallel to the face. A parallel circle on the cylinder carries this very compression at all the nearby positions. The disk is supported in the sense of \sref{sc:14.1}{\S{}14.1}, including through the passage. Generic further changes can be made elsewhere. At either end change between disks of like sign by a path of disjoint successive disks, using the two outer sides of the square of independent shrinkings for a pair. Keep an already supported endpoint disk in its given position. The carried boundary can be kept off the changes of the second disk. All these paths arise with homotopies back to the given isotopy, by releasing the shrinkings and using the squares at the ends. During each elementary crossing on them a disk of the indicated sign is common, and at each change of witnesses the sign is unchanged. This proves the assertion.

To compare two paths from negative to positive, join their like-sign ends. The homotopy class of the path joining the negative ends can be chosen to make the circuit null homotopic. Replace the two joining paths by the zero-cost paths just constructed. This proves independence. A genuine disjoint global pair can be shrunk simultaneously off the faces, and a constant position with a change of signs there has exactly the actual increment. This works separately for each genuine pair. For a change of tests choose actual endpoint witnesses shrunk off \textbf{both} tests. Use the same generic path, with one event in the union at a time. Sum the rectangle equalities. The vertical crossings at the ends have zero cost at the chosen signs, proving the test assertion. Augmentation follows by addition of differences.

At a fixed peak connect any two regular positions by a generic path, and for every geometric disk use one shrunken position. The required assertions follow from the single-edge comparisons.\qend

This proof also explains the use of the free vector space. At an ordinary peak a priori the integral from negative to positive can have several terms. Two actual lower values, when available, are \emph{individual basis vectors}, so equality implies equality of their graph components. When proving coverage, augmentation one suffices to give a term. The argument does not identify a symbol at an empty common graph with a particular integral just because its underlying position was used on that path.

\section{Bounded relations}\label{sc:14.3}

Suppose first the incidence under consideration can be taken from finitely many models. The precise covering requirement is given below. We may have already computed some corners or sides by another rule. They are required to have the properties for lower-dimensional incidences in \sref{sc:14.2}{\S{}14.2}. The following relations suffice.

\begin{enumerate}
  \item At an ordinary corner with both signs use the jump of \sref{ch:7}{Chapter~7} if needed, and otherwise the cone argument of \sref{st:14.1}{Lemma~14.1}. For an empty graph take a formal reference of number $1/2$. One may retain a name for this position. A nonempty graph with one sign needs only that sign.
  \item At an ordinary edge with a common disk pass at that disk with zero cost. If both signs are common we need the two jumps to be equal. An actual common pair gives this, and so does the cone argument in the presence of a visible disk circle. Otherwise compare on a model for the common graph with both signs and no pair. \textbf{Equate all generators} in the two jumps. Each jump has augmentation one. When there is no common disk, give the edge a name on the empty model with its marked graph. Between the references use that name times the difference of the endpoint reference numbers. Apply the endpoint adjustments for all other crossings. Use the same rule for the vertical change of tests.
  \item With a common disk a square or a rectangle already has total zero by taking it round at that disk. Without one use a model for the empty common graph and compute the four costs at the references. Equate all generators occurring in these computations. Augmentations sum to zero, proving the required relation.
  \item At a fixed position take the reading of \sref{ch:7}{Chapter~7} or a visible disk. Across an edge a common disk identifies the readings. Otherwise equate the endpoint readings on the marked empty model for the edge. This includes the regular comparison of two tests.
\end{enumerate}

Whenever this prescription equates several generators the calculation must use terms representing the \textbf{same genuine output} in the complete system. In particular the data on the other chambers and the determinant at a fixed peak are part of this convention. The relations are effective only with a method for making these computations on models and transferring them to all occurrences. We will give that method in \sref{ch:16}{Chapter~16}, including the case where one child of a bounded incidence is evaluated by \sref{ch:15}{Chapter~15}.

Here is the \textbf{disk convention} used throughout. At a birth of a trivial disk circle or a saddle splitting a trivial disk off a strand use the identity on the pruned data whenever the disk is trivial also on $H$ and the strand is identified after the move. A trivial circle can be a boundary of a much larger disk on the face than the changing strip. In applying this rule the little band and the two disks give the strip identification after pruning. More precisely, replace the disk by its parallel cap on the face side and push the remaining strand past the resulting disk and band, in their little collar. Other disk circles in the way are pruned first. No essential component of the diagram lies inside either disk. If a visible disk is enclosed, retain that common witness instead. In the absence of such a witness the position after these replacements is unique up to regular isotopy and caps. Indeed discard the maximal trivial disks on $H$, keeping the band neighborhoods of the relevant components. At the remaining trivial circles the disk fillings in the cut regions are unique up to isotopy there by irreducibility and disk uniqueness. This is the disk argument of \sref{sc:9.3}{\S{}9.3} without tubes. It works for the simultaneous traces too. Outside changes in a disk of the surface and an open face as in \sref{st:14.1}{Lemma~14.1} can thus be pruned before applying the incidence rules. At an empty ordinary graph the reference is carried to the corresponding reference. The high rule of \sref{ch:15}{Chapter~15} will respect this convention.

For the cusp of \sref{sc:9.6}{\S{}9.6} there is a direct check in a disk chart. Solve for a critical point in the transverse $y$ coordinate as a function of $x$ and the parameters. Subtract the critical value, factor the square of the displacement in $y$ by Taylor's formula, and absorb the nonzero smooth factor into that coordinate, reversing the sign of the equation if needed. We are left with $y^2+g(x,q)=0$, where $g_{xxx}$ has constant nonzero sign. In the three-root region the two arcs over the short bounded interval with $g\le0$ form a little circle. The other two arcs meet at the third root and run out to the boundary of the chart. At one double root the circle contracts. At the other it joins the strand by a saddle, all inside the two disk charts. Its disk on $H$ and its disk on the face are both in these charts. Thus the two changes give the identity of the pruned picture. A regular motion along the remainder of the cusp circuit completes the identification. The same check works with a second disjoint test retained.

\section{Width, winding and the finite drawing off regular annuli}\label{sc:14.4}

On a testing annulus, before restriction to the chamber, take the \textbf{width} $d$ to be the maximum number of through arcs in its regular resolutions. A through arc joins its two ends. In using this definition for the moving top only, regard its trace as a drawing on the whole annulus, avoiding the cuts $P$. At an event take both resolutions, at two events all four. Centers can be ignored in this count. The number of endpoints on both ends is prescribed. On a testing disk we need no width.

We give an equivalent description. Let $c$ range over core circles of the open annulus avoiding the vertices of the trace graph and transverse to its edges. Then
\begin{equation}
                  d=\min_c |c\cap\Gamma|.                         \tag{14.1}\label{eq:14.1}
\end{equation}
Collapse each end to a vertex in the graph for the following calculation. The minimum size of an edge cut between them equals the maximum number of edge-disjoint paths between them. For completeness orient a maximum set of edge-disjoint paths forward. Try to reach the far end by using unused edges freely and occupied edges backwards. Success would give one extra unit of flow by adding the path and canceling opposite traversals. Decomposing that integral flow into paths and discarding cycles would contradict maximality. The reachable set thus omits the far end, and every edge leaving the set is used with the forward orientation out of it. The cut size is the net flow. This proves the equality since every path has to cross every such cut. From a minimizing partition draw separating curves in the annulus crossing only the cut edges, once each, as the frontier of a neighborhood of one colored subgraph and the corresponding rim. At least one such curve is essential. Conversely orient a maximum path family from the first to the second end. Orient the remaining edges in cycles and paths returning to the same end. This is possible because interior vertices have even valence and an additional path between ends is impossible. At each four-valent vertex there is a noncrossing resolution respecting the orientations, since there are two incoming and two outgoing germs. The resulting algebraic flux forces at least as many through arcs as the number of paths. Each resolution can be made off a prescribed transverse core, which then meets at least as many edges as there are through arcs. This proves \sref{eq:14.1}{(14.1)}. At a maximum resolution all hits on a minimizing circle belong to through arcs, one per arc.

For an incidence needing a model we may use the pruning of \sref{st:14.1}{Lemma~14.1}. Keep all boundary arcs and all components at events, with their two outside resolutions. The graph so retained has bounded size. The vertices, their cyclic orders, the prescribed boundary positions and the complementary surfaces give finitely many drawings up to relative homeomorphisms of the disk or annulus. To enumerate, thicken the proposed graph with the given orders, insert the complementary surfaces with their boundary identifications, and test the resulting labeled surface. On a disk this is already finite up to isotopy. On an annulus the remaining integer is a power of a full twist. At $d=0$ the twist can be supported off the drawing by \sref{eq:14.1}{(14.1)}. The uncounted part then consists of unmarked ordinary essential circles. At $d>0$ such circles are impossible, and the only possible infinite choice on the face is the integer twist.

If $P$ meets the annulus in a fiber circle it precludes positive width. A fixed spanning arc bounds the through-arc winding by disjointness. Thus the unbounded integer occurs only on an annulus wholly in the working chamber, with nonvertical rims on its end torus $T$. Indeed vertical rims have been avoided at the test ends, and a nonvertical cut on $T$ reaches the annulus. A torus product uses the vertical choice of \sref{sc:13.6}{\S{}13.6} with zero width. The integer bound for the general case is the subject of \sref{ch:15}{Chapter~15}. For the remainder of this chapter we suppose a bound given on the twist at each \textbf{positive} width. We will keep the entire corresponding face in such a model. A meridian disk test and faces cut by horizontal sheets have the ordinary bounded drawing. All prescribed pieces of $P$ are retained.

We first cut at the two outside offsets, using one or two tests. All nondisk pieces have bounded total negative Euler characteristic and bounded total number of boundary components except possibly annuli and Möbius bands. To see this, cutting at circles preserves Euler characteristic and cutting along the bounded number of arcs changes it by a bounded amount. The event bands have bounded topology. A disk needs an arc, an event, an original rim or a special mark, since ordinary unmarked circles are essential in the ambient manifold. There is no new closed sphere component away from the events. Thus the positive contributions are bounded. Disjoint Möbius bands give independent one-sided cores by the mod two intersection pairing, so their number is bounded by the nonorientable genus. A closed component here is an entire top. The bounds apply to a thick with empty test too. For an annulus having an original rim, a retained mark, a rim on a kept test or any portion at a fixed cut, count one incidence at that bounded data. What remains is a family of annular pieces with \textbf{both} ends at ordinary essential fiber circles on tests which can be forgotten. Call these the regular annuli. Their number is not assumed bounded. The counting proof gives effective bounds by using the maximal number of arc endpoints, events, and the topology of the original surface.

\section{Replacing the long strings of annuli}\label{sc:14.5}

A regular annulus is incompressible. It has both boundary circles at the distinguished torus of one of the pieces obtained by cutting the planar base along the test arc or arcs. We use the following relative observation.

\assertion{\sref{st:14.3}{Lemma~14.3}.\label{st:14.3}} In each such piece the regular annuli can simultaneously be made vertical, keeping the stationary cuts and the face endpoints fixed. The other moving sheets are carried with this isotopy.

\pf With a horizontal stationary system the vertical circles on the test annulus were already impossible. In the remaining case the stationary system in the root Seifert block is vertical. A piece cut out of that block has planar base with its inherited sites. For a solid torus with fiber direction nonmeridional, an incompressible annulus with this slope is parallel into the boundary on its actual side of parallelism, and can be drawn vertically there. For a torus product an annulus returning to the same end is parallel into that end. Both assertions use the incompressible annulus classification of \sref{ch:6}{Chapter~6}. In the product case the fiber slope is the chosen slope at the outer end. In a more general piece put the annuli in minimal position at its internal JSJ walls. We give the argument in the presence of the stationary surfaces.

Trivial intersections at a wall can be cleared using innermost disks and balls, since the stationary circles there are essential, and the other surfaces can move with the annuli. The first essential annular part running from the distinguished torus to an inner wall must be vertical in the incident block, by the vertical or horizontal alternative and its boundary slope. The assertion holds through a product collar too. Thus it reaches a wall with the fiber slope of the incident block. On the far side the annulus must return, since the original ends are on the distinguished torus. Any incompressible returning annulus there of this slope is parallel into the wall. Indeed after minimizing at the deeper tori a nonparallel one must start with a nonparallel annulus in the next block. A hyperbolic block cannot provide it. In a Seifert block the starting slope would be its fiber by the annulus classification, contrary to the JSJ mismatch. The excluded zero orbifold Euler characteristic bundle with a Klein bottle is impossible in the sphere. Boundary-parallel initial returns can be removed innermost first in this argument.

A parallelism back to the wall cuts out a longitudinal solid torus. The stationary pieces in its interior, if any, can meet its boundary only on the returning strip on the wall. They would be parallel annuli there, by injection and the longitudinal direction, contrary to the minimized stationary position. A stationary torus parallel to the wall has already been set aside. Taking innermost returns among the regular annuli therefore removes these intersections off the stationary surfaces. We may move all remaining nonregular sheets along. This proves the assertion about the inner walls.

In the incident block cut at the stationary vertical pieces. The same classification, now with the prescribed fiber slopes, puts the system in vertical position. For a boundary parallelism choose its actual side and use a narrow vertical collar of the corresponding fiber strip. In a solid torus or a product obtained by a cut the same choice is available. For several annuli one can cut at the essential ones and use nested collars on the parallel ones, or successively cut at an already vertical annulus. We give the relative detail since the two incident pieces must not make independent slides of an endpoint. Work in the piece now being straightened, \textbf{after} cutting along any already vertical sheets. Its rounded boundary tori are fibered. A free-boundary straightening of the next annulus can be followed by a boundary motion taking its final boundary fibers to the required ones in their orders, extended by a fiber-preserving isotopy in the collars. The endpoint map of each torus is isotopic to the identity and takes the indicated fibers to fibers. As in \sref{sc:13.3}{\S{}13.3} adjust this endpoint map to a fiber-preserving one through maps preserving the final marked fibers. Extend the adjustment on a product collar keeping the final vertical annuli vertical. At unmarked tori there is no restriction.

Write $g_t$ for the resulting path of boundary maps starting at the identity. On a product collar with depth $0\le z\le1$, postcompose at time $t$ with the map $(x,z)\mapsto(g_{(1-z)t}^{-1}(x),z)$. This keeps the boundary fixed throughout. At the final time replace this collar map, by isotopy rel the two ends, by a fiber-preserving collar map as proved in \sref{sc:13.3}{\S{}13.3}. Choose the collar beforehand where the straightened annulus is vertical and a product in depth. The new final annulus is vertical and has the required boundary. The argument is on each cut piece, so already prescribed stationary faces are fixed pointwise on gluing. This proves the lemma.\qend

There is still a planar counting issue. A sheet in one region can have an unbounded number of regular annular neighbors. We now retain a smaller copy of each needed region and forget those unmarked adjacencies.

In the base disk of each piece cut at all the vertical arcs of the regular annuli. These are disjoint, proper, with endpoints at the outside. The regions left are disks with subsets of the sites. Include disks with empty subset. In the product case cut the annular base first at the spanning tests. Mark as retained every region meeting a site, a nonregular sheet, a prescribed exterior interval, a kept test, a required stationary portion, or a bounded portion of the event data. More precisely a sheet in the cut region is disjoint from all the vertical annuli and so lies in a single resulting piece. Use that piece. Prescribe small intervals containing the ends of its traces and the portions of the face on which the nonregular drawing lies. The bounded part at an event can be confined between the nearest ordinary circles. At the end of an annular run meeting a nonregular sheet keep the contact interval on the nonregular side. The stationary projected arcs and circles are disjoint from the regular arcs, and they and their collar intervals can be kept. Subdivide the kept tests and the actual exterior intervals at the bounded incidences. Ordinary ends of regular arcs are in the interiors of the \textbf{forgotten} test strips, so cannot subdivide these prescribed exterior or kept intervals arbitrarily. All the numbers of prescribed portions and retained regions are bounded in this way.

Inside a retained base region take a smaller disk with the same sites, touching the rim in just the prescribed intervals, in their cyclic order. Keep the stationary drawing inside this copy with its indicated boundary values. This is accomplished by a collar of the unused parts of the boundary, tapering it to zero at the prescribed intervals and making it sufficiently thin off the stationary drawing. Use the inverse image of this operation, extending by the identity beyond sites. The nonregular sheets can be put inside the smaller footprint so obtained. Their boundary uses only the prescribed intervals, so the collar can be chosen off the sheets, or the copies can be reduced by a product isotopy. Keep the relevant relative compression neighborhoods in that copy too. It is homeomorphic to the old retained piece with its specified intervals. The point of the trimming is that its boundary no longer has to record every old unused corner. Each footprint is an allowed smaller ambient piece, since it comes from a cut by the test system and has a subset of its sites. The empty-site footprint is a regular solid torus.

Glue the original pieces along the test strips. The regular annuli continue through matched ordinary circles as annuli over paths in the original planar base or as tori over circles there. These paths and circles are embedded and mutually disjoint. At an unmarked contact the matching is precisely a common vertical fiber. They avoid the interiors of the smaller footprints, the actual exterior and the kept tests. The path ends are at the bounded terminal contacts, and a circular trajectory without contacts is an entire surface component. Thus the number of these paths and circles is bounded. Even a path running many times along a footprint can be recorded as \textbf{one arc} with its two ends, because of the collar just taken. There is no requirement to keep all its crossings with the old test strips.

On the top itself a string of parallel marked circles with nothing in its intervening annuli can be shortened to one circle. For two colors temporarily retain one of each present there. This changes no support for essential compression classes. A curve avoiding the remaining circle either lies in an incident piece with a lengthened collar, or can be pushed into such a piece. The intervening annulus itself has nontrivial fiber as core and supplies no compression. The same reasoning applies to simultaneous representatives of disjoint curves. When dropping one test recompute the consecutive parallel classes after dropping its color. For the union support forget ordinary colors. No alternating word of colors is needed, and no compression region attached to a surviving support has changed except by collar length. There is no alteration of the surface itself, its stabilization or its sign.

\section{What is bounded and what can be fixed}\label{sc:14.6}

The remaining planar drawing includes the disks with prescribed intervals, their sites, the prescribed stationary subdrawing and any kept tests, the graph portions at the bounded contacts, and the bounded family of arcs and circles in the complementary surface. In representing a bounded singular portion on a forgotten face use a short substrip between the ordinary circles, or an end strip if it reaches that end. Keep the band data and the two offset drawings in these strips. They can be taken disjoint from the open trajectories, by retaining contacts first. They require only a bounded number of intervals and a bounded graph on each corresponding annulus. One can now list the planar drawings up to oriented homeomorphism fixing all the prescribed parts. Use the cyclic orders, regular neighborhoods and complementary planar surfaces, with the indicated incidences and site labels. Test the prescribed subdrawing by cutting the surface, and choose an identification with it first. A matching homeomorphism can be made the identity on that subdrawing, on prescribed end intervals and on the site boundary circles. Lift in the product section, fixed in the circle coordinate, and extend by the identity beyond the sites. This acts trivially on the stationary surfaces there. The argument also works in the annular base for a product. For a solid torus cut at a meridian disk there are no long strings.

In a footprint keep its whole boundary fixed and the old cuts there pointwise. The latter inject by cutting at essential circles or proper arcs. Use \sref{st:6.2}{Lemma~6.2} and \sref{st:7.1}{Proposition~7.1} for the actual remaining sheets, their fronts, lower splittings and comparisons. These are the data \textbf{before} the bands at the incidence are put back. For example a nonorientable support may need its own smaller splitting even when there is no geometric disk at the marked top. The maximal bodies are taken on its horizontal double. If there was no trimming, use the original smaller cut regions with these same markings. Maps on the footprints fixed on their whole boundary and on the prescribed cuts glue directly. The planar identification and these maps therefore give models rel the entire boundary of the working chamber. The positive-width annulus retained in a change of tests has its whole isolated one-site side off the other test. Keep this side with its actual attaching position. Even if annuli are forgotten on the other side the surface in the retained one-site piece is available for a calculation there.

\assertion{\sref{st:14.4}{Proposition~14.4}.\label{st:14.4}} Given twist bounds at positive widths, we can compute covering lists of marked supports for \sref{sc:14.1}{\S{}\S{}14.1}--\sref{sc:14.3}{14.3}, including the active sheets and expansions of \sref{ch:7}{Chapter~7}. They retain the required placements at positive-width tests. We allow redundant markings. At a forgotten annulus we need never decide whether adding crossings realizes a shortened drawing. Each imposed relation still requires genuine terms with the same output.

The supports control the lower values. \sref{ch:16}{Chapter~16} treats the matching of supports to listed terms and the use of redundant drawings.

\chapter{Large winding}\label{ch:15}

A full twist of the through arcs on a testing annulus can change both of the adjacent boundary slopes. It cannot in general be undone by a permitted homeomorphism in a chamber comparison. We give a recursion at a position with large winding. Its elementary step is an isotopy across a disk ending at a gap of a core circle of the annulus. The step changes the width of the position. It is never counted as a switch of a splitting.

Here is the difficulty. With several possible disks the step has to give consistent comparisons for all choices. In \sref{sc:15.2}{\S{}15.2} we make a graph of the choices, including the compressions supported away from the trace. \sref{st:15.1}{Lemma~15.1} provides enough disks and enough paths in this graph. We prove it by bounding the boundary slopes that could obstruct the construction. We then use the graph to extend the costs of \sref{ch:14}{Chapter~14}. The exceptional two-strand move accounts for the second coordinate in the induction.

\section{The order}\label{sc:15.1}

Use the only unbounded positive-width situation left in \sref{sc:14.4}{\S{}14.4}. The testing annulus $A$ separates the isolated site from the other sites. It is disjoint from the stationary cuts. The rim slope at $T$ is not the fiber slope $f$. Each incident piece $U$ has a new torus $T'$ made of a copy of $A$ and the strip of $T$ on that side. It is irreducible with incompressible torus boundary, or is a solid torus with $f$ nonmeridional. The stationary cuts in $U$ are away from $T'$. The same notation is used if some other chambers have already been cut off. Use the ambient $U$ before these stationary cuts when taking boundary slopes.

Here is an intrinsic origin for winding. Use the torus $T_A=A\cup Z$ on the isolated-site side with its strip $Z\subset T$. Round and push it slightly inwards. In $H_1(T_A;\mathbb R)$ give the two primitive generators of the inclusion kernels into the complementary sides in the sphere length one and make them orthogonal. They are a basis by Mayer--Vietoris, since the two sides have first Betti number one by duality. Their signs are immaterial. Write
\[
             \ell(x)=\langle x,f\rangle/\langle f,f\rangle .
\]
Choose an orientation of $f$ and order the ends of $A$. Direct all through arcs from the first to the second end. Close each across $Z$ by following its rim from the latter endpoint back to the first fiber and joining to the initial point on that fiber. Use the mean of the two simple joining paths as a rational chain, or the constant path for a common point. Average this closing path also with the reverse of the one constructed starting at the other end. The rim arcs across the strip are the prescribed spanning arcs in minimum position. Apply $\ell$ to the closed cycles and take their mean. Use the absolute value $w$ of this signed mean. Take $w=0$ at width zero.

The number $w$ is preserved by the transports of \sref{ch:13}{Chapter~13}. Such maps extend over the sphere, and the end order or fiber direction only affects signs. The small motions in that chapter carry the actual endpoint and strip convention. In a fixed drawing modulo twist, one full twist adds one or subtracts one from every signed displacement. Thus the possible $w$ have bounded denominators, effectively by the finite reference drawings. Use an integer multiple common to those denominators when ordering by $w$. At a regular position use lexicographic order $(d,w)$ with $d$ the width. Use the maximum over resolutions on an edge or a square.

A full twist also acts as the annular shear on every $T'$ at its outside cut. In particular on an essential rim of slope $\alpha$ it adds $\pm\Delta(\alpha,f) f$ in consistently directed coordinates. Here $\Delta$ denotes absolute determinant. This holds even at an unresolved diagram, using the outside offset for that side. All fixed constants between the signed winding and the respective shear parameters are computable by using one representative of each drawing modulo twist. Differences between the signed windings at the positive-width resolutions of one diagram are bounded by the same observation, since there are at most two events and every through arc gains the same turn. Disk components irrelevant to this count can be pruned. Even in the presence of a visible compression one can discard unmarked disk circles for the \emph{count} and keep any required routes around them when doing the disk comparisons.

We will use three computable thresholds $b_0<b_1<b_2$ for positive width, respectively at vertices, edges of equal width and squares. Above the threshold use the high rule below. Choose the first to dominate the estimates of \sref{sc:15.3}{\S{}\S{}15.3}--\sref{sc:15.6}{15.6}. Choose the others successively large enough that at a high edge all maximum-width ends are high, and at a high square all the maximum-width corners and incident equal-maximum edges at them are high. This is possible by the bounded differences. A strictly width-decreasing edge with high upper vertex always uses its upper-vertex step rule, in either direction. The other incidences use \sref{sc:14.3}{\S{}14.3}. In a given order treat vertices before edges before squares. In particular a square all of whose resolutions have smaller order can be used at a vertex.

\section{Steps and common diagrams}\label{sc:15.2}

Choose a core $c$ attaining \sref{eq:14.1}{(14.1)}, called a latitude here. Put a copy at each outside cut. At $d\ge 2$ use a disk with one arc on the outside sheet and one interval of $c$ between successive hits, with interior off the sheets, in the corresponding $U$ cut at the stationary surfaces. Call it a step disk. Its surface arc can be boundary parallel. The disk permits pushing a strip of the top through $A$ in a little collar of the interval. In the giving cell one cuts along the surface arc, and in the other one receives a band. On $A$ this is the saddle switching two strands. There is a core in the strip meeting the result in $d-2$ points. The whole position after the step, even with one or two other events still unresolved, has width at most $d-2$. Indeed the core can be drawn at the performed strip missing the other events. For $d=1$ use no step disks.

Here are local details of the isotopy. The chosen interval is on the \textbf{open} annulus. The two hits need not be on different rims of the outside sheet. Join the interval at the outside offset to the original face by the rectangle of the face collar. The short sides are on $H$, since the two strands are products near the hits. Append this rectangle to the disk and round, keeping the arc of the enlarged disk on $H$ in the interior of $H$. One can do this even for a disk initially constructed in a torus collar along a portion of an exterior rim. Push the arc into the sheet, leaving the two feet on the open face, and push the open disk off the torus. The disk used in the construction now meets the testing faces just at the interval, with interior disjoint from the top.

A thin strip along the surface arc can be drawn toward the interval through this disk. To see the saddle take a small product normal to the disk. Along its surface arc the product is a strip of $H$, and along the interval a strip of the face. The chosen positive transverse direction at one foot determines that at the other by this product, also for a one-sided top. First bring the surface strip up to the face on the giving side, leaving two transverse ends. Pass its middle through the face. In longitudinal and transverse coordinates $s,t$ on the strip, a local choice of normal height during the crossing is $\lambda-s^2+t^2$ with $\lambda$ decreasing through zero, up to reversing the normal, interpolated on the ends where it is monotone. The old two strands are replaced by the two long sides of a thin rectangle about the interval, connected to the old strands \textbf{on the same side of the core}. The old core now passes between these sides. No other part of the trace in the core neighborhood has been moved. This gives the asserted decrease of two at this core regardless of how the trace joins up away from it. In particular it does not require two through strands at a nonmaximum resolution. The strip isotopy fixes the prescribed exterior collar. By taking products on disjoint disks and rectangles one obtains independent parameters for the simultaneous placements below.

We specify placements to be used for simultaneous steps. Put them at close successive offsets of $c$ in $A$, using the same order at both feet of each step on the through strands they share. Require disjoint strips on the surface. In one cell require disjoint disks at these offsets. In two different cells either common offset order is available. One local check is as follows. On a product near a regular hit take coordinates $x$ along the latitude, $t$ the offset in the face and $z$ the normal to the face. The strand on the face has $x=0$, and the top near it is $x=0$ in the product. Use small distinct $t$ values for the steps. The extended feet on this top use strips $t=$ constant going respectively to the positive or negative outside cut. In each given cell the ordered positions at that cut can be carried a short distance on the boundary of the sheet and extended in its collar. On opposite sides the interiors of the strips use opposite signs of $z$. The same $t$ order at both feet is available even if the two prescribed intervals coincide, since the interval lies in an orientable annulus with the two offsets chosen from its end order. This construction also places any one further step in the other cell before or after a whole ordered collection in the first cell. It does not assert that arbitrary intersecting disks on the same side can be simultaneously placed. Use an edge for each such placement of a pair. After any nonempty subset has been performed the width estimate still holds, even with the other steps unresolved, by taking the core at a performed strip. We give one additional internal edge in \sref{sc:15.6}{\S{}15.6}. A compression is compatible with a step if it can be carried off its surface strip. Its boundary class survives the step. It suffices to use the original global disk with that boundary class, transported by the isotopy. For an actual compression used within the same cell one can also remove interior circles against the step disk.

For a position, edge or square form a graph $L$ with the carried disks $G$ and the steps, with the stated disjointness and placement edges. A vertex of the common graph at an event uses the actual outside sheet before any changing bands are restored. Thus it is usable on each resolution. In the absence of a visible disk of \sref{st:14.1}{Lemma~14.1} this is the join over the two incident pieces, with additional independent disk factors if necessary. Use the cut regions in a given $U$ as one factor, ignoring portions of the stationary system with no moving top. At a regular diagram the latitude is unique up to motion after pruning trivial circles, with its hits following the through arcs. Cut along the through arcs. In the resulting rectangles the nonspanning arcs cut off end disks, and a joining arc across the remaining disk has just one class with sliding ends. The motion of the foot along its strand extends over the strip. Retain actual placements and regular motions when transporting step data.

We need the following estimates.

\assertion{\sref{st:15.1}{Lemma~15.1} (incident factors).\label{st:15.1}} Above an effective winding threshold, in the absence of the visible compression of \sref{st:14.1}{Lemma~14.1}, both incident factors are nonempty on the outside data. At a regular ordinary position each incident factor is connected, using also \sref{sc:15.6}{\S{}15.6}. At an ordinary edge of equal maximum widths the two nonempty factors therefore give a connected common graph even without the extra edges. At a square only nonemptiness is needed. At a fixed peak one needs just nonemptiness of both factors at a regular position and of the common graph at an edge.

The last assertions about joins follow from the definitions. The proof of the slope and connectedness assertions occupies \sref{sc:15.3}{\S{}\S{}15.3}--\sref{sc:15.6}{15.6}. The separate connectedness of the isolated factor at a regular ordinary position will be important for changing tests.

\section{A normal slope estimate}\label{sc:15.3}

We record carefully what disk hypothesis we need. First suppose $U$ has incompressible boundary. The torus slope on $T'$ of sheets in the following situations belongs to an effective finite set. Other boundary data are taken from finitely many prescribed slopes and counts. Ignore removable disk caps on trivial rims. The essential rims on $T'$ form an efficient parallel family, meaning that they meet $c$ minimally and coherently as unoriented parallel lines.

\begin{enumerate}
  \item A system meeting $T'$ has no geometric compression and no boundary compression at $T'$ with interior missing the system. Use essential boundary arcs for the latter. Nonorientable components are allowed.
  \item A connected orientable sheet $R$ has at least two essential rims on $T'$, ordinary compressions on both sides, and no opposite disjoint pair among ordinary compressions and the following boundary disks. Put the rims in straight minimum position on a fixed one-vertex triangulation of $T'$ with edges of slopes $f,e_1,e_2$, each pair of determinant one. Use disks with intervals between successive hits \textbf{on an open boundary edge}. In a pair include intervals originally meeting in one endpoint with disjoint surface interiors, separating the endpoint slightly. We use the absence of such pairs for the straight position with the other prescribed caps removed. The sides at the gap sectors on this torus are consistent. This condition will hold from a separating ordinary top when the active sheet has all the essential rims.
\end{enumerate}

Here and below straightening can be done with $c$ straight too, by cutting along it and straightening parallel spanning arcs with their turns. Fix the marking of the torus up to isotopy throughout. We can place the one vertex off the parallel rims.

\topic{Keeping the other tori.} In the first assertion discard components without rims on $T'$. A test disk can be cleared back off them. After surgery on inessential intersection circles an innermost remaining essential one would give a geometric compression of a discarded sheet, with interior missing the others. There are no intersection arcs from a torus interval at $T'$. The same argument applies to the stationary cuts. Keep all sheets with essential rims at $T'$ together in the first assertion. Remove any trivial disk caps that are isolated by their ball collars. In the second assertion we use the hypothesis on $R$ itself. We specify below when disks for $R$ alone can be cleared off the other sheets.

Use the two-triangle one-vertex triangulation on $T'$ only. On every other boundary torus choose a triangulation in which the prescribed curves are normal and \textbf{each open edge meets their entire union at most once}. For example use separate annular strips around the curves, triangulate the strips by divided rectangles with the curves at middle height, then triangulate the rest off the curves. For this calculation the other rims can first be put at any representative of their isotopy class. There are finitely many possibilities by the hypotheses. Extend to a triangulation of $U$ retaining those boundary triangulations. Relative subdivision away from the boundary can be used so that the six open edges in each tetrahedron are distinct, even where boundary vertices are identified. In particular one may cone subdivided faces in a collar, keeping each prescribed boundary triangle whole, and use an interior cone point for each three-cell. The bottom of any tetrahedron on $T'$ then uses distinct open edges, with possibly distinct edges to the same vertex. All local edge arguments take place away from vertices.

Hold all boundary curves fixed in the one-skeleton argument. There is \textbf{no} disk going to an interval of an edge on the other boundary components, since such a disk needs two distinct hits on that edge. This puts no restriction on other kinds of boundary compressions at these tori. In particular the proof has no step requiring disjoint opposite compressions to stay disjoint under surgery along a common auxiliary annulus.

\topic{The normal list.} We need the slopes at $T'$ of normal and almost normal surfaces whose \textbf{total boundary weight away from} $T'$ is bounded. We give the exact finiteness argument. Jaco and Sedgwick~\cite[Proposition 3.7]{JS} assume only that the \textbf{first} of two compatible normal or almost normal surfaces has boundary confined to the one-vertex torus. Thus, if both meet $T'$ in nontrivial slopes, those slopes are equal or complementary, even if the second surface also meets other tori. Each slope has a unique computable complement in the one-vertex coordinates. This asymmetric hypothesis is useful here.

For each compatible choice enumerate a Hilbert basis for the nonnegative matching equations. An almost normal tube can first be replaced by its disks with the same trace. For an octagon use its exceptional coordinate, with total value one on the desired solutions. Only generators with exceptional coordinate zero or one can occur, and just one has coordinate one in such a decomposition. Let $B$ bound the number of boundary crossings away from $T'$ in the chosen drawings. In a sum of basis elements each term with positive weight away from $T'$ has coefficient at most $B$, by additivity and nonnegativity. Include the possible single octagon generator among the bounded terms too. If any remaining normal summand has nontrivial boundary at $T'$, apply~\cite[Proposition 3.7]{JS} with that summand first and the entire sum second. Only the first has to have all its boundary on the distinguished torus. They are compatible, and their addition uses only the prescribed disk types. This gives a finite list of slopes and complements. Otherwise every unbounded term contributes on $T'$ only vertex links or nothing. A vertex link adds equally to the three arc coordinates and splits off disjointly from every normal family of curves on the torus, so cannot change its nontrivial slope. Enumerate the finitely many bounded sums and read their boundary slopes there. This gives the required effective list. A position obtained by isotopy relative to the one-skeleton has the same boundary weight and slope, even if the arcs within triangles have moved.

In situation 1 take a minimum straight boundary, then minimize interior weight and remove face loops. The usual normalization proof needs only the absence of embedded geometric disks here. An innermost essential face loop or a nondisk piece in an abstract tetrahedron gives a compression, taking a boundary-parallel push from an innermost boundary circle there. A loop trivial on the whole surface uses the disk replacement and ball instead. A return to an interior edge reduces weight. At a boundary edge a return is possible only at $T'$. An outermost return there would give a boundary disk, essential since its interval joins successive straight parallel lines in the torus cover. With only one rim such an interval approaches it on opposite sides, as above. The same argument applies to a disjoint system with the innermost choices and no component in a ball, since the retained components have essential boundary. Finally a normal boundary of length greater than four on a tetrahedral disk gives an edge disk on an outermost such piece, with the same alternatives. These are the ordinary elementary normalizations. Thus the slope belongs to the normal list.

In situation 2 the statement needs an additional argument. We prove it next. It does not follow by calling all boundary compressions spanning disks.

\section{The one-skeleton argument for the restricted boundary tests}\label{sc:15.4}

Keep the entire chosen boundary drawing fixed on $U$ and use its triangulation, writing $K$ in this subsection only for the one-skeleton. Use the disk graph of~\cite[\S{}2]{BDTS} at transverse positions of the sheet. Its vertices are compressions of the punctured sheet off $K$ and disks going to an interval of an edge. Its disjointness edges include two intervals meeting at just one endpoint and coincident intervals with the two open disks otherwise disjoint.

An ordinary compression still essential on the unpunctured sheet is called honest. A disk to a boundary edge is honest too. It is necessarily at $T'$ by the subdivision of the other boundary tori. Its interval spans different rims, since the straight parallel lines of at least two rims are met cyclically along an open edge. Say the sign of an honest disk is its ordinary local side. Even if the sheet is nonseparating these are the two copies of the sheet in the cut manifold. Fix their names at one point of a prescribed rim on $T'$ by the two local sides of the rim in $T'$. The sheet is connected and two-sided, so this names the copies everywhere. All positions and all auxiliary isotopies for the sign argument are relative to this boundary drawing. A loop of such isotopies cannot reverse these names. The surgery argument for one side uses disks incident to the same copy, whether or not the two copies are in the same component of the cut manifold. An edge between honest disks of opposite signs is excluded by situation 2. In particular with a common endpoint on a boundary edge the interval ends can be separated slightly. With a common interval both disks have the same sign there.

Every other vertex gives an isotopy lowering the number of interior edge crossings. For an interior edge disk push off the indicated interval. For a compression inessential after unpuncturing replace the punctured disk by the compression disk, using the ball between them. The rest of the sheet reaches the exterior so is outside this ball. A replacement is allowed to pass over an interior vertex. These moves keep the boundary exactly fixed.

Suppose the graph at every transverse position rel this boundary were nonempty and connected. Assign a sign to each position by induction on the number of interior edge crossings. For an honest vertex use its sign. Otherwise use the sign already assigned at the lower position. We show adjacent vertices have equal signs. During the induction the sign is invariant under regular isotopies, since the graph, signs and lower positions transport under such isotopies.

\begin{itemize}
  \item Disjoint dishonest moves have a common lower result. For disjoint strips this is simultaneous removal. For two disk replacements the two disk sides on the surface are disjoint or nested. In the nested case the larger replacement absorbs the smaller. For a strip with its surface arc inside a disk to be replaced, make that strip move first and then use the cap. If it leaves the disk unpunctured the latter replacement is a regular isotopy. Indeed the ball between the two disks now misses $K$, since its boundary misses $K$ and the connected one-skeleton reaches the exterior. These observations also apply to parallel choices. In each case the comparisons go through lower positions or regular isotopies there. A disjoint honest disk survives a dishonest move with the same sign. Its essential curve or spanning surface arc cannot be inside a discarded disk.
  \item Two interior intervals meeting in one endpoint give the two straightenings of the same three-crossing picture. The one-crossing pictures are isotopic keeping the edge as a set and without further crossings, by the local interval move in~\cite[proof of Lemma 3.11]{BDTS}. This is entirely in a neighborhood of the two disks.
  \item For coincident interior intervals take the disk formed by the two disks along their shared interval. A push to either side gives a disk off the edge, with its boundary parallel to the two surface arcs and off both. A punctured-essential boundary compares the two vertices through this compression, using the disjoint case. In fact one can choose such a boundary. If the simple closed curve made by the arcs is essential on the sheet, either push works. If trivial there, use the side enclosing the original disk and the two punctures at the feet. It is essential on the punctured sheet, since the other side reaches the boundary. The pushes are made inside the cut manifold at the sheet, using the two normal directions of the disk with the interval as diameter.
\end{itemize}

This proves the sign assignment. For the contradiction choose one ordinary compression on either side at a common starting position. Their interiors can avoid the finitely many vertices. Shrink each in its own neighborhood until it misses $K$ and is honest in a transverse position. The isotopies avoid the vertices, and after perturbation only simple tangencies at open interior edges change the weight. At a tangency the higher picture has the interval move to the lower one, so the two positions have the same sign. The two resulting signs would have to coincide, which is impossible. This argument needs no isotopy avoiding the vertices between placements having different vertex sides.

Consequently some position has empty or disconnected graph. The empty case gives normal disks by the elementary face and edge argument of \sref{sc:15.3}{\S{}15.3}. For the disconnected case we record explicitly why the fixed boundary convention causes no problem with~\cite[Propositions 4.1 and 5.1]{BDTS}. The sheet is connected, two-sided and orientable, with essential rims on an injective torus. It cannot lie in a ball. The ambient manifold is orientable, irreducible with incompressible boundary. Use their graph of compressions and edge disks, with sides on the two copies after cutting. At a boundary edge only a half disk of directions is available. No passage of a foot over a vertex is needed.

Here is also the passage to the tetrahedra directly. All disks on any one local side are connected by the same-side surgery of~\cite[Lemma 2.12]{BDTS}, or the argument of \sref{sc:7.6}{\S{}7.6}. At an interior interval take parallel copies and at a boundary interval use parallel copies in the half tube, retaining their order at the ends. In the latter case the intervals of the two representatives can also be left coincident and only the interiors of the strips separated. Thus opposite components give the two signs, with no opposite edge. Shrink a disk of each sign separately, as in \sref{sc:4.4}{\S{}\S{}4.4} and \sref{sc:9.5}{9.5}, into a tetrahedron, keeping the one-skeleton and the boundary curves fixed. At a boundary interval use the prescribed interval itself. A surface arc in a small half disk about one of its ends can turn to any incident sector while its foot stays fixed. Take the path between the two shrinkings and keep all tangencies in the open interior faces. A return in a face or an essential face circle gives a witness, of only one possible sign. Neighboring active levels have the same sign by parallel offsets. At an inactive level clean the trivial circles by \sref{sc:9.3}{\S{}9.3}. The ball between the two disks misses the one-skeleton since its boundary misses it and the one-skeleton is connected to the exterior. The cleaned picture is unchanged across a single inactive change, and a witness at an adjacent active position is a local disk in the cleaned picture by offsets. At each end one has the shrunk disk as well. Hence some cleaned position has both signs locally, by the one-parameter argument of \sref{sc:9.5}{\S{}9.5}. Every local compression is genuine by cutting at arcs on the punctured sheet, and local edge intervals are actual intervals. There is no local opposite edge.

Disks from different tetrahedra can be used disjointly off their allowed intervals. Hence there is just one tetrahedron with local disks, and its local complex is disconnected. Apply~\cite[Lemmas 5.6 and 5.7]{BDTS} in the abstract tetrahedra. This gives triangles and quadrilaterals except for a single octagon or an annulus obtained by tubing two normal disks. These local tests use the open edges of each tetrahedron, which are distinct, and avoid the vertices. Thus identifications at vertices of the two prescribed boundary triangles do not alter the argument. The resulting slope is on the finite list. This proves situation 2 with precisely the restricted use of boundary disks in \sref{sc:15.3}{\S{}15.3}.

\topic{Solid torus substitute.} Retain the meridian slope as a separate value. At any other slope use a meridian disk meeting each essential rim minimally. At any regular position with a nonempty set of such rims, a circle essential in a sheet gives a visible compression by innermost surgery. Otherwise remove the trivial circles. An outermost arc gives a disk with interval between consecutive hits on the meridian. For two or more parallel rims the ends lie on distinct rims. For a single rim the arc approaches its opposite sides, and is essential. This proves the substitute for situation 1.

For a connected active sheet in situation 2 use intervals on this meridian in place of the triangulation edges. Shrink an ordinary disk of each side, separately, off the meridian disk, keeping the essential rim positions. Along the resulting generic path every regular position has at least one of the visible choices just proved. At a given position use parallel copies of the meridian disk to compare disjoint witnesses, as in \sref{st:4.2}{Lemma~4.2}. More explicitly the same collection of innermost essential face circles and outermost consecutive arcs can be used in parallel levels of a transverse product. The boundary curves and surface arcs of the witnesses are disjoint after separation, and any intervening interior intersections can be removed by innermost surgery. At a single tangency use the two offsets of its entire saddle or center level. Choices at opposite offsets give disjoint witnesses as well, using parallel intervals on the meridian for the arcs. At the shrunk ends compare also to the ordinary shrunken disk off the meridian. Without an opposite disjoint pair all these signs would agree. Hence there is an opposite pair using ordinary disks and the stated meridian intervals. If both intervals are used, they are in distinct gap sectors by their signs. In comparing them with the latitude below we can use a meridian of a fixed slope in straight position. No almost normal theorem on a boundary-compressible manifold is being invoked.

\section{Proof of the estimates apart from a cyclic pair}\label{sc:15.5}

Use a maximum diagram with $d>0$ and an outside torus $T'$ of either incident piece. At an event this is the diagram at \textbf{that offset}, with $d$ intersections with the latitude. It need not itself have $d$ through arcs. The number of rims is bounded by the incidence count of \sref{sc:14.4}{\S{}14.4} in the absence of a visible disk. The other torus slopes and counts, and the topology of the sheets, are bounded. Use $G$ and the steps of \sref{sc:15.2}{\S{}15.2}. We first prove nonemptiness.

If a contractible rim off $c$ belongs to a nondisk sheet, use an innermost such rim for a peripheral compression, removing intervening caps. It is disjoint from all ordinary disk boundaries and can be kept away from every step, since the steps have feet elsewhere. If the torus drawing is inefficient at $c$, take an innermost bigon, with the part on $c$ a single interval and the rim part having no other hit. Indeed cut at $c$ and take an outermost return in the cut annulus. Closed contractible rims inside the bigon are disk caps after the preceding alternative, and one can push past their ball collars. A collar of the rim arc now gives a step disk. This is also sufficient for connectedness. The strip can be used disjointly from all ordinary disks and with any other step. At common feet offset the short bigon strip toward the side of $c$ containing the rim segment, and the other disk the other way. Both feet admit the same order. Use the short surface collar on the rim segment and the ball collars for disk caps. Thus the bigon vertex serves as a cone. In particular if $d=1$ this alternative cannot occur.

In the efficient case let $k$ be the number of essential rims, all of slope $\alpha$. Then
\[
                         k\Delta(\alpha,f)=d.
\]
For an ordinary top $k$ is even. The whole collar of this torus before cutting at the moving sheet lies in the chamber. At every rim the local sign changes, and a transverse circle meeting each essential rim once has an even number of changes. Disk caps off the latitude can be set aside. Use a meridian rim separately in a solid torus. We can also exclude the case of longitude there at sufficiently large winding. For a longitude the meridian determinant has absolute value one, whereas the signed determinant changes by the nonzero integer step $\pm\Delta(\alpha,f)\det(f,\mu)$ at each full turn, with $\mu$ the meridian.

For $k\ge2$ an individual disk spanning consecutive distinct rims can be made to use any specified gap of $c$ at that pair in that sector. Move its ends on the two rims and take whole turns at one end to obtain the correct arc in the annulus. The motion extends over the boundary and the sheet collars. It is used to position a \textbf{disk} with the sheet kept setwise. Funnel the result back off cap collars at the indicated interval. A boundary compression returning into the same rim on one side gives an ordinary geometric compression by adding the disk of the return in the gap, unless its surface arc is inessential. Therefore in an empty factor the system at $T'$ satisfies situation 1 of \sref{sc:15.3}{\S{}15.3}. One can clear stationary sheets by disk surgery, and retain together all components reaching the torus as in that subsection. This bounds its slope, which is impossible at sufficiently large winding.

\topic{One essential rim.} This is needed only for the geometric calculation. Assume no geometric compression. Use the component with that rim, leaving any rims on the other tori at their prescribed positions. A boundary compression at $T'$ must span from one side of its single rim to the other. Cutting along its surface arc removes a one-sided band and replaces $\alpha$ by a neighboring slope of determinant two. For a coordinate check write $\alpha=(1,0)$ on the torus and lift the transverse arc in the annulus cut at $\alpha$. If the longitudinal displacement of its endpoints is strictly between $j$ and $j+1$, the boundary surgery has transverse coefficient two and longitudinal coefficient $2j+1$, up to simultaneous signs. Indeed the two parallel copies cross in the same transverse direction and the two connecting rim segments close the displacements by the two neighboring integers. The feet approach opposite sides on the same rim, giving one new rim. There can be no component separated by this cut, since a separating arc on one rim would give two new rims. The Euler characteristic increases by one. Any geometric compression afterwards would persist on restoring the band near the boundary, since attaching a surface band injects on fundamental groups. Thus this process continues with geometrically incompressible surfaces and ends at a slope from situation 1, or at a meridian in a solid torus. Its length is at most $1-\chi$ of the initial surface. Each change is supported at $T'$, so the same finite list of boundary drawings on the other tori suffices throughout.

The sequence has no backtrack. To check this keep successive changes in consecutive collars. Each intervening two-rim surface between successive tori is the elementary one-band cobordism. The boundary disk across its band from either end is read by the same transverse-arc calculation, with the two slopes interchanged. For a backtrack the two disks facing the intermediate torus use arcs with displacements in the same open unit interval in coordinates of that rim. They can be matched by sliding the endpoints together, remaining distinct on the circle, and by the annulus arc isotopy. Joining gives a geometric compression of the banded surface. To check essentiality, view just the second cobordism as the collar of its final rim with a band attached, so that the other boundary is the intermediate rim. The part of the joined disk boundary in this cobordism is a co-core of the band, with its ends on the intermediate rim. A closed curve running once lengthwise through the band and returning in the collar of the final rim meets that co-core once. It misses the other part of the disk boundary, which is in the first cobordism. The intersection on the original surface is therefore one modulo two, which is impossible for a disk-bounding circle. This contradicts geometric incompressibility at the start of the two changes.

For clarity the slopes in a fixed nonzero parity class with determinant-two adjacency form a tree, as also in~\cite[\S{}3.1]{Bart}. Fix a target slope $u$ in the class. At a different vertex $\alpha$ take coordinates $\alpha=(1,0)$ and $u=(r,m)$ with $m>0$ even and $r$ odd. The neighbors are $(2j+1,2)$. Exactly one has smaller determinant with $u$, since
\[
          |(2j+1)m-2r|<m \quad\Longleftrightarrow\quad
                         j<r/m<j+1 .
\]
No equality is possible. This gives connectivity by descent and excludes a cycle by taking a maximum on it.

Use now coordinates with $f=(1,0)$. Adjacent slopes $(x,y),(x',y')$ different from $f$ have
\[
                  |x/y-x'/y'|=2/|yy'|\le2 .
\]
If the path avoids $f$, the finite terminal slopes and length bound the original ratio effectively, with $|y|=d$. For $d=1$ there is no path through $f$ by parity. If the path does go through $f$, its first step is the unique decreasing neighbor for this target. In the coordinates with $\alpha=(1,0)$ and $f=(r,d)$, a gap of $c$ has displacement $r/d$, precisely the interval giving that neighbor. The boundary disk can be moved to a step with that interval. Clear it back off the stationary cuts and discarded sheets as in \sref{sc:15.3}{\S{}15.3}, keeping this interval. This proves nonemptiness in the one-rim case too. The argument uses only a first disk in the original piece, with no assertion of uniqueness of the final surface after a sequence of band removals.

\topic{Connectedness at an ordinary regular position.} We are left with $k\ge2$ and efficient essential rims. The following details explain why a possible failure of connectedness would force a strong ordinary sheet. A spanning disk on a sheet between two distinct rims gives an ordinary compression on its side unless that sheet is an annulus. Use the third boundary of a pants neighborhood of the two rims and its surface arc. A disk for this curve is given by the complementary gap cut open along the spanning interval, with two copies of the disk. If the curve bounds a disk on the sheet, that sheet is an annulus. For a compressible sheet same-side disk surgery then joins the spanning disk to ordinary compressions. Even if the displayed disk touches the strip, surgery of a same-side compression against subdisks away from the interval gives a disjoint one as in \sref{sc:7.6}{\S{}7.6}.

For an incompressible annulus with such a spanning disk the disk cuts the annulus to a disk parallel to the gap cut along the interval. The ball between them and the reverse strip give a longitudinal solid torus bounded by the annulus and the gap. The disk at a given interval there is unique up to the allowed motions. A meridian prescribes the turn on the annulus and then disk uniqueness applies. The disks can be taken in parallel at the different intervals. Other sheets cannot obstruct this argument in the presence of a spanning disk with interior off them. After cutting open the gap the ball contains no sheet reaching the exterior elsewhere, and removable disk sheets can be pushed into their caps. If a single annulus has available products on opposite gaps the manifold is a solid torus with longitudinal rim slope, already excluded. A sheet with only these product disks therefore gives a connected factor.

Disks on different sheets are joined by disjointness. Their interval endpoints cannot coincide on different sheets. Any boundary motions in the preceding argument for one disk can be made before placing a disk at a different sheet, and interior circles are removed by surgery. Ordinary disks of one sign on a sheet are connected. Consequently a disconnected factor requires \textbf{one} sheet with ordinary disks on both sides, no ordinary opposite pair on it and no disk on the other sheets. The other sheets then inject in the uncut piece. Indeed apply the maximal neighborhood and negative boundary argument of \sref{sc:7.3}{\S{}7.3} to the active sheet with no ordinary opposite pair and the inactive sheets with no compressions. The old cuts inject too. Thus we can test the active sheet alone with the given rim intervals, clearing the other sheets by surgery whenever those intervals miss their rims.

If another incompressible sheet meets $T'$ essentially, it either gives the finite slope estimate of situation 1, or is a parallel annulus. This follows from the return and pants arguments with at least two rims of that sheet. If it has only one, its two-sidedness excludes the one-sided band. Apply this statement to the sheet by itself. An innermost parallelism with no active sheet in it gives an available step, contrary to the assumption of disconnection. In using innermost parallelisms one may first ignore the disk caps. Any other inactive sheet inside such a longitudinal solid torus with essential ends on its strip is again a parallel annulus, and a closed injective positive-genus sheet there is impossible.

In the remaining case take an innermost parallelism containing the active sheet. Inside it all the active rims lie on a proper annular strip and are longitudinal. No other torus boundary can be involved. There are no further inactive sheets in the way by the preceding innermost choice. Use a meridian meeting these rims once each in a \textbf{linear} list on the strip. Their number is positive and even since crossing the closed meridian returns to the original sign. At every regular position of the active sheet there is an essential circle witness or a spanning witness on an interval internal to that list. For the latter assertion a noncrossing matching of the points in a linear list has a consecutive pair, and one may clear inner trivial circles. Run the independent shrinks and the parallel-witness argument of the end of \sref{sc:15.4}{\S{}15.4} in this solid torus. The two ordinary disks can indeed be taken inside, as they miss the bounding annulus. We obtain a disjoint opposite pair, with any spanning intervals in the linear list.

One interval of such a pair can always be moved to a specified latitude gap. For two gaps in distinct sectors which form a proper subchain of a circle, do it simultaneously. Match the endpoint positions in their orders on each rim. At a shared rim the two endpoints are distinct after an arbitrarily small offset and can be placed at either prescribed pair of distinct points. Correct the integral turns along the chain, beginning at one end and choosing the turn on each next rim. This realizes the required pair of intervals at ordered offsets of $c$. These motions use torus and sheet collars and leave the active sheet setwise fixed. Hence the disjoint pair joins the two signs of the factor in the linear case, a contradiction.

Finally suppose all essential rims belong to the single active sheet. For sufficiently large winding it cannot have the finite slopes of situation 2 in \sref{sc:15.3}{\S{}15.3}. Thus we have an opposite pair among ordinary disks and the prescribed edge disks there, or using the meridian in a solid torus. With at most one interval or with any proper chain of sectors the same positioning argument gives connectedness. Opposite intervals lie in different sectors by their signs. The only missing case is the pair of sectors running all the way round the torus when there are just two rims.

\section{The cyclic pair and the extra edge}\label{sc:15.6}

Write $\alpha=(1,0)$ and $f=(r,m)$ with $m>0$, using coordinates $(x,y)$ directed so $\alpha$ crosses the annulus from the chosen first to second end and $f$ is in increasing transverse direction. The two rims are at $y=0,\delta$, $0<\delta<1$. Direct the gap arcs successively across those heights and to the next lift of the first. Let the lifted endpoint $x$ coordinates be $a,b$ on the first arc and $u,w'$ on the second. Separate the endpoints on each rim. The integer
\[
                    t=\lfloor w'-a\rfloor-\lfloor u-b\rfloor
\]
is invariant under a motion of this pair with endpoints kept distinct. It is independent of the lift choices. It suffices as well. Translate the lifts to have $0<u-b<1$. Then $t<w'-a<t+1$. These two strict linear conditions give a connected set of endpoint data, and spanning arcs with the same lifted endpoints are isotopic rel ends. The motions extend over the torus preserving the rims and over the sheet collars. We are thus comparing placements of the actual pair of disks, without changing the sheet or making an arbitrary replacement of its two surface arcs.

For two intervals of $c$ the sum of their displacements is $r/m$. For the straight boundary edge intervals used in situation 2, the sum is a convex combination of the two ratios $x/y$ of the corresponding edge vectors, with weights $\delta,1-\delta$. A shared endpoint can be perturbed by as small an amount as necessary. In the solid torus use the fixed meridian slope for both intervals. We have the following alternatives.

\begin{itemize}
  \item If $m>1$ put $j=\lfloor r/m\rfloor$. The nonintegral ratio $r/m$ is at distance at least $1/m$ from the integers. For every fixed edge $e=(x,y)$ other than $f$,
\[
                      |x/y-r/m|=\Delta(e,f)/(m|y|).
\]
Here $|y|=\Delta(e,\alpha)$ grows without bound under the indicated shear. The same holds for the meridian when it is used. Thus all the ratios lie strictly between $j$ and $j+1$ at sufficiently large winding. Since $w'-a=(u-b)+(b-a)+(w'-u)$, the integer $t$ must be $j$ or $j+1$. Both occur for ordered offsets of intervals of $c$. Choose initially two successive intervals with $u=b$ on the second rim. Offset the second by a little positive or negative amount along $\alpha$. The reduced value of $u-b$ is then near zero from above or one from below respectively. The other foot is distinct before the offset since $r/m$ is nonintegral. This realizes both integers.
  \item For $m=1$ take the transverse basis vector to be $f$, so $r=0$. Write $\alpha=\alpha_0+n f$ for a fixed initial direction $\alpha_0$ and the integer shear coordinate $n$. For a fixed direction other than $f$ its coordinates now have the form $(p,q-np)$ with $p\ne0$. Its ratio lies in $(-1,0)$ at large positive $n$ and in $(0,1)$ at large negative $n$. Two opposite edge disks cannot both use the straight edge of slope $f$, since that open edge has just one interval between the two hits. In the solid torus the meridian is not $f$. Thus at least one of the two contributions is nonzero. After small enough endpoint separation the possibilities are $t=0,-1$ at large positive $n$ and $t=0,1$ at large negative $n$. The choice $t=0$ is realized by the usual common offset. The other requires the following additional edge.
\end{itemize}

In the latter case $d=2$. For $t=1$ use $a=b=0$, $u=-\eta$, $w'=\eta$ for small $\eta>0$. In the actual annulus choose a short tilted arc at the second gap with these offsets at its feet, in a product neighborhood of $c$. For $t=-1$ reverse the tilt. The two intervals lie in different sectors. Their ends have \textbf{opposite} offset orders on the two strands, and they are disjoint. The integer check shows the actual pair can be used at these placements. Either strip alone is an ordinary step after a small motion of its ends. Add an edge internal to this one factor for the tilted placement, using the two disjoint strips simultaneously.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\linewidth]{figures/tilt.pdf}
  \caption{The tilted pair for $t=1$. The top and bottom edges in each chart are identified. Before the move the dark vertical and diagonal intervals are the two strips to be used. After both surgeries follow either colored strand from the left. It crosses the seam once in the positive direction, gaining one full turn.}\label{fig:tilt}
\end{figure}

Both single changes have width zero. The double change has two through arcs again, with one additional signed turn $t$ on each. For example at $t=1$ follow the first strand in the positive $x$ direction to the first strip. It passes in increasing $y$ across the first gap, returns down the second strand to $u$, then crosses the tilted strip in increasing $y$ to $w'$ and continues on the first strand. This adds $f$. Starting on the second strand gives the same extra turn. The opposite placement subtracts $f$. The original endpoints are unchanged. In the chosen coordinates the signed winding of \sref{sc:15.1}{\S{}15.1} equals $n$ plus a bounded constant, by directing both strands across $A$ and measuring the turn along the same $f$. This statement is independent of which of the two incident tori is used, since the signed displacement is along the annulus, before choosing an orientation of its outside torus. Thus the double change has strictly smaller $w$ at sufficiently large winding. The required bounds are effective for every finite starting diagram.

No extra edge is needed at an event. When coning this edge at a regular position to a step on the opposite side put that step entirely beyond both tilted offsets. Every resolution having the new step performed has smaller width. All other nonempty resolutions are the single and double changes just checked. Thus the faces of this cube with one step already made use only lower comparisons. A compression off the two strips is even simpler. This completes the proof of \sref{st:15.1}{Lemma~15.1}.\qend

To choose the threshold of that lemma, use the prescribed slope lists and the determinant inequalities on each of the finitely many drawings modulo twist. The numbers $m,k$ are at most the endpoint bound. In the one-rim case use the upper bound $1-\chi$ for the possible initial sheets. In the cyclic case use the inequalities just proved for each fixed edge and meridian, and dominate the absolute offsets between $n$ and signed winding by at least one further unit. The exclusions are tests on linear functions of a single integer outside a bounded interval. This produces the $b_0$ required in \sref{sc:15.1}{\S{}15.1}.

\section{Potentials at a high position}\label{sc:15.7}

We now prove the path conditions of \sref{sc:14.2}{\S{}14.2} by induction on the order of \sref{sc:15.1}{\S{}15.1}. At bounded occurrences use \sref{sc:14.3}{\S{}14.3}, including the stated hypotheses about marked models. Suppose first that $v$ is a high ordinary vertex.

For a step $D$ use the reference at the lower position $v_D$ as the endpoint associated to this vertex of $L(v)$. Use the actual endpoints with sign at the carried compression vertices. Assign the following directed costs, reversing by negation.

\begin{itemize}
  \item Between compatible compressions use zero for equal signs and the directed lower weak-pair reading for different signs.
  \item From a compression $C$ to a compatible step $D$ take the lower cost from the surviving sign of $C$ at $v_D$ to its reference.
  \item Between two compatible steps use the lower path
\[
                          v_D\longrightarrow v_{DE}\longrightarrow v_E
\]
between the references, with the indicated placements. Include any regular adjustments needed at those placements. All the intervening orders are smaller, also for the tilted edge of \sref{sc:15.6}{\S{}15.6}.
\end{itemize}

In particular every cost has the prescribed augmentation by using the lower reference numbers at steps. Transport of a placement by a regular motion gives the same costs by lower invariance. One may work with actual disks and their motions as representatives. The motion of a foot along the same through strand extends over a collar. For isotopic boundary arcs with the same interval data use disk isotopy in the cut region. A motion of the entire strip then gives a regular motion at the lower position. All paths involving lower positions here and below are actual paths of \textbf{isotopies} of the top.

Check first the triangles that have compatible placements of all three vertices. With three steps, take the three square faces of the corresponding cube having one change already done. Sum the lower square equalities. At the three single-step positions the remaining paths are exactly the three costs in question. For an internal tilted edge coned to a vertex in the opposite factor the needed faces are lower by the end of \sref{sc:15.6}{\S{}15.6}. A compression off two steps survives on all remaining pictures with zero cost when carried along an edge. Two disjoint compressions off a step have the same weak-pair value after the step by lower invariance of the \textbf{system} calculation, and have zero cost for equal signs. At three compressions use the triangle rule. These checks prove zero sum for the indicated triangles.

There can be more than one order for a cross edge between steps $D,E$ on opposite sides, even sharing both strands. Put a parallel copy $D'$ of $D$ on the other side of $E$ in the order. Push the disk normally to its interval, giving the same offset direction at both feet. The strips of $E$ are on the opposite cell side. The cost between $D,D'$ is zero with the natural parallel identification of their lower positions. Indeed in the position with both changes made, the rectangle between the two copies of the surface arc, together with the two short pieces at the ends, supplies the disk cut off by the second saddle. On the face this is the extra little circle between two parallel returns. It bounds the disk on the surface by the product between the parallel boundary disks. Removing the circle gives precisely the slide of the single strip. The disk convention of \sref{sc:14.3}{\S{}14.3} at lower width therefore gives zero. There is a simultaneous placement for $D,D',E$. On the side of $D$ use parallel copies of its entire product neighborhood at two offsets. Insert the opposite strip at an intermediate offset using the two half collars of \sref{sc:15.2}{\S{}15.2}. To see the identity of the lower data, do the comparison of $D$ and $D'$ first with $E$ unperformed. After one saddle the two ends of the remaining parallel interval lie on the same new return. The second saddle splits off a circle. On the top its disk is the rectangle between the two parallel surface arcs with the short end strips, and on the face it is the rectangle between the two parallel intervals with their ends rounded. There is no intervening trace in a sufficiently thin product. Hence the two paths to the double change both use the identity of the pruned marks. The triangle $D,D',E$ identifies the two orders. No interleaved pair of feet is needed for this comparison.

These costs have a potential on $L(v)$. In the absence of a visible cone use the two nonempty factors with one connected, and for the moment choose all cross edges with the first factor before the second. Edges within either factor can be coned to a vertex in the other, using the outermost offset there. For vertices of the connected factor a two-edge path through an outside vertex has the same cost as a path in the connected factor, by these triangles. Loops in the connected factor can themselves be coned to an outside vertex. This proves zero on every loop. It also works for multiple placements of an internal edge. The cross-order check allows the other orders as well.

At a visible cone use the compression of \sref{st:14.1}{Lemma~14.1}. At a regular corner all hits of the latitude are on through arcs, so the disk circle at the face can have its parallel boundary kept off every step strip. Allow any needed interval routes past intervening disk circles, retaining these routes when the circles are essential on the surface. A step with that route still lowers width. For two disjoint steps the cone survives at every lower corner. Thus triangles to it suffice, with no need to make new placements across an essential circle. For two actual disks of the sign opposite the cone use the same-side surgery argument of \sref{st:14.1}{Lemma~14.1}, even if the path leaves the supported graph.

The potential is constant on all actual vertices of a given sign. Away from the visible case this follows by same-side surgery on the cleaned pieces and the joins, and at a cone it follows by the preceding paragraph. It gives the required local increments on weak pairs. Its value at a step is the potential of going down to that lower reference. Thus, when measuring a cost to a different endpoint below that step, add the lower end adjustment. The absolute additive constant in the potential is irrelevant.

We specify the \textbf{reference at an empty high graph} $G(v)$, so that it too transports under all the required motions. In this case both incident factors have step vertices. Use the following nonempty finite invariant collection of them.

\begin{enumerate}
  \item When a torus drawing is inefficient use the innermost bigons of \sref{sc:15.5}{\S{}15.5} there, taking all eligible intervals on all inefficient sides. Use the short collar strips, ignoring removable disk caps. An intervening nondisk with a contractible rim would have given an actual compression. The interval and short rim segment determine the step up to the indicated isotopies.
  \item Otherwise on either torus $k\ge2$ by the sign condition. Every step disk lies at a longitudinal annular product, by the surrounding compression argument, since an ordinary compression is unavailable. Take all such product disks at the prescribed intervals, on both sides. They exist by \sref{st:15.1}{Lemma~15.1}. The meridian of each product prescribes the surface arc class for fixed ends, and the disks with that boundary are isotopic. The product sector contains no other essential rim in the prescribed gap, and cap disks can be set aside. These finitely many alternatives are detectable by the longitudinal product test.
\end{enumerate}

Take the affine average of their potentials and of their numbers as the reference and its number. In case 1 it suffices to use just the sides on which that case occurs. The choice is invariant under regular transports, and complementing signs complements the numbers. The reference at a nonempty graph was already specified. No invariant choice of a disk in a varying compressible sheet has been assumed. This completes the construction at a regular ordinary position.

\section{Edges, squares and the fixed version}\label{sc:15.8}

At a high end of an edge dropping width, the edge itself is a step. In fact the only saddle decreasing the number of through arcs joins two different through arcs to give returns. In their intervening rectangle use the saddle band as part of a minimum core, extending in the other rectangles by joining arcs. The giving side supplies the disk from the local saddle chart. Thus use the regular-position potential for this step. A common compression for the edge passes at zero cost.

At a high edge with both widths maximal one can pass at a common compression or descend on a common step, cross its lower edge and return by that step. The costs agree. For two compatible common steps the comparison uses the two lower squares of their cube with the edge in which one of the two steps is already made. The double-step costs at the ends are exactly those of \sref{sc:15.7}{\S{}15.7}. The placements on the outside sheets give the required placements at both ends. For a step and a surviving compression use that compression along the lower edge. Two adjacent common compressions agree by the sign convention and the identical genuine pair reading at either end for opposite signs. Connectedness of the common join is sufficient, so no tilted placement is required on this edge. With a visible disk at an outside cut it serves as a cone here too. Since both resolutions are maximal, a disk circle in either resolution is away from the latitude.

We include the details about the choice of latitude and pruning for this argument.

\begin{itemize}
  \item For an ordinary top in the unbounded case, $d$ at a regular position is even. A closed core in the annulus has even intersection modulo two with this separating top in the chamber. Use \sref{eq:14.1}{(14.1)}, or count the returns twice modulo two. Thus at an ordinary equal-width high edge $d\ge2$.
  \item After removing irrelevant disk circles an equal-width event disjoint from through arcs is confined on an end side in their rectangles. A portion joining the ends in a rectangle would admit a through resolution by \sref{eq:14.1}{(14.1)}. A saddle involving two through arcs changes width, since in a rectangle the other smoothing connects their ends on the respective end sides. If a component at the saddle contributes one through arc in both resolutions it has either three endpoints on one end and one on the other, or a loop at the vertex and an edge to each end. In the first case a minimum core must cross the single branch, since separating the vertex from the three endpoints would require extra hits. The other branches lie on the other side of the core. The remaining choices agree by cutting into rectangles as in \sref{sc:15.2}{\S{}15.2}. In the loop case at an ordinary equal-width high edge there is another through arc disjoint from this entire component, by $d\ge2$. Hence the loop cannot be essential in the annulus. Both end branches lie outside its disk. The loop germs are consecutive, and one smoothing splits off a disk circle. A visible disk gives the common passage independent of the core. Otherwise it is the pruned identity change. These arguments include a minimum core supplied by a square.
  \item At a prunable disk circle the original surface arc of a step runs off the circle and has ends on through strands. It cannot lie in the pruned disk. Put the cap closer to the face than the strip neighborhoods. The resulting lower picture is obtained by the same disk convention. This works on any finite disjoint collection of the placed strips. If the circle surrounds an event on the face, the enclosed connected graph is in a disk of the face. Either the outside cuts there supply a common visible witness, or use the disk neighborhood argument of \sref{st:14.1}{Lemma~14.1}. In particular a center or a saddle splitting a trivial disk from a strand uses the identity convention also at high width. For the latter check an equal-width edge by taking the latitude away from that disk, and prune again after the step. The lower edge is the same identity. A visible witness surviving instead gives the check at its sign. The reference choices at the two pruned copies agree. An interval taking a route past circles essential on the surface uses the surviving cone of \sref{sc:15.7}{\S{}15.7}. Passing two strip intervals to common ordered offsets need not carry them across such a circle, since that cone gives the comparison using the original routes.
  \item Changes in a diagram having a visible compression at an unaffected circle can use this common disk at every edge. This includes a circle in the rectangle between two strips. At a regular high corner the visible disk can be kept over the lower comparison through the two strips whenever their placement is actually used. With no such witness in the rectangle the circles can first be pruned. Thus the passage argument includes the disk convention at the changes used in the parallel-copy comparison of \sref{sc:15.7}{\S{}15.7}.
\end{itemize}

Consider now a high square of maximum width $d$. Use a common latitude as in \sref{eq:14.1}{(14.1)}. With a common compression take it round the square. Otherwise take a common step $D$ on the outside data by \sref{st:15.1}{Lemma~15.1}. Perform it over the whole square. The opposite square has width at most $d-2$. Check the four side squares as follows.

\begin{itemize}
  \item If both original ends of an edge have width below $d$ its entire side square is already lower, by the regular resolution test for width.
  \item If both are maximal the edge rule allows the common step.
  \item With one maximal end the decreasing edge is itself a step $E$ there. It can be ordered with $D$. The saddle is on one side of the chosen core and its two through strands at that corner go to the core, one hit on each. Move its interval toward the core in the intervening rectangle. For clarity, use the maximum resolution and cut the annulus at its through strands. The saddle interval of $E$ and the latitude segment join the same opposite sides of one rectangle. The subrectangle between them misses the two ends. Nothing with endpoints on the exterior can enter its interior, so the only intervening traces are disk circles. The surface strip for $E$ lies in the chart of the old event. The one for $D$ on the outside sheets avoids it. Enlarge the event disk by the subrectangle in the giving side of $E$, stopping short of the latitude. This means sliding the short sides in the face collar, with a parallel push in the normal direction. The subrectangle is on one side of the whole latitude, so the extension on the two through strands stops before both feet of $D$. If the disks are in the same cell the extra rectangle can be taken inside the face collar, where the extended disk of $D$ uses just its own interval and feet. The same construction retracts the extension after the old event, with the new step already performed. Use the preceding disk convention in this rectangle. A surviving essential disk circle instead supplies a common passage across the side square. This gives the same ordered placements on both strands whenever a two-step comparison is needed. The side comparison is the two-step cost at the high vertex, via the lower doubly changed picture.
\end{itemize}

Summing these equalities gives zero total on the original square. This avoids needing an ordered interpretation of the \textbf{two original events together} at a maximum corner. It is the new common step that is ordered with the original decreasing edges one at a time.

For a fixed peak assign each carried geometric disk its actual value and each step the reading at the position after performing it. At a regular position any two adjacent vertices have the same value. Use disjointness, survival of a carried disk at a step, or the two lower edges through a doubly changed position. The join is connected by the two nonempty factors. In the visible case the disk itself serves as a cone. Thus there is a common reading. At $d=1$ the nonemptiness proof supplies actual disks without steps, including on the common outside data of an equal-width high edge. There is a possible saddle in the annulus here in which an essential loop meets the strand between the ends at a single vertex with alternating germs. Both smoothings can give one through arc, with different turns. No disk-circle pruning or uniqueness of a route past that vertex is used. The common geometric disk works at both resolutions. At every equal-width high edge a single common vertex suffices for equality. At a decreasing edge use its upper step. The pruning and route conventions apply without signs. The transported determinant is that of the actual top throughout these isotopies. This proves all the individual test rules subject to the bounded relations.

\section{Two simultaneous tests}\label{sc:15.9}

We prove the remaining edge and rectangle assertions of \sref{sc:14.2}{\S{}14.2}. Apply the individual rule already established at each test. For the comparison between $A$ and $B$ at a common position use
\[
                         (d_A+d_B,\ w_A+w_B)
\]
with zero winding at width zero. At a rectangle use the maximum order of its corners. Only one of the tests has an event. The vertical direction of the rectangle compares the two test rules. Use the high rule at a vertical edge if either test is above the individual vertex threshold. Use it at a rectangle if either test at a corner of maximum width for that test is above a further threshold, large enough for the individual high edge rule and the high vertical rules at the relevant maximum corners. The finite-difference argument of \sref{sc:15.1}{\S{}15.1} gives such a choice. The complementary incidences have bounded winding at every positive width. If an unchanging test is used as high it is high on both vertical edges.

A key point about applying the individual lemma is that the outer, single-site piece at $A$ is disjoint from $B$. Use steps in this piece only when lowering at $A$ in the simultaneous calculation. They cross into a small collar on the other side, still off $B$. At the $B$ test alone the motion is regular. Ordinary compressions in this outer factor are common carried disks. This works in either direction.

\topic{Vertical edge.} Suppose $A$ is high. Use the common carried disks $G$ for the union and the outer factor at $A$. A common compression passes for free. At an outer step descend in the $A$ calculation, cross by the lower vertical edge and come back in the $B$ calculation by regular transport. These choices agree. Indeed the outer factor is nonempty and connected by \sref{st:15.1}{Lemma~15.1} for an ordinary regular picture, and any common compression outside it is joined to it by disjointness. To see the latter assertion use \sref{st:14.1}{Lemma~14.1} in the simultaneous outside data. The isolated piece is untouched by $B$. With a visible disk in $B$ use its boundary off the entire isolated piece. With a visible disk in $A$ use the cone convention of \sref{sc:15.7}{\S{}15.7}. A common visible disk alone is enough to identify all free passages, by the common-cone triangles and the like-sign convention, and it survives any of the stated outer steps.

For two adjacent outer steps compare their costs by the double step in the $A$ rule. Use also the two lower rectangles taking one step with the other already made. In the $B$ rule all these motions are regular. A tilted pair in the outer factor has strictly smaller sum order at the double step by \sref{sc:15.6}{\S{}15.6}, so these rectangles are lower too. With a common compression use its survival through a compatible step. Two common disjoint compressions on opposite sides use the same actual disk-pair increment at both tests. Like signs have zero difference. This proves independence of the vertical passage.

If both tests are high, take a common disk when one exists. Otherwise take one isolated step at each test. They are disjoint. Compare the two routes by doing both and crossing at the doubly lowered picture. With either step already made the rectangle for the other is lower in the sum order. The steps commute and each is regular for the other test. This proves equality for the two high prescriptions.

\topic{Rectangle.} Say the original event is at $A$. A common disk for the entire incidence gives zero. If using high $B$, its isolated piece is unchanged over the $A$ event. Use a common step there, available by nonemptiness if there is no common disk. This very step can be used at both vertical edges, and the event cost at $A$ is unchanged by regular transport off $A$. Thus the lower rectangle with this step performed proves the equality.

If using high $A$, take a common outer vertex on the outside offset at the $A$ event. In the absence of a common compression \sref{st:15.1}{Lemma~15.1} gives a step $D$. Carry the original event past it. In the $A$ calculation the side square uses the high equal-width rule, or the two-step comparison at the higher end if the event is descending. The two strips in the latter case are ordered exactly as in \sref{sc:15.8}{\S{}15.8}. At $B$ all motions here are regular. For each maximum-width corner the vertical edge permits the chosen outer step. If the other corner is lower in width, its side comparison to the position with $D$ performed is a lower rectangle because both those positions have smaller width. The remaining rectangle opposite the original one has $D$ already performed, so is lower too. Summing gives the required equality.

At a fixed top use just the regular vertical comparison. With either test high take an isolated outer vertex there. For a compression compare through that common disk. For a step the single-test reading is unchanged by the step, the other test has regular motion and the resulting vertical comparison is lower. Separate connectedness of the outer factor is not needed for a fixed top.

\assertion{\sref{st:15.2}{Proposition~15.2}.\label{st:15.2}} Under the bounded marked relations of \sref{ch:14}{Chapter~14} the path requirements of \sref{sc:14.2}{\S{}14.2} hold for the entire finite family of tests and changes of tests in \sref{ch:13}{Chapter~13}. The calculations at larger winding require only finite computations in strictly smaller orders and the indicated simpler incidences of the same order.

Connectivity lets us search for finite paths of placed disks in $L$. The supported disk tests detect ordinary compressions and their signs. Steps, order and disjointness have finite PL witnesses. The empty ordinary reference uses the finite bigons or products of \sref{sc:15.7}{\S{}15.7}. At a high fixed position search for a geometric disk or a step. \sref{ch:16}{Chapter~16} justifies the searches on bounded redundant data.

\chapter{The second finite graph}\label{ch:16}

We construct the second graph, for the ambient cases of \sref{ch:13}{Chapter~13}. In this chapter there are no auxiliary strands. It uses the relative splitting claim on the smaller pieces of \sref{sc:6.2}{\S{}6.2}. There are two finiteness requirements. We need the local relations of \sref{ch:14}{Chapters 14}--\sref{ch:15}{15} as relations on \textbf{marked} tuples. We also need any auxiliary vertex used in the construction, even one at which a further reduction is possible, to give the right graph component. We separate the construction from the consistency proof.

\section{Thins and supported terms}\label{sc:16.1}

Use all systems of \sref{ch:3}{Chapter~3} of the specified order or reflected type, with the stabilized output genus fixed. The induction on systems will be over the multiset of thick complexities upstairs, with no auxiliary crossings. It is enough to list models of the following bounded sizes.

A terminal system has no erasure or disk reduction. At a system where different immediate readings need to be compared with lower invariance in force, \sref{sc:4.1}{\S{}4.1} already handles erasures. The different readings must be at a single chamber or exchanged pair, since independent changes commute. There is then no reduction at the other chambers. By \sref{sc:4.5}{\S{}4.5} in both cases the thins inject, using also the horizontal doubles at the fixed thins. The count in \sref{sc:7.4}{\S{}7.4} applies. Use the number of exterior components upstairs and the target genus there in that count. This bounds both the number of levels and their topologies. No disk thin is possible with an essential suture rim, and sphere erasures have been excluded. Use these bounds also on the extra models.

At an ordinary chamber a product to an inner thin has already been excluded. A product to an exterior horizontal component carries any compression on the other side to a compression of the exterior, which is impossible. If both bodies are products, either there is an inner product erasure or we have just an entire product with exterior ends. Thus a nonproduct ordinary chamber has genuine disks of both signs. In the elementary product use its standard representative. At a fixed chamber which is just a normal interval bundle with the standard splitting one may likewise use the marked section as an elementary representative if no erasure applies. These descriptions use \sref{sc:6.7}{\S{}6.7}, and do not classify arbitrary splittings in the underlying products. An entire closed top used in a cut cell has the nontrivial-image property of \sref{sc:7.1}{\S{}7.1}. The chamber hypotheses of \sref{sc:14.1}{\S{}14.1} are therefore met.

Use \sref{st:6.2}{Lemma~6.2} and \sref{sc:6.7}{\S{}6.7} for the exterior cuts and the thins as an arrangement $P$. Keep the invariant thin bundles with their sections, the order and copies of the chambers and the datum on the determinant line. Choose one representative for each arrangement and the finite families of tests and changes of tests of \sref{st:13.2}{Proposition~13.2}. The choices in the chambers may be made separately, including all the mixed choices needed to change one test with the others held still. A chamber missed by a test is in a smaller piece of its complement. Use the empty trace there. It is not necessary to put every thick in a single common transverse position with all of its possible tests.

A \textbf{supported term} on one thick consists of its actual surface and a bounded graph on the surface with the neighborhood data of \sref{sc:14.1}{\S{}\S{}14.1} and \sref{sc:14.5}{14.5}. This can include isolated circles, arcs ending at rims and the indicated vertices at an unresolved event. Keep the actual rims too. Use cyclic endpoint orders with their prescribed positions. For a graph of two colors take the union when testing the common support. On dropping one color, recompute its surviving support. The shortened parallel classes of \sref{sc:14.5}{\S{}14.5} suffice for both operations. At a single graph use just one per consecutive parallel class separated by unmarked annuli. Retain the prescribed vertices and bands. There is no marking of a three-dimensional test in the equality of terms. At certain bounded \textbf{incidences} of terms we do keep the actual test in order to evaluate some of the terms.

The supporting surfaces $R_i$ are the pieces outside the small ribbon neighborhood of the graph and the rims. Discard the inactive disk parts and fill the holes trivial on the surface on the appropriate side, keeping their disk markings separately. Equivalently use the pieces with essential interior boundary as in \sref{st:14.1}{Lemma~14.1}. There is no ambiguity about the side of such a hole on a surface with rims or on a closed top of positive genus. Such a piece can be taken slightly trimmed, with its rim parallel to a rim of the outside drawing wherever necessary. A curve can be moved off a filled disk again. This preserves the essential curve and simultaneous disjointness tests. The pieces inject into the top. For an orientable $R_i$ there are two horizontal copies in the chamber cut at the top. At a one-sided $R_i$ there is one horizontal double. Extract the maximal relative compression bodies at these copies as in \sref{sc:7.3}{\S{}7.3}. Use the same operation for a term without a three-dimensional test. On an actual incidence without a visible witness the operation can be made inside the smaller pieces, by \sref{st:14.1}{Lemma~14.1}.

\topic{Compatibility of the two descriptions of a support.} We record the justification for using a smaller-cell calculation in a comparison phrased entirely on the marked top. Near a prescribed exterior rim first move slightly into the interior of the top. Near the trace use the boundary of its ribbon, rounded where a strip meets a rim collar. In a regular strip these are the two copies at the outside cuts. Near a saddle they are the two pairs of branches of the two outside smoothings, joined along the sides of the strips between charts. Equivalently the part of the top in the thin face collar retracts onto the saddle graph, with product strips going to the prescribed rim collars. At a center use its disk. Consequently each nondisk piece outside, after pruning, is the corresponding $R_i$ up to removing a boundary collar. An ordinary unmarked annulus between parallel cuts only lengthens these collars. For a closed component missing the strips there is no trimming to do.

In this assertion discard graph components contained in disks as in \sref{st:14.1}{Lemma~14.1}, using the disk convention. To retain their markings for a match, keep a small disk about each maximal such component with the marked pattern inside, including any nesting. A disk might have to contain several components. It suffices to record the positions up to isotopy in the filled support and the disk patterns. Indeed disjoint labeled interior disks can be moved successively along arcs avoiding the others. Their parametrizations can be adjusted by isotopies once the local directions agree. On a nonorientable connected support the direction at one disk can also be changed by taking the disk round a reversing loop missing the others. These are isotopies of the unmarked support rel its boundary and extend over its normal bundle and the adjacent body collars. In particular this procedure gives no extra condition of fixing a disk during the \textbf{unmarked} splitting calculation. Alternatively one may first prune all components irrelevant to the calculation. Marked trivial holes along a retained event have the specified disk fillings on the away side, as in \sref{st:14.1}{Lemma~14.1}.

Choose complete disjoint defining disk systems on the horizontal copies of the trimmed $R_i$ in the chamber cut at the top. Use \sref{sc:14.1}{\S{}14.1} to clear the outside faces for the whole collection, including the two parallel boundary traces when using the horizontal double. The disks then lie in the corresponding cells. Conversely disks there, with boundaries moved in from the rims, are available on the trimmed copies. To check completeness in the cells, a further compression of a front lifts to the horizontal copy off the scars. If it remains essential on the front it was essential on the copy and disjoint from the chosen system, so would also have been a further compression in the chamber. Ball fillings agree as well. A sphere to be filled in the interior of a cell bounds its ball there by irreducibility, off the other sheets by their boundary or nontrivial image. We can include these neighborhoods in the trimmed footprints of \sref{sc:14.5}{\S{}14.5}. The same reasoning shows that starting instead with a complete system in the cells is sufficient. In clearing another disk disjoint from that system the face surgeries can be made off the system, which already avoids the faces.

Finally compare the \textbf{marked regions} at these systems. Add the deleted boundary collars back on the sheets, extending the normal bundles and the product parts of the bodies by the same collars. This just adds a product collar to each of the vertical annuli of the region between fronts. For instance at a rim with circle coordinate $x$, use the inward coordinate $u$ in the sheet and the transverse interval coordinate $z$ in its normal bundle and continuing bodies. All disk feet can be kept beyond the collar. Moving its vertical boundary from $u=\eta$ to $u=0$ and rescaling $u$ gives a homeomorphism of the two region patterns, taking the splitting to the splitting and continuing each of the front markings. Each rim annulus has this chart also at a twisted region. The same choice can be made across the rounded corners. In the cell the vertical annulus is on its exterior and the relative solver there applies. In the intrinsic region it is an interface inside the chamber with the rest of the marked top. The comparison of these two abstract patterned regions does not require any map carrying the interior interface to the exterior \textbf{in the original chamber}. This gives the claimed target for the smaller solver in \sref{sc:16.2}{\S{}16.2}.

The following data are sufficient for finite lists.

\begin{itemize}
  \item At an ordinary top with empty graph of supported disks use the incompressible pieces. With ordinary disks of both signs and no pair use the single active sheet with incompressible maximal fronts and all other sheets incompressible. Include all the smaller splittings on the indicated region between the fronts having the required structure. A true absence of pairs is not a list test. Include the expansion relations of \sref{sc:7.4}{\S{}\S{}7.4}--\sref{sc:7.5}{7.5}. For a possible discrepancy on two active sheets compare one opposite pair of each kind as in \sref{sc:7.2}{\S{}7.2}. That comparison uses actual lower terms and need not name an extra jump there.
  \item At a fixed top use all the structural models of \sref{sc:7.3}{\S{}7.3} with ordinary maximal neighborhoods on the horizontal copies, retaining the geometric disk relations and one-sided expansions. This includes the case of no geometric disk. A two-sided support with ordinary disks can immediately supply an actual geometric reading. Include all actual sign choices needed in gluing.
  \item At an edge the common graph with both signs and no pair requires the same outside data as a vertex of that type, now with the event graph and the two resolutions. At an edge or square with empty common graph use the corresponding empty type. For a fixed top the latter is needed only at an edge. These conventions include the union at a vertical comparison and the single event in a rectangle. Use the support \textbf{before} restoring changing bands, also on an enlargement used only for computing other terms.
\end{itemize}

At each bounded incidence use the drawings of \sref{st:14.4}{Proposition~14.4}, with the actual positive-width tests kept whenever needed. The topology bounds there and the front bounds of \sref{ch:7}{Chapter~7} apply also to the extra single-active-sheet models with weak pairs, or the geometric models with actual disks, provided their front hypotheses hold. Use the same lists of genuine smaller splittings and incompressible additional cuts. Lettering the bands specifies the resolved graphs on the very same top. The models can be chosen rel the entire boundary of the working chamber. No unknown surface type has to be added to the lists after a band is restored. One will recompute its support on the resulting marked surface, finding a lower term or matching the needed model.

\section{Matching terms}\label{sc:16.2}

\assertion{\sref{st:16.1}{Lemma~16.1}.\label{st:16.1}} For the terms above one can test a match to a listed term, rel the whole boundary of a chamber. One can also compare tuples of listed terms under the full allowed maps of the system with the exterior fixed, including the lifts and sign conditions.

\pf Try the finite matches of incidences, ribbon data and actual rim labels. Maps on the little ribbon neighborhoods are prescribed up to these choices and peripheral powers. To see this, map the graph and vertex disks, then the product strips on its edges and finally collars of the remaining boundary curves. Isolated circles have the corresponding annular rule, or the circle-bundle neighborhood rule if one-sided. The latter is a Möbius band, with only the indicated directions and boundary adjustments. Inactive disks can be filled with their marked data. Keep the actual rim maps on the exterior. Intermediate rotations and relative powers on intervening annuli are exactly the integer data of \sref{ch:2}{Chapter~2}. Preservation of the graph as an embedded marked graph implies preservation of the supporting boundary classes. In particular one may first trim the supports and keep the intervening rigid pieces on their actual sides.

On a supporting piece the two horizontal copies are linked by the normal product, or the horizontal double is linked by the twisted bundle rule. Maximal relative compression of the horizontal copies is intrinsic in the cut-open chamber. By \sref{st:1.2}{Lemma~1.2} any map of the marked term takes the extracted regions to the corresponding ones up to isotopy, with the induced maps on the fronts determined by its given maps on the tops and side pattern. The normal bundle and the associated bodies form the splitting region described in \sref{sc:7.3}{\S{}7.3}. For the uncompressed piece retain the product or twisted bundle directly. For a nontrivial region of a \textbf{listed} model with incompressible horizontal fronts use the decorated boundary calculation of \sref{sc:5.4}{\S{}5.4}, using just the known smaller solver there. If the candidate to be matched has no given smaller ambient description, first compare its corresponding underlying region, with the horizontal labels, vertical pattern and orientations, to this known region. The ordinary patterned homeomorphism procedure gives rejection or one identification. Transfer the candidate by that identification to the known target region for the relative calculations. This use of a supplied target avoids making a recursive call on an uncontrolled new ambient manifold.

The remaining pieces have only the incompressible case of \sref{st:2.1}{Proposition~2.1} to solve. A rigid region, including any prescribed part of a ribbon, can first be compressed with its prescribed map and the peripheral powers. The variable supporting pieces have either already been dealt with on their compression regions or are incompressible. On the outer sides of the compression fronts use maximality, and on their inside use the tested front condition. All actual thin surfaces retained as variables inject too. Their maps are linked on the two sides by the appropriate product rules. Invariant thins use the normal bundle condition. This gives necessity and sufficiency by the gluing in \sref{ch:1}{Chapters 1}--\sref{ch:2}{2}. Compression data and products here are actual submanifolds, including on the candidate after a successful match. The sign of each induced map on a whole top with the given decomposition is obtained by gluing the determinant contributions at the pieces and the known actions on the ribbon and rims as in \sref{sc:1.4}{\S{}\S{}1.4} and \sref{sc:4.3}{4.3}.

We spell out the lift test. A paired chamber has two disjoint copies. For each indicated match choose the image of one copy and map its mate by reflection. At a fixed chamber cut open at its one-sided top. The double cover is the two copies of this exterior body joined with the prescribed deck gluing at the horizontal orientation cover. A map respecting the top uses the same body map on both copies, either preserving or interchanging them. The horizontal map commutes with the deck identification. Thus its choices on \textbf{all} bottom occurrences of that body agree. Use the same description at an invariant thin bundle. Test equality of the matched copies and sides along every gluing sheet. The actual maps on each lifted sheet then agree because their downstairs maps agree. This tests even gluing around an undirected cycle. Try all the admissible orders, permutations and the action on the graded line of \sref{sc:4.3}{\S{}4.3}. These tests are necessary by restriction and sufficient by gluing. There is no assumption that every exterior-fixed map upstairs has to be the identity on the fiber over every exterior point.

When transporting a thin arrangement alone, the underlying cover is fixed by the exterior class as in \sref{sc:3.2}{\S{}3.2}. A map of an actual arrangement can be lifted and its two choices read from a cellular representative of that cover. In that calculation the marked thick surface is being transported, so one needs no independent decision whether a chamber map fixes all possible thicks in it. This proves the lemma.\qend

\section{Computing the bounded relations}\label{sc:16.3}

We give the evaluation rules in some detail. The graph will use names of marked systems and also individual lower terms, each calling for a search after a genuine first reduction or a strict expansion. The latter searches are justified separately in \sref{sc:16.5}{\S{}16.5}. For now a lower term may simply specify the system to be used.

\topic{Individual supported data.} First check the given ordinary or reflected system and the bodies, levels, orders and bounds. Only use genuine lower changes. At a graph actually present on the top one can detect the ordinary signs at the supports, by the relative disk tests on the two horizontal copies in the cut chamber. A visible witness at a true incidence is detected on the outside cut. On an abstract marking one can test the indicated peripheral curve for a disk when using it as a cone. It is enough that the disk is genuine and its marked boundary disjoint from the supports. For a geometric witness use the simple projected boundary.

At an ordinary jump with both signs, two different supports supplying opposite signs give an actual pair. When just one support supplies both signs use the following test. Take the actual relative compression bodies and check the conditions of \sref{sc:7.3}{\S{}7.3}. With the required structural conditions use the single-sheet model, whether or not a weak pair exists. Match by \sref{st:16.1}{Lemma~16.1}. If the required model is missing on a redundant incidence discard that incidence. With a failure of the inside front conditions on this splitting region an actual opposite pair exists. Indeed a compressible horizontal front or an essential interior sphere there gives the testing disk or sphere of \sref{st:4.2}{Lemma~4.2}, and both ordinary signs are available. The no-pair alternative of \sref{sc:7.3}{\S{}7.3} is impossible. Search then for one pair. A peripheral disk in a disk-front exception gives the cone with a disk of the opposite sign. The ball product cases are treated directly. The empty ordinary graph uses just its incompressible marking. A single sign needs no jump.

At a fixed reading any ordinary disk on an orientable support supplies a geometric disk. Otherwise take the ordinary maximal neighborhoods at the nonorientable supports on their horizontal doubles. If the inside hypotheses fail, the geometric version of the same testing-disk or sphere argument supplies a geometric disk on a failing piece. Search for one. If all structural tests hold use the given models and the matching test, allowing actual geometric disks to be present on the listed terms. Include all the relations of \sref{sc:7.4}{\S{}7.4} at every such model. In particular we need no test for \emph{absence} of an arbitrary simple projected disk in a body with compressible horizontal double. At a fixed edge one may use the same structural test at the common graph. In the listed case impose the agreement also on extra incidences having disks. In the detected-disk case use the genuine common disk.

These existence arguments apply to the intrinsic regions. Use them only after checking the required hypotheses of the chamber argument there. A supported piece with trivial holes filled is an actual subsurface up to collar adjustment. A compression reading extends to the whole chamber since it injects in the top. On a proposed incidence failing any required topological condition use a verified available alternative or discard that incidence. In particular a failure of a search for a marked model is \textbf{never} a reason to start an unguaranteed search for a disk. The model test itself is a decision. At a genuine bounded occurrence needing this term, \sref{sc:7.3}{\S{}7.3} and \sref{st:14.4}{Proposition~14.4} ensure that the required model exists. At a proposed incidence one can check the inside conditions, and any geometric or ordinary disk used is itself finite data. The structural argument is also sufficient at a support obtained after omitting some markings. In that case use the actual newly defined relative bodies at the supports. When their structural tests hold use a match to a known model for the resulting type.

For a true ordinary occurrence \sref{st:7.1}{Proposition~7.1} gives equality of every actual pair reading with the indicated jump. The two-active-sheet and expansion comparisons in that proposition are imposed separately on the whole list of relevant models, including the extra single-sheet and geometric ones. They use all the other marked choices fixed. For a discrepancy their hypotheses are met on the required outside data. The expansion comparison for a single-sheet name with actual pairs applies to all such pairs on the indicated support. It is enough to use the actual lower systems in that finite comparison. No prior enumeration of all pairs on a marked surface is used. The fixed reading has the corresponding property for every geometric disk. In particular if there is a common actual lower value at a supported term, transporting the term by more than one permitted identification does not cause an ambiguity in using that value, by lower invariance.

\topic{Incidences.} Use the finite bounded corner, edge and square models of \sref{sc:14.3}{\S{}\S{}14.3} and \sref{sc:16.1}{16.1}. Evaluate their parts in the order of \sref{ch:14}{Chapters 14}--\sref{ch:15}{15}. An empty edge symbol uses the intrinsic singular marking. On dropping a test, or resolving a band at a corner, take the actual resulting graph on the top for each supported term. At an edge of two common signs it suffices to use a detected common pair or the listed common two-sign comparison. Use the structural criterion above, imposing the jump agreement also on the extra listed two-sign occurrences with pairs. An empty ordinary common graph at a square calls for its marked four-cost relation. The same rules apply to a vertical edge or a rectangle. At a fixed working chamber use only the single reading and the edge relations. In every use of an individual marked name put in an actual tuple with the other marked chambers unchanged.

A bounded parent sometimes uses high calculations on its parts because the thresholds differ. The following is the reason for keeping certain actual annuli in the list.

\begin{itemize}
  \item At a positive-width annulus use a real placement on the given surface and the prescribed smaller pieces. Its geometry and the adjacencies of its rim strips have been retained. All subsequent \textbf{single-test} calculations there can be made with this actual test alone. In particular high geometry, slope hypotheses and the smaller positions after disk steps belong to the ordinary individual calculation. At every lower bounded occurrence use the preceding tests on its newly computed supports. For the fixed meridian disk and for bounded tests at stationary spanning arcs there is no high child.
  \item At a simultaneous bounded parent where an unretained test matters to a high child, the missing test has width zero. The isolated piece of the retained high test and a narrow strip at it are available in the retained geometry, disjoint from the markings of the other test. At a high vertical edge use a common compression from the union if available or a step in that isolated piece. A real single-test outer factor suffices for the latter search. Its compression would already be common. The step at the retained test has ordinary regular transport for the forgotten test, carrying its support on the same top. This works also after a prescribed resolution at the other test. Continue by smaller order, using outer steps only as needed. No step at a forgotten annulus is required. When both tests have positive width keep both. On redundant drawings check the actual retained test, the separation from the other markings needed for the calculation, and the indicated transports of these markings. Use the finite support comparisons for the omitted data, with a failed required match discarding the tentative incidence.
  \item A finite evaluation on an actual retained picture uses the search for only finitely many disks and paths of compatible disks by \sref{st:15.2}{Proposition~15.2}. For example the reference average at an empty high position uses the explicit bigons or annular products. A path between its finitely many terms and an indicated step exists by the factor argument. In a simultaneous calculation with an omitted test one needs only a single permitted vertical route and the retained individual calculations. This avoids a search over all original pictures of the omitted test.
  \item Use only actual equivalent outputs for every relation. Isotoping a thick at a retained face off the other support data gives an actual transport of the marked terms used. A genuine pair on the surface, including one at the resolved markings on that same surface, gives a true lower value. A matching support symbol transports its actual top and the remaining chamber data. On omitted faces existence of an entire movie realizing the proposed incidence is not needed for soundness, since each generator used is verified separately for that same whole output. Conversely, at a genuine bounded occurrence the relative covering construction of \sref{sc:14.6}{\S{}14.6} preserves all required supports and the kept geometry. Failure on some extra drawing therefore cannot delete the required relation.
\end{itemize}

There is a finite check here which should be distinguished from the very equivalence problem being solved. Construct each instance on one given system. A symbol appearing in a cost comes with its occurrence on that system, followed only by the indicated changes of position, transports by marked maps and, for a lower term, its given first reduction or relative expansion and subsequent certificate. Keep the correspondence with this common origin, even on the two sides of a square. Each arrow in the correspondence is checked on actual pictures, by a specified local move, by a match of listed data, or by the previously completed calculation on a smaller region. If it is necessary to realize a positive marked match, recover the map by PL search after that decision. When an intermediate face has been dropped we check only the transport of the surviving marking on the given top. A required correspondence is not inferred from a formal equality of sums. No instruction to compare arbitrary output classes at the current input is implicit in this test.

For precision concerning this last transfer, consider a bounded relation on an actual occurrence and carry it to a representative by the maps of the retained pieces and chamber. Transported generators of marked terms agree by the matching rule, and actual lower values agree by lower system invariance. The computations of a cost on a child may have used other paths or other step vertices on the representative. Equality of those costs follows at smaller order or at the earlier dimension of the same order in \sref{ch:15}{Chapter~15}. In the comparison of two tests the individual rules have already been established. A rectangle uses lower vertical or lower rectangle comparisons in the sum order. Thus the imposed equality on a representative transfers as an equality of the required costs, without assuming consistency of a parent in order to establish that very consistency.

\section{Vertices and edges}\label{sc:16.4}

For every representative of the thin arrangement take the lists of individual supported terms in its chambers, including the elementary products where allowed. Form all compatible tuples. A vertex is a genuine marked system on such a tuple, with the prescribed stabilized output. Check the actual genus, bodies, rim incidences, reflected data and marking. Exclude the sphere and product erasures, without requiring absence of disk reductions. We include the following edges.

\begin{enumerate}
  \item Join marked tuples matched by \sref{st:16.1}{Lemma~16.1}. This includes comparisons by a map of the whole system which moves several chamber markings at once. Include the stabilization convention of \sref{sc:4.3}{\S{}4.3} as an explicit edge between opposite markings of the same one-sided system with a positive final stabilization count. A move after such a count has become positive leaves it positive. Repeating any subsequent descent with the other orientation therefore ends at the same vertex or at the vertex joined by this edge. Its soundness uses the actual interchange on the stabilized output.
  \item Impose all the bounded relations of \sref{sc:16.3}{\S{}16.3}, including the comparisons of \sref{ch:7}{Chapter~7}, with every compatible tuple of other marks. For a lower system use \textbf{one} successful descent to a vertex, found by the search below. For a formal expression use rational coefficients on the vertex names. In an equation of \sref{sc:14.3}{\S{}14.3} equate all the generators indicated there, using the individual identifications just described. The calculations may be performed before taking the quotient by these edges.
  \item At every vertex $M$ do one single-chamber computation for each of its thicks. At a nonproduct ordinary chamber use a genuine disk of each sign, shrink them separately off the chosen tests, and take a generic path between the endpoints via the initial placement. Compute the cost from negative to positive. At a fixed chamber take its reading in a regular position. An elementary case carries its corresponding mark. Join $M$ to every term used in this calculation, with the other marks unchanged. For lower terms use the same descent search.
  \item Also retain each of the individual formal expressions in part 3 before including the other marks. A term here is a supported name or a request for a genuine lower value. Take \textbf{all} choices of one supported name in each expression simultaneously, and join $M$ to the corresponding tuples. One may keep the individual terms before any cancellations. A symbol with separately imposed lower comparisons is a supported name. We do not need a simultaneous choice involving a required switch.
\end{enumerate}

The simultaneous rule is finite, since one computation was used in each actual chamber. Its assignments can be realized independently rel boundary with the actual lift and line conventions. They represent the original output because each marked term is on the same thick up to isotopies and relative chamber maps. The separate lower terms preserve the output by the moves, expansions and stabilization conventions. Thus \textbf{all} the graph edges represent genuine equivalences. They use no claimed uniqueness of descendant searches. Steps of \sref{ch:15}{Chapter~15} have the original multiset, and are used only as isotopies in the computations of costs.

\section{Coverage and the descent search}\label{sc:16.5}

On a genuinely terminal ordinary chamber none of the calculations by isotopies of its top, even steps into smaller orders, can use a genuine weak pair. A pair there could be brought back to give a reduction. The same holds for geometric disks on a terminal fixed thick. It follows that the individual calculation from part 3 of \sref{sc:16.4}{\S{}16.4} on such a chamber uses only marked terms. To see coverage \textbf{before} the graph has been formed, use this calculation with distinct formal names wherever necessary, and look just at augmentations.

At bounded positions and edges an augmentation is the difference of endpoint numbers by definition. At a high vertex each step vertex has the number of its indicated lower reference. The differences along any chosen finite paths in the connected graph telescope, by lower induction, also through a double step. The affine averages have the prescribed numbers. The high edge paths again telescope. Thus the entire ordinary expression between actual signs has augmentation one. This only uses existence of paths and the numerical differences, and does not assume the consistency of the vector-valued rules. At a terminal fixed thick one obtains a marked term by the bounded rule or by going to a lower order through a step. The same reasoning for an individual irreducible thick works when other thicks of a system are being considered separately.

In particular every such thick has an actual representative on the marked list, by a map rel its chamber boundary. Combine these maps in a terminal system positioned at its thin representative. This proves coverage of genuine terminal systems by the vertex list. Every system of \sref{ch:3}{Chapter~3} admits a finite descent to a terminal, since the multiset is well ordered. Search for one finite sequence of genuine reductions ending at a system which matches a vertex after forgetting the extra support marks. Include the allowed relative transports, carrying the lifts and determinant data, and permit a zero-length sequence. This is a positive search for a PL witness, which terminates by coverage. In particular the search can stop at a reducible model. To implement the last match, enumerate actual maps in parallel over all candidate vertices and all proposed sequences of moves. Forgetting the marks in this search does not call for a decision procedure for unmarked maps. At an expansion use the same search starting on its genuine lower system. This justifies all the lower searches used in \sref{sc:16.4}{\S{}16.4}. We do not need to recognize a true terminal in order to perform them.

\section{Induction on the systems}\label{sc:16.6}

Let $E$ now be the rational vector space freely generated by the components of the constructed graph. We prove that a system gives just one component under descent, including \textbf{any} realization of the system itself as a vertex. The assertion includes invariance under the allowed maps of systems. Induct on the multiset of thick complexities. Immediate values are the values of the respective lower systems by induction.

If there are different immediate values they must be on the one working thick or exchanged pair described in \sref{sc:16.1}{\S{}16.1}. All the preliminary count and injection conclusions apply. Put the remaining terminal thicks on marked representatives by \sref{sc:16.5}{\S{}16.5}. With these held still, all required bounded relations are now present, with the correct lower values by induction. In particular a comparison by expansion in \sref{ch:7}{Chapter~7} is justified at a smaller \textbf{global} multiset, as required in \sref{sc:7.5}{\S{}7.5}. The triangle or disjointness conditions hold by \sref{st:4.1}{Lemma~4.1}. \sref{st:14.4}{Propositions 14.4} and \sref{st:15.2}{15.2} and \sref{st:14.2}{Lemma~14.2} therefore imply equality of the immediate values on the remaining thick. This is a contradiction. The common value at a reducible system is invariant, since any system map takes a reduction to a reduction and the lower values are invariant.

We still have to compare that value to a realization of a reducible system as an extra vertex $M$. There is no product or sphere erasure at such a vertex. Choose a chamber with a genuine reduction, leave its other marked choices fixed and apply part 3 of \sref{sc:16.4}{\S{}16.4} there. The hypotheses on the thins and bounds hold at the model. All actual immediate values now agree, in particular the hypotheses for the path calculation hold even when several chambers are reducible. At this working chamber \sref{st:14.2}{Lemma~14.2} identifies the expression from a negative to a positive sign with the single generator of the common lower value, or gives that generator as the fixed reading. But every term was joined to $M$, and the augmentation is one. The generator is that of $M$, as required.

\section{Invariance at a terminal}\label{sc:16.7}

For a genuine terminal system place the thins at a chosen representative. In each chamber calculate a formal expression as in \sref{sc:16.5}{\S{}16.5}. For a fixed chamber and an elementary chamber it is a single marked term of coefficient one. For an ordinary chamber all terms are also marked, with total coefficient one. Define a value in $E$ as follows. If the expression in chamber $i$ has coefficients $a_{ij}$ at marked terms $m_{ij}$, put
\begin{equation}
          I=\sum_{(j_i)}\left(\prod_i a_{ij_i}\right)
                    [\, (m_{ij_i})_i\,].                         \tag{16.1}\label{eq:16.1}
\end{equation}
The bracket denotes the component of the entire tuple, with the actual orders, exterior data and sign. This is a multilinear evaluation. For example let two chambers give $2m_1-m_2$ and $(n_1+n_2)/2$. The expression in the graph is
\[
   [(m_1,n_1)]+[(m_1,n_2)]
       -\tfrac12[(m_2,n_1)]-\tfrac12[(m_2,n_2)].
\]
The brackets are applied only after the compatible marks have been assembled. There is no multiplication of basis elements of $E$. Every tuple exists by relative chamber coverage, and different realizations of the same marked tuple have the same generator by \sref{st:16.1}{Lemma~16.1}. In forming the full tuple use the transported orientation of the whole graded line, with the choices on its components related by the gluing convention of \sref{sc:4.3}{\S{}4.3}. Each permitted sign choice transferred independently in a chamber is combined with the given choices on the others by that same rule.

With any fixed tuple on the remaining chambers, changing one individual expression does not change the corresponding sum. This is precisely \sref{st:14.2}{Lemma~14.2} and the single-test rules, using the marked relations with the other terms fixed. Multiply by the coefficients on those remaining chambers and add. The result is independence of the paths, witnesses, step computations, and initial positions up to isotopy of each top in its chamber. By the same argument one may change a test along any of the finite disjoint change paths. The mixed tuples used for this were included in the lists.

Now take an actual transport of the thin arrangement for which the tests move to one of the generator or reference positions of \sref{ch:13}{Chapter~13}, up to the permitted positioning isotopies. Move all the individual calculations by that map, \textbf{at once}. Every transported tuple in \sref{eq:16.1}{(16.1)} has the same generator by the comparison of whole tuples, even if the map permutes chambers. For a reversal of ordinary sides reverse the path too. Complementing the endpoint numbers and negating the carried costs then gives the same coefficients in the negative-to-positive computation. One can transport the particular reference choices of \sref{ch:14}{Chapters 14}--\sref{ch:15}{15}. Their affine rules and the intrinsic winding normalization respect the indicated maps. The determinant is transported on the actual zero cut. Changes of choices on the transported calculations have already been accounted for. Hence the value for the new positions is the original $I$. Use now the finite path of test changes to return to the chosen tests.

The factorization of \sref{sc:13.4}{\S{}13.4} permits applying this argument successively to each actual lifting generator. The remaining actual map need only take the tests to their reference positions. No relation by a nonlifting reference map is needed. The exterior and old-cut collar corrections of \sref{ch:13}{Chapter~13} leave the thick markings carried by the stated maps and isotopies. Consequently \sref{eq:16.1}{(16.1)} is invariant under all choices of identification with the thin representative and under the full system maps.

Finally, if a terminal system is itself a vertex $M$, use its chosen computations in \sref{eq:16.1}{(16.1)}. Part 4 of \sref{sc:16.4}{\S{}16.4} joins every term tuple to $M$, so $I$ is exactly its generator. Every terminal system has such a realization by \sref{sc:16.5}{\S{}16.5}. Invariance and linear independence of the generators now prove uniqueness at terminal systems. This completes the multiset induction. Without the simultaneous rule it would not follow just from the individual calculations that an arbitrary changing system map preserved one chosen generator on the list.

\section{Recognition}\label{sc:16.8}

The established value is constant on all moves and their inverses, and on system maps. By the movie and stabilization assertions of \sref{ch:3}{Chapters 3}--\sref{ch:4}{4} it is constant on the marked outputs up to the required homeomorphisms. Conversely all edges joined genuine equivalent outputs. Every supplied splitting is already a system with that output. In the language of \sref{st:0.10}{Lemma~0.10}, the extra-vertex calculation in \sref{sc:16.6}{\S{}16.6} and the simultaneous calculation in \sref{sc:16.7}{\S{}16.7} together give condition 4. In particular taking a vertex as an initial presentation and taking no steps is one of the permitted descents. Thus take one actual stabilized output in each component. To recognize an input, search among these representatives in parallel for an actual relative identification with the input, preserving order or realizing the specified sign. A successful witness exists and all successful witnesses give the same component.

\assertion{\sref{st:16.2}{Proposition~16.2}.\label{st:16.2}} With the preceding lemmas, the relative splitting claim holds at a Seifert component, a torus product or a solid torus, assuming it for the strictly smaller ambient pieces of \sref{sc:6.2}{\S{}6.2}. All additional descents of systems, width comparisons and incidence calculations used here are internal to the finite construction at this step.

\chapter{The connected decision algorithm}\label{ch:17}

The input consists of finite PL models as in \sref{sc:0.1}{\S{}0.1}. We first separate the choices that change the geometric calculation from those that change its interpretation. Cutting depends on whether the surface has boundary. The ambient space determines which complementary components can correspond. A prescribed identification removes the search for a surface map. The choice of isotopy changes the requested motion but leaves the endpoint test unchanged.

\section{From the surface to the boundary equations}\label{sc:17.1}

Write \texttt{FREE} for an image comparison. Otherwise let $f:S_1\to S_2$ be the given PL identification, so $f=e_2e_1^{-1}$ for two parametrized embeddings with common source. In three-space compactify and retain infinity as a marked complementary point. In the sphere there is no marked point. Throughout, homeomorphisms between the oriented three-dimensional pieces preserve orientation.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}MatchSurfaces(first, second, space, motion, identification)}\par
\hangindent=4.16em\hspace*{2.16em}Compare orientability, Euler characteristic and number of rims\par
\hangindent=4.16em\hspace*{2.16em}If any differ, return NO\par
\hangindent=4.16em\hspace*{2.16em}For either motion use the endpoint criterion of \sref{sc:0.2}{\S{}0.2}\par
\hangindent=4.16em\hspace*{2.16em}Cut each sphere at its surface, retaining the boundary projections\par
\hangindent=4.16em\hspace*{2.16em}If there are no rims\par
\hangindent=6.32em\hspace*{4.32em}return Closed(cuts, space, identification)\par
\hangindent=4.16em\hspace*{2.16em}Otherwise return WithBoundary(cuts, identification)\par
\end{minipage}\par\addvspace{.8\baselineskip}

\texttt{motion} is ordinary or ambient isotopy. By \sref{st:0.2}{Lemma~0.2} the two values give the same answer. The choice of motion requires no additional subroutine. In both branches we decide the existence of a single homeomorphism at the endpoint.

\topic{Closed surfaces.} The two components of the cut carry opposite boundary orientations on the surface. With a fixed naming on the source, try both namings on the target in $S^3$. In $\mathbb R^3$ name the component at infinity $B$ on each input. An extension on a ball with a prescribed sphere map is tested by the orientation condition and coning.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}Closed(cuts, space, identification)}\par
\hangindent=4.16em\hspace*{2.16em}For each allowed matching of the two components\par
\hangindent=6.32em\hspace*{4.32em}label corresponding pieces A and B\par
\hangindent=6.32em\hspace*{4.32em}use the surface orientations induced by A\par
\hangindent=6.32em\hspace*{4.32em}if a map f is prescribed\par
\hangindent=8.48em\hspace*{6.48em}if f reverses these orientations, continue\par
\hangindent=8.48em\hspace*{6.48em}if f extends on A and on B, return YES\par
\hangindent=6.32em\hspace*{4.32em}otherwise\par
\hangindent=8.48em\hspace*{6.48em}if the surface is a sphere, return YES\par
\hangindent=8.48em\hspace*{6.48em}insert a product between A and B on each input\par
\hangindent=8.48em\hspace*{6.48em}require one common base map at the two ends\par
\hangindent=8.48em\hspace*{6.48em}if SolveConfiguration succeeds, return YES\par
\hangindent=4.16em\hspace*{2.16em}Return NO\par
\end{minipage}\par\addvspace{.8\baselineskip}

Use \sref{st:1.1}{Lemma~1.1} with no variable annuli for prescribed extension on either side of positive genus. In particular a prescribed map of a sphere still goes through the orientation check. A reversal can be realized by exchanging the two balls in $S^3$ but would exchange the components at infinity and away from infinity in three-space. The supplementary low-genus tests in \sref{sc:0.7}{\S{}0.7} are optional. No separate knot-isotopy algorithm is required.

\topic{Surfaces with boundary.} Here the cut has one component and its boundary has seams. Retain the projection $\rho_S$ of \sref{sc:0.4}{\S{}0.4}, including the local orientation on each face. Since the open complement is connected there is no remaining dependence on the ambient space. In particular both faces of an orientable surface lie on the boundary of the same piece, wherever infinity is placed.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}WithBoundary(cuts, identification)}\par
\hangindent=4.16em\hspace*{2.16em}If a map f is prescribed\par
\hangindent=6.32em\hspace*{4.32em}compute L(f) on the entire cut boundary by \sref{eq:0.2}{(0.2)}\par
\hangindent=6.32em\hspace*{4.32em}return whether L(f) extends on the one piece\par
\hangindent=4.16em\hspace*{2.16em}If the surface is a disk, return YES\par
\hangindent=4.16em\hspace*{2.16em}Construct P, the trimmed base R and the embedded bundle on each input\par
\hangindent=4.16em\hspace*{2.16em}For each bijection of rims and each choice of their directions\par
\hangindent=6.32em\hspace*{4.32em}fix the circle maps and prescribe the annuli by \sref{eq:0.3}{(0.3)}\par
\hangindent=6.32em\hspace*{4.32em}discard assignments impossible on the base by \sref{sc:0.5}{\S{}0.5}\par
\hangindent=6.32em\hspace*{4.32em}if R is orientable\par
\hangindent=8.48em\hspace*{6.48em}retain the product end matching determined by the directions\par
\hangindent=6.32em\hspace*{4.32em}otherwise\par
\hangindent=8.48em\hspace*{6.48em}use the orientation lift on the single twisted horizontal face\par
\hangindent=6.32em\hspace*{4.32em}for each of these trials compatible with the rim maps\par
\hangindent=8.48em\hspace*{6.48em}if SolveConfiguration succeeds, return YES\par
\hangindent=4.16em\hspace*{2.16em}Return NO\par
\end{minipage}\par\addvspace{.8\baselineskip}

In the first branch use the prescribed test of \sref{st:0.6}{Proposition~0.6}, including the disk convention. In the free branch a trial specifies where the horizontal faces and each of their rims go. Check the induced directions and incidences, and require the base map to have the specified values at $u=1$. The map across each $Q_C$ is prescribed with zero additional power. The rim directions of an orientable base with nonempty boundary determine a global sign once checked for compatibility. Use one base map on both product ends. For a twisted bundle we accept either determinant sign. There is no independent choice of the lift after the base map is known.

\topic{The common solver.} The two initial configurations differ in how the ends of the bundle meet the pieces. All later calls use the same rules. A recursive instruction to solve the resulting configurations succeeds if any allowed branch succeeds. Run positive searches in parallel when existence of at least one witness has been proved. Negative answers must follow from a decision procedure or exhaustion of a finite list.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}SolveConfiguration(source, target, constraints)}\par
\hangindent=4.16em\hspace*{2.16em}Try each permissible finite incidence match\par
\hangindent=6.32em\hspace*{4.32em}normalize the elementary surfaces and the disjoint powers\par
\hangindent=6.32em\hspace*{4.32em}if no free region remains\par
\hangindent=8.48em\hspace*{6.48em}solve the extension lattices and the remaining integer equations\par
\hangindent=6.32em\hspace*{4.32em}else if a facing product compresses at both ends,\par
\hangindent=9.02em\hspace*{7.02em}or a twisted end compresses\par
\hangindent=8.48em\hspace*{6.48em}extract its relative compression bodies\par
\hangindent=8.48em\hspace*{6.48em}build the splitting region with its actual suture data\par
\hangindent=8.48em\hspace*{6.48em}replace it by the output of DecoratedActions\par
\hangindent=8.48em\hspace*{6.48em}solve the resulting configurations\par
\hangindent=6.32em\hspace*{4.32em}else\par
\hangindent=8.48em\hspace*{6.48em}compute the one-piece boundary descriptions\par
\hangindent=8.48em\hspace*{6.48em}if a nonperipheral refinement is available\par
\hangindent=10.64em\hspace*{8.64em}refine at the finite possible matches and solve again\par
\hangindent=8.48em\hspace*{6.48em}else\par
\hangindent=10.64em\hspace*{8.64em}transmit whole products through intervening ends\par
\hangindent=10.64em\hspace*{8.64em}solve closed product cycles and transport all boundary powers\par
\hangindent=10.64em\hspace*{8.64em}consume remaining relations of maximum weight as in \sref{sc:2.6}{\S{}2.6}\par
\hangindent=10.64em\hspace*{8.64em}solve the resulting configurations\par
\hangindent=4.16em\hspace*{2.16em}Return YES if any branch succeeds, and NO otherwise\par
\end{minipage}\par\addvspace{.8\baselineskip}

All comparisons on pieces without free ends use the actual boundary maps, with the powers recorded on the indicated copies. Once the reductions leave the product of disjoint twists and linear equations, \sref{st:1.1}{Lemma~1.1} supplies the lattice cosets, including any required rejection. The cycle test is \sref{sc:2.4}{\S{}\S{}2.4}--\sref{sc:2.5}{2.5}. The multiset of \sref{sc:2.6}{\S{}2.6} decreases for each recursive step, taking the indicated grouped operation as a single step. In the independent incompressible case this routine makes no call to the splitting algorithm. This distinction is essential in the calls for matching incompressible cuts and for recognizing terms.

\section{The splitting calls}\label{sc:17.2}

The arguments for the next routine are two actual marked splittings of oriented sphere submanifolds, with the orders or determinant data in question. It returns a finite description of possible boundary maps as in \sref{sc:2.1}{\S{}2.1}. A finite union may have no member.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}DecoratedActions(source, target)}\par
\hangindent=4.16em\hspace*{2.16em}Use sphere decomposition and horizontal maximal bodies in each input\par
\hangindent=4.16em\hspace*{2.16em}For each irreducible core with injective horizontal boundary\par
\hangindent=6.32em\hspace*{4.32em}use the disk and ball conventions if applicable\par
\hangindent=6.32em\hspace*{4.32em}otherwise make the ambient problem once by \sref{sc:6.1}{\S{}6.1}\par
\hangindent=6.32em\hspace*{4.32em}compute its relative lists through the required genus\par
\hangindent=6.32em\hspace*{4.32em}compute the finite reference comparisons of \sref{sc:5.4}{\S{}5.4}\par
\hangindent=4.16em\hspace*{2.16em}Make the record graphs with orders, signs and final stabilizations\par
\hangindent=4.16em\hspace*{2.16em}Locate the two input records under their own exterior prescriptions\par
\hangindent=4.16em\hspace*{2.16em}Match records across all allowed summand and incidence choices\par
\hangindent=4.16em\hspace*{2.16em}Return the boundary constraints on the plain pieces,\par
\hangindent=7.94em\hspace*{5.94em}product or twisted regions, rigid maps and disjoint powers\par
\end{minipage}\par\addvspace{.8\baselineskip}

The justification is \sref{st:5.1}{Proposition~5.1}. In particular \sref{sc:5.4}{\S{}5.4} on a region with injective horizontal boundary needs only the relative calculation on that same region, followed by boundary action computations. When this call concerns a listed splitting \textbf{already in a smaller cell}, pass that smaller ambient description instead of invoking \sref{sc:6.1}{\S{}6.1}. The use of the boundary action at such a splitting introduces no new general configuration problem. The remaining free surfaces in the marked match are incompressible.

The relative input consists of the ambient manifold, the prescribed cuts and chosen region, the marked boundary and the target type and genus. We want all the equivalence classes under maps fixed on the boundary of this region. Include the ordered ordinary case and the determinant-marked one-sided case as required. Retain actual representatives throughout.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}RelativeList(X, F, C, boundary, type, genus)}\par
\hangindent=4.16em\hspace*{2.16em}Dispose of the elementary cases and boundary parallelisms of \sref{sc:6.2}{\S{}6.2}\par
\hangindent=4.16em\hspace*{2.16em}Choose the distinguished end and compute the JSJ data\par
\hangindent=4.16em\hspace*{2.16em}If it meets a hyperbolic block\par
\hangindent=6.32em\hspace*{4.32em}form the partial cells, strands and fixed cuts of \sref{ch:8}{Chapter~8}\par
\hangindent=6.32em\hspace*{4.32em}compute the relative kernel list by HyperbolicGraph\par
\hangindent=6.32em\hspace*{4.32em}recognize images under the finite coset representatives\par
\hangindent=6.32em\hspace*{4.32em}take orbits on this list\par
\hangindent=4.16em\hspace*{2.16em}Otherwise\par
\hangindent=6.32em\hspace*{4.32em}use the Seifert, product or solid torus tests\par
\hangindent=6.32em\hspace*{4.32em}compute the relative list by AnnularGraph\par
\hangindent=4.16em\hspace*{2.16em}Return one genuine splitting per component or orbit\par
\end{minipage}\par\addvspace{.8\baselineskip}

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}HyperbolicGraph(problem, distinguished end)}\par
\hangindent=4.16em\hspace*{2.16em}Obtain the shorter lists for the same kernel when required\par
\hangindent=4.16em\hspace*{2.16em}Use \sref{ch:10}{Chapters 10}--\sref{ch:12}{12} for the level and collar bounds\par
\hangindent=4.16em\hspace*{2.16em}Make the bounded tuples and shorter names of \sref{sc:12.3}{\S{}12.3}\par
\hangindent=4.16em\hspace*{2.16em}Use the smaller cell lists and the expansion comparisons of \sref{ch:7}{Chapter~7}\par
\hangindent=4.16em\hspace*{2.16em}Add all the edges of \sref{sc:12.3}{\S{}12.3}, using the searches of \sref{sc:12.4}{\S{}12.4}\par
\hangindent=4.16em\hspace*{2.16em}Return the components and their actual outputs\par
\end{minipage}\par\addvspace{.8\baselineskip}

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}AnnularGraph(problem)}\par
\hangindent=4.16em\hspace*{2.16em}List the thin arrangements with their orders and lifts\par
\hangindent=4.16em\hspace*{2.16em}Make the finite tests and changes of \sref{ch:13}{Chapter~13}\par
\hangindent=4.16em\hspace*{2.16em}Compute the thresholds of \sref{ch:15}{Chapter~15} and the bounded drawings of \sref{ch:14}{Chapter~14}\par
\hangindent=4.16em\hspace*{2.16em}Make the marked tuples and compare them by \sref{sc:16.1}{\S{}\S{}16.1}--\sref{sc:16.2}{16.2}\par
\hangindent=4.16em\hspace*{2.16em}Impose the local and incidence relations of \sref{sc:16.3}{\S{}16.3}\par
\hangindent=4.16em\hspace*{2.16em}For each vertex add the individual and simultaneous edges of \sref{sc:16.4}{\S{}16.4}\par
\hangindent=4.16em\hspace*{2.16em}Use the searches of \sref{sc:16.5}{\S{}16.5} whenever an actual lower term is required\par
\hangindent=4.16em\hspace*{2.16em}Return the components and their actual outputs\par
\end{minipage}\par\addvspace{.8\baselineskip}

Each run needs only finitely many smaller requests. No uniform bound over higher targets is needed. First transfer a region with a specified target to it by a patterned homeomorphism. \sref{ch:7}{Chapter~7} bounds the genera needed for insertions from the topology after the bounded cuts. Test an order reversal against the oppositely ordered entry. Carry the determinant sign through the actual identifications and stabilization. Locate an input by parallel search for maps of marked pairs to the finite representatives. At the kernel stage include the certificate of \sref{sc:8.5}{\S{}8.5} or use adaptation and descent as in \sref{sc:12.6}{\S{}12.6}.

\section{Why the procedure halts}\label{sc:17.3}

The preliminary tests are finite. In the closed case there are at most two component matchings. With nonempty boundary there are at most $2^b b!$ rim assignments, with at most two product end matchings for each. Constructing the cut, the collars and the lift terminates by \sref{sc:0.4}{\S{}0.4} and \sref{sc:0.5}{\S{}0.5}. A prescribed map leaves only the finite extension tests of \sref{sc:1.1}{\S{}1.1} and the ball convention. These bounds concern the initial choices only.

For the free map there are three nested arguments. We solve equations for unknown boundary maps, we classify splittings in successively smaller ambient manifolds, and we form a finite graph at a fixed ambient input. Within the last argument an auxiliary search can pass through configurations of unbounded size. Its termination follows from existence of a successful finite path and fair enumeration. The orders that enter these arguments are different.

\par\addvspace{.5\baselineskip}\noindent{\small\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.12}%
\begin{tabular}{@{}p{.36\linewidth}@{\hspace{.035\linewidth}}p{.605\linewidth}@{}}\toprule
\textbf{\color{ink}Operation} & \textbf{\color{ink}Reason given for termination} \\[2pt]
\midrule
\raggedright Replacements at a free surface & \raggedright The multiset of surface weights in \sref{sc:2.6}{\S{}2.6}, independent of the complexity of the plain pieces \tabularnewline[3pt]
\raggedright Making a core list & \raggedright One drilling per new core, followed by the ambient induction in \sref{sc:6.2}{\S{}6.2} \tabularnewline[3pt]
\raggedright Splittings used at sheet fronts, expansions and marked matches & \raggedright Strictly smaller ambient weight, even if genus or boundary data there change \tabularnewline[3pt]
\raggedright Shorter boundary calculation at a hyperbolic end & \raggedright Same root and kernel, with fewer sutures \tabularnewline[3pt]
\raggedright Lowering at one or two annular tests & \raggedright Lexicographic width and winding, using incidence dimension last, \sref{sc:15.1}{\S{}\S{}15.1} and \sref{sc:15.9}{15.9} \tabularnewline[3pt]
\raggedright Search for a representative after a prescribed first move & \raggedright Existence of some finite descending path, \sref{sc:12.4}{\S{}\S{}12.4} and \sref{sc:16.5}{16.5} \tabularnewline[3pt]
\raggedright Finding a map once existence is decided & \raggedright Enumeration of finite PL witnesses \tabularnewline[3pt]
\bottomrule\end{tabular}\par}\addvspace{.65\baselineskip}

A sphere sum, an erasure, a recorded descent or an auxiliary expansion does not require solving the full equivalence problem on an arbitrary lower \textbf{system} by a recursive call. Where an actual lower term is needed, search for one successful representative path. The multiset induction on global systems proves that any such path gives the right answer. The finite graph uses neither an oracle for genuine terminality nor a decision that an arbitrary pair of disk sets has no disjoint representatives. It is important that the coverage steps of \sref{sc:12.4}{\S{}\S{}12.4} and \sref{sc:16.5}{16.5} precede the uniqueness arguments and do not use them.

A further distinction concerns soundness. The construction must give an identification for every edge by the checked moves starting on a common system, by a listed match with an actual map, or by an already completed smaller comparison. In particular an instruction to identify generators in a rational relation in \sref{sc:16.4}{\S{}16.4} uses the correspondences of \sref{sc:16.3}{\S{}16.3}. It would be circular to submit pairs of arbitrary outputs at the current type and genus for an equality decision. The graph components are computed only after the finite edges have been made.

\clearpage
\section{Proof of the decision theorem}\label{sc:17.4}

\assertion{\sref{st:17.1}{Theorem~17.1} (decision theorem).\label{st:17.1}} Let $X$ be $\mathbb R^3$ or $S^3$. For finite PL models of compact connected tame surfaces in $X$, \texttt{MatchSurfaces} terminates and decides each of the following questions.
\begin{enumerate}
  \item Does an ambient isotopy carry the first image onto the second?
  \item Can some parametrizations of the two images be joined by an ordinary isotopy?
  \item For given embeddings $e_1,e_2$, can an ambient isotopy realize $H_1e_1=e_2$?
  \item Are those given embeddings ordinarily isotopic?
\end{enumerate}
The conclusions apply uniformly to closed surfaces and to surfaces with nonempty boundary, including one-sided surfaces. Genus and the number of boundary components are unrestricted. Ordinary paths may include wild embeddings. Boundary circles are free to move during the isotopy.

\pf\textit{Recognition of splittings.}\phantomsection\label{induction} First establish the relative splitting assertion of \sref{sc:0.8}{\S{}0.8}. Use induction on the ambient weight of \sref{sc:6.2}{\S{}6.2}, for all cut systems, orders, genus bounds and labels at once. A new irreducible core can be put into this class once by \sref{sc:6.1}{\S{}6.1}. Thereafter every call concerning splittings of local pieces uses the inherited ambient description. In each hyperbolic case take the subsidiary induction over the number of sutures on the distinguished torus, keeping the kernel fixed. The ball and elementary cases of \sref{ch:5}{Chapters 5} and \sref{ch:6}{6} start the inductions. For the other inputs the block at the distinguished torus or the exception for a product or solid torus chooses one of the two finite graphs.

In each graph the following implications are needed. They also describe where termination alone would fall short of a decision.

\begin{enumerate}
  \item Every graph edge compares two outputs related by the permitted maps. This uses actual realizations of the moves, smaller comparisons and marked terms, including the tested redundant terms.
  \item Immediate lower readings at a common system agree. In a possible discrepancy all unaffected chambers are already terminal for the local operations and can be represented on the indicated lists. The localization and finite local relations then rule out the discrepancy. For the two constructions use \sref{sc:12.5}{\S{}\S{}12.5} and \sref{sc:16.6}{16.6} respectively.
  \item At a terminal the assignment is independent of the choices of positions and marks and invariant under the required maps. Any extra vertex receives just the value of its actual output. This includes the collar and translation identifications in \sref{sc:12.5}{\S{}12.5} and the simultaneous comparison \sref{eq:16.1}{(16.1)}.
  \item Connectivity of the presentations of the same marked output, \sref{st:3.2}{Proposition~3.2} with the conventions of \sref{ch:4}{Chapter~4}, makes these assignments invariant on the whole output, including the prescribed stabilizations. Conversely step 1 prevents any false identification. Hence the two lists have the required recognition property by \sref{st:12.2}{Propositions 12.2} and \sref{st:16.2}{16.2}.
\end{enumerate}

Thus the induction computes the relative classes with recognition. At a hyperbolic block the final finite quotient is part of \sref{st:12.2}{Proposition~12.2}. Each graph calculation has finite scope by \sref{sc:12.3}{\S{}\S{}12.3}--\sref{sc:12.4}{12.4} or \sref{sc:16.1}{\S{}\S{}16.1}--\sref{sc:16.5}{16.5}. The one-piece relative calculations in \sref{st:5.1}{Proposition~5.1} now supply the required boundary actions for splittings. In making these calculations on smaller regions we have only used the independent, incompressible case of \sref{st:2.1}{Proposition~2.1} in addition to the smaller solvers. No invocation of the general configuration decision at the original weight has been made.

\topic{The simultaneous boundary calculation.}\phantomsection\label{joint} At this point \sref{st:2.1}{Proposition~2.1} applies in full by the multiset induction of \sref{sc:2.6}{\S{}2.6}. This finishes the general configuration calculation. Its input can contain any finite number of free bases, since the induction in \sref{sc:2.6}{\S2.6} is on finite multisets. In particular, the algorithm keeps a shared twist variable through every restriction and solves the resulting integer equations jointly. This is the conclusion used in \sref{st:20.4}{Proposition~20.4}. We verify that the two initial calls ask exactly for the desired endpoint. For prescribed identifications we can omit the preceding splitting argument altogether.

\topic{Closed input.} Every match determines one of the allowed component matchings by \sref{st:0.1}{Lemma~0.1}. For such a permutation the two product ends must carry a common base map. This condition is necessary and sufficient by \sref{st:0.3}{Proposition~0.3}. A solution gives matching restrictions after a collar adjustment, hence a sphere homeomorphism. Conversely a sphere match gives such a solution by restriction, including when it exchanges the two sides. The sphere shortcut uses two balls. For a prescribed identification \sref{st:0.4}{Corollary~0.4} tests the two extensions of that very map. The orientation check prevents an exchange incompatible with the chosen permutation.

\topic{Input with boundary.} The cut of \sref{st:0.5}{Lemma~0.5} is connected. With a prescribed identification the necessity and sufficiency of extending $L(f)$ are \sref{st:0.6}{Proposition~0.6}. For an image match the issue is whether there exists any such $f$. By \sref{st:0.7}{Proposition~0.7} every match survives one of the rim assignments, with an actual product or twisted bundle embedded next to $P$. Hence the call to the configuration solver lies in its stated domain. In the other direction read a base map from a solution, restore the strips by the chosen circle maps, and transfer the extension to the original cut. Its boundary restriction is isotopic to $L(f)$ for the reconstructed $f$. Realize that representative by a collar adjustment. Descent under the quotient gives an ambient match. The disk shortcut uses the same test on a ball. These implications use neither a classification of unmarked thickenings nor an assumption that the complement has two components.

\topic{The ambient space and the motion.} In $S^3$ the oriented match is the required ambient endpoint. In three-space the necessity of the component condition follows by compactification. Its sufficiency follows by moving the marked point within the target complement component and then taking an isotopy fixing that point, as in \sref{st:0.1}{Lemma~0.1}. This works for all the matches just obtained, since the closed branch imposes that condition and in the other branch it is automatic. Finally \sref{st:0.2}{Lemma~0.2} identifies questions 1 and 2 and questions 3 and 4 without changing the prescribed point correspondence. The finite preliminary choices and \sref{sc:17.3}{\S{}17.3} ensure termination in every case.\qend

\topic{Recovering a map.} After a positive answer one may search directly for an oriented PL match of the input pairs, including the marked point at infinity where present. For prescribed PL maps require the exact restriction. Subdivide compatibly and enumerate simplicial witnesses as in \sref{sc:0.9}{\S{}0.9}. Existence of such a witness follows from \sref{sc:0.2}{\S{}0.2}. The proof gives no practical running-time bound.

\section{Using the invariants as input}\label{sc:17.5}

\assertion{\sref{st:17.2}{Corollary~17.2}.\label{st:17.2}} Equivalence of the closed diagrams of \sref{eq:0.4}{(0.4)}, with sides ordered or allowing exchange, is decidable under the promise that both are realizable. The same holds for the marked inclusions of \sref{eq:0.6}{(0.6)}, with changes of marking in $\Gamma_F$ or with the marking fixed, under the corresponding realization promise.

\pf The input convention and the two positive searches are given in \sref{sc:0.7}{\S{}0.7}. The promise concerns all the data, including the form for closed surfaces and the prescribed domain and marking convention for surfaces with boundary.

\par\addvspace{.8\baselineskip}\noindent\begin{minipage}{\linewidth}\small\ttfamily\raggedright\setlength{\parindent}{0pt}
\hangindent=2.00em\hspace*{0.00em}{\bfseries\color{sea}CompareInvariants(first, second, convention)}\par
\hangindent=4.16em\hspace*{2.16em}Reject different types when a model type is specified\par
\hangindent=4.16em\hspace*{2.16em}For each input\par
\hangindent=6.32em\hspace*{4.32em}enumerate embedded models with the relevant side or surface marking\par
\hangindent=6.32em\hspace*{4.32em}search in parallel for isomorphisms to the computed data\par
\hangindent=6.32em\hspace*{4.32em}retain a successful model with its isomorphism\par
\hangindent=4.16em\hspace*{2.16em}For closed diagrams\par
\hangindent=6.32em\hspace*{4.32em}use FREE in three-space for ordered sides, marking B exterior\par
\hangindent=6.32em\hspace*{4.32em}use FREE in the sphere when exchange is allowed\par
\hangindent=4.16em\hspace*{2.16em}For inclusions with boundary\par
\hangindent=6.32em\hspace*{4.32em}use the sphere, with FREE if changes of marking are allowed\par
\hangindent=6.32em\hspace*{4.32em}otherwise use the identification given by the two retained markings\par
\hangindent=4.16em\hspace*{2.16em}Return MatchSurfaces on the retained models with these choices\par
\hangindent=6.32em\hspace*{4.32em}and ambient motion\par
\end{minipage}\par\addvspace{.8\baselineskip}

Each search succeeds by realizability, including for the fixed marking convention because we enumerate the parametrizations as well. In the closed case \sref{st:0.8}{Theorem~0.8} makes the answer independent of the recovered models, with the sign change of the form in a side exchange. In the boundary case this is \sref{st:0.9}{Corollary~0.9}. Thus \sref{st:17.1}{Theorem~17.1} gives the desired decisions. On success one can compose the first retained isomorphism, the isomorphism induced by a geometric match and the inverse of the second retained isomorphism to obtain a witness.\qend

In both settings the restriction on the middle or domain map is essential. Completeness turns a geometric match into an algebraic certificate and conversely. The decision on negative inputs comes from the extension problem with that restriction imposed. We have made no test for realizability of arbitrary finite group data.

\chapter{Prescribed maps of surface links}\label{ch:18}

A prescribed map on a union poses a new extension problem even if each component has a simple neighborhood. A single complementary region can have many boundary components and can admit a reducing sphere. We keep its full boundary marked during decomposition and reassembly.

\fig{annuli}{.87}{Two unknotted annuli of framing zero can have linked or split cores. A comparison of the individual annuli misses the obstruction.}

\topic{The example.} An annulus homeomorphism carries a core to a curve isotopic to a core, up to orientation. Indeed the curve is essential and cuts the band into two annuli. Thus the absolute linking number of the two cores is an invariant even if components can be exchanged. One can take the absolute value of the class of one core in the infinite cyclic first homology of the complement of the other \cite[Cor.~3.45]{AT}. For either order this is $1$ in the coordinate-circle model of the Hopf link in $S^3$, by projecting to the phase of the nonvanishing coordinate. It is $0$ for the split pair, by a spanning disk in its own ball. In \sect{c18:examples} we see how the extension test detects the difference without computing linking numbers.

\topic{Reading guide.} The main criterion is \hit{c18:criterion}{Theorem~18.3}. The relative decomposition in \hit{c18:factors}{Theorem~18.5} is useful also for free endpoint maps. The decision procedure and its proof appear in \sect{c18:algorithm}.

\section{The endpoint problem}\label{c18:input}\label{sc:18.1}

Write $X=S^3$ or $\R^3$, with an orientation. A \emph{surface link} here is a finite disjoint union $S=\bigsqcup_{i=1}^n S_i$ of compact connected tame surfaces embedded in $X$. This is a codimension-one problem. Surfaces are disjoint up to and including their boundary circles, which we call rims. We use no assumption of separation by balls. Consider a second link $S'$ and a homeomorphism
\[
       f=\bigsqcup_i f_i:S\longrightarrow S',\qquad f_i:S_i\longrightarrow S'_{\sigma(i)} .
\]
If the data are two embeddings $e_0,e_1$ of the same source, take $f=e_1 e_0^{-1}$ on their images.

An \emph{ordinary isotopy} realizing $f$ is a continuous map $S\times[0,1]\to X$ whose slices are embeddings, beginning with the inclusion and ending with $f$ followed by inclusion. An \emph{ambient isotopy} is an isotopy $H_t$ of $X$ by homeomorphisms, starting at the identity, with $H_1|_S=f$. Both evaluation and inverse evaluation are continuous. The prescription is imposed only at the endpoint. For the image problem one may choose $f$ freely, subject to any component labels. A label specifies where a component goes, leaving the point correspondence open.

\claim{Theorem~18.1.}\label{st:18.1}\label{c18:main} There is a uniform algorithm for both prescribed endpoint problems. Their answers agree. It permits unbounded genus, number of rims and number of components. For a finite list of candidate maps it can return the sublist of all realizable ones.

\topic{Input convention.} Use finite oriented PL three-spheres with the surfaces as subcomplexes. Here PL means piecewise linear. For three-space use the one-point compactification with an additional marked point $\infty$ outside the surfaces. Give $f$ as a simplicial isomorphism on specified subdivisions. Coordinates when needed are real algebraic. A pair of abstract ambient models is identified with the common ambient space by oriented charts of the entire spheres, respecting the marked points. The choice does not matter by \sect{c18:motion}. We assume valid input. The empty link matches just the empty link, provided the empty assignment is admitted. Below $n>0$.

A finite model is needed for a decision problem. The assertion about tame surfaces means that one can pass to such representatives without changing the topological question. It does not ask for a triangulation algorithm on an arbitrary continuous function. The prescribed PL data must model the markings too.

\topic{Relation to other problems.} A free map amounts to a quantifier over all surface homeomorphisms. The test below handles a single choice at a time. Enumerating such choices and waiting for success would give no stopping rule on a negative instance. This distinction persists even for one torus.

\topic{Background.} The connected cutting constructions and the rigid extension test are given in \sref{sc:0.3}{\S\S0.3}--\sref{sc:0.5}{0.5} and \sref{sc:1.1}{\S1.1}. We give the full argument for a union here. The proof uses the pattern methods of Friedl, Munser, Quintanilha and Santos Rego \cite{FMQR} and the Haken--Matveev recognition theorem they state. The additional issue for a union is that one piece can be reducible and can carry many old boundary components.

\section{Which endpoints are possible?}\label{c18:motion}\label{sc:18.2}

\claim{Lemma~18.2.}\label{st:18.2}\label{c18:endpoint} For a PL input the following are equivalent.
\begin{enumerate}
\item There is an ordinary isotopy with endpoint $f$.
\item There is an ambient isotopy with endpoint $f$ on $S$.
\item There is an oriented homeomorphism of the compactified pairs restricting to $f$. In three-space it must carry the region containing the source mark to the region containing the target mark.
\end{enumerate}
In the third condition one can require a PL homeomorphism and exact agreement at the marks.

\pf An ambient motion gives an ordinary one. It preserves orientation, and its last map in three-space is proper, so extends across infinity.

For the implication from ordinary to ambient motion use Craggs's theorem \cite[Thm.~2]{CraA}, applied to the entire source. It is a compact polyhedron without local cut points. A disk or half-disk neighborhood remains connected on deletion of its center. Hence the two PL embeddings are related by a PL ambient isotopy. The theorem replaces the path and preserves the parametrized ends.

Here is the ambient implication using the local form \cite[Thm.~1.1(a)]{CraI}. Each embedding, possibly wild, has a uniform neighborhood in which any two embeddings with tame images are related by an ambient isotopy. Subdivide time so each closed interval of the path lies in one such neighborhood, possible by uniform continuity and the Lebesgue number lemma. At each shared endpoint choose an embedding with tame image in both neighborhoods by Bing's approximation theorem for finite two-complexes \cite[Thm.~5]{BingC}. This version allows the rims to lie in the ambient interior. For the relation between the two approximation results see \cite[\S4.2, after Thm.~4.9]{Par}. Keep the two given ends. Concatenate the successive motions, composing each with the preceding endpoint. This uses only approximation at finitely many times.

Suppose now there is a homeomorphism as in 3. Move the image mark to the target mark along a path in its open region by homeomorphisms supported in finitely many coordinate balls. The whole link stays fixed. Every oriented homeomorphism of the sphere is isotopic to the identity. Indeed, isotope to a PL map by uniqueness of the PL structure applied to the transported structure \cite[Thm.~2(2)]{Ham}. Use the Disc Theorem \cite[Thm.~3.1]{FMQR} to correct the map on one parametrized ball, then the Alexander trick on the complementary ball \cite[Prop.~3.22(i)]{RS}. If the endpoint fixes a mark, identify the mark with the unit quaternion $1$ and replace the isotopy $h_t$ from the identity by $x\mapsto h_t(1)^{-1}h_t(x)$. This fixes the mark at every time with the same endpoints.

For the PL conclusion in three-space one may apply Craggs in the sphere to the ordinary path just obtained. The new oriented endpoint still has the same correspondence of regions, by the side rule proved in \sect{c18:tree}. Move the mark by PL maps along a polygonal path as above. In a ball moving one interior point to another is done by coning a boundary triangulation from the two points.\finish

\section{The incidence tree and the exterior}\label{c18:tree}\label{sc:18.3}

Let $c$ count the closed components. Alexander duality \cite[Cor.~3.45]{AT} gives
\[
 \dim_{\F_2}\widetilde H_0(S^3\setminus S;\F_2)
       =\dim_{\F_2} H^2(S;\F_2)=c .
\]
Indeed over $\F_2$ the sum of the triangles is the only nonzero top cycle on each closed component. On a component with boundary a cycle must have zero coefficient along every boundary triangle and hence everywhere. The complement has $c+1$ open connected regions.

First use only the closed components. Each by itself separates, with two distinct local sides by the PL disk charts. For detail, the sides along a connected component locally continue along every path. The two open regions must both meet this collar since each has nonempty frontier. Thus they label its two sheets globally. The resulting coorientation makes the surface orientable. With several closed components, the same two sides still meet distinct regions, each along the whole component.

Join the two incident regions by an edge for each closed surface. A polygonal path transverse to these surfaces gives a walk, so the graph is connected. It has $c$ edges and $c+1$ vertices and is a tree. Adding the bordered components leaves the number of regions unchanged. Each old region retains open points, so none can split. Attach each bordered component as a label to its containing vertex. In three-space root this tree at the region containing $\infty$.

\fig{root}{.75}{The underlying path is the same. The rust dot records the region of infinity, an end vertex for concentric spheres and the middle vertex for side-by-side spheres.}

\topic{The side rule.} An orientation of a closed component selects the side inducing that orientation as its boundary. An oriented ambient match must take it to the side inducing the transported orientation. Consequently a given surface map determines the vertex match if it exists. Each vertex is incident to an edge unless the tree has just one vertex. This proves the assertion used in \sect{c18:motion}. In the example the unrooted sphere pairs do match. Choose the point at infinity in the shell of the concentric pair and use stereographic projection from there. The two spheres then bound disjoint round balls, which can be moved to any specified two separate round balls by the Disc Theorem \cite[Thm.~3.1]{FMQR}. Choose the chart to preserve orientation. The rooted trees preclude an image match in the original three-space.

\section{A simultaneous extension criterion}\label{c18:cut}\label{sc:18.4}

Delete the face gluings across all surface triangles, retaining only the identifications forced by the other face gluings. Subdivide to obtain a compact oriented PL three-manifold $M$ and a quotient $q:M\to S^3$. Locally at a surface point the construction cones the cut in the link sphere. For an interior point cut along a polygonal circle to get two disks. At a rim cut along a polygonal arc to get one disk. Indeed, after straightening the arc on the sphere its complement is connected and the cut has one boundary circle and Euler characteristic $2-1=1$. Endpoints of the arc stay single while its interior is doubled. These descriptions apply after subdivision at any point. Away from $S$ the quotient is unchanged, so $\operatorname{int}M\cong S^3\setminus S$. There is one compact piece $M_v$ per vertex.

Let $\widetilde S_i$ denote the cover of local orientations with involution $\tau$. At a rim extend local orientations by half-disk charts. The indicated part of $\partial M$ and its projection are
\begin{equation}\label{c18:double}
  \Sigma(S_i)=\widetilde S_i/
  (z\sim\tau z\ \text{for }z\in\partial\widetilde S_i),
             \qquad \rho_i:\Sigma(S_i)\longrightarrow S_i .
\end{equation}
The boundary orientation on a side labels the local orientation downstairs. At a rim the two sides meet in a single circle, the \emph{seam}. Thus a closed component gives two copies on different pieces. A bordered component gives one connected closed oriented surface, even when the cover itself is disconnected. Its genus is $1-\chi(S_i)$ since gluing circles does not change Euler characteristic. The unique orientation-preserving lift of a homeomorphism $f_i$ is
\begin{equation}\label{c18:lift}
  L(f_i)[x,o]=[f_i(x),(f_i)_*o].
\end{equation}
This follows by choosing sides on open faces and then taking limits at seams. The construction respects compositions and isotopies, including permutations of the rims. Write $L(f)$ for the union of the component lifts.

\claim{Theorem~18.3.}\label{st:18.3}\label{c18:criterion} A chosen $f$ is realizable precisely if there is a tree matching $\lambda$ respecting its components, the root when present and the sides in \eqref{c18:lift}, for which
\[
 p_v=L(f)|_{\partial M_v}:
       \partial M_v\longrightarrow\partial M'_{\lambda(v)}
\]
extends over an oriented homeomorphism of pieces for every $v$.

\pf An ambient match lifts on the interiors. Half-ball charts show that approaching from a chosen side forces its image side. Over a rim the target fiber is a singleton, forcing convergence by compactness. The same works for the inverse. Conversely the extensions and their inverses preserve the quotient fibers by \eqref{c18:lift}. They descend to inverse homeomorphisms, oriented on the open regions. Apply \hit{c18:endpoint}{Lemma~18.2}.\finish

\section{Keeping the original boundary}\label{c18:decompose}\label{sc:18.5}

\topic{Isotopy on the boundary.} If an extension has boundary value $p$ and $p_t$ is an isotopy starting at $p$, compose in a target collar by $p_t p^{-1}$, with time decreasing from $1$ to $0$ as one goes in. Collars exist by \cite[Cor.~2.26]{RS}. Therefore the entire boundary class suffices. For a PL isotopy use a PL taper. If the initial prescription is PL, existence of a topological match also gives a PL match by \hit{c18:endpoint}{Lemma~18.2}. Cutting that match gives actual PL extensions in \hit{c18:criterion}{Theorem~18.3}.

\topic{Tame representatives.} A finite disjoint union of compact tame images is closed and locally tame, hence tame by \cite{BingL}. Work in the sphere, keeping any mark away from the link. Carry each input to a PL image by a homeomorphism, correcting orientation by reflection and the mark by a local motion or an oriented choice of chart. By \sect{c18:motion} these oriented changes preserve the question. With PL images, each marking is isotopic within its image to a PL marking by surface classification and \cite[Appendix, Thm.~A4]{Eps}, applied after one PL identification. This adjustment is realized ambiently. Lift the isotopy of the image starting at the identity by \eqref{c18:lift}, taper in the cut collars, and descend as in \sect{c18:cut}. The collars can avoid any marked interior point. This proves the claim about finite representatives and permits free endpoint maps to be taken PL.

\topic{Separating spheres.} An interior sphere in a piece is called reducing if it does not bound a ball there. A manifold is irreducible if there is no such sphere. We use PL spheres. In an inward collar with parameter in $[0,2]$, rescale this interval onto $[1,2]$. This embeds $M_v$ into its own interior, with the boundary at height $1$. Applying $q$ embeds this copy in $S^3$.

Find a reducing sphere or certify irreducibility by \cite[Thm.~7.12]{FMQR}. An interior sphere separates its piece into exactly two parts. It separates the ambient sphere and both sides meet the piece. A path on either side can be obtained by replacing excursions across the sphere by paths in a thin parallel copy. Cut and cap with a ball on each side. Doing so simultaneously to the enclosing sphere gives spheres again by PL Schoenflies \cite[\S3.2]{FMQR}. Repeat on each new piece.

\claim{Lemma~18.4.}\label{st:18.4}\label{c18:bound} At most $n-1$ cuts occur. Every final factor has original boundary. A factor with a sphere boundary is a ball.

\pf If a side has no old boundary it fills its entire ambient ball, since its interior there is nonempty, open and closed. That contradicts reduction. Each cut therefore partitions a nonempty set of old boundary components into two nonempty sets. There are $n+c$ such components and $c+1$ initial pieces. Each cut increases the number of pieces by one. Finally an interior sphere parallel to a sphere boundary in an irreducible factor bounds a ball on the side away from that boundary. Adding its collar gives a ball.\finish

\section{Reassembling the factors}\label{c18:sums}\label{sc:18.6}

Carry a separate label on each original boundary component, including sphere boundaries. A factor remembers its parent vertex. We need uniqueness under homeomorphisms with \emph{specified restrictions} on the old boundary.

\claim{Theorem~18.5.}\label{st:18.5}\label{c18:factors} Let $p:\partial M_v\to\partial M'_w$ be an oriented PL homeomorphism. Decompose both pieces by \sect{c18:decompose}, with arbitrary choices of reducing spheres. Then $p$ extends by an oriented PL homeomorphism if and only if it takes the partition into factors to the target partition and its restrictions extend on the corresponding factors.

\pf We give the relative details of the sphere surgery proof of prime decomposition \cite[Thm.~1.5 and proof]{Hat}. Record a system of disjoint interior spheres before capping. Successive cuts can be recorded this way. In a capped piece first move the old capping balls off the next sphere by an interior isotopy, using the parametrized Disc Theorem \cite[Thm.~3.1]{FMQR}. Pull the sphere back instead. More explicitly, shrink the balls and move them into disjoint coordinate balls away from the sphere. One can place finitely many balls in sequence, fixing those already placed by applying the theorem in their connected complement. Other balls move along with the isotopy.

For the comparison allow additional capped factors homeomorphic to $S^3$ with no old boundary. Adding any disjoint sphere preserves the capped factors with their old boundary pointwise, up to an oriented identification, and adds just such an unmarked factor. In fact the sphere lies in one punctured factor. After restoring its caps it bounds a ball on a side with no old boundary by irreducibility, or by Schoenflies in $S^3$. Cutting off this ball and capping replaces the ball by another, with its attaching identification extendible by coning. The old punctures have no effect since one can cap in either order.

Suppose an extension exists. Transport the source system by it and compare with the target system. Put them in transverse position by an interior PL perturbation. If they meet, take an intersection circle innermost on a sphere of the second system. Its disk has interior disjoint from the first system. Surger the first sphere along this disk to give two spheres, pushed slightly off the old sphere on the disk side, using parallel copies of the disk. They are disjoint from the entire first system. The old sphere and these two bound a punctured sphere with three boundary spheres, disjoint from the other first-system spheres and the old boundary. This is the collar of the sphere with a thickened disk attached along the surgery circle.

Add the two new spheres and then delete the old one. The addition changes no marked factor. On deletion, the intervening punctured sphere capped on the two new faces is just a ball in place of the old cap. Thus the deletion too preserves the marked factors with their boundary parametrizations.

The surgery decreases the number of intersection circles. The copies of the disk miss the second system after pushing to opposite sides of the disk, and the remaining parts retain just the other intersection circles. At disjointness, adjoining both systems gives a common refinement. Its identifications on the original boundary are the identity in the target. Composing with the transported map proves necessity.

Conversely the sum graph of each piece is a tree, since every cutting sphere separates. If there is a single factor there is nothing to restore. Otherwise move all summing balls in each factor inside one larger interior ball. The portions of these large balls outside the summing balls are punctured spheres. Gluing them according to the sum tree gives a central sphere with one ball removed per factor. To see this, join two punctured spheres along a sphere. Filling their other holes gives two balls glued to a sphere, by coning the gluing map. Retain the other holes and iterate along the tree.

Thus each piece may be obtained by attaching the factors, each punctured once, to a central punctured sphere. Choose an oriented map of the central parts matching the holes by the factor bijection, using the Disc Theorem on the filled spheres. Its restrictions and the attaching maps prescribe maps on the puncture spheres in the factors. These prescriptions preserve boundary orientations because both attaching maps reverse them. Extend across the puncture balls by coning. By the parametrized Disc Theorem adjust each given factor map in the interior so it has exactly the resulting restriction on the ball. The adjusted maps glue to the central one without changing $p$.\finish

\topic{Consequences.} The partition into groups of old boundary components is intrinsic. Apply \hit{c18:factors}{Theorem~18.5} to the identity with the two decompositions. In particular the proof does not require a homeomorphism to take the actual cutting spheres onto one another. Nor is there any extra condition on the order of connected sums or on the positions of capping balls. Retaining just the unmarked prime types could lose the prescribed boundary correspondence.

\topic{An extreme case.} With $n$ disjoint spheres, every capped factor is a ball. The $2n$ boundary copies give exactly $2n$ factors, so there are $n-1$ cuts, attaining the bound. For prescribed comparisons the decorated tree with the side rule completely decides these links. For image comparisons each sphere permits either side assignment by choosing the corresponding orientation sign. Thus the tree, rooted in three-space, together with any labels suffices. The distinction in Figure~18.2 is an instance.

\topic{Simultaneous use.} In applying the theorem to a link, the boundary maps on different vertices do have relations with one another. One retains the same $f_i$ on both copies of a closed component and the entire map \eqref{c18:lift} on the double of a bordered component. The theorem removes the artificial sphere identifications only.

\section{A boundary pattern that forces a map}\label{c18:patterns}\label{sc:18.7}

\claim{Proposition~18.6.}\label{st:18.6}\label{c18:pattern} For two matched irreducible factors $P,P'$ of \sect{c18:decompose} and an oriented PL map $p:\partial P\to\partial P'$ that is a homeomorphism, there is an algorithm to decide whether $p$ extends to an oriented PL homeomorphism.

\pf If either boundary contains a sphere, both factors are balls by \hit{c18:bound}{Lemma~18.4} and coning works. Otherwise choose an honest simplicial triangulation of the whole target boundary. Use its one-skeleton, with short pendant edges added in triangle corners. Give the old vertices distinct valences all greater than the maximum old valence and at least four, using one distinct number per vertex over \emph{all} components. The new edges end at distinct leaves and meet only at their common starting vertex when in the same corner. Call the resulting graph $G'$. Use $G=p^{-1}G'$ on the source.

Any PL extension gives a map of these patterned manifolds. Conversely a pattern match gives a boundary homeomorphism $h$ for which $hp^{-1}$ preserves $G'$. This self-map fixes the original vertices by valence. It preserves each original edge setwise since there is just one between its two endpoints and no pendant edge joins two original vertices. Here one ignores auxiliary bivalent vertices of the PL realization. On each vertex link it preserves cyclic order, since reversal cannot fix three distinct original germs. Each triangular face is carried to itself, as its three vertices determine the simplex. Forget the pendant edges from this point onward.

Straighten the restrictions on edges by isotopies rel endpoints, using increasing maps of intervals. These give isotopies of the surface by extending the changing boundary maps over the triangles. For instance use a collar on each triangular disk, tapering to the identity, and compose with the old map. One can use PL edge isotopies by triangulating the time strip between two increasing edge maps on a common subdivision. The affine interpolation on each triangle has positive slope in the edge coordinate. The Alexander trick rel boundary on each triangular disk now gives a PL isotopy to the identity. Thus $h$ is isotopic to $p$. The match is oriented, since its boundary map is and the manifold is connected. A collar adjustment realizes $p$ exactly.

Finally, $G'$ and $G$ are one-dimensional polyhedra without isolated vertices. Their complementary components are open disks, including triangles slit from corners. Indeed cutting a triangle along an arc from the boundary to an interior leaf again gives a disk, with the two sides of the slit in its boundary. The same argument works one slit at a time, even at a common corner. A simple closed curve missing the pattern bounds a disk missing it in the same open disk. Hence no clean properly embedded disk reduces the patterned boundary. Both manifolds are irreducible with nonempty boundary, so they are sufficiently large or handlebodies. In the latter case the genus is positive and the pattern nonempty. These are exactly the required Haken hypotheses in \cite[Defs.~6.4, 6.8, 7.1--7.2, Prop.~7.3]{FMQR}. Apply Haken--Matveev recognition \cite[Thm.~7.4]{FMQR}.\finish

\section{The decision procedure}\label{c18:algorithm}\label{sc:18.8}

\begin{procedure}{PrescribedMatch$(S,S',f)$}
\step{0}{Handle the empty case. Check the supplied component and surface maps.}
\step{0}{Cut both systems and record the incidence trees, rooted if applicable.}
\step{0}{Compute all lifted maps $L(f_i)$ from oriented faces.}
\step{0}{For each tree match respecting the component maps, sides and any root}
\step{2}{split and cap each piece, keeping its original boundary components.}
\step{2}{Discard this match if the induced factor partitions disagree.}
\step{2}{For each corresponding pair of factors}
\step{4}{test the entire induced boundary map by Proposition~18.6.}
\step{2}{If all tests succeed, return yes.}
\step{0}{Return no.}
\end{procedure}

\claim{Proof of Theorem~18.1.} An affirmative endpoint gives a PL match by \hit{c18:endpoint}{Lemma~18.2}. It induces one of the tree matches. By \hit{c18:criterion}{Theorem~18.3} and the necessity part of \hit{c18:factors}{Theorem~18.5} the partitions agree and all the factor tests pass. Conversely on any successful branch \hit{c18:pattern}{Proposition~18.6} gives actual extensions on the factors. \hit{c18:factors}{Theorem~18.5} restores extensions over the pieces. These descend by \hit{c18:criterion}{Theorem~18.3} and give both kinds of motion by \hit{c18:endpoint}{Lemma~18.2}.

The cuts, labels and lifts use finite face incidences. There are finitely many tree matches and at most one for a given $f$ by the side rule. The reducing-sphere algorithm terminates at each call and \hit{c18:bound}{Lemma~18.4} bounds the number of successful cuts. Each pattern test halts. A finite list is handled by repeating the procedure.\finish

\topic{Finding a witness.} After a positive answer one can find an oriented PL sphere map by search. Enumerate finite subdivisions on both sides and simplicial isomorphisms, checking the orientation, restriction and any marks. Such searches can also recover a PL chart, collar or product once existence has been proved \cite[\S1.3]{Bar}. For precision, enumerate the abstract subdivisions with carriers in the old simplices. At a fixed size use barycentric coordinates for all new vertices. Nondegeneracy, intersections in specified faces, covering every old simplex and equality of affine restrictions are first-order real conditions. Covering, for example, quantifies over all barycentric coordinates of a point of an old simplex and tests membership in a finite union of new simplices. Real closed field quantifier elimination decides these conditions \cite[Thms.~2.77, 14.16]{BPR}. A nonempty solution set over the given algebraic data has a real algebraic point by the same theorem, obtainable by enumeration. This avoids a rational placement assumption. No such unbounded search supplies a negative decision.

\section{What the test sees}\label{c18:examples}\label{sc:18.9}

\topic{Two bands.} Consider a narrow annulus about a core in a product tube $S^1\times D^2$. In tube coordinates the band is a product with a short segment strictly inside the transverse disk. Cutting this disk along the segment gives an annulus. Its outer boundary is the old circle and the inner boundary traverses both sides of the slit. Thus the cut in the tube adds just a collar to the exterior. This calculation applies to each band of Figure~18.1 in its own tube.

For the Hopf link use the coordinate circles in the unit sphere in $\mathbb C^2$. Leaving $|z_1|$ in a closed interval strictly between $0$ and $1$ gives $T^2\times I$, with angles of $z_1,z_2$ and the radius as coordinates. This exterior is irreducible. Indeed an interior sphere separating the two boundary tori would make the angular projection of one boundary torus null on second homology, since the separating sphere projects nullhomotopically to $T^2$. This contradicts projection of degree one. A sphere separating off no boundary bounds a ball by \sect{c18:decompose}. For two split unknots a separating sphere gives two factors, each the exterior of one unknot in a sphere, a solid torus by the same coordinates. A solid torus is irreducible by the one-boundary case of \hit{c18:bound}{Lemma~18.4}. The factor partitions therefore disagree under every component match.

\topic{One surface, two side conditions.} On the torus $|z_1|=|z_2|$ the two sides are solid tori. Let $a,b$ be the angle classes. The kernels of the two inclusion maps on first homology are $\Z a$ and $\Z b$. Consider the torus automorphism with columns
\[
                     \begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
Its determinant is positive, so it must preserve the sides. It extends over the side with meridian $a$ by rotating the disk once as the other angle goes around. It fails on the other side, since $b$ is sent to $a+b$. Thus even when the two images coincide there can be a negative prescribed answer.

\topic{Scope.} The construction addresses disjoint images and lets rims move throughout the motion. It does not test isotopy relative to an external link fixed at every time. All simultaneous restrictions used in the proof concern the endpoint. In particular one does not extend the original path across the surrounding space.

\chapter{Torus equations and finite choices}\label{ch:19}

Sometimes we can remove every free choice before testing the complementary regions. A closed torus has two homological slopes in the original sphere. They restrict its mapping class even when the adjacent regions in the simultaneous cut give no such information. For abstract gluings along a forest we give a second calculation, in which infinitely many matrices can survive.

\fig{paths}{.92}{Three parallel tori in a genus-one splitting of the sphere. Each torus has two distinguished slopes. In the second procedure the six boundary copies form a path of five matrix transports.}

The finite decision for links ends in \sect{c19:direct}. The more general torus problem begins in \sect{c19:assembly}. Both proofs are independent of the relative splitting argument.

\section{The image problem}\label{c19:statement}\label{sc:19.1}

Use the finite links $S=\bigsqcup S_i$ and $S'=\bigsqcup S'_j$ of
\sref{sc:18.1}{\S18.1}. We now allow any finite list of component
bijections $\sigma$, and in each bijection we may prescribe the PL
maps $f_i:S_i\to S'_{\sigma(i)}$ on just some of the components.
The others are free. We ask whether one motion realizes any allowed
assignment. By \sref{st:18.2}{Lemma~18.2} and \sref{sc:18.5}{\S18.5},
ordinary and ambient motion give the same endpoint test.

\claim{Theorem~19.1.}\label{st:19.1}\label{c19:thm} Suppose each component without a prescribed map is a sphere, a torus, a disk, an annulus, a M\"obius band or a pair of pants. There is a decision algorithm for both motions with any number of components of these types and arbitrary prescribed components. For each permitted component and side assignment it computes the finite set of all simultaneous isotopy classes on the cut boundary that occur in matches.

A side assignment records which copy of each closed surface goes where. The boundary of the cut is defined in \sect{c19:cut}. We count classes on its whole closed components. These may forget distinctions on a surface with rims, but suffice for extension. In particular the matrices returned on tori describe all possibilities up to isotopy.

\claim{Corollary~19.2.}\label{st:19.2}\label{c19:finite} The simultaneous image problem is decidable if every component has nonnegative Euler characteristic.

\pf By classification the connected possibilities with boundary are a disk, an annulus and a M\"obius band. The closed components are orientable, since each separates the sphere and has a global coorientation. They are therefore spheres or tori. Apply \hit{c19:thm}{Theorem~19.1}.\finish

\topic{Why a torus is different.} The two homology kernels refer to the two full sides of a torus in the sphere. They need not be kernels of the two inclusion maps after cutting all the other surfaces. For instance, each product in Figure~19.1 has injective torus inclusions. We recover the full sides simply by ignoring the other surfaces for this preliminary computation. We restore all the simultaneous constraints in the final test.

\section{The cut and its variables}\label{c19:cut}\label{sc:19.2}

We recall the exact conclusions used from \sref{st:18.3}{Theorems 18.3} and \sref{st:18.5}{18.5}. A closed surface is an edge of the incidence tree, between the two regions it meets. A bordered surface belongs to the vertex of the region in which it lies after the closed surfaces alone have been cut. This follows from Alexander duality, which counts one more region than closed components, and from connectedness of the adjacency graph. In three-space mark the vertex of infinity.

Cut all components at once by removing gluings across their triangles. The boundary over $S_i$ is the orientation double cover with the two lifts of each rim identified pointwise over that rim. Denote it by $\Sigma(S_i)$. A closed component gives two copies of opposite induced orientations. A bordered one gives a single closed surface of genus $1-\chi(S_i)$. In particular a disk contributes a sphere, and an annulus or M\"obius band contributes one torus. The uniquely forced lift is
\[
                   L(f_i)[x,o]=[f_i(x),(f_i)_*o]
\]
in local orientation coordinates. Lifts of an isotopy give an isotopy on this whole boundary, even if the boundary circles move.

Split each region on reducing spheres and cap. This gives irreducible factors embedded in spheres, each carrying a nonempty set of the original boundary components. A factor having a sphere boundary is a ball. Try the finitely many type, component and tree matches, keeping the root when present and checking the prescribed maps. Branch over the side assignments and require the resulting bijection of boundary components to respect the partitions into factors at each vertex. These tests occur before considering the infinite variables.

\claim{Extension criterion.} In one fixed branch there must be a choice of the $f_i$ inducing the selected sides such that, at every factor $P$, the restrictions of all $L(f_i)$ on $P$ extend by \emph{one} oriented homeomorphism to the matched factor $P'$. This is necessary and sufficient.

\pf Necessity follows by cutting a match and transporting the marked factors. For sufficiency, the factor maps restore the piece maps by \sref{st:18.5}{Theorem~18.5}. Gluing according to the lifts descends to an oriented sphere map by \sref{st:18.3}{Theorem~18.3}. It realizes the endpoint since the exterior was respected. An isotopy on the whole boundary of any factor can be corrected in a collar before gluing. Consequently it suffices to realize the classes of the restrictions simultaneously. For clarity, if we have only topological factor maps, isotope them to PL maps as in \sref{sc:18.2}{\S18.2}. Apply the relative sum theorem to their new PL boundary restrictions. Now correct the resulting piece maps in collars to the original lifts, before descent. This only uses isotopy on the whole boundary, and avoids requiring a PL isotopy between arbitrary representatives.\finish

If all factors and chosen lifts have been matched exactly, no further matching of auxiliary summing balls is required. The grouping of the matrices below comes from the \emph{original} boundary components on those factors.

\section{Finite choices on the doubles}\label{c19:low}\label{sc:19.3}

Take fixed standard models of the component types. They and identifications with the input can be found by classification and positive PL search \cite[\S1.3]{Bar}, \sref{sc:18.8}{\S18.8}. Compute a reference map between matched components. The difference of two maps is a self-map of a single model. It suffices to give lists of actual maps realizing all possible isotopy classes of their lifts.

For a sphere both signs occur and the sign specifies its class. It selects which side goes to which. For a disk a lift on its sphere always preserves orientation, so one representative suffices for the free comparison. We use here the elementary mapping class group of the sphere \cite[\S2.2]{FM}.

\claim{Lemma~19.3.}\label{st:19.3}\label{c19:lowtor} For an annulus or a M\"obius band $F$, the induced automorphisms of $H_1(\Sigma(F);\Z)$ of all lifts of self-homeomorphisms are exactly $I$ and $-I$.

\pf The sheet exchange $J$ on the torus $\Sigma(F)$ is an orientation-reversing involution. Its fixed set consists of the seams, the circles lying over the rims. Every lift commutes with $J$. Over $\mathbb Q$, $J_*$ has two distinct eigenlines with eigenvalues $1,-1$. A commuting integral automorphism preserves the primitive lattice on each line, hence acts by a sign on each. Orientation of the lift makes the signs equal.

The identity gives $I$. The reflection $(x,y)\mapsto(-x,y)$ works both for the cylinder and for the strip with $(x,y)\sim(x+1,-y)$, using $-1\le y\le1$. It reverses the direction of a preserved rim. The corresponding seam is homologically nonzero. For an annulus its projection maps once around a generator, and for a M\"obius band twice. Hence the action is $-I$.\finish

These matrices determine isotopy classes on the torus \cite[Thm.~2.5]{FM}. For a pair of pants take the six rim permutations and both orientation signs, realized on a sphere with three symmetric holes by rotations and reflections. For fixed permutation and sign a difference first becomes the identity on the rims by circle isotopies extended in collars. The relative mapping class group is generated by three boundary twists by \cite[Prop.~2.3, Prop.~3.19 and \S3.6]{FM}. Each twist disappears when its rim can move, using $(x,t)\mapsto(x+s t,t)$ for $x\in\R/\Z$, time $s\in[0,1]$ and collar coordinate $t$ from the inner circle to the rim. Thus these maps exhaust the lifted classes as well.

\section{Two distinguished slopes on a torus}\label{c19:slopes}\label{sc:19.4}

Fix one closed torus $T$ of the link. Ignore all other components for the moment. Let $A,B$ be the closures of the complementary regions of $T$ in $S^3$. If the original space was $\R^3$ include the point at infinity in this calculation. Record the marking separately. Put
\[
       K_A=\ker\big(H_1(T)\to H_1(A)\big),\qquad
       K_B=\ker\big(H_1(T)\to H_1(B)\big)
\]
using integer coefficients. A slope here is a primitive homology class up to sign.

\claim{Lemma~19.4.}\label{st:19.4}\label{c19:twok} The two kernels are infinite cyclic and
\[
                           H_1(T)=K_A\oplus K_B .
\]
Their primitive generators are computable from the input.

\pf The Mayer--Vietoris sequence for $S^3=A\cup_T B$ gives an isomorphism
\[
                      H_1(T)\xrightarrow{\;\cong\;}H_1(A)\oplus H_1(B)
\]
because $H_2(S^3)=H_1(S^3)=0$ \cite[\S2.2]{AT}. The sign in one coordinate is immaterial. Both summands are free abelian. Each has rank at least one. Indeed, doubling $A$ gives a closed oriented three-manifold of Euler characteristic zero by Poincar\'e duality \cite[Thm.~3.30]{AT}. Thus $2\chi(A)=\chi(T)=0$. Since $A$ is connected with nonempty boundary, $b_3(A)=0$ and $b_1(A)=1+b_2(A)$. The same holds for $B$. The total rank is two, so both ranks are one. The kernels are the inverse images of the complementary coordinate summands. Simplicial boundary matrices for the two sides and their common torus give both kernels by integral row and column operations.\finish

\claim{Corollary~19.5.}\label{st:19.5}\label{c19:two} Fix a matched torus $T'$ and its sides $A',B'$ in the order assigned to $A,B$. At most two isotopy classes $T\to T'$ can occur in a match of the links.

\pf Any match still carries the two full sides to their assigned mates upon forgetting the other components. The assignment is determined locally by the side copies. Naturality sends each kernel to its mate. Choose primitive generators in the order $K_A,K_B$, making the basis positive for the boundary orientation from $A$. Do the same for $T'$ with $A'$ first. The matrix must be diagonal with unit entries. It has determinant one because the match is oriented with these assigned sides. Thus the only candidates are $I$ and $-I$ in these bases. This reasoning includes a side exchange, since the target was ordered after the assignment. Linear maps in torus charts realize both candidates on the abstract surface, and their matrices determine their isotopy classes \cite[Thm.~2.5]{FM}.\finish

\section{The finite algorithm for links}\label{c19:direct}\label{sc:19.5}

\begin{procedure}{FiniteChoices$(S,S',\text{assignments})$}
\step{0}{Check the assignments and types. Handle empty links, then build the incidence trees with their marks.}
\step{0}{For every compatible component, region and side assignment}
\step{2}{use the exact prescribed maps, rejecting incompatible sides.}
\step{2}{For each free closed torus compute the two bases of Corollary~19.5.}
\step{2}{List the two maps per torus. For each other free component use \sect{c19:low}.}
\step{2}{For each tuple of maps run PrescribedMatch of \sref{sc:18.8}{\S18.8} on the whole link.}
\step{2}{Keep the lifted classes of every successful tuple.}
\step{0}{Return the recorded classes and accept if any tuple succeeded.}
\end{procedure}

\claim{Proof of Theorem~19.1.} Every match gives one of the finite assignments. For each free torus its matrix agrees with one of the two candidates by \hit{c19:two}{Corollary~19.5}. Its restrictions on the two cut copies are the lifts of this same map up to isotopy. Every other free component gives a lifted class in the corresponding list by \sect{c19:low}. Replace the maps by those representatives simultaneously. The changes of the lifts are isotopies on disjoint whole boundary components, so the collar argument of \sect{c19:cut} preserves extension over each region. This proves that the test for that tuple succeeds.

Conversely every success is a match on the original link with all the proposed maps, by \sref{st:18.1}{Theorem~18.1}. Therefore the returned tuples of lifted classes are exact. The loops are finite. At a fixed assignment, $t$ free closed tori contribute at most $2^t$ tuples. Each annulus or M\"obius band gives two choices, a pair of pants at most twelve and a sphere or disk just one once the sides are fixed. Duplicates can be discarded by the surface isotopy test \cite[Thm.~1.2]{Bar}. For two empty links the one empty tuple succeeds. All tests halt.\finish

\topic{A limit of the argument.} For a closed surface of genus $g$ the two full sides still give complementary homology kernels, now of rank $g$ by the same calculation. If $g>1$, preserving two complementary rank-$g$ summands and the intersection form need not give a finite list. For example in a symplectic basis with those coordinate summands, all block matrices
\[
            \begin{pmatrix} U&0\\0&(U^{-1})^{\mathsf T}\end{pmatrix},
                    \qquad U\in\GL(g,\Z),
\]
preserve the summands and the form. Such a basis occurs at the standard genus-$g$ splitting of $S^3$, by summing the standard genus-one examples. The finite test above uses a special feature of rank one.

\section{A second problem for torus gluings}\label{c19:assembly}\label{sc:19.6}

We give a second procedure which also applies without a common ambient sphere. On each side of a comparison take a finite collection of oriented, connected, irreducible, compact PL three-manifolds, each with nonempty boundary consisting of tori. Call them factors. Each factor separately is assumed embeddable in $S^3$. Pair some boundary tori by specified orientation-reversing PL identifications. The graph with one vertex per factor and one edge per pair is a forest. All unpaired tori have prescribed oriented maps to their targets.

Fix a matching of the two collections, including the boundary components and the pairs. We ask for one oriented homeomorphism per factor inducing that matching, agreeing with the prescriptions and compatible with the identifications. For paired tori $D_0,D_1$ write $c:D_0\to D_1$ and $c':D'_0\to D'_1$ for the identifications in corresponding orders. Compatibility of restrictions is
\[
                         f_1 c=c' f_0 .
\]
Matching concerns this specified decomposition. Homeomorphisms of the glued manifolds that do not respect the decomposition have no bearing on the test.

\claim{Theorem~19.6.}\label{st:19.6}\label{c19:forestthm} In this problem the simultaneous matrices on all boundary tori form a computable finite union of translates of subgroups of the additive group of lists of integral $2$-by-$2$ matrices. In particular one can decide existence.

\topic{Why this is a different computation.} Glue two solid tori by the matrix $C=\operatorname{diag}(1,-1)$ in oriented meridian-longitude coordinates. In a self-comparison preserving the factors, for every integer $k$ the maps
\[
          X=\begin{pmatrix}1&k\\0&1\end{pmatrix},\qquad
          Y=C X C^{-1}=\begin{pmatrix}1&-k\\0&1\end{pmatrix}
\]
extend on their solid tori and respect the pairing in class, hence exactly by collars. The two meridian kernels agree after transport. This cannot happen in \sect{c19:slopes}.

\topic{How links fit.} For links of nonnegative Euler characteristic use \sect{c19:cut} and \sect{c19:low}. After the sphere factors have been handled by coning, the tori over free closed components supply pairings via their projections. All other torus maps are fixed in a branch. The resulting graph is a forest. Any cycle would project, by sending each factor back to its original region, to a closed walk through distinct edges of the incidence tree. No such walk exists. Thus \hit{c19:forestthm}{Theorem~19.6} gives another proof of the decision in \hit{c19:finite}{Corollary~19.2}. In that application \hit{c19:two}{Corollary~19.5} already implies the resulting list is finite.

\section{Three kinds of torus piece}\label{c19:pieces}\label{sc:19.7}

Fix a matching as in \sect{c19:assembly}. On each use an integral basis of first homology oriented by the boundary of its factor. We write matrices on column vectors. A map of a torus to its assigned target preserving the boundary orientation has matrix $X\in\SL(2,\Z)$. Every such $X$ occurs and determines the entire isotopy class, by taking linear representatives in charts and using \cite[Thm.~2.5]{FM}. Bases and induced maps are computable by simplicial homology or by PL charts to standard tori.

Every factor $P$ is irreducible with nonempty torus boundary, possibly with several components. We distinguish the following cases.
\begin{enumerate}
\item A solid torus.
\item A product $T^2\times I$.
\item An irreducible manifold with incompressible torus boundary, excluding $T^2\times I$.
\end{enumerate}
If a boundary torus compresses, add a neighborhood of a compressing disk to an inward collar of that torus. This attaches a two-handle along an essential simple curve on the inner torus. Its frontier is a sphere, which bounds a ball on the side away from the old boundary by irreducibility. This is a solid torus, since reversing the construction adds a single one-handle to a ball. In particular there can be no further boundary.

Use the handlebody algorithm \cite[Thm.~1.3(4)]{Bar} to recognize the first case. In the other cases the oriented homeomorphism algorithm \cite[Thm.~1.4]{Bar} applies with empty curve systems, since the entire boundary is incompressible. Use it to recognize the product and compare remaining factors. The standard product satisfies the hypotheses, for it is the Hopf exterior of \sref{sc:18.9}{\S18.9} and the boundary inclusions are homotopy equivalences. Reject incompatible types. On success obtain charts or a reference oriented homeomorphism by the positive search of \sref{sc:18.8}{\S18.8}. Its boundary permutation may still need to be changed.

\topic{Solid tori.} Use oriented meridian-longitude bases transported from standard solid tori by these charts. The entire list of possible matrices is
\begin{equation}\label{c19:solid}
    X=\begin{pmatrix}\epsilon& k\\0&\epsilon\end{pmatrix},
          \qquad \epsilon\in\{1,-1\},\quad k\in\Z .
\end{equation}
The meridian kernel forces the first column and the determinant forces the other diagonal entry. Conversely a meridian match extends. Isotope the meridian curve to the desired one, map a meridian disk by extending its boundary value and cone the resulting sphere map after cutting to balls. Use the same disk map on both copies and then undo the boundary correction by a collar.

\section{The nonproduct boundary action}\label{c19:action}\label{sc:19.8}

Let $P,P'$ be matched factors of the third kind and $u:P\to P'$ a reference map. Every oriented match is $h u$ for a self-homeomorphism $h$ of $P'$. We require the full image of restriction to $\partial P'$, up to isotopy.

\claim{Proposition~19.7.}\label{st:19.7}\label{c19:affine} For each prescribed boundary permutation the possible simultaneous matrices for a third-kind pair are effectively a finite union of families
\begin{equation}\label{c19:aff}
     X_j=\left(I+\sum_{r=1}^{m} m_{jr} k_r N_j\right) A_j,\qquad
     (k_1,\dots,k_m)\in\Z^m,\qquad N_j^2=0 .
\end{equation}
The fixed data $A_j,N_j,m_{jr}$ are integral and $A_j\in\SL(2,\Z)$. The same integers $k_r$ occur at all boundary components of the factor.

\pf Use Baroni's theorem \cite[Thm.~2.23, p.~4749]{Bar} for $(P',R)$ with $R=\partial P'$. Here irreducibility of the pair includes incompressibility of $R$. A torus parallel to a boundary component supplies a closed two-sided incompressible surface of positive genus, so the manifold is sufficiently large. No component of $R$ is a disk, and the part outside $R$ is empty.

We check the extra hypothesis for mutually disjoint twisting curves. In the pair decomposition \cite[Defs.~2.3, 2.5 and \S2.7]{Bar}, the cutting annuli are incompressible. Their boundary curves are essential on the boundary tori, since a core is homotopic to either boundary curve and is nontrivial by the loop theorem \cite[Cor.~3.3]{Hat}. Hence cutting $R$ gives only annuli and entire tori. An interval bundle piece has these parts of $R$ as its horizontal boundary and its frontier in the decomposition as its vertical boundary. An annular horizontal component forces a base annulus or M\"obius band by the orientation cover and surface classification. A torus horizontal component gives a closed base and empty vertical boundary. Connectedness then makes the piece the whole manifold. The only possibilities are the product already excluded and an orientable twisted bundle over a Klein bottle. The latter would embed its zero section in a sphere, impossible by separation. Thus every interval bundle piece meets the disjointness clause.

The theorem returns finitely many representatives $h_\ell$ on $\partial P'$ and paired twists $T_{a_r}T_{b_r}^{-1}$, whose subgroup times those representatives is exactly the restriction image. Keep the $h_\ell u|_{\partial P}$ inducing the chosen permutation. Paired twists preserve each boundary component. On a target torus all essential returned curves are parallel by disjointness. Inessential twists act trivially. In a positive basis beginning with their primitive slope, a positive twist acts by a unit shear, so in the chosen basis it is $I+N_j$ with $N_j^2=0$. Take $N_j=0$ if none occurs.

Consequently $(I+N_j)^a=I+aN_j$ for every integer $a$, including negative $a$. Put $m_{jr}$ equal to the signed number of curves of pair $r$ acting on that target torus, ignoring trivial curves. Compute the sign of the chosen twist convention in the given basis, or compute the action of the returned twist directly. Put $A_j$ equal to the corresponding matrix of $h_\ell u|_{\partial P}$. The product of all paired twists has exactly the form \eqref{c19:aff}. Since these twists commute and Baroni gives equality of images, every integer choice occurs simultaneously. This proves both directions.\finish

\topic{A possible loss of information.} A generator acting by a twist on one torus and an inverse twist on another gives just one integer. Replacing it by two independent integers would in general change the subgroup computed by the theorem. We retain every shared variable even when the boundary components lie on different paths in the construction below.

\section{Transports with known coefficients}\label{c19:move}\label{sc:19.9}

Suppose an oriented product factor is matched to another, with either permutation of the ends. Let $D_0,D_1$ be the source ends and $D'_0,D'_1$ their assigned targets in that order. The product identifies $D_0$ with $D_1$ by an orientation-reversing map in boundary coordinates. Write $C$ for its matrix and $C'$ for the corresponding target identification, following the chosen assignment. The matrices $X,Y$ on the two ends must satisfy
\begin{equation}\label{c19:transport}
              Y C=C' X,\qquad\text{or}\qquad Y=C' X C^{-1}.
\end{equation}
Indeed both ends include by homotopy equivalences and the two inclusions agree up to the product homotopy after identification. Conversely use the map of the first end in bundle coordinates, constant along the interval, reflecting the interval if the ends are exchanged. Its orientation is positive because it preserves the induced boundary orientation at the assigned end and takes inward to inward. Equation \eqref{c19:transport} gives the required class at the other end. Collar correction allows arbitrary representatives in these classes.

For a paired set of tori let $C,C'$ instead be the homology matrices of $c,c'$ from \sect{c19:assembly}. Again these both reverse boundary orientation. Equation \eqref{c19:transport} is exactly compatibility of the two restrictions in class. To get exact agreement choose any representative $f_0$ at one end and set $f_1=c' f_0 c^{-1}$ at the other. This is in the right class. These changes are made in disjoint collars. In the link application a chosen map on the first copy projects to an actual original torus map. Its lift uses the assigned sheets because that first map preserves boundary orientation. The second restriction then has the right class. For a prescribed closed torus compute both matrices from its given map instead.

Both kinds of transport are invertible integral linear maps of the four matrix entries. They preserve determinant because $\det C=\det C'=-1$. This remains true for an exchanged pair of ends.

\section{Why the matrices lie on paths}\label{c19:paths}\label{sc:19.10}

Form a finite graph with one vertex for each source boundary torus, its target already specified. Join the ends of every product factor by a product edge. Join every paired set of tori by a gluing edge. An unpaired torus contributes one vertex with a prescribed matrix and no gluing edge.

\claim{Lemma~19.8.}\label{st:19.8}\label{c19:forests} Every component is a path, possibly a single vertex. At either endpoint its matrix has an affine prescription. An isolated vertex has two such prescriptions.

\pf Each vertex lies on at most one edge of either kind. A cycle would have to alternate and contain a gluing edge. Project the boundary tori to their factors. A product edge stays at the same factor, and a gluing edge goes across the corresponding edge of the forest of \sect{c19:assembly}. Different gluing edges go across different forest edges. Thus a cycle gives a nonempty closed walk in a tree using no edge twice. Removing the first traversed tree edge separates its ends, so a return requires a second traversal. This is impossible.

Absence of a product edge gives \eqref{c19:solid} or \eqref{c19:aff}. Absence of a gluing edge gives a fixed matrix from a prescription. This accounts for each missing edge.\finish

\topic{Elimination.} Choose the signs in \eqref{c19:solid} and the representatives in \eqref{c19:aff} for all factors. Introduce distinct integer variables for distinct generators of the factor descriptions. Keep all repetitions of one generator tied to a single variable. On a nontrivial path choose one endpoint and substitute its affine prescription. Use \eqref{c19:transport} or its inverse at each step to express every matrix on the path in terms of these same variables. At the last endpoint equate this expression to its own prescription, entry by entry. At an isolated vertex equate its two prescriptions and use either one as its expression.

All entries are affine over $\Z$. Every expression has determinant one for \emph{all} integer values, by \eqref{c19:solid}, \eqref{c19:aff} and determinant preservation under transport. No simultaneous determinant tests are left over. The equations from all paths together form one system
\[
                    D z=d,\qquad z\in\Z^r.
\]
We include zero rows and allow $r=0$. Find a Smith form $U D V=\Delta$ by integral row and column operations with unimodular $U,V$. For $w=V^{-1}z$ the nonzero diagonal entries of $\Delta$ must divide the corresponding entries of $Ud$, and the remaining rows of $Ud$ must vanish. On success solve those coordinates and leave all other coordinates free. This gives a particular solution and generators of the integral kernel after multiplication by $V$.

For completeness the diagonal reduction only needs Euclidean division. Move a nonzero entry to the first position and make it positive. Clear its column and row by taking remainders, exchanging any smaller nonzero remainder into the pivot position and repeating. After clearing, if an entry of the remaining block is not divisible by the pivot, add its row to the pivot row and obtain a smaller nonzero remainder by a column operation. Each restart lowers the positive pivot. Once it divides the entire remaining block, recurse there. These unimodular operations give the claimed diagonal form.

\section{The algorithm and its proof}\label{c19:algorithm}\label{sc:19.11}

\begin{procedure}{TorusEquations$(\text{matched factors, pairings, prescriptions})$}
\step{0}{Recognize the factor types and compare each matched pair.}
\step{0}{Reject an incompatible pair or a failed homeomorphism test.}
\step{0}{Compute the product charts and the nonproduct matrix families.}
\step{0}{For each finite choice of signs and family representatives}
\step{2}{build the graph on the boundary tori.}
\step{2}{Substitute along every path and solve all endpoint equations together.}
\step{2}{For a consistent system, record the affine image of its solution set.}
\step{0}{Return the union of the recorded sets and accept exactly when it is nonempty.}
\end{procedure}

\claim{Proof of Theorem~19.6.} Suppose there is a match. Its nonproduct restrictions occur in \eqref{c19:solid} or \eqref{c19:aff}, with the requisite shared parameters. The product maps and gluing compatibilities imply all equations \eqref{c19:transport}. These parameters therefore survive elimination, and the corresponding tuple is recorded.

In the other direction take any solution. Equations \eqref{c19:solid} and \eqref{c19:aff} give whole tuples realized by one map per nonproduct factor. The product argument gives maps of the remaining factors. For each gluing choose two exactly compatible representatives as in \sect{c19:move}. On unpaired tori use the actual prescribed maps. The full set of choices has the indicated classes on every factor. Correct to the exact representatives in disjoint target collars. The maps satisfy every condition and yield exactly the recorded matrices.

All initial tests are finite algorithms by \sect{c19:pieces} and \hit{c19:affine}{Proposition~19.7}. The branches over signs and representatives are finite. The graph is finite and the integer calculation halts. Substituting the solution coset into the list of affine matrix expressions gives a translate of the subgroup generated by the linear images of the kernel generators. This proves the stated description. An empty collection gives one empty tuple.\finish

\claim{Corollary~19.9.}\label{st:19.9} One may additionally impose any finite system of linear equations and congruences on the boundary entries.

\pf Add those equations after substitution. A congruence modulo $m>0$ becomes an equality by introducing a new variable for the integer multiple of $m$.\finish

\topic{Relation to the finite algorithm.} On the torus problem coming from a full link of \hit{c19:finite}{Corollary~19.2}, every transport across a free surface is a pairing by projection. Realize the compatible representatives by the lift of one map downstairs, keeping the other prescriptions. The criterion of \sect{c19:cut} produces the ambient match. The finite algorithm therefore implies that all the output subgroups for such a problem have rank zero. Internal parameter solutions can still be infinite if some generators have redundant boundary action.

\section{Two calculations}\label{c19:examples}\label{sc:19.12}

\topic{Nested tori.} Take three levels $|z_1|=r_i$ in $S^3\subset\mathbb C^2$ with $0<r_1<r_2<r_3<1$. Compare the link with itself preserving all regions. The pieces from left to right in Figure~19.1 are the solid torus with meridian the first angle, two products, and the solid torus with meridian the second angle.

Use oriented coordinates at one end and propagate the angular coordinates along the products and across the original tori. The total identification between the end homologies interchanges the meridian and longitude. In more detail, order the angles at the left end as meridian and longitude with the boundary orientation. Use the two same signed angles in the opposite order at the right end. This is positively oriented there because five transports reverse the boundary orientation five times. Thus the total matrix in both systems is
\[
     P=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
With $X_1,X_6$ denoting the end variables, the remaining equation is
\[
 \begin{pmatrix}\eta&l\\0&\eta\end{pmatrix}
   =X_6=P X_1 P^{-1}
   =\begin{pmatrix}\epsilon&0\\k&\epsilon\end{pmatrix}.
\]
It follows that $\eta=\epsilon$ and $k=l=0$. Both signs occur. The identity gives one, and simultaneous complex conjugation gives the other, preserving the orientation of $S^3$ and all the levels. The calculation works for any positive number of parallel levels, since the identified angle coordinates remain the same along them. The individual solid tori allow unlimited shear, all of which disappears when the two conditions are coupled.

\topic{A product with no free closed torus.} For annuli around the Hopf link the cut factor is $T^2\times I$ by \sref{sc:18.9}{\S18.9}. Its two ends give a path consisting of a single product edge. For a fixed assignment choose reference lifts with matrices $A_1,A_2$. By \hit{c19:lowtor}{Lemma~19.3} the four possibilities are $(\delta_1 A_1,\delta_2 A_2)$ with independent initial signs. The product test keeps just those satisfying
\[
               \delta_2 A_2 C=C'\delta_1 A_1 .
\]
For a self-comparison with the identity assignment and identity references one gets $\delta_1=\delta_2$. Reversing only one oriented core is impossible. Both can be reversed together. This also follows from invariance of their nonzero linking number, and illustrates why a free twist at a seam would be an erroneous extra variable.

\chapter{Simultaneous isotopy in arbitrary genus}\label{ch:20}

We now allow the endpoint map to be free on components of any genus. We will place the equations of \sref{sc:2.1}{\S2.1} in the actual cut sphere. The construction has to keep each prescribed map, every identification between two faces and every restriction at a rim.

\fig{three}{.83}{Three rectangular cores and a section through two disjoint spanning disks. Thin bands around the cores can be separated in pairs. The triple cannot be separated. Section~\ref{c20:borromean} computes the obstruction.}

\topic{The issue.} A motion of a disconnected surface must keep all its components disjoint at the same times. Even simultaneous answers for every proper sublink need not determine the answer for the link. Here the constraints are imposed on one map of each complementary region.

\section{Statement and proof structure}\label{c20:statement}\label{sc:20.1}

Use the input convention of \sref{sc:19.1}{\S19.1} in either ambient space.
We drop the restriction on free components. Each allowed assignment
specifies a permutation between the two sets of components and any
prescribed PL correspondences on subdivisions. For embeddings
$e_0,e_1$ of the same source take the correspondence $e_1e_0^{-1}$.
An ordinary motion is a path of embeddings of the entire union, and
an ambient motion starts at the identity. All rims can move.

\claim{Theorem~20.1 (reduction).}\label{st:20.1}\label{c20:reduction} The two questions have the same answer. They reduce effectively to a finite disjunction of instances of the simultaneous boundary problem of \sect{c20:interface}. Only zero additional powers on intervening annuli are required in the input instances. The reduction is independent of any splitting algorithm.

\claim{Theorem~20.2 (decision).}\label{st:20.2}\label{c20:decision} For the above finite models, \hit{c20:algorithm}{\textsc{CompareLinks}} halts and decides both questions in either ambient space. On success an oriented PL match realizing the endpoint data can be recovered.

\topic{Order of proof.} The shared cutting and sphere-decomposition arguments are in \sref{ch:18}{Chapter~18}. Sections~\ref{c20:cut}--\ref{c20:proof} prove \hit{c20:reduction}{Theorem~20.1}. Sections~\ref{c20:solver}--\ref{c20:algorithm} derive \hit{c20:decision}{Theorem~20.2} from the configuration calculation. We use the intermediate conclusion in \sref{joint}{the proof of Theorem~17.1} before its specialization to one connected surface.

The direct decisions of \sref{ch:18}{Chapters 18} and \sref{ch:19}{19} avoid the relative splitting argument in their ranges. Sections~\ref{c20:blocks}--\ref{c20:example} give additional criteria for avoiding the relative splitting step. The closed image case in three-space is the question recorded by Lackenby in \cite[Problem 3.32]{K3}. See also Baroni's genus-two algorithm \cite{Bar}.

\section{An obstruction that disappears on every pair}\label{c20:borromean}\label{sc:20.2}

Here are coordinates for Figure~20.1. This version of the Borromean rings computation \cite[pp.~23--24]{AT} works with finite polyhedra. Use three rectangular core curves $A,B,C$, each the boundary of the indicated rectangle.
\[
\begin{array}{c@{\qquad}c@{\qquad}l}
 &\text{plane}&\text{rectangle in that plane}\\[2pt]
 A&z=0& |x|\leq2,\quad |y|\leq1\\
 B&x=0& |y|\leq2,\quad |z|\leq1\\
 C&y=0& |z|\leq2,\quad |x|\leq1 .
\end{array}
\]
On each plane increase both half-widths by $1/10$ for an outer rectangle and decrease both by $1/10$ for an inner one. Use the closed band between them. Compare the result with three such annuli in disjoint balls.

\topic{Each pair.} Translate the second band in the $x$ direction with the first fixed. Its points at $z=0$ have $|y|\geq 1.9$, while the first band has $|y|\leq 1.1$. They remain disjoint, including at the start. Cyclic permutation of coordinates treats the other pairs. These translations give ordinary matches to separated pairs, hence ambient matches by \sref{st:18.2}{Lemma~18.2}. Separated round or rectangular planar bands with these labels can be moved to any chosen separated copies by shrinking and moving the containing balls \cite[Thm.~3.1]{FMQR}.

\topic{The triple.} Bound $A$ by its flat rectangle. For $B$ use the graph
\[
   x=3\min\{2-|y|,\,1-|z|\},\qquad |y|\leq2,\quad |z|\leq1 .
\]
Its boundary is $B$. At $z=0$, $|y|\leq1$ the graph has $x=3$, outside the first disk. The disks are disjoint. Follow $C$ upward at $x=1$. It crosses the bent disk at $z=-2/3$, the flat disk at $0$, then the bent disk at $2/3$. On the downward side at $x=-1$ it crosses only the flat disk. The two crossings of each disk have opposite signs.

Delete small open tubes of $A,B$, leaving proper disks after trimming. The exterior is a deformation retract of the complement of those two cores by radial retraction in the tubes. Map a bicollar of each trimmed disk around its own circle in a wedge of two circles, taking the transverse coordinate once around the circle and the rest of the exterior to the wedge point. These disjoint bicollars can be chosen so thin that with suitable coorientations $C$ reads $bab^{-1}a^{-1}$. The word is reduced and nontrivial. Thus $C$ cannot contract in the complement of $A\cup B$. A match to separated bands would give such a contraction inside the inverse image of one ball, even if the components could be permuted.

\topic{A circular diagram.} Draw three circles of radius $91$ at the vertices of an equilateral triangle of side $114$, with $B$ above $A$, $C$ above $B$ and $A$ above $C$ at their respective crossings. Each pair separates by raising the upper band. Put the disks of $A,B$ at heights $-1,1$. Travel around $C$ starting at entry into $A$ from outside both projected disks. The order is $A,B,A,B$. Indeed the two arcs inside the disks have centers $60^\circ$ apart and equal half-angle $\arccos(57/91)$ between $30^\circ$ and $60^\circ$. Give $C$ successive heights $-2,2,-2,2$ there and interpolate monotonically. The four intervening arcs lie over $A$ only, both disks, $B$ only and neither. The same test reads $ab^{-1}a^{-1}b$ with upward crossings positive. Again the three bands cannot lie in separate balls.

\section{The common cut}\label{c20:cut}\label{sc:20.3}

We use \sref{st:18.2}{Lemma~18.2} and \sref{st:18.3}{Theorems 18.3} and \sref{st:18.5}{18.5}. We specify the consequences here to make explicit which maps, orientations and equivalences enter the reduction.

The endpoint theorem of Craggs \cite[Thm.~2]{CraA} applies to the whole finite union, since a disk or half-disk chart is connected after deletion of its center. In particular there are no local cut points. For tame representatives and the passage to PL markings see \sref{sc:18.2}{\S\S18.2} and \sref{sc:18.5}{18.5}. Thus an ordinary match and an ambient match are equivalent to an oriented sphere homeomorphism carrying the link by the chosen correspondences, with the following extra condition in three-space. It must carry the source region containing infinity to the target region containing infinity. Within that region the point itself can be corrected, and an isotopy of the sphere can then be taken fixing the point. We can use PL witnesses for PL input.

Delete face gluings across the surface triangles, retaining the tetrahedra and all identifications forced by the other gluings. Let
\[
                  q:\bigsqcup_v M_v\longrightarrow S^3
\]
be the resulting quotient back to the input sphere. Its restriction to the interior is a homeomorphism to the open complement. For $c$ closed components there are $c+1$ regions by mod-two Alexander duality. Their graph with the closed components as edges is a tree. Each separates and gives two distinct incident regions. A bordered component belongs to one region of the complement of the closed surfaces and does not divide it. Record it at the corresponding vertex. Root the tree only for three-space.

Write $\widetilde S_i$ for the cover of local orientations and $\tau$ for sheet exchange. The whole boundary over $S_i$ is
\[
     \Sigma(S_i)=\widetilde S_i/
       (z\sim\tau z \text{ when } z\in\partial\widetilde S_i).
\]
The identified rim circles are the \emph{seams}. A closed component has two copies, each oriented as boundary of its piece. A bordered component has a connected double, orientable even for a one-sided surface. The lift forced by the ambient orientation is
\begin{equation}\label{c20:lift}
          L(f_i)[x,o]=[f_i(x),(f_i)_*o].
\end{equation}
For a chosen component and tree match $\lambda$, preserving the root when present, require that the lifts send each boundary to the indicated target boundary. Write $L(f)$ for the union of the lifts. The unknowns must satisfy
\begin{equation}\label{c20:whole}
 L(f)|_{\partial M_v}
       \text{ extends over }M_v\longrightarrow M'_{\lambda(v)}
       \text{ by an oriented homeomorphism, for all }v .
\end{equation}
These conditions are necessary and sufficient. Extensions identify quotient fibers, so they descend simultaneously. Agreement up to isotopy on each whole boundary suffices, by correcting in collars. In particular the choices of $f_i$ in \eqref{c20:whole} precede all the extension tests.

\section{The boundary problem we will use}\label{c20:interface}\label{sc:20.4}

The following is a restricted instance of the configuration problem defined in \sref{sc:2.1}{\S2.1}. We call it \Conf. Each input has an oriented finite union of three-spheres with finitely many disjoint compact connected oriented three-manifolds with nonempty boundary in it, called pieces. Their orientations are induced by the ambient spheres. There is a specified matching of pieces, boundary parts and incident data. Use the following boundary parts.
\begin{enumerate}
\item On certain whole boundary components prescribe oriented PL maps.
\item On other components use horizontal boundaries of actual orientable interval bundles, together with intervening annuli. Interiors of the bundles are disjoint from one another and from the pieces. Their horizontal boundaries lie on the pieces. The two ends of a product may be on the same piece. Specify the matching of the bundles, horizontal ends and rim circles.
\item Prescribe the map on each intervening annulus, with actual values on its rims. A horizontal region is either closed or has these same prescribed circle values at its boundary.
\end{enumerate}
A product requires the same base homeomorphism on both ends under the two product identifications. This includes the specified permutation of ends. On the horizontal boundary of a twisted bundle require the unique orientation-compatible lift of a base homeomorphism to the orientation cover. There is no extra determinant restriction here. Horizontal classes are relative to the chosen rim maps.

\topic{Question.} Can one choose these maps so that the induced map on the entire boundary of each piece extends by an oriented homeomorphism to its assigned mate? The test is about all pieces simultaneously. It allows uncovered regions in the ambient spheres. A solution need not furnish a map of those regions.

\topic{Comparison with the full problem.} In \sref{sc:2.1}{\S2.1} powers along the intervening annuli can satisfy arbitrary affine integral equations and congruences. We start each at zero relative to its prescribed map, imposing the equation $k=0$. One must retain that equation through any subsequent redistribution of powers. The optional sign on the determinant of real first homology of a capped nonorientable base is left free, or both signs can be tried. Closed rigid components in item 1 are allowed rigid regions in that formulation.

The embedding hypothesis matters. During elimination an entire chain of bundles can enter one calculation, and the topology of its ambient sphere is used in \sref{sc:2.5}{\S\S2.5}--\sref{sc:2.6}{2.6}. Merely specifying abstract pairings of boundary surfaces would leave this hypothesis unchecked. We now construct all the bundles in the original ambient sphere, before making any cuts on reducing spheres.

\section{Realizing all the bundles at once}\label{c20:bundles}\label{sc:20.5}

Choose disjoint PL inward collars $\partial M_v\times[0,2]$ in the cut pieces, starting at height $t=0$ and avoiding the marked interior point. Remove $t<1$ and identify the remaining piece $P_v$ with $M_v$ by compressing the longer collar to $[1,2]$. The map $q$ embeds the union of these $P_v$ in the sphere. Transfer the boundary coordinates to $t=1$. On each prescribed component put the entire map \eqref{c20:lift} in the rigid part and leave its collars out of the list of bundles.

\topic{Free closed components.} Over a closed $S_i$ the two collars up to height $1$ join at $t=0$ under $q$, forming $S_i\times[-1,1]$. The ends are on the pieces of its two incident vertices. The tree match selects which ends are paired with which targets. A single base map giving the required boundary orientations has exactly the two restrictions of \eqref{c20:lift}. The possibility of an end exchange, when allowed, is included in this construction.

\topic{Free components with boundary.} In the original surface take disjoint collars $C\times[0,2]$ of all rims $C$, with $u=0$ at the rim. Call the surface with $u<1$ removed $R$. For the collar of the cut boundary use the coordinates of \sect{c20:cut}. The image under $q$ of the part over $R$ and $0\leq t\leq1$ is
\begin{equation}\label{c20:bundle}
 E_R=(\widetilde R\times[0,1])/
       ((z,0)\sim(\tau z,0)).
\end{equation}
In a disk or half-disk chart two half intervals join to one interval, and a change of local orientation interchanges the ends. This gives the product for orientable $R$ and the orientable twisted bundle otherwise. Its horizontal boundary is $\widetilde R$ at $t=1$. For an orientable bordered component both ends meet the same $P_v$. A twisted bundle has one horizontal surface.

\fig{collar}{.92}{Transverse section at a rim. At $t=0$ identify $s$ with $-s$. The horizontal faces at $t=1$ are blue. The rust part of that level is a prescribed annulus.}

The only identifications in these collars are the ones just specified at $t=0$. The induced map from each compact quotient into the sphere is injective, hence an embedding, PL in the cut charts. Distinct bundles are disjoint, and each meets the pieces exactly in its horizontal boundary. The construction uses no choices about unlinking the components.

\section{The seam data}\label{c20:seams}\label{sc:20.6}

Orient the rim circles temporarily for coordinates. Over a rim collar use $(x,s)\in C\times[-2,2]$ on the cut boundary, with $u=|s|$. The $s>0$ sheet is the one whose local orientation induces the chosen direction on $C$ by the outward-normal-first rule. The seam is $s=0$. On the transferred boundary of $P_v$ put
\[
                      Q_C=C\times[-1,1].
\]
The $Q_C$ and the horizontal boundaries in \eqref{c20:bundle} cover precisely the boundary component over $S_i$. Their interiors are disjoint. The transverse quotient of the portion of the three-dimensional collar over $Q_C$ is
\[
       ([-1,1]\times[0,1])/
              ((s,0)\sim(-s,0)).
\]
It is a disk. Split at $s=0$ and glue the two rectangles along the arc consisting of the common side and the bottom edge of each. This unused solid torus has the seam annulus and the vertical side of the bundle as its boundary. We will recover it by descent.

For each free bordered component branch over rim bijections and the two directions at each rim. Choose an actual PL circle map $r_C:C\to C'$ of the chosen degree $\epsilon_C=\pm1$ in the temporary coordinates. In the orientable case also branch over the two assignments of product ends. For the twisted case there is only one horizontal surface. On $Q_C$ prescribe the map
\begin{equation}\label{c20:seam}
                  (x,s)\longmapsto (r_C(x),\epsilon_C s).
\end{equation}
Use $r_C$ on the corresponding boundary of the trimmed base $R$ at $u=1$. The sign in \eqref{c20:seam} is forced, since a local orientation inducing the chosen direction must be carried to one inducing the transported direction. Thus the orientations of the annulus and the assignments of its two ends are both determined. Relative twist on $Q_C$ is zero.

\topic{Feasibility before the piece tests.} For an orientable base the signs, measured using coherent boundary orientations, must agree with the global sign selected by the end assignment. Both global signs exist on standard models by reflection. Permute any two cap disks by a homeomorphism in the disk neighborhood of the disks and a joining arc missing all other caps. This realizes arbitrary rim permutations on either type of surface.

On a nonorientable base a single direction can also be reversed independently. After capping use a M\"obius neighborhood of a one-sided circle joined by an arc to the chosen disk, avoiding all other disks. In such a band put this cap in a small symmetric rectangle about the core by an interior change of coordinates. In the strip model $(x,y)\sim(x+1,-y)$ the map $[x,y]\mapsto[x+a(y),y]$ with $a$ even, PL, one near the rectangle and zero near the outer rim, is well defined with inverse given by $-a$. It reflects that rectangle and fixes the outside.

\section{No twisting is lost in normalization}\label{c20:normal}\label{sc:20.7}

The cap construction in \sect{c20:seams} can be made on standard surface models by classification. For instance use a crosscap disjoint from the cap disks and take a regular neighborhood of its core, a joining arc and one cap. The last two parts enlarge a M\"obius band by a disk along a boundary arc, so the result is again a M\"obius band. The cap can be repositioned by the surface Disc Theorem \cite[Thm.~3.34]{RS}. Exact circle values of the given degrees can be arranged as follows.

\claim{Lemma~20.3.}\label{st:20.3}\label{c20:strip} For a map $f:S_i\to S'_j$ inducing a selected rim assignment there is an isotopic map $f^\circ$ given over the strips $0\leq u\leq1$ by
\begin{equation}\label{c20:base}
                (x,u)\longmapsto(r_C(x),u)
\end{equation}
and elsewhere by a homeomorphism $g:R\to R'$ with the prescribed boundary values. The lift is \eqref{c20:seam} on each $Q_C$. A PL initial map permits a PL final map. Every such $g$ is allowed by the normalization.

\pf On each target rim correct $f|_C$ to $r_C$ by applying $r_C(f|_C)^{-1}$. This orientation-preserving circle map is isotopic to the identity by interpolation of increasing degree-one lifts to the real line. Taper the isotopy in a target collar. For PL data triangulate the strip between the two increasing maps using a common subdivision and a diagonal in every rectangle. Periodic affine interpolation has positive horizontal slope on each triangle, since one horizontal side lies on one of the increasing maps. This makes the end correction PL. Denote the corrected homeomorphism again by $f$.

For $0\leq d\leq1$ write $j_d$ for the map of the source onto the surface with $u<d$ deleted, equal to the identity off the collars and rescaling $[0,2]$ linearly onto $[d,2]$. Write $j'_d$ for the target version. Set
\[
   f_d=
   \begin{cases}
     j'_d f j_d^{-1} & \text{on the trimmed surface at }d,\\
     (x,u)\mapsto(r_C(x),u)& \text{on the strips }0\le u\le d .
   \end{cases}
\]
The rules agree at $u=d$, and each map is a homeomorphism since it maps the two parts bijectively to their counterparts. The formulas vary continuously, including at $d=0$ by uniform convergence of the rescalings and agreement on the rims. They give the desired isotopy from $f$ to $f^\circ=f_1$. Formula \eqref{c20:lift} gives \eqref{c20:seam}. Conversely any such $g$ glues directly to \eqref{c20:base}.\finish

The point of the rescaling is that all original collar twists can remain in $g$. Requiring $g$ to be trivial in a mapping class group relative to the rims would lose choices. Allowing an independent power on a seam would add choices.

\section{Exactness of the reduction}\label{c20:proof}\label{sc:20.8}

\claim{Proof of Theorem~20.1.} Try every permitted component bijection, type-preserving tree match and side assignment, imposing the root if required. Check prescribed maps on the whole doubles. For the remaining components make the choices of \sect{c20:seams}. The construction in \sect{c20:bundles} gives instances of \Conf\ with the additional powers constrained to be zero. We show
\[
 \text{a link match exists}\quad\Longleftrightarrow\quad
             \text{some constructed instance has a solution}.
\]

\topic{From a match.} Choose the induced discrete data and use a PL match as in \sect{c20:cut}. Leave prescribed maps unchanged. On free closed components use the actual maps as product variables. Normalize the other free components by \hit{c20:strip}{Lemma~20.3}. The disjoint union of the resulting isotopies lifts by \eqref{c20:lift} and gives one isotopy of the entire cut boundary, keeping its prescribed components fixed. Compose the original extensions in target collars to obtain extensions realizing the normalized lifts. Transfer those extensions to the trimmed pieces $P_v$ by the collar identifications. The closed and trimmed maps are exactly the required base maps, including for any product with both ends on the same piece.

Although the rescaling argument uses a continuous isotopy, the final surface correspondences are PL. If PL extensions are needed, first descend the corrected extensions in \eqref{c20:whole}. Apply the PL endpoint statement of \sref{st:18.2}{Lemma~18.2} to the resulting full PL correspondence and cut again. The induced permutation of the regions is fixed by the orientations of the closed components or by uniqueness of the one region. This gives a PL solution in the same branch.

\topic{From a solution.} Read the single map on each free closed base. For a free bordered component take the map of its trimmed base and restore every strip by \eqref{c20:base}. For a prescribed component keep its given map. The lifts now agree with the assembled boundary data. In the case of classes, choose the actual lifts of these base representatives. The relative isotopies on the horizontal parts agree with the intervening annuli at every shared rim, so they glue to an isotopy on the full boundary. If extension was tested only up to whole-boundary isotopy, use a collar once more to obtain the exact lifts.

Return from $P_v$ to $M_v$ by the collar identifications. Condition \eqref{c20:whole} holds. The extensions descend under $q$ and the target quotient, reconstructing all the unused regions over rims and prescribed components. No slope test on an arbitrary solid torus filling has to be added. The tree condition gives the required mark for three-space.

\topic{Effectivity.} All choices are finite. For a component with $b>0$ rims there are at most $2^b b!$ rim assignments and at most two end assignments. The covers, lifts and quotients are finite face constructions. Disjoint PL collars exist by \cite[Cor.~2.26]{RS} and can be found by the search of \sref{sc:18.8}{\S18.8}. This completes the reduction.\finish

\section{The simultaneous solver}\label{c20:solver}\label{sc:20.9}

We now pass from exact boundary problems to decisions. The result used is an intermediate conclusion \emph{before} specialization to one connected surface. We record it separately since the connected endpoint theorem alone would not justify this step.

\claim{Proposition~20.4 (simultaneous configuration calculation).}\label{st:20.4}\label{c20:config} The problem \Conf\ of \sect{c20:interface} is decidable for any finite number of pieces and bundles. The same holds when the pieces initially have reducing spheres. If every free horizontal region is incompressible in its incident piece after sphere decomposition, the calculation does not require the relative splitting argument.

\pf We apply the \sref{joint}{simultaneous boundary calculation in \S17.4}. We spell out the order of the implications to check that multiple free components are allowed throughout.
\[
\begin{array}{c}
\text{Propositions 3.2, 12.2 and 16.2 with the inductions of \S\S6.2, 17.4}\\
\Downarrow\\
\text{relative splitting lists with recognition (\S0.8)}\\
\Downarrow\quad\text{Proposition 5.1}\\
\text{boundary actions of ordered and one-sided splittings (\S2.1)}\\
\Downarrow\quad\text{Proposition 2.1}\\
\text{decision of the simultaneous boundary equations.}
\end{array}
\]

\topic{First, the independent case.} Lemmas 1.1--1.3 and \S\S2.2--2.6 give the incompressible case of Proposition 2.1 without the splitting subroutine. The hypothesis concerns the free faces. Rigid regions can require compression. A cut in an incompressible free face at the essential curves of \S2.3 preserves injection for its retained essential subregions. The third step of \S2.6 has no free compression body top to retain in this case. Hence the splitting calls at compressible faces never occur. This establishes the earlier calculation used inside the construction of relative lists.

\topic{The relative list being used.} On a compact connected irreducible oriented submanifold of a sphere with nonempty boundary, take incompressible horizontal regions and intervening annuli with marked middle circles, with the disk and sphere conventions of Chapters 5--6. An ordered ordinary splitting has two ordered compression bodies with common connected top and one rim in each indicated annulus. In the one-sided version an interval neighborhood of a connected nonorientable surface has a compression body on the outside. The common horizontal surface is the orientation cover. One keeps a choice of orientation of the determinant line of real first homology of the capped nonorientable surface when requested. The list is up to oriented homeomorphisms fixed on the entire exterior boundary, through a given Euler genus. It must recognize the class of a given splitting.

\topic{Why the list result applies.} Use the induction of \S17.4 on the ambient weight in \S6.2, simultaneously for all genus bounds, cuts and markings. The auxiliary embedding of \S6.1 is made once per new core. Inside the induction the smaller calculations inherit the ambient descriptions. The elementary cases are handled in Chapters 5--6. At a hyperbolic distinguished block use Proposition 12.2, with the shorter suture computations taken first at the same ambient data and fixed kernel. At a Seifert block, torus product or solid torus use Proposition 16.2. Each uses the list calculations on strictly smaller ambient inputs. These are the two alternatives of the construction of \S17.2.

For precision, the inference from these graph results uses all the assertions of Lemma 0.10. A vertex has an actual output class. Edges preserve that class, so each graph component gives one class. Conversely every output admits a presentation and a computable reading to a vertex. The agreement of readings under moves and transports in \S\S12.5 and 16.6--16.7, together with connectivity in Proposition 3.2 and the markings of Chapter 4, makes the component independent of the presentation. A reading preserves the output, so passing from an output to a component and back fixes the output. The extra-vertex assertion in the two graph comparisons gives a reading of each vertex's own output into its component. This proves the reverse composite is the identity too. In the hyperbolic case take the indicated finite coset orbits after the kernel calculation. The searches in \S\S12.4 and 16.5 use the coverage statements there, before deciding equivalence of the outputs. Finiteness of a covering list by itself would not suffice.

This is the relative splitting assertion used in Proposition 5.1. Its hypotheses there concern the irreducible cores after the horizontal compressions and summand operations. That proposition returns the boundary actions on the compressed surfaces together with extension requirements on the remaining plain compression bodies, including the suture and determinant conditions of \S2.1. When used within the relative induction the calculation at an incompressible smaller core uses the list on that core and the independent case already obtained. It does not call unrestricted configuration recognition at the same ambient weight.

\topic{Application to configurations.} We now have the subroutine required in Proposition 2.1. That proposition quantifies over two \emph{finite configurations} in unions of spheres, allowing several ends on one piece, rigid regions and affine conditions on annular powers. In \sect{c20:interface} the rigid whole components need no extra power, each intervening annulus has the equation $k=0$, and the free regions have exactly the indicated product or twisted identifications. Our data are therefore a special case. The sphere convention is part of \S2.1. For our inputs \sect{c20:capping} below also proves it directly. To see explicitly what remains coupled, let $x$ denote all the free base maps, let $p_v(x)$ be the resulting entire boundary map on piece $v$, and write $E_v$ for its extension predicate. The problem of Proposition 2.1 with the above incidences and zero powers has the form
\[
              \exists\, x\quad\forall\, v\quad E_v(p_v(x)).
\]
An identification at two ends introduces a single coordinate of $x$ in the occurrences on both ends. The choice of $x$ precedes the choice of $v$, even when each $E_v$ sees only some coordinates. Proposition 2.1 decides precisely this condition.\finish

\section{Elimination and termination}\label{c20:termination}\label{sc:20.10}

We spell out how the last induction just invoked treats several unknowns. This also specifies which operations in Chapter~2 to run. References to numbered steps in this section are to \sref{sc:2.6}{\S2.6}.

First reduce the elementary surfaces and relative powers by \sref{sc:2.2}{\S2.2}. With no remaining free region, the simultaneous lattice test on each piece is \sref{st:1.1}{Lemma 1.1}. Combine the lattice memberships with all surviving integer equations and congruences. Until then count one weight per free variable. Use the orientable base for a product and the horizontal orientation cover for a twisted bundle. Its weight is
\[
             w(R)=(-\chi(R),\,3g(R)-3+b(R)),
\]
ordered lexicographically, with the torus assigned $(0,0)$. Here $b$ counts boundary circles. The remaining entries are nonnegative after removal of elementary cases.
\begin{enumerate}
\item If both ends of a product compress, or the horizontal surface of a twisted bundle compresses, extract the relative compression bodies of \sref{st:1.2}{Lemma 1.2}. Across that actual bundle they give an ordered or one-sided splitting. Use the boundary actions above and the first step's suture equations for the old collar powers. In particular moving a marked middle circle by one turn changes the two side powers with opposite signs in a common chart. Their total must still satisfy the original equation. A nonseparating compression increases Euler characteristic by two. For a separating compression the sum increases by two, and neither output has Euler characteristic above one, since a sphere would require a redundant disk. Thus each surviving front has smaller weight. On a twisted bundle this calculation is on the horizontal cover.
\item Otherwise compute the incompressible boundary descriptions of \sref{st:1.3}{Lemma 1.3} after the indicated auxiliary compressions. When a finite list of necessary images yields a cut, use the refinement of \sref{sc:2.3}{\S2.3} and impose the original restrictions upon reassembly. A nonseparating cut changes $(g,b)$ to $(g-1,b+2)$, lowering the second coordinate by one at fixed Euler characteristic. A separating essential nonperipheral cut of a negative Euler characteristic surface has two negative parts, each strictly improving the first coordinate. A torus gives an annulus. On a twisted end refine by the curve together with its deck translate, retaining only the essential complementary pieces as in \sref{sc:2.3}{\S2.3}.
\item For the remaining whole bundle faces substitute along products, keeping the boundary powers and sign choices. The closed chains require \sref{sc:2.4}{\S\S2.4}--\sref{sc:2.5}{2.5}. The argument excluding two twisted ends uses the embedded bundles. On completing the grouped third step, every new relation of the previous maximum weight can be consumed immediately by the first step, since surviving faces of that weight are compression body tops. After these consumptions there are no entries of that weight.
\end{enumerate}
The strict decreases and the two directions of the replacements are those of \sref{sc:2.6}{\S2.6}. The multiset order is well founded. For instance encode $(a,b)$ by the ordinal $\omega a+b$ and sum the corresponding powers of $\omega$ in decreasing order. This argument permits any finite initial multiplicities. The proof neither bounds the number of variables by one nor assumes the initial incidence tree remains a tree during internal operations.

\section{Summing spheres and the actual embeddings}\label{c20:capping}\label{sc:20.11}

Here we give the promised implementation of the sphere convention. It is useful both before invoking \hit{c20:config}{Proposition~20.4} and for the smaller comparisons of \sect{c20:blocks}. All pieces have the original boundary labels from \sect{c20:cut}.

Use \sref{st:18.4}{Lemma~18.4} and \sref{st:18.5}{Theorem~18.5} on the pieces $P_v$. Keep the full sets of boundary components at each irreducible factor and branch only over compatible assignments to target factors. In our initial configurations each cut is along an interior reducing sphere. Each side must contain an original boundary, so the total number of cuts in either input is at most $n-1$ for $n>0$. Sphere boundaries remain present, even when their factor is a ball.

\claim{Lemma~20.5.}\label{st:20.5}\label{c20:cap} For every such assignment the test on the factors is again an instance of \sect{c20:interface}. Passing to the disjunction of these tests preserves the answer for each fixed set of original surface maps, and therefore for the free comparison too.

\pf At each cut also cut the current ambient sphere on the very same sphere and cap both sides. The two new ambient manifolds are spheres by PL Schoenflies \cite[\S3.2]{FMQR}. The cutting sphere lies inside one piece and misses the bundles, the other pieces and all the boundary parts. Each connected untouched object therefore stays intact in one new sphere. The pieces meeting the cut are exactly the prescribed capped pieces. Iteration preserves the entire family of horizontal identifications, including when a piece supporting several ends splits into factors. Every connected chain of actual bundles still lies in one sphere.

For fixed PL surface maps, \sref{st:18.5}{Theorem~18.5} gives precisely the necessity and sufficiency of the tests on the factors over the old maps. In the necessity direction use a PL witness as in \sect{c20:proof}. For the converse we need only factor maps in the indicated whole-boundary classes. If initially topological, isotope each factor map to a PL map by \cite[Thm.~2(2)]{Ham} using the transported PL structure. This preserves its boundary class. Assemble those actual PL restrictions by \sref{st:18.5}{Theorem~18.5} first, and only then correct the boundary values on the whole pieces by collars. Only the old boundary prescriptions matter. The assignments of the finitely many boundary components to factors are already determined by the selected side and component data. Taking the disjunction commutes with the choice of the surface maps.\finish

The point at infinity is tested on the original tree. There is no requirement to match it inside an auxiliary capped factor. Indeed it may be moved anywhere in its original open region after reassembly. The same observation explains why two systems with no closed components have identical answers in three-space and the three-sphere.

\section{The algorithm for links}\label{c20:algorithm}\label{sc:20.12}

\begin{procedure}{CompareLinks$(S,S',\text{assignments})$}
\step{0}{Reject an empty assignment list. Handle empty links and reject incompatible types.}
\step{0}{Construct the two cuts, incidence trees, marks and collars.}
\step{0}{For every permitted component and tree match}
\step{2}{discard incompatible labels, root or sides forced by prescribed maps.}
\step{2}{Use those prescribed lifts on the whole corresponding boundaries.}
\step{2}{For each compatible choice of free ends, rim bijections and directions}
\step{4}{construct all embedded bundles and the fixed seam maps \eqref{c20:seam}.}
\step{4}{Split and cap simultaneously in the ambient spheres.}
\step{4}{Discard incompatible matches of the original boundary partitions.}
\step{4}{Test the resulting simultaneous equations by Proposition~20.4.}
\step{4}{If the test succeeds, return yes.}
\step{0}{Return no.}
\end{procedure}

\claim{Proof of Theorem~20.2.} The type comparison and all preliminary operations are effective by \sect{c20:proof} and \hit{c20:cap}{Lemma~20.5}. For $n$ components, $c$ of them closed, there are at most $n!$ distinct component bijections. If one bijection carries several different sets of prescriptions, run it once for each such input entry. There are at most $(c+1)!$ region matches and at most
\[
             2^n\prod_{i:\ \partial S_i\ne\varnothing}
                           2^{b_i} b_i!,\qquad b_i=|\pi_0(\partial S_i)| ,
\]
choices of ends and rims per match before consistency checks. Every call has the specified input of \hit{c20:config}{Proposition~20.4}. The order of the terminating subprocedures is given in \sect{c20:solver} and \sect{c20:termination}. A successful branch gives a simultaneous solution by \hit{c20:cap}{Lemma~20.5} and a link match by \hit{c20:reduction}{Theorem~20.1}. Conversely an actual match supplies a branch there and survives the summand tests, so the configuration calculation accepts. Exhausting the branches proves a negative answer.

On success search over subdivisions for an oriented simplicial isomorphism of the sphere pairs respecting the discrete assignment, the specified point maps and any exterior point. One may first choose the successful component assignment, or search all permitted ones. Existence follows from \sref{st:18.2}{Lemma~18.2} and \sref{sc:18.5}{\S18.5}, and the finite search at each size is described in \sref{sc:18.8}{\S18.8}. This supplies a witness without extracting a motion from the internal relative lists.\finish

For wholly prescribed maps one may omit \hit{c20:config}{Proposition~20.4} and use \sref{st:18.1}{Theorem~18.1}. When all free surfaces have nonnegative Euler characteristic or are pairs of pants, \sref{st:19.1}{Theorem~19.1} computes all possible tuples of lifted classes. These simpler routes have independent proofs.

\section{Separating independent subproblems}\label{c20:blocks}\label{sc:20.13}

Fix the assignments of components, boundary copies and factors, leaving the free rim data undecided. Consider the following graph, which is formed \emph{before} any internal elimination. Its vertices are the capped source factors. Each free closed component gives one edge joining the factors that carry its two boundary copies. Attach each free bordered component to the unique factor carrying its double. A prescribed map supplies fixed data wherever its copies occur.

\claim{Proposition~20.6.}\label{st:20.6}\label{c20:separation} This graph is a forest. Within the fixed assignment, solvability is the conjunction of independent tests, one on each connected component of the forest.

\pf Associate each factor with its region in the original incidence tree. The edges of a cycle would give distinct tree edges forming a closed walk. Removing the first edge of such a walk would separate its endpoints, making return impossible without reusing it. Thus there is no cycle. Each extension condition is confined to a vertex. Each free map appears in the conditions at one vertex or at the two vertices joined by its edge. Hence no unknown occurs in different connected components. The assignment also matches the corresponding target graph because the factor partition and boundary copies were respected. One can omit other pieces and bundles when testing a component, by the unused-region rule of \sect{c20:interface}. Conversely combine the solutions, using the same prescribed maps on both sides of any omitted prescribed edge. Restore the sums by \hit{c20:cap}{Lemma~20.5} and use \sect{c20:proof}.\finish

\claim{Corollary~20.7.}\label{st:20.7}\label{c20:small} Before solving the independent subproblems one may prescribe actual representatives for every free sphere, torus, disk, annulus, M\"obius band or pair of pants, at the cost of finite branching. Every free torus edge removed this way separates its former tree into two independent tests after the choice.

\pf Use the lists of \sref{sc:19.3}{\S\S19.3}--\sref{sc:19.4}{19.4}. For a closed torus compute the two homology kernels in the sides of the \emph{whole original sphere} after forgetting every other surface. This is necessary for any global solution. The resulting finite list covers every possible restriction in class, even if the pieces after the simultaneous cut have very different homology kernels. The lists on the other types likewise cover all lifted classes. Within a branch replace the lifts simultaneously and correct on the whole boundary in collars. Conversely every match of the prescribed representatives is a match of the original problem. Apply \hit{c20:separation}{Proposition~20.6} after making the choices.\finish

\topic{A useful distinction.} A free closed component couples two factors. A free bordered component can give two horizontal faces but its double belongs to a single factor. Once a lift on a whole boundary component is known, the factor on which it lies needs only that actual representative. No independent rim choice is then necessary.

\section{A prescribed end of a product}\label{c20:force}\label{sc:20.14}

There is another way to dispense with free maps, this time without a genus bound. We continue to work before assigning any free rim data.

\claim{Proposition~20.8.}\label{st:20.8}\label{c20:forced} Suppose a matched factor is $D\times I$ for a connected closed oriented surface of positive genus, and the class of the map at one end is already fixed. Either the branch can be rejected or one can effectively fix the other end in class. If that end belongs to a free component, the component can be replaced by a prescribed surface map without changing solvability in this branch.

\pf Products are recognizable here. Use \cite[Thms.~1.3(2), 1.4]{Bar} to test boundary irreducibility and then to compare with the standard product by the empty pattern. The standard product has injective boundary and is irreducible. Embed it as a collar of the standard genus-$g$ surface in a sphere. An interior sphere cannot separate its two ends, since projection to $D$ would make the fundamental class of one end equal up to sign to the image of a sphere class, zero by asphericity. A side with no boundary is a ball by \sref{sc:18.5}{\S18.5}. A product must match a product. Find charts by \sref{sc:18.8}{\S18.8}.

Write $c,c'$ for the product identifications from the first end to the second, respecting the assigned order. For a given first-end representative $p_0$, put $p_1=c'p_0 c^{-1}$. Homotopy along the fibers shows that the second restriction of any extension is homotopic to $p_1$, hence isotopic by \cite[Thm.~8.1]{FM}. Conversely these classes extend by the product map with interval reversal if needed. Compare a previously fixed second map with $p_1$ by \cite[Thm.~1.2]{Bar}.

If the second end is a copy of a free closed component, project $p_1$ to the original surface. Its lift realizes the chosen assignment and determines the other copy too. If the second end is a bordered double with sheet involutions $J,J'$, test whether $p_1J$ and $J'p_1$ are isotopic. By \sref{st:21.2}{Theorem~21.2} and Dehn--Nielsen--Baer this is equivalent to the class of $p_1$ containing a surface lift. This uses only the model theorem of \sref{ch:21}{Chapter~21}, proved there without any decision result for links. On success find such a base homeomorphism by PL enumeration and the isotopy test on the double. Failure in either comparison rejects the branch.

Taking this actual map as prescribed preserves all extensions by collar correction. In the closed case an isotopy of one copy projects to an isotopy downstairs and lifts on the other copy. In the bordered case the whole double is the only boundary copy. Hence no condition at any other factor is lost.\finish

The two ends here cannot be copies of the same surface. A closed component has copies at distinct original vertices, and a bordered double has only one copy.

\section{A class of examples in arbitrary genus}\label{c20:example}\label{sc:20.15}

\claim{Corollary~20.9.}\label{st:20.9} The comparison is decidable independently of the relative splitting argument when, in each surviving assignment, the finite lists of \hit{c20:small}{Corollary~20.7} followed by repeated use of \hit{c20:forced}{Proposition~20.8} leave no free surface.

\pf Each new prescription removes a free surface, or checks a fixed compatibility. Scan the finite product list until a scan makes no change, rejecting any inconsistent datum. At every stage there are finitely many branches and the preceding results preserve the disjunction of their answers. After exhaustion apply the prescribed test \sref{st:18.1}{Theorem~18.1}. The criterion for this procedure to suffice is itself decidable from the finite assignments and recognized products.\finish

\topic{Surfaces with prescribed surrounding boundaries.} Start with any finite set of disjoint compact surfaces, of any genera and with or without rims. For each free bordered surface $S_i$ include as an additional prescribed component a nearby copy of $\Sigma(S_i)$ at positive height in its cut collar, viewed in the sphere by $q$. For a free closed surface include a nearby parallel copy on a chosen side. Make the same construction in the target. Require corresponding components to match, and give the maps of these additional closed surfaces. They are part of the link and need only reach their prescribed positions at the end.

The collars may be chosen disjoint, even for linked surfaces. Cutting along the enlarged link isolates the product between the specified parallel boundary and the original boundary copy. In the bordered case the cut at its lower end restores the double. For positive genus the product is irreducible as proved in \sect{c20:force}. Thus in any compatible assignment one end is prescribed and the other is forced. Spherical cases are already covered by the finite lists. All remaining extension conditions on the exteriors of these neighborhoods are tested jointly by \sref{ch:18}{Chapter~18}. In this way the relative splitting step can be avoided for this class with arbitrary linking and genus.

\topic{What changes for linked surfaces.} A single irreducible factor can carry several boundary doubles and sides of closed surfaces. Its one extension condition relates all these maps. In the general algorithm it is submitted once with all its incident data. In particular one cannot replace the simultaneous solver by a routine deciding unmarked isotopy of a connected surface on its own. A cited result for that narrower endpoint problem would supply no information about which boundary actions occur together.

\topic{Which motions have been decided.} For ordinary isotopy the final ambient motion need not extend the supplied path. For images the correspondence of points may be chosen, including on every free rim. For prescribed maps it is retained exactly, with no fixed-rim condition at intermediate times. Intersecting surfaces, noncompact surfaces and isotopies relative to a separate fixed subset of the ambient space fall outside this argument.

\chapter{A complete marked group diagram}\label{ch:21}

We return to the question of what data determine a surface link. The arrows from closed surfaces and bordered doubles will share a single group at each complementary region. The relations among their oriented classes will recover the boundary partition of \sref{sc:18.6}{\S18.6}.

\fig{region}{.89}{A Hopf pair of bands, a separate band and a disk. All four boundary groups map to a single region group. The last arrow has trivial domain and retains its place in the diagram.}

\topic{An example of the recovery.} In Figure~21.1 the region group is $\Z^2*\Z$. In its second homology the first two classes are opposite generators and the last two vanish. The resulting three groups of boundary components are $\{1,2\}$, $\{3\}$ and $\{4\}$. The proof in \sect{c21:partition} explains why this calculation works for every link.

\section{The classification problem}\label{c21:statement}\label{sc:21.1}

Keep the assignments, ambient spaces and motions of
\sref{sc:20.1}{\S20.1}. For three-space, mark the region of
infinity. We allow closed and bordered components in the same link,
with component labels or any mixture of free and prescribed maps.

\claim{Theorem~21.1.}\label{st:21.1}\label{c21:main} The diagram of \sect{c21:data} with the algebraic isomorphisms of \sect{c21:rules} is a complete invariant of surface links under ambient isotopy, with the changes just described. It is also complete for ordinary isotopy through embeddings of the whole union, including paths with wild intermediate images. A representative of the diagram is computable from a finite PL model.

Here completeness means that the existence of an allowed diagram isomorphism is equivalent to the existence of a geometric match. We do not require a geometric realization of every specified isomorphism on all the region groups. The allowed actions at the surface groups will be realized.

\topic{Earlier results.} Bellettini, Paolini and Wang gave the group diagram for a connected closed surface \cite{BPW1} and the fundamental tree for a possibly disconnected closed surface \cite[Thm.~1.1, Cor.~1.4]{BPW}. Their proof uses a generalized Kneser theorem \cite[Thm.~1.5]{BPW}. For one bordered component, the marked inclusion with changes of marking defined by surface lifts appears in \sref{sc:0.6}{\S0.6}, \sref{st:0.9}{Corollary~0.9}. Below we give a group-theoretic description of that action, combine the two types of data and prove completeness using boundary classes in group homology. We use the ambient sphere in the proof that peripheral images normally generate a factor group.

\topic{Proof outline.} First identify exactly which isomorphisms of the domain groups arise from surface maps. Then recover the factors using only the diagram. Finally convert the group isomorphisms into simultaneous extensions of the chosen boundary maps. We use the relative decomposition and descent results of \sref{ch:18}{Chapter~18}. The separate question of deciding diagram isomorphism, given a realization promise, is treated in \sect{c21:decision}.

\topic{Conventions.} All homology groups in this chapter use $\Z$. Group homology $H_i(G)$ means $H_i(K(G,1))$. An outer isomorphism is an isomorphism taken up to conjugation in its target. Changing base points along paths has exactly this ambiguity. Inner automorphisms act trivially on group homology by the free homotopy interpretation in \cite[Thm.~1B.8, Prop.~1B.9]{AT}.

\section{One group per region}\label{c21:data}\label{sc:21.2}

Cut the sphere along the whole surface link as in \sref{sc:18.3}{\S\S18.3}--\sref{sc:18.4}{18.4}. This gives a compact oriented three-manifold $M_v$ at each complementary region $v$. Its interior is the open region. Keep the following data.
\begin{enumerate}
\item The incidence tree of regions with one edge for each closed component, and a label at the appropriate vertex for each bordered component. In three-space keep the root at infinity. Record the type of every surface, including orientability and number of rims, its component label if any and the incidences of its boundary copies below.
\item One group $G_v=\pi_1(M_v)$ per vertex, including trivial groups.
\item For each surface type fix a single model $F$. Use the orientation cover $\widetilde F$ with sheet involution $\tau$, and form
\[
      \Sigma(F)=\widetilde F/
      (z\sim\tau z\text{ for }z\in\partial\widetilde F).
\]
Give this double the orientation determined by the local orientations on the sheets. Denote its sheet exchange by $J$. A bordered $F$ gives a connected closed oriented surface $D=\Sigma(F)$ of genus $1-\chi(F)$ and an orientation-reversing involution $J$ fixing the seams. A closed $F$ gives copies $D^+,D^-$ labelled by an arbitrary orientation on $F$ and its opposite. Both are identified with $F$ by projection.
\item Choose a marking $a_i:F\to S_i$ of each component, using the actual source marking for parametrized embeddings. A component $D$ of $\Sigma(F)$ indexes one boundary surface on its incident $M_v$. Record the arrow
\begin{equation}\label{c21:arrow}
        k_D:\Pi_D=\pi_1(D)\longrightarrow G_v,\qquad
        k_D=(\iota_D\circ L(a_i)|_D)_* .
\end{equation}
Here $L(a_i)[x,o]=[a_i(x),(a_i)_*o]$ and $\iota_D$ includes the resulting boundary component in $M_v$. Use the intersection form $\omega_D$ on the abelianization of $\Pi_D$ with the indicated orientation. For a bordered component also keep $j_D=[J_*]\in\Out(\Pi_D)$. The forms and involutions belong to the fixed models.
\end{enumerate}

Choose paths when computing the arrows. None of them is required to be injective. For example a meridian can vanish in one of the adjacent groups. There is no extra vertex for a bordered surface. Its two local sides have already been coupled in its one domain group. An empty link has a single vertex with trivial group and no surface data.

\section{Isomorphisms of diagrams}\label{c21:rules}\label{sc:21.3}

Match the trees, types, incidences, labels and any roots. Match the boundary copies accordingly. Choose one isomorphism $\alpha_v:G_v\to G'_{v'}$ at each matched vertex. For a surface component choose the domain changes $\gamma_D:\Pi_D\to\Pi'_{D'}$ by the rules below, up to inner automorphisms. All arrows at $v$ must satisfy
\begin{equation}\label{c21:eqdiag}
           \alpha_v k_D\ \sim\ k'_{D'}\gamma_D .
\end{equation}
The symbol $\sim$ permits a single conjugation in $G'_{v'}$ for the whole arrow. Distinct arrows have independent conjugating elements. This absorbs changes of paths, including changes in representatives of the outer classes.

\topic{Free closed component.} Identify the two domain groups by projection to $F$. Use the same outer isomorphism on both copies. Require
\[
                 \gamma_{D,\mathrm{ab}}^*\omega_{D'}=\omega_D
\]
on each indicated pair of copies. In terms of one orientation on the model the change preserves the form for a sheet-preserving assignment and negates it for an exchange. For the sphere both assignments are allowed, even though its group cannot distinguish the sheets.

\topic{Free bordered component.} In the common model for this type use precisely the group
\begin{equation}\label{c21:central}
 \Gamma_F=\{\gamma\in\Out(\Pi_D):
       \gamma_{\mathrm{ab}}^*\omega_D=\omega_D,\quad \gamma j_D=j_D\gamma\}.
\end{equation}
Both conditions are algebraic. In particular the commutation is in the \emph{outer} automorphism group. Requiring literal commutation of arbitrary based representatives would introduce a dependence on the chosen paths.

\topic{Prescribed component.} For a prescribed map $f_i$ take the actual permutation of copies and outer actions of the lift of $(a'_{\sigma(i)})^{-1}f_i a_i$. These are part of the input to the comparison. For parametrized embeddings of one source this is the identity, with the corresponding copies kept fixed. The prescription of the sheet permutation still matters for a sphere.

Model identification for equal types is understood in these rules. For image comparisons a change of the freely chosen marking $a_i$ precomposes the arrows by induced lift actions. These are allowed by the rules, since lifts preserve boundary orientations and commute with sheet exchange. All changes are invertible and compose by the same rules. For marked comparisons the fixed prescriptions are transported along any changes of coordinates.

\section{Which actions come from lifts?}\label{c21:realize}\label{sc:21.4}

\claim{Theorem~21.2.}\label{st:21.2}\label{c21:liftthm} For a bordered $F$, the image of the homeomorphisms of $F$ on the group of the double by orientation-preserving lifts is exactly \eqref{c21:central}. The closed rule of \sect{c21:rules} likewise gives exactly the actions of lifts of a single homeomorphism, including the copy assignment.

\pf Every lift has the stated properties by the local orientation formula. Recall that each closed oriented surface of positive genus is aspherical. Its first homology has positive rank, so the universal cover is a noncompact simply connected surface. It has zero top homology, and is contractible by Hurewicz and Whitehead \cite[Thms.~4.32, 4.5]{AT}. For the converse on a closed component of positive genus, the Dehn--Nielsen--Baer theorem \cite[Thm.~8.1]{FM} gives a homeomorphism in the required outer class. The intersection form picks its orientation sign, since the form is nonzero and a reversal negates it. Hence it induces exactly the chosen assignment. For a sphere choose the required orientation sign directly.

For a bordered component with spherical double the action is trivial and the identity realizes it. With torus double the base is an annulus or a M\"obius band. The involution acts with determinant $-1$ and two rational eigenlines. A commuting integral automorphism acts by a sign on each primitive eigenvector. Determinant one forces the signs equal. Both $\pm I$ occur. Reflection in the first coordinate of the strip with $(x,y)\sim(x+1,\pm y)$ reverses a preserved rim. Its seam projects to a nonzero homology class, so the lift acts by $-I$, as in \sref{st:19.3}{Lemma~19.3}.

Suppose the genus of $D$ is at least two. Give $D$ a conformal structure for which $J$ is anticonformal. To do this triangulate $F$, lift the triangles to the double and give each an equilateral metric, gluing isometrically. Straighten the flat metric across edges. At a vertex of cone angle $\theta$ use the oriented polar coordinate $r^{2\pi/\theta}\exp(2\pi i\phi/\theta)$. These charts define a Riemann surface. The sheet exchange reverses the flat orientation and acts by a reflection followed by rotation in the cone charts.

By Dehn--Nielsen--Baer a class $\gamma$ in \eqref{c21:central} has an orientation-preserving representative $u$. Choose the unique extremal quasiconformal representative $h$ of its homotopy class by Teichm\"uller's existence and uniqueness theorems \cite[Thms.~11.8--11.9]{FM}, using this conformal structure with markings differing by $u$. The map $JhJ^{-1}$ has the same dilatation, since conjugation uses conformal similarities with reversed orientation. It is in the same homotopy class by outer commutation and \cite[Prop.~1B.9]{AT}. Uniqueness gives $JhJ^{-1}=h$ as actual maps.

Consequently $h$ descends to a homeomorphism of $D/J=F$. Since $h$ preserves orientation it is the forced lift on the two local sides, and continuity determines the seam values. This proves surjectivity. One can take PL representatives downstairs by \cite[Appendix, Thm.~A4]{Eps}. The lifted isotopy leaves the outer actions unchanged.\finish

\section{Recovering the partition into factors}\label{c21:partition}\label{sc:21.5}

We recover the grouping of the boundary components without including any cutting spheres in the data. Fix a vertex $v$, let $\mathcal D_v$ be its boundary copies and abbreviate $G=G_v$. For each $D$ let $[D]_{\rm gr}\in H_2(\Pi_D)$ denote the image of its oriented fundamental class under a classifying map. It is the usual oriented generator in positive genus, and zero for a sphere. Define
\[
 z_D=(k_D)_*[D]_{\rm gr}\in H_2(G),\qquad
 \mathcal R_v=\ker\left(\Z^{\mathcal D_v}\longrightarrow H_2(G),\
                           (a_D)\longmapsto\sum_D a_D z_D\right).
\]
The classes are intrinsic under the domain rules since \hit{c21:liftthm}{Theorem~21.2} realizes those rules by maps preserving the indicated boundary orientations.

Split $M_v$ on interior reducing spheres and cap as in \sref{sc:18.5}{\S\S18.5}--\sref{sc:18.6}{18.6}. The resulting irreducible factors $P$ embed in three-spheres, and each has a nonempty set $B_P$ of old boundary components. If the input is empty skip this construction and compare the two empty links directly.

\claim{Proposition~21.3.}\label{st:21.3}\label{c21:partlem} The kernel $\mathcal R_v$ consists of exactly the vectors constant on each $B_P$. In particular two boundary copies belong to the same factor precisely when their coordinates agree in every vector of $\mathcal R_v$.

\pf Choose paths along the sum tree. Van Kampen gives
\begin{equation}\label{c21:free}
                      G\cong\mathop{*}_{P} G_P,\qquad G_P=\pi_1(P),
\end{equation}
since attaching or removing an interior ball does not affect the fundamental group and summing spheres are simply connected. Each boundary arrow into $G$ factors through its own $G_P$ up to conjugacy. The maps $H_2(G_P)\to H_2(G)$ have independent images and are injective. Indeed the retraction killing all the other free factors is the identity on this one and induces zero in positive homology on the others.

Each $P$ is aspherical. A ball is contractible and all other factors are orientable irreducible manifolds with nonempty boundary \cite[Cor.~3.9]{Hat}. Thus $H_2(G_P)=H_2(P)$ under the classifying map. Naturality identifies the classes from $B_P$ with the usual images of the oriented boundary classes in $H_2(P)$, including the zero class for a ball. The exact sequence
\[
     H_3(P,\partial P)\xrightarrow{\partial}
        H_2(\partial P)\longrightarrow H_2(P)
\]
gives precisely one generating relation among them. The first group is infinite cyclic and its generator maps to the sum of all oriented boundary classes \cite[Thm.~3.43 and proof]{AT}. Hence on $B_P$ the kernel consists of constant vectors. Independence across factors finishes the proof, since the indicator of one block separates it from every other.\finish

\section{Recovering the groups and their arrows}\label{c21:quotients}\label{sc:21.6}

Let $B$ be one of the blocks just recovered. Form the quotient
\begin{equation}\label{c21:quot}
        G_B=G_v/\langle\!\langle
                   k_D(\Pi_D): D\in\mathcal D_v\setminus B
                            \rangle\!\rangle .
\end{equation}
Double brackets denote normal closure in the whole group. In particular the quotient is independent of the choices of conjugates. Retain the composites of the remaining arrows into $G_B$.

\claim{Lemma~21.4.}\label{st:21.4}\label{c21:kill} If $P$ is a connected compact PL three-dimensional submanifold of $S^3$ with nonempty boundary, then the images of all its boundary groups together normally generate $\pi_1(P)$.

\pf Let a homomorphism $\beta:\pi_1(P)\to H$ kill each of those images. Realize it by a map $b:P\to K(H,1)$ using \cite[Prop.~1B.9]{AT}. The restriction to each boundary component is nullhomotopic by the same proposition. Homotope all these restrictions to the same point and extend the homotopy to $P$ by the homotopy extension property \cite[Prop.~0.16]{AT}. The resulting map extends constantly over the closure of the complement, regardless of its number of components. Since $\pi_1(S^3)=1$, the induced homomorphism is trivial. The homotopy changed $\beta$ at most by conjugation. Apply this argument to the quotient by the stated normal closure.\finish

\claim{Proposition~21.5.}\label{st:21.5}\label{c21:recover} For $B=B_P$ the group in \eqref{c21:quot} is isomorphic to $\pi_1(P)$ with all arrows indexed by $B$ equal up to conjugation to the original arrows of the capped factor.

\pf Use \eqref{c21:free}. For each other factor all its peripheral images are killed. They normally generate that factor by \hit{c21:kill}{Lemma~21.4}, so its group is killed entirely. Conversely projection onto $G_P$ kills all these images. The induced projection and the inclusion of the remaining factor in the quotient are inverse isomorphisms. Connecting paths affect the remaining arrows only by conjugation.\finish

A diagram isomorphism preserves the relation groups after reindexing, by \eqref{c21:eqdiag} and functoriality. It therefore matches the blocks. Formula \eqref{c21:quot} sends the one isomorphism at $v$ to isomorphisms of the corresponding factor groups over exactly the same boundary actions. These arguments require neither an algorithm for computing second homology from an arbitrary group presentation nor a choice of a preferred free product decomposition.

Spherical boundaries deserve mention. A zero class makes its coordinate unrestricted, hence a singleton block, as it must for the ball cut off at a sphere. Different zero classes remain separate. A single torus bounding a solid torus also gives a zero class, but its domain and quotient group distinguish it from a sphere.

\section{Realizing a whole boundary map}\label{c21:wald}\label{sc:21.7}

\claim{Lemma~21.6.}\label{st:21.6}\label{c21:waldlemma} Let $P,P'$ be matched irreducible factors and let $p:\partial P\to\partial P'$ be an orientation-preserving PL homeomorphism. Write $i,i'$ for boundary inclusions. If there is an isomorphism $\alpha:\pi_1(P)\to\pi_1(P')$ such that
\begin{equation}\label{c21:waldsquare}
          \alpha\, (i|_D)_*\ \sim\ (i' p|_D)_*
               \quad \text{on every connected component }D\subset\partial P,
\end{equation}
then $p$ extends over an orientation-preserving PL homeomorphism $P\to P'$.

\pf A sphere boundary gives balls on both sides and coning suffices. In the other cases $P$ and $P'$ are aspherical by \cite[Cor.~3.9]{Hat}. Realize $\alpha$ by a map $u:P\to P'$ using \cite[Prop.~1B.9]{AT}. Realizing the inverse likewise shows that $u$ is a homotopy equivalence. On each $D$, condition \eqref{c21:waldsquare} means exactly that $u|_D$ is freely homotopic in $P'$ to $i'p|_D$. Indeed, change the path to the base point by the conjugator, then apply based uniqueness in the same mapping property. The homotopies are on disjoint components and can be prescribed independently. Extend them by \cite[Prop.~0.16]{AT} to make $u$ equal to $p$ on the boundary.

Here are details for making this map PL relative to the boundary. Realize the target triangulation $K$ in the simplex on all its vertices. A closed polyhedral neighborhood of $K$ in the simplex retracts to $K$ by a PL retraction. In fact, in the first barycentric subdivision $K$ has become a full subcomplex $L$. In the next subdivision take the subcomplex spanned by barycenters of faces $\eta$ meeting $L$. Send each such barycenter to the barycenter of the face $\eta\cap L$ and extend linearly over chains. The intersections are nested, the map fixes $L$, and every simplex meeting $L$ is in this neighborhood. For the latter assertion a chain containing a face lying in $L$ consists entirely of faces meeting $L$.

Triangulate the source compatibly with the PL boundary map and subdivide finely. Interpolate the values of $u$ at vertices affinely in the large target simplex. This fixes the boundary map exactly. Uniform continuity puts the interpolant and its straight-line homotopy to $u$ in the retracting neighborhood. Compose with the retraction.

Finally insert an outer product collar in both manifolds. Extend the PL map over this collar by $p$ times the identity. Identify the enlarged manifolds with the old ones by rescaling longer collars. We still have a homotopy equivalence and now the preimage of the boundary is exactly the boundary.

\topic{Sufficiently large target.} For compact orientable irreducible manifolds with nonempty boundary, the target is sufficiently large or a handlebody \cite[Def.~7.1, Prop.~7.3]{FMQR}. In the first case a closed two-sided incompressible surface of positive genus has injective fundamental group by the loop theorem \cite[Cor.~3.3]{Hat}. It witnesses sufficient largeness in Hamilton's formulation. The relative homeomorphism theorem of Waldhausen in \cite[Lemma 3]{Ham} applies to our proper PL homotopy equivalence that is already a homeomorphism on the boundary. It gives a PL homeomorphism rel boundary.

\topic{Handlebody target.} Choose disjoint meridian disks cutting $P'$ to a ball. Their boundary preimages under $p$ are nullhomotopic in $P$ by \eqref{c21:waldsquare} and injectivity of $\alpha$. By Dehn's lemma \cite[Cor.~3.2]{Hat} they bound embedded disks in $P$. Choose these disks successively, putting a new disk transverse to the earlier disjoint ones. Intersections are circles since their boundaries are disjoint. Replace the portion of the new disk inside a circle innermost on an earlier disk by a pushed-off copy of that innermost subdisk. This removes intersections and creates none. Thus all disks can be taken disjoint.

After cutting, the boundary is a single sphere, by exactly the same boundary surgery as in the target. Every cut component has boundary. Each is irreducible because a sphere in its interior bounds a ball in $P$ and the proper disks, being disjoint from that sphere and meeting $\partial P$, cannot enter the ball. Thus the cut gives one ball. Extend over the disks and then over this ball by coning. Each pair of disk copies uses identical maps, with the side assignment prescribed by $p$. This glues to the required homeomorphism. In both cases preservation of the boundary orientation forces the ambient orientation.\finish

\topic{Why the arrows share an isomorphism.} At the start of the proof the same map $u$ must restrict correctly up to free homotopy on every boundary component. Independent choices of $\alpha$ on the different arrows need not supply such a map. On the other hand, the homotopies correcting $u$ on those components are independent. This accounts for exactly one $\alpha$ per factor but a separate conjugation for each arrow.

As a simple illustration take $P=P'=T^2\times I$. Both inclusions induce isomorphisms. Each boundary torus separately allows every matrix of determinant one. The two squares in \eqref{c21:waldsquare} with a common $\alpha$ force equality of the matrices in product coordinates, just as the product homeomorphism requires.

\section{Completeness}\label{c21:complete}\label{sc:21.8}

\claim{Proof of Theorem~21.1.} A match of links carries complementary regions to regions, preserves the exterior if required and induces a map of the cuts by \sref{st:18.3}{Theorem~18.3}. Its boundary maps are the prescribed lifts of its surface restrictions. The induced isomorphisms of groups satisfy \eqref{c21:eqdiag} by functoriality with changes of connecting paths. The orientation and sheet conditions hold by \hit{c21:liftthm}{Theorem~21.2}. This gives necessity.

Conversely let a diagram isomorphism be given. For each free component use \hit{c21:liftthm}{Theorem~21.2} to choose a PL homeomorphism $h_i$ of its model inducing the selected domain actions and copy matching. Define
\[
               f_i=a'_{\sigma(i)} h_i a_i^{-1}.
\]
For prescribed components take the actual prescribed PL maps. Outer ambiguity in choosing $h_i$ does not affect \eqref{c21:eqdiag}, since changing a domain homomorphism by an inner automorphism only conjugates its composite. The lifts $L(f_i)$ give an oriented map on every boundary of the cut, and the incident copies agree with the selected tree match.

At each region the isomorphism $\alpha_v$ carries the kernel in \sect{c21:partition} to the target kernel. Match the corresponding blocks by \hit{c21:partlem}{Proposition~21.3} and take the quotient isomorphisms of \hit{c21:recover}{Proposition~21.5}. The commuting squares \eqref{c21:eqdiag} descend under these quotients to \eqref{c21:waldsquare} for the actual lifts, using the markings to identify the domains with the boundary surfaces. In particular every factor has one isomorphism serving its entire boundary.

Apply \hit{c21:waldlemma}{Lemma~21.6} to get the simultaneous factor maps. Restore the summing balls by \sref{st:18.5}{Theorem~18.5} and descend through the cut quotient by \sref{st:18.3}{Theorem~18.3}. The tree matching preserves the required exterior and all assigned sides. The ambient and ordinary statements now follow from \sref{st:18.2}{Lemma~18.2} and \sref{sc:18.5}{\S18.5}. No assertion of the configuration calculation is needed.

To compute a diagram, take the finite cut, choose markings by the PL search of \sref{sc:18.8}{\S18.8} after surface classification, and use maximal trees of the one-skeleta to write group presentations. Each remaining edge gives a generator and each triangle a relation \cite[\S1.2]{AT}. The same edge paths compute inclusion words and the sheet involution. For the intersection forms use oriented standard polygonal models or signed transverse intersections of basis cycles. This gives finite data and finishes the proof.\finish

\topic{A second representation.} One may instead store the partition, one group per irreducible factor and the boundary arrows into those groups. These data suffice by the last part of the proof and are invariant by \sref{st:18.5}{Theorem~18.5}. Conversely they reconstruct the regional diagram by the free products \eqref{c21:free}. Thus the two descriptions carry the same classification information.

\section{Reading the diagram in examples}\label{c21:examples}\label{sc:21.9}

\topic{The mixture in Figure~21.1.} Take a zero-framed Hopf pair of annuli and a zero-framed unknotted annulus and disk, with the three groups of surfaces in separate balls. Cutting a thin band in a tube adds a collar to the core exterior. The Hopf pair gives $T^2\times I$ and the isolated band a solid torus \sref{sc:18.9}{\S18.9}. A single disk gives a ball since its one cut boundary is spherical and the bound on reducing cuts is zero. Separating the three groups by spheres and capping gives these three factors. Thus
\[
                 G_v=\Z^2*\Z*1,\qquad
       (z_1,z_2,z_3,z_4)=(z,-z,0,0)
\]
where $z$ generates $H_2(G_v)$. Indeed a wedge of a torus and a circle is a classifying space for $\Z^2*\Z$. Its universal cover consists of planes and lines glued at points with incidence a tree, since a cycle would give a nonempty reduced free product word equal to one. Each finite subtree gives a contractible union by successively retracting leaves. Compact sphere maps into this locally finite complex have image in finite subtrees. Thus the cover is contractible by Whitehead's theorem. The first two tori carry opposite boundary orientations in the product. Consequently the kernel consists of $(a,a,b,c)$. Killing the images of the third and fourth arrows gives $\Z^2$, killing the first two and fourth gives $\Z$, and killing the first three gives the trivial group.

\topic{The signed framing of a band.} Fix a zero-framed product tube $S^1\times D^2$ about an unknot. Write $t\in\R/2\pi\Z$ for the core angle and use an oriented complex coordinate on the disk. For $0<\delta<1$ consider the annuli
\[
        (t,x)\longmapsto(t,x e^{ikt}),\qquad
                   -\delta\le x\le\delta,\quad k\in\Z.
\]
All have the same cut manifold, a solid torus. In the double of the model annulus take $a$ to be the seam at $x=\delta$ traversed in the direction of increasing $t$. Take $b$ around the doubled interval at one fixed $t$, oriented so that $(a,b)$ is a positive basis. Orient the tube by the core followed by the disk. On the exterior torus the positive basis is then the zero longitude followed by the positive meridian of the core, by the outward-normal-first convention.

In each slit disk the circle of the doubled interval can be pushed to the outer circle. In coordinates rotated by $kt$ the slit is constant, so $a$ goes to longitude plus $k$ meridians and $b$ to a meridian. The longitude dies in the exterior and the meridian generates it. The resulting arrow is
\[
                       \Z^2\longrightarrow\Z,\qquad (p,q)\longmapsto kp+q .
\]
The two domain choices $\pm I$ and the target signs preserve this family only at equal $k$, by comparing first the coefficient of $q$ and then that of $p$. With unrestricted torus reparametrization every primitive such row would be equivalent.

\section{Deciding isomorphism with a realization promise}\label{c21:decision}\label{sc:21.10}

Completeness by itself does not decide nonisomorphism. We describe the precise additional input for which the geometric algorithms give this decision. Use fixed surface models, their standard domain presentations, finite presentations for the regional groups and words for all the arrows. For prescribed components supply the actions and sheet assignments of specified model maps, or take identity markings. Require that both inputs arise from surface links with the recorded data, up to isomorphism of the regional groups and choices of paths. This includes all choices of copies and markings. If initially given up to free changes of model, one can absorb these into the markings by \hit{c21:liftthm}{Theorem~21.2}.

\claim{Proposition~21.7.}\label{st:21.7}\label{c21:positive} Isomorphisms have enumerable positive certificates. Under the realization promise there is an algorithm to find a realizing PL model. In particular the partition and quotients of \sect{c21:partition} and \sect{c21:quotients} can be computed on promised inputs.

\pf Try the finite discrete assignments. For every group isomorphism enumerate images of generators in both directions. Require derivations that all relators go to the identity and that both composites equal the identity on generators. Derivations of a word equality in a presented group are enumerable, by writing a difference word as a product of conjugates of relators and their inverses in the free group. For \eqref{c21:eqdiag} use one enumerated conjugator per whole arrow. Treat equality in the outer commutation condition in \eqref{c21:central} likewise. The form conditions are integer matrix checks on known surface abelianizations. Enumerate all these data by increasing total length. Each true isomorphism has finite witnesses and every successful witness is sound.

Now enumerate finite surface subcomplexes in subdivisions of a standard PL sphere with the required labels, choices of a marked complement region and PL model markings. Test the surface condition by links in the subcomplex. PL subdivisions and witnesses can be enumerated by \sref{sc:18.8}{\S18.8}. Every tame input has a PL model of this kind, using a common subdivision of the sphere triangulations and of the source markings. Compute the diagram of each candidate by \sect{c21:complete} and dovetail the positive searches with the given input, keeping its model coordinates fixed. The promise forces eventual success. The same enumeration applies if the exterior point is arbitrary within its chosen region, since it can be moved there. The sphere procedure of \sref{sc:18.5}{\S18.5} on that model now computes the partition, and \eqref{c21:quot} gives finite presentations by adding words killing the indicated generators.\finish

\claim{Corollary~21.8.}\label{st:21.8} On promised inputs any decision procedure for the corresponding geometric match gives one for diagram isomorphism.

\pf Recover two marked realizations. If a prescribed map is given only by its permitted action and copy assignment, enumerate PL model maps and certificates that the induced actions agree up to inner automorphisms. This search succeeds by \hit{c21:liftthm}{Theorem~21.2}. Any one realization of the prescription suffices by \hit{c21:main}{Theorem~21.1}, which uses just this action and assignment. Apply the geometric test. In particular \sref{ch:18}{Chapters 18} and \sref{ch:19}{19} give the direct cases and \sref{ch:20}{Chapter~20} gives the general case with the relative splitting argument of \sref{sc:0.8}{\S0.8}. There is no need to decide in advance whether an arbitrary diagram satisfies the promise.\finish

\backmatter
\renewcommand{\bibname}{References}

\end{document}